\RequirePackage{fix-cm}
\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{bm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[round]{natbib}
\definecolor{citeblue}{HTML}{0071BC}
\definecolor{fndbg}{HTML}{F4F6F9}
\definecolor{fndbd}{HTML}{64748B}
\definecolor{pilbg}{HTML}{FAFBFD}
\definecolor{pilbd}{HTML}{CBD5E1}
\definecolor{pilhdr}{HTML}{EBF0F7}
\definecolor{lembg}{HTML}{FFFFFF}
\definecolor{lembd}{HTML}{94A3B8}
\definecolor{klembg}{HTML}{EBF2FA}
\definecolor{klembd}{HTML}{234B7C}
\definecolor{thmbg}{HTML}{DCE7F5}
\definecolor{thmbd}{HTML}{16324F}
\definecolor{witbg}{HTML}{F7F3EB}
\definecolor{witbd}{HTML}{8A663D}
\definecolor{arrcol}{HTML}{475569}
\usepackage[colorlinks=true,linkcolor=citeblue,citecolor=citeblue,urlcolor=citeblue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{question}{Question}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{claim}[theorem]{Claim}
\newtheorem{fact}[theorem]{Fact}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{setting}[theorem]{Setting}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcounter{algorithm}
\renewcommand{\thealgorithm}{\arabic{algorithm}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbf{E}}
\renewcommand{\Pr}{\mathbf{Pr}}
\newcommand{\Var}{\mathbf{Var}}
\newcommand{\Sph}{\mathbb{S}}
\newcommand{\calN}{\mathcal{N}}
\newcommand{\sign}{\mathrm{sign}}
\newcommand{\clip}{\mathrm{clip}}
\newcommand{\erf}{\mathrm{erf}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\Bern}{\mathrm{Bernoulli}}
\newcommand{\Pois}{\mathrm{Poisson}}
\newcommand{\STAT}{\textnormal{\textsc{STAT}}}
\newcommand{\VC}{\mathrm{VC}}
\newcommand{\err}{\mathrm{err}}
\newcommand{\opt}{\mathrm{OPT}}
\newcommand{\Vecop}{\mathrm{Vec}}
\newcommand{\DN}{\mathcal{D}_{\mathcal{N}}}
\newcommand{\Wrot}{\mathcal{W}_{\alpha,\mathrm{rot}}}
\newcommand{\Dprot}{\mathcal{D}_{p,\mathrm{rot}}}
\newcommand{\DsubG}{\mathcal{D}_{\mathrm{subG}}}

\title{{\fontsize{15.2}{19}\selectfont\normalfont Tight Bounds for Smoothed Agnostic Learning of Halfspaces}}
\author{
Xiaoyu Li\\
University of New South Wales\\
\texttt{xiaoyu.li2@unsw.edu.au}
}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study smoothed agnostic learning of halfspaces, where a learner receives labeled examples from a distribution $D$ on $\R^d \times \{\pm 1\}$ and competes with the optimal halfspace error $\opt_\sigma$ under $\sigma$-Gaussian input perturbations. For subgaussian marginals, $L_1$-polynomial regression achieves error $\opt_\sigma + \varepsilon$ in complexity $d^{\tilde{O}(1/\sigma^2 \log\mspace{1.8mu}(1/\varepsilon))}$, whereas existing Statistical Query (SQ) lower bounds under Gaussian marginals give $d^{\Omega(1/\sigma^2 + \log\mspace{1.8mu}(1/\varepsilon))}$. This leaves open the exact joint dependence on $(\sigma, \varepsilon)$, learnability under heavy-tailed marginals where high-degree polynomials fail to be integrable, and whether $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$-time algorithms achieve $O(\opt_\sigma) + \varepsilon$ (Open Problems~1 and~2 of Diakonikolas and Kane, 2026).

We resolve all three questions. Under standard Gaussian marginals, de la Vall\'{e}e Poussin Hermite tapering and oscillatory dual witnesses show that the minimax $L_1(\calN)$ degree vanishes if and only if $\varepsilon \ge \frac{2}{\pi}\arctan\mspace{1.8mu}(1/\sigma)$, scales as $\Theta\mspace{1.5mu}\bigl(\frac{1 + \log\mspace{1.8mu}(1 + \sigma/\varepsilon)}{(\sigma + \varepsilon)^2}\bigr)$ for $\sigma \le 1$, and scales as $\Theta\mspace{1.5mu}\bigl(\lceil \frac{\log\mspace{1.8mu}(1/(\sigma\varepsilon))}{\log\mspace{1.8mu}(1 + \sigma^2)}\rceil\bigr)$ for $\sigma > 1$, yielding matching PAC and SQ bounds. For rotationally invariant sub-Weibull ($\alpha \in (0, 2]$\kern0.06em) and finite-$p$-th-moment ($p \ge 1$) marginals with $\sigma \le 1$, spherical shell-normalized $L_1$-regression and two-shell scale mixtures give tight degree rates $\Theta_\alpha\mspace{1.5mu}\bigl(\min\mspace{1.8mu}\{\varepsilon^{-2}, \frac{(1 + \log\mspace{1.8mu}(1 + \sigma/\varepsilon))^{2/\alpha}}{(\sigma + \varepsilon)^2}\}\bigr)$ and $\Theta_p\mspace{1.5mu}\bigl(\min\mspace{1.8mu}\{\varepsilon^{-2}, \sigma^{-\frac{2p}{p+1}}\varepsilon^{-\frac{2}{p+1}}\}\bigr)$. Finally, on $1$-subgaussian marginals, even-degree Veronese embeddings rule out $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ SQ algorithms for $C\cdot\opt_\sigma + \varepsilon$ at $1/\sigma = \Theta_a(d^a)$, while conic hinge regression achieves $O\mspace{1.5mu}\bigl((1 + \frac{1}{\sigma})\opt_\sigma\,\sqrt{\log\mspace{1.8mu}(e/\opt_\sigma)}\bigr) + \varepsilon$ in $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ time.
\end{abstract}

\newpage
{\small\renewcommand{\baselinestretch}{1.04}\selectfont\setlength{\parskip}{0.35pt}\hypersetup{linkcolor=black}\setcounter{tocdepth}{2}\tableofcontents}
\newpage

\section{Introduction}\label{sec:intro}

\subsection{Background and Motivation}\label{ssec:background}

A halfspace, or Linear Threshold Function (LTF), is any Boolean-valued function $f : \R^d \to \{\pm 1\}$ of the form $f(x) = \sign\mspace{1.8mu}(w \cdot x - t)$ for a unit weight vector $w \in \Sph^{d-1}$ and a threshold $t \in \R$. Learning an unknown halfspace from labeled examples is a foundational problem in machine learning and computational learning theory, tracing back to the Perceptron algorithm~\citep{rosenblatt1958perceptron} and motivating core algorithmic frameworks throughout supervised learning~\citep{odonnell2014analysis,diakonikolas2023algorithmic}. While halfspaces are efficiently learnable via linear programming in Valiant's realizable PAC model~\citep{valiant1984theory}, their computational complexity changes drastically in the presence of adversarial label noise.

In the agnostic learning model~\citep{haussler1992decision,kearns1994toward}, the learner is given i.i.d.\ samples $(x, y)$ from an arbitrary joint distribution $D$ on $\R^d \times \{\pm 1\}$ and an excess error parameter $\varepsilon > 0$, and the goal is to output a hypothesis $h : \R^d \to \{\pm 1\}$ satisfying
\[
\Pr_{(x,y)\sim D}\mspace{1.8mu}\bigl[h(x) \neq y\bigr] \;\le\; \opt_0\mspace{1.8mu}(D) + \varepsilon, \qquad \text{where} \quad \opt_0\mspace{1.8mu}(D) \;:=\; \inf_{f \in \mathcal{H}_d}\Pr_{(x,y)\sim D}\mspace{1.8mu}\bigl[f(x) \neq y\bigr]
\]
denotes the misclassification error of the best-fit halfspace in $\mathcal{H}_d$. Importantly, no assumptions are placed on the conditional label distribution. Although $O(d/\varepsilon^2)$ samples information-theoretically suffice to agnostically learn $\mathcal{H}_d$ across all distributions~\citep{blumer1989learnability}, distribution-free agnostic learning of halfspaces is computationally intractable even up to weak relative approximations under standard complexity and worst-case lattice assumptions~\citep{daniely2016complexity,diakonikolas2022cryptographic,tiegel2023hardness}.

One well-studied route around distribution-free hardness is to impose structural assumptions on the marginal distribution $D_x$ over feature vectors, such as Gaussianity or log-concavity. Under standard Gaussian marginals $D_x = \calN(0, I_d)$, the $L_1$-polynomial regression algorithm of \citet{kalai2008agnostically} achieves error $\opt_0\mspace{1.8mu}(D) + \varepsilon$ in $d^{O(1/\varepsilon^2)}$ samples and time, and a sequence of Statistical Query (SQ) and cryptographic reductions proved matching $d^{\Omega(1/\varepsilon^2)}$ computational lower bounds~\citep{goel2020statistical,diakonikolas2020near,diakonikolas2021optimality,diakonikolas2023near}. If one relaxes the error benchmark on Gaussian or isotropic log-concave marginals to a constant-factor approximation $O(\opt_0\mspace{1.8mu}(D)) + \varepsilon$, localization and non-convex optimization algorithms run in $\poly\mspace{1.8mu}(d, 1/\varepsilon)$ time~\citep{awasthi2017power,diakonikolas2018learning,diakonikolas2021proper,diakonikolas2022general}.

A complementary route, introduced by \citet{chandrasekaran2024smoothed} in the spirit of smoothed analysis of algorithms~\citep{spielman2004smoothed}, relaxes the comparator benchmark by evaluating candidate halfspaces under slight Gaussian perturbations of the inputs. To make our discussion concrete, we recall the smoothed agnostic learning model below.

\begin{definition}[Smoothed Agnostic Learning of Halfspaces~\citep{chandrasekaran2024smoothed}]\label{def:intro-smoothed}
Let $\mathcal{D}_x$ be a family of marginal distributions on $\R^d$. Given $\sigma > 0$, $\varepsilon \in (0, 1/2)$, and i.i.d.\ samples from a distribution $D$ on $\R^d \times \{\pm 1\}$ whose $x$-marginal satisfies $D_x \in \mathcal{D}_x$, an algorithm agnostically learns $\mathcal{H}_d$ in the \emph{$\sigma$-smoothed setting} if with probability at least $2/3$ it outputs a hypothesis $h : \R^d \to \{\pm 1\}$ such that $\Pr_{(x,y)\sim D}\mspace{1.8mu}[h(x) \neq y] \le \opt_\sigma\mspace{1.8mu}(D) + \varepsilon$, where
\begin{equation}\label{eq:intro-opt-sigma}
\opt_\sigma\mspace{1.8mu}(D) \;:=\; \inf_{f \in \mathcal{H}_d} \E_{z \sim \calN(0, I_d)}\left[\Pr_{(x,y)\sim D}\mspace{1.8mu}\bigl[f(x + \sigma z) \neq y\bigr]\right].
\end{equation}
\end{definition}

Some comments are in order. Note that as $\sigma \downarrow 0$ one recovers the standard agnostic benchmark $\opt_0\mspace{1.8mu}(D)$, whereas for $\sigma > 0$ the learner's unsmoothed $0$-$1$ error is compared against the optimal $\sigma$-perturbed halfspace error $\opt_\sigma\mspace{1.8mu}(D)$. Equivalently, introducing the Gaussian smoothing operator $T_\sigma f(x) := \E_{z \sim \calN(0, I_d)}\mspace{1.8mu}[f(x + \sigma z)]$, each halfspace $f_{w,t}(x) = \sign\mspace{1.8mu}(w \cdot x - t)$ is replaced inside the comparator by a smooth univariate profile satisfying
\begin{align*}
T_\sigma f_{w,t}(x) &\;=\; \erf\mspace{2mu}\left(\frac{w \cdot x - t}{\sqrt{2}\sigma}\right), \\
\E_{(x,y)\sim D}\mspace{1.8mu}\bigl[\bigl|T_\sigma f_{w,t}(x) - y\bigr|\bigr] &\;=\; 2\,\E_{z \sim \calN(0, I_d)}\left[\Pr_{(x,y)\sim D}\mspace{1.8mu}\bigl[f_{w,t}(x + \sigma z) \neq y\bigr]\right].
\end{align*}
The central goal in this model is to determine the computational and statistical complexity of smoothed agnostic learning as a function of the dimension $d$, the inverse smoothing scale $1/\sigma$, and the inverse excess error $1/\varepsilon$ across natural families $\mathcal{D}_x$.

On the algorithmic side, \citet{chandrasekaran2024smoothed} showed that $L_1$-polynomial regression learns halfspaces (and more general low-intrinsic-dimension concepts) on $1$-subgaussian marginals in complexity $d^{\tilde{O}(1/\sigma^2 + \log^2\mspace{1.8mu}(1/\varepsilon))}$. \citet{koehler2025agnostic} subsequently sharpened the polynomial approximation analysis via constructive Carleman moment bounds, improving the complexity on subgaussian marginals to $d^{\tilde{O}(\min\mspace{1.8mu}\{1/\sigma^2\log\mspace{1.8mu}(1/\varepsilon),\, 1/\varepsilon^2\})}$ and extending to sub-exponential marginals in $d^{\tilde{O}(1/\sigma^2\log^2\mspace{1.8mu}(1/\varepsilon))}$ (see also \citet{kou2025smoothed} for a Boolean hypercube analogue). Most recently, \citet{diakonikolas2026smoothed} initiated the computational hardness theory of smoothed agnostic learning, proving via linear-programming duality that even under standard Gaussian marginals $D_x = \calN(0, I_d)$, any Statistical Query learner requires complexity $d^{\Omega(1/\sigma^2 + \log\mspace{1.8mu}(1/\varepsilon))}$.

Despite this progress, three basic gaps remain in our understanding of smoothed agnostic halfspace learning. To begin with, even in the cleanest setting of standard Gaussian marginals $D_x = \calN(0, I_d)$ with $\sigma \le 1$, the known upper bound exponent $\tilde{O}(\sigma^{-2}\log\mspace{1.8mu}(1/\varepsilon))$ is a \emph{product} of $\sigma^{-2}$ and $\log\mspace{1.8mu}(1/\varepsilon)$, whereas the SQ lower bound exponent $\Omega(\sigma^{-2} + \log\mspace{1.8mu}(1/\varepsilon))$ of \citet{diakonikolas2026smoothed} is a \emph{sum}. Whenever $\sigma$ and $\varepsilon$ decay jointly (for instance along $\varepsilon = \sigma^3$ or $\varepsilon = \sigma/\log\mspace{1.8mu}(1/\sigma)$\kern0.06em), the ratio between these two exponents grows unboundedly, and for large smoothing $\sigma > 1$ neither the exact constant-classifier threshold nor the geometric decay rate in $\sigma$ was known.

Beyond sub-exponential tails, the Carleman power-series framework of \citet{koehler2025agnostic} diverges once directional moments grow faster than $k!$ (stretched-exponential sub-Weibull laws with tail exponent $\alpha \in (0, 1)$\kern0.06em), and breaks down altogether under heavy-tailed marginals with only $p \ge 1$ finite moments, where polynomials of degree above $p$ need not even lie in $L_1(D_x)$ (posed as Open Problem~2 in \citet{diakonikolas2026smoothed}). Finally, because achieving $\opt_\sigma + \varepsilon$ requires $d^{\Omega(1/\sigma^2)}$ complexity even on Gaussian inputs, \citet{diakonikolas2026smoothed} posed as Open Problem~1 whether relaxing to an \emph{approximate} guarantee $O(\opt_\sigma) + \varepsilon$ admits a $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$-time algorithm across subgaussian marginals, or whether computational hardness persists. These three gaps motivate the central question of our work:

\begin{question}\label{q:main}
Across ambient dimension $d$, smoothing parameter $\sigma > 0$, and excess error $\varepsilon > 0$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item What is the exact minimax polynomial degree and Statistical Query complexity of smoothed agnostic halfspace learning under standard Gaussian marginals across all regimes of $(\sigma, \varepsilon)$?
\item Does sub-exponential ($d^{o(1/\varepsilon^2)}$) smoothed agnostic learning survive beyond Carleman's condition, under stretched-exponential sub-Weibull ($\alpha \in (0, 1)$\kern0.06em) and heavy-tailed finite-$p$-th-moment ($p \ge 1$) marginals, and what are the tight complexity rates?
\item Does there exist a $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$-time algorithm achieving constant-factor error $C \cdot \opt_\sigma\mspace{1.8mu}(D) + \varepsilon$ across $1$-subgaussian marginals, and what is the strongest proper guarantee achievable in $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ time?
\end{enumerate}
\end{question}

Before stating our answers to Question~\ref{q:main}, we briefly recall the Statistical Query model~\citep{kearns1998efficient}, in which our unconditional computational lower bounds are proved.

\paragraph{Statistical Query model.}
Rather than accessing individual labeled samples directly, a Statistical Query (SQ) algorithm interacts with the unknown distribution $D$ on $\R^d \times \{\pm 1\}$ by querying expectations of bounded functions up to an adversarial tolerance $\tau > 0$.

\begin{definition}[\textsc{STAT} Oracle~\citep{kearns1998efficient,feldman2017statistical}]\label{def:intro-stat}
Let $D$ be a distribution on $\R^d \times \{\pm 1\}$ and let $\tau > 0$. Given any measurable query function $q : \R^d \times \{\pm 1\} \to [-1, 1]$, the oracle $\STAT_D\mspace{1.8mu}(\tau)$ returns a real number $v$ satisfying
\[
\Bigl|v - \E_{(x,y)\sim D}\mspace{1.8mu}\bigl[q(x, y)\bigr]\Bigr| \;\le\; \tau.
\]
\end{definition}

The complexity of an adaptive randomized SQ algorithm is measured by its total query count $Q$ (analogous to running time) and the inverse tolerance $1/\tau$ (where tolerance $\tau$ corresponds heuristically to concentration from $\Theta(1/\tau^2)$ i.i.d.\ samples). With the exception of Gaussian elimination over finite fields, nearly all standard algorithmic techniques in machine learning, including $L_1$ and $L_2$ polynomial regression, moment and tensor methods, convex surrogate minimization, and gradient descent, are implementable in the SQ model~\citep{blum1994weakly,feldman2017general,feldman2017statistical,brennan2021statistical}.

\subsection{Our Results}\label{ssec:results}

We resolve Parts~(1), (2), and~(3) of Question~\ref{q:main} across all parameter regimes. Throughout, we assume $d \ge 6$ and $\varepsilon \in (0, 1/8]$; algorithmic upper bounds run in the unit-cost real-RAM PAC model (solving all empirical subproblems explicitly via Gram--Schmidt QR and projected subgradient descent without black-box conic calls), while unconditional lower bounds hold against adaptive randomized $\STAT\mspace{1.8mu}(\tau)$ algorithms (supplemented in Theorem~\ref{thm:main3-informal}(2) by conditional Boolean Turing-machine PAC hardness under worst-case $\mathrm{GapSVP}$; see Setting~\ref{set:quotient}). Table~\ref{tab:summary} summarizes the resulting phase diagram.

\begin{table}[t]
\centering
\caption{Tight polynomial degree and $\STAT\mspace{1.8mu}(\tau)$ complexity phase diagram for $\sigma$-smoothed agnostic learning of halfspaces $\mathcal{H}_d$ ($d \ge 6$, $\varepsilon \in (0, 1/8]$\kern0.06em), with $A_\sigma := \frac{1}{\pi}\arctan\mspace{1.8mu}(1/\sigma) \in (0, 1/2)$.}
\label{tab:summary}
\footnotesize
\setlength{\tabcolsep}{4.2pt}
\resizebox{\textwidth}{!}{\begin{tabular}{llll}
\toprule
Marginal family & Regime & Tight PAC / $\STAT$ degree rate & Reference \\
\midrule
Gaussian $\calN(0, I_d)$ ($\varepsilon \ge \frac{4}{3} A_\sigma$) & All $\sigma > 0$, large error & $m = 0$ ($O(\varepsilon^{-2})$ majority vote) & Thm.~\ref{thm:main1-informal} \\
Gaussian $\calN(0, I_d)$ ($\sigma \in (0, 1]$\kern0.06em) & $\varepsilon < 2 A_\sigma$ & $\Theta\left(\dfrac{1 + \log\mspace{1.8mu}(1 + \sigma/\varepsilon)}{(\sigma + \varepsilon)^2}\right)$ & Thm.~\ref{thm:main1-informal} \\
Gaussian $\calN(0, I_d)$ ($\sigma > 1$) & $\varepsilon < 2 A_\sigma$ & $\Theta\left(\left\lceil \dfrac{\log\mspace{1.8mu}(1/(\sigma\varepsilon))}{\log\mspace{1.8mu}(1 + \sigma^2)}\right\rceil\right)$ & Thm.~\ref{thm:main1-informal} \\
Sub-Weibull $\Wrot\mspace{1.2mu}(d)$ & $\alpha \in (0, 2]$, $\sigma \in (0, 1]$ & $\Theta_\alpha\left(\min\mspace{1.8mu}\left\{\varepsilon^{-2},\, \dfrac{(1 + \log\mspace{1.8mu}(1 + \sigma/\varepsilon))^{2/\alpha}}{(\sigma + \varepsilon)^2}\right\}\right)$ & Thm.~\ref{thm:main2-informal}(1) \\
Heavy-tailed $\Dprot\mspace{1.2mu}(d)$ & $p \ge 1$, $\sigma \in (0, 1]$ & $\Theta_p\left(\min\mspace{1.8mu}\left\{\varepsilon^{-2},\, \sigma^{-\frac{2p}{p+1}}\varepsilon^{-\frac{2}{p+1}}\right\}\right)$ & Thm.~\ref{thm:main2-informal}(2) \\
$1$-Subgaussian $\DsubG\mspace{1.2mu}(d)$ ($C \cdot \opt_\sigma + \varepsilon$) & $1/\sigma = \Theta_a(d^a)$ vs.\ all $\sigma > 0$ & $\exp\mspace{1.8mu}(\Omega((a\log d)^{16/13}))$ SQ vs.\ conic hinge & Thm.~\ref{thm:main3-informal} \\
\bottomrule
\end{tabular}}
\end{table}

Our characterization under Gaussian marginals determines the exact univariate minimax $L_1(\calN)$ approximation degree
\[
m^*_{\calN}(\sigma, \eta) \;:=\; \min\mspace{1.8mu}\Bigl\{m \in \N_0 : \sup_{t \in \R}\inf_{p \in \mathcal{P}_m}\E_{G \sim \calN(0,1)}\mspace{1.8mu}\bigl[\bigl|T_\sigma f_t(G) - p(G)\bigr|\bigr] \le \eta\Bigr\}
\]
for every pair $(\sigma, \eta) \in (0, \infty)^2$ (where $f_t(u) = \sign\mspace{1.8mu}(u - t)$ and $\mathcal{P}_m$ denotes real univariate polynomials of degree at most $m$), and translates this degree into matching PAC upper bounds and SQ lower bounds.

\begin{theorem}[All-Regime Gaussian Characterization; Formal Version in Theorem~\ref{thm:char1_gaussian}]\label{thm:main1-informal}
Let $A_\sigma := \frac{1}{\pi}\arctan\mspace{1.8mu}(1/\sigma) \in (0, 1/2)$. The following statements hold:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \textbf{Exact minimax $L_1(\calN)$ approximation degree:} For all $\sigma, \eta > 0$, we have $m^*_{\calN}(\sigma, \eta) = 0$ if and only if $\eta \ge 2 A_\sigma$, and for $\eta \in (0, 2 A_\sigma)$,
\[
m^*_{\calN}(\sigma, \eta) \;=\;
\begin{cases}
\Theta\left(\dfrac{1 + \log\mspace{1.8mu}(1 + \sigma/\eta)}{(\sigma + \eta)^2}\right) & \text{if } \sigma \in (0, 1], \\[10pt]
\Theta\left(\left\lceil \dfrac{\log\mspace{1.8mu}(1/(\sigma\eta))}{\log\mspace{1.8mu}(1 + \sigma^2)}\right\rceil\right) & \text{if } \sigma > 1,
\end{cases}
\]
whereas sharp Hermite truncation of $T_\sigma f_0$ at degree $m = 2\lceil 1/\sigma^2\rceil$ incurs exact $L_1(\calN)$ remainder
\[
\bigl\|R^{\mathrm{sharp}}_{2\lceil 1/\sigma^2\rceil}\bigr\|_{L_1(\calN)} \;=\; \left(\frac{4 e^{-1}}{\pi^{5/2}} + o_{\sigma \downarrow 0}(1)\right)\sigma\log\mspace{1.8mu}(1/\sigma) \qquad \text{as } \sigma \downarrow 0.
\]
\item \textbf{Algorithmic upper bound:} For all $d \ge 6$, $\sigma > 0$, and $\varepsilon \in (0, 1/8]$, degree-$m$ $L_1$-polynomial regression at $m = \widehat{m}_{\calN}(\sigma, \varepsilon)$ (matching the rate in Item~(1) at $\eta = \varepsilon$) learns $\mathcal{H}_d$ under $D_x = \calN(0, I_d)$ to error $\opt_\sigma\mspace{1.8mu}(D) + \varepsilon$ with probability at least $2/3$ using $n = O\mspace{1.5mu}\bigl(\varepsilon^{-2}\binom{d+m}{m}\bigr)$ samples and $\poly\mspace{1.8mu}\bigl(n, \binom{d+m}{m}\bigr)$ real-RAM operations (reducing for $\varepsilon \ge \frac{4}{3} A_\sigma$ to $O(\varepsilon^{-2})$ dimension-free empirical majority vote).
\item \textbf{Statistical Query lower bound:} There exist universal constants $c_0 > 0$ and $C_0 \ge 4096$ such that for all $\sigma > 0$, $\varepsilon \in (0, \frac{2}{3} A_\sigma] \cap (0, 1/8]$, $m_{\mathrm{LB}} := \max\mspace{1.8mu}\{1, m^*_{\calN}(\sigma, 3\varepsilon)\}$, and every sufficiently large dimension $d \ge d_{\min,\STAT,\calN}(\sigma, \varepsilon)$, any adaptive randomized SQ algorithm achieving error $\opt_\sigma\mspace{1.8mu}(D) + \varepsilon$ with probability at least $2/3$ under $D_x = \calN(0, I_d)$ satisfies
\[
Q \;\ge\; \exp\mspace{1.8mu}\bigl(c_0\sqrt{d}\bigr) \qquad \text{or} \qquad \tau \;<\; 2\,d^{-m_{\mathrm{LB}}/8}.
\]
\end{enumerate}
\end{theorem}

Some comments are in order. Notice that for $\sigma \in (0, 1]$, the factor in the numerator of $m^*_{\calN}(\sigma, \varepsilon)$ is $\log\mspace{1.8mu}(1 + \sigma/\varepsilon)$ rather than $\log\mspace{1.8mu}(1/\varepsilon)$. When $\varepsilon \ge \sigma$, this numerator collapses to $\Theta(1)$ and recovers the unsmoothed $O(1/\varepsilon^2)$ rate smoothly; when $\varepsilon \ll \sigma$, the exponent is genuinely multiplicative in $\sigma^{-2}$ and $\log\mspace{1.8mu}(1 + \sigma/\varepsilon)$, closing the product-versus-sum gap of \citet{koehler2025agnostic} and \citet{diakonikolas2026smoothed}. Moreover, for large smoothing $\sigma > 1$, every halfspace is nearly balanced after $\sigma$-perturbation: its advantage over the optimal constant sign classifier cannot exceed $A_\sigma = \frac{1}{\pi}\arctan\mspace{1.8mu}(1/\sigma) \asymp \frac{1}{\pi\sigma}$, so empirical majority vote suffices whenever $\varepsilon \ge \frac{4}{3} A_\sigma$, and below that threshold each additional polynomial degree buys a geometric factor of $(1 + \sigma^2)^{-1/2}$ in $L_1(\calN)$ error.

\begin{remark}[Explicit Separations Along Joint Scaling Curves]\label{rem:main1}
Along the joint crossover curve $\varepsilon = \sigma/\log\mspace{1.8mu}(1/\sigma)$ ($\sigma \in (0, 1/8]$\kern0.06em), Theorem~\ref{thm:main1-informal} gives degree $\Theta(\sigma^{-2}\log\log\mspace{1.8mu}(1/\sigma))$, which strictly improves upon both the unsmoothed $L_1$ bound $O(\varepsilon^{-2}) = O(\sigma^{-2}\log^2\mspace{1.8mu}(1/\sigma))$~\citep{kalai2008agnostically} and the sharp-truncation / Carleman bound $O(\sigma^{-2}\log\mspace{1.8mu}(1/\varepsilon)) = O(\sigma^{-2}\log\mspace{1.8mu}(1/\sigma))$~\citep{koehler2025agnostic,diakonikolas2026smoothed}. Conversely, along $\varepsilon = \sigma^3$, Theorem~\ref{thm:main1-informal}(3) forces SQ degree $m_{\mathrm{LB}} = \Theta(\sigma^{-2}\log\mspace{1.8mu}(1/\sigma))$, strictly dominating the additive bound $\Omega(\sigma^{-2} + \log\mspace{1.8mu}(1/\varepsilon)) = \Omega(\sigma^{-2})$ of \citet{diakonikolas2026smoothed}. At large smoothing $\sigma = 100$, Proposition~\ref{wit:separations}(1) certifies the exact finite degrees $m^*_{\calN}(100, 10^{-2}) = 0$ and $m^*_{\calN}(100, 10^{-5}) = 2$.
\end{remark}

We next turn to Part~(2) of Question~\ref{q:main} (Open Problem~2 of \citet{diakonikolas2026smoothed}) and characterize smoothed agnostic learning beyond sub-exponential tails. Specifically, for fixed $\alpha \in (0, 2]$ and fixed $p \ge 1$, we consider the families $\Wrot\mspace{1.2mu}(d)$ and $\Dprot\mspace{1.2mu}(d)$ of $O(d)$-invariant marginals $D_x$ on $\R^d$ whose one-dimensional projections satisfy, respectively,
\begin{align*}
\sup_{u \in \Sph^{d-1}}\Pr\mspace{1.8mu}\bigl[|u \cdot X| > t\bigr] &\;\le\; 2\exp\mspace{1.8mu}\bigl(-(t / 4^{1/\alpha})^\alpha\bigr) \qquad (\forall t > 0), \\
\sup_{u \in \Sph^{d-1}}\bigl(\E\mspace{1.8mu}\bigl[|u \cdot X|^p\bigr]\bigr)^{1/p} &\;\le\; B_p := 2\bigl(\E_{G \sim \calN(0,1)}\mspace{1.8mu}\bigl[|G|^p\bigr]\bigr)^{1/p}.
\end{align*}

\begin{theorem}[Phase Transitions Under Rotational Sub-Weibull and Heavy-Tailed Marginals; Formal Version in Theorem~\ref{thm:char2_tails}]\label{thm:main2-informal}
Let $(\sigma, \varepsilon) \in (0, 1] \times (0, 1/8]$. The following characterizations hold:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \textbf{Sub-Weibull marginals ($\alpha \in (0, 2]$\kern0.06em):} Let
\[
F_\alpha(\sigma, \varepsilon) \;:=\; \min\mspace{1.8mu}\left\{\varepsilon^{-2},\; \frac{(1 + \log\mspace{1.8mu}(1 + \sigma/\varepsilon))^{2/\alpha}}{(\sigma + \varepsilon)^2}\right\}.
\]
For every $d \ge \max\mspace{1.8mu}\{6, \lceil C'_\alpha\log\mspace{1.8mu}(1/\varepsilon)\rceil\}$, spherical shell-normalized $L_1$-regression at uniform shell degree $M = \lceil K^{\mathrm{deg}}_\alpha F_\alpha(\sigma, \varepsilon)\rceil$ achieves error $\opt_\sigma\mspace{1.8mu}(D) + \varepsilon$ with probability at least $2/3$ across $\Wrot\mspace{1.2mu}(d)$ using $n = \tilde{O}_\alpha(\varepsilon^{-3}\log\mspace{1.8mu}(e/\sigma))\,\binom{d+M}{M}$ samples and $\poly\mspace{1.8mu}(n, \binom{d+M}{M})$ real-RAM operations. Conversely, for $\varepsilon \in (0, c_{0,\alpha}]$ and $d \ge d_{\min,\STAT,\alpha}(\sigma, \varepsilon)$, any randomized SQ learner on $\Wrot\mspace{1.2mu}(d)$ requires $Q \ge \exp\mspace{1.8mu}(c_0\sqrt{d})$ queries or tolerance $\tau < 2\,d^{-\Omega_\alpha(F_\alpha(\sigma, \varepsilon))}$.
\item \textbf{Heavy-tailed marginals ($p \ge 1$):} Let
\[
m^*_p(\sigma, \varepsilon) \;:=\; \min\mspace{1.8mu}\left\{\varepsilon^{-2},\; \sigma^{-\frac{2p}{p+1}}\varepsilon^{-\frac{2}{p+1}}\right\}.
\]
For every $d \ge 6$, spherical shell-normalized $L_1$-regression at uniform degree $M = \lceil K^{\mathrm{deg}}_p m^*_p(\sigma, \varepsilon)\rceil$ achieves error $\opt_\sigma\mspace{1.8mu}(D) + \varepsilon$ with probability at least $2/3$ across $\Dprot\mspace{1.2mu}(d)$ with sample complexity $n = \tilde{O}_p(\varepsilon^{-3}\log\mspace{1.8mu}(e/\sigma))\,\binom{d+M}{M}$ and $\poly\mspace{1.8mu}(n, \binom{d+M}{M})$ real-RAM operations. Conversely, for $\varepsilon \in (0, c_{0,p}]$ and $d \ge d_{\min,\STAT,p}(\sigma, \varepsilon)$, any randomized SQ learner on $\Dprot\mspace{1.2mu}(d)$ requires $Q \ge \exp\mspace{1.8mu}(c_0\sqrt{d})$ queries or tolerance $\tau < 2\,d^{-\Omega_p(m^*_p(\sigma, \varepsilon))}$.
\item \textbf{Statistical sample bound and clipped 1D separation:} Inefficient empirical $0$-$1$ risk minimization over $\mathcal{H}_d$ achieves error $\opt_\sigma\mspace{1.8mu}(D) + \varepsilon$ using $O(d/\varepsilon^2)$ samples on every distribution $D$. Moreover, on any marginal with directional $p$-th moment at most $B_p$, every $T_\sigma f_{w^*,t^*}$ admits a univariate polynomial $P$ satisfying
\[
\E_{D_x}\mspace{1.8mu}\Bigl[\bigl|\clip_{[-1,1]}\mspace{1.8mu}\bigl(P(w^* \cdot X)\bigr) - T_\sigma f_{w^*,t^*}(X)\bigr|\Bigr] \;\le\; \varepsilon, \qquad \deg P \;=\; O_p\left(\frac{\sqrt{\log\mspace{1.8mu}(1/\varepsilon)}}{\sigma\varepsilon^{1/p}} + \log\mspace{1.8mu}(1/\varepsilon)\right),
\]
whereas $\Dprot\mspace{1.2mu}(d)$ contains an explicit Pareto scale mixture on which every unclipped polynomial of degree at least $p + 1$ has infinite $L_1(D_x)$ norm along every direction.
\end{enumerate}
\end{theorem}

Some comments are in order. Theorem~\ref{thm:main2-informal} reveals that smoothed agnostic learning remains strictly sub-exponential ($d^{o(1/\varepsilon^2)}$ for fixed $\sigma$) even when only $p = 1$ moment exists ($d^{\tilde{O}(\sigma^{-1}\varepsilon^{-1})}$) or when moments grow faster than Carleman's threshold ($\alpha \in (0, 1)$\kern0.06em), yet undergoes a sharp phase transition between stretched-exponential and power-law tails. Specifically, for fixed $\sigma \in (0, 1)$, every sub-Weibull exponent $\alpha \in (0, 2]$ enjoys polylogarithmic degree growth $\Theta_\alpha(\log^{2/\alpha}\mspace{1.8mu}(1/\varepsilon))$, whereas finite $p$-th moments force polynomial degree growth $\Theta_p(\varepsilon^{-2/(p+1)})$ (for example, $\Theta(\varepsilon^{-2/3})$ under bounded covariance $p = 2$).

\begin{remark}[Separation Between 1D Clipped Approximation and High-Dimensional Search]\label{rem:main2}
At $p = 2$ and $\sigma = 1$, Item~(3) of Theorem~\ref{thm:main2-informal} shows that if the target direction $w^*$ were known, a clipped polynomial of degree $\tilde{O}(\varepsilon^{-1/2})$ would approximate $T_1 f_{w^*,t^*}$ within $\varepsilon$ in $L_1(D_x)$. Because $\{x \mapsto \clip_{[-1,1]}\mspace{1.8mu}(P(w \cdot x))\}$ is nonlinear in $w$, however, this 1D bound does not yield a low-dimensional linear feature space, and Item~(2) proves that any SQ learner must pay the strictly larger exponent $\Omega(\varepsilon^{-2/3})$. Note also that normalizing inputs radially onto $\sqrt{d-3}\,\Sph^{d-1}$ keeps all shell basis functions bounded even at $p = 1$ where $\E\|X\|_2^2 = \infty$.
\end{remark}

Finally, we address Part~(3) of Question~\ref{q:main} (Open Problem~1 of \citet{diakonikolas2026smoothed}) across the class $\DsubG\mspace{1.2mu}(d)$ of $1$-subgaussian marginals on $\R^d$ ($\Pr\mspace{1.8mu}[|u \cdot X| > t] \le 2 e^{-t^2/2}$ for all $u \in \Sph^{d-1}$ and $t > 0$).

\begin{theorem}[Dichotomy for Approximate Smoothed Learning; Formal Version in Theorem~\ref{thm:char3_approx}]\label{thm:main3-informal}
Let $d \ge 6$. The following three statements hold:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \textbf{Sharp comparator transfer:} For every distribution $D$ on $\R^d \times \{\pm 1\}$ and every $\sigma > 0$, affine halfspaces $\mathcal{H}_d$ and homogeneous halfspaces $\mathcal{H}_{d,0}$ satisfy the sharp inequalities
\[
\opt_0\mspace{1.8mu}(D) \;\le\; \opt_\sigma\mspace{1.8mu}(D), \qquad \opt_{0,\mathrm{hom}}\mspace{1.8mu}(D) \;\le\; 2\,\opt_{\sigma,\mathrm{hom}}\mspace{1.8mu}(D),
\]
where neither constant $1$ nor $2$ can be improved in any dimension $d \ge 6$. Consequently, unsmoothed constant-factor algorithms immediately yield $\poly\mspace{1.8mu}(d, 1/\varepsilon)$-time ($\sigma$-independent) PAC guarantees $O(\opt_\sigma\mspace{1.8mu}(D)) + \varepsilon$ on $\calN(0, I_d)$ and $O(\opt_{\sigma,\mathrm{hom}}\mspace{1.8mu}(D)) + \varepsilon$ on isotropic log-concave marginals.
\item \textbf{Super-polynomial SQ impossibility across polynomial inverse smoothing scales:} For every fixed $a \in (0, 1]$ and all sufficiently large $d \ge d_0(a)$, there exist a smoothing scale $\sigma_{\mathrm{Ver}}(d, a)$ with $1/\sigma_{\mathrm{Ver}}(d, a) = \Theta_a(d^a)$ and an ensemble of distributions $\{D_v\}_{v \in \mathcal{V}}$ supported on $\Sph^{d-1} \times \{\pm 1\}$ with $D_x \in \DsubG\mspace{1.2mu}(d)$ satisfying
\[
\frac{1}{2}\exp\mspace{1.8mu}\bigl(-c'_{\mathrm{Ver},1}(a\log d)^{2/13}\bigr) \;\le\; \opt_{\sigma_{\mathrm{Ver}}}\mspace{1.8mu}(D_v) \;\le\; 2\exp\mspace{1.8mu}\bigl(-c_{\mathrm{Ver},1}(a\log d)^{2/13}\bigr),
\]
such that any randomized SQ algorithm achieving error at most $\frac{1}{2} - \exp\mspace{1.8mu}(-c_{\mathrm{Ver},2}(a\log d)^{16/13})$ with probability at least $2/3$ satisfies
\[
Q \;>\; \exp\mspace{1.8mu}\bigl(c_{\mathrm{Ver},2}(a\log d)^{16/13}\bigr) \qquad \text{or} \qquad \tau \;<\; \exp\mspace{1.8mu}\bigl(-c_{\mathrm{Ver},2}(a\log d)^{16/13}\bigr).
\]
In particular, no $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ SQ algorithm (and, assuming worst-case $\mathrm{GapSVP}_{\tilde{O}(d^{1.5})}$ hardness, no randomized $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$-time Boolean Turing-machine PAC algorithm) achieves error $C \cdot \opt_\sigma\mspace{1.8mu}(D) + \varepsilon$ across $\DsubG\mspace{1.2mu}(d)$ for any constant $C \ge 1$.
\item \textbf{Proper $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$-time conic $\sigma$-margin hinge upper bound:} There exists a universal constant $C_{\mathrm{h}} \ge 1$ such that for all $d \ge 6$, $\sigma > 0$, $\varepsilon \in (0, 1/8]$, and $D$ with $D_x \in \DsubG\mspace{1.2mu}(d)$, jointly rescaled conic $\sigma$-margin hinge regression with extreme-threshold screening outputs a halfspace $h \in \mathcal{H}_d$ achieving
\[
\Pr_{(x,y)\sim D}\mspace{1.8mu}\bigl[h(x) \neq y\bigr] \;\le\; C_{\mathrm{h}}\left(1 + \frac{1}{\sigma}\right)\opt_\sigma\mspace{1.8mu}(D)\,\sqrt{\log\mspace{1.8mu}\bigl(e / \opt_\sigma\mspace{1.8mu}(D)\bigr)} + \varepsilon
\]
with probability at least $2/3$ using $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ samples and real-RAM operations.
\end{enumerate}
\end{theorem}

Some comments are in order. Item~(2) of Theorem~\ref{thm:main3-informal} answers Open Problem~1 of \citet{diakonikolas2026smoothed} in the negative for SQ algorithms (and conditionally under $\mathrm{GapSVP}$ for PAC algorithms): input smoothing at polynomial inverse scale $1/\sigma = \Theta_a(d^a)$ does \emph{not} make $1$-subgaussian marginals behave like Gaussian or log-concave marginals, even when $\opt_\sigma\mspace{1.8mu}(D) = 2^{-\Theta((\log d)^{2/13})} = o(1)$ and the learner is merely asked for error $0.49$. Conversely, Item~(3) shows that the obstruction comes specifically from large $1/\sigma$: a simple proper convex surrogate runs in $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ time across all $\DsubG\mspace{1.2mu}(d)$ at the cost of a $(1 + 1/\sigma)\,\sqrt{\log\mspace{1.8mu}(e/\opt_\sigma)}$ factor on $\opt_\sigma\mspace{1.8mu}(D)$.

\begin{remark}[Consistency Between Veronese SQ Hardness and Conic Hinge Learning]\label{rem:main3}
On the hard Veronese ensemble of Theorem~\ref{thm:main3-informal}(2), we have $1/\sigma_{\mathrm{Ver}} = \Theta_a(d^a)$ whereas $\opt_{\sigma_{\mathrm{Ver}}}$ equals $\exp\mspace{1.8mu}(-\Theta((a\log d)^{2/13}))$, so the product $(1 + 1/\sigma_{\mathrm{Ver}})\,\allowbreak\opt_{\sigma_{\mathrm{Ver}}}\allowbreak\sqrt{\log\mspace{1.8mu}(e/\opt_{\sigma_{\mathrm{Ver}}})}$ diverges to $\infty$ as $d \to \infty$; hence Item~(3) becomes vacuous there, in complete harmony with Item~(2). Whenever $\sigma = \Theta(1)$ is a fixed constant (or whenever $\opt_\sigma\mspace{1.8mu}(D) \le \tilde{O}(\min\mspace{1.8mu}\{1, \sigma\}\varepsilon)$\kern0.06em), Item~(3) delivers non-trivial proper learning in $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ time.
\end{remark}

\subsection{Related and Prior Work}\label{ssec:related}

We briefly summarize the bodies of literature most closely connected to our results.

\paragraph{Distribution-specific agnostic learning via polynomial regression.}
\citet{kalai2008agnostically} showed that $L_1$-polynomial regression learns halfspaces to error $\opt_0\mspace{1.8mu}(D) + \varepsilon$ in $d^{O(1/\varepsilon^2)}$ time under Gaussian marginals (and $d^{O(1/\varepsilon^4)}$ under log-concave marginals) by combining level-set threshold rounding with noise-sensitivity and Gaussian surface-area bounds~\citep{klivans2008learning,odonnell2014analysis}. Matching $d^{\Omega(1/\varepsilon^2)}$ SQ and lattice-based lower bounds under Gaussian marginals were established in \citet{goel2020statistical}, \citet{diakonikolas2020near}, \citet{diakonikolas2021optimality}, and \citet{diakonikolas2023near}. Our multi-block $L_1$-regression procedure (Lemma~\ref{lem:unbounded_l1_gen}) refines the generalization step of \citet{kalai2008agnostically} by separating comparator variance from hypothesis-space capacity, eliminating any fourth-moment or hypercontractive requirement on candidate polynomials.

\paragraph{Smoothed analysis in agnostic learning.}
Building on smoothed analysis~\citep{spielman2004smoothed}, \citet{chandrasekaran2024smoothed} formulated $\sigma$-smoothed agnostic learning for single- and multi-index models on subgaussian marginals, and \citet{kou2025smoothed} studied smoothed halfspaces over the hypercube. \citet{koehler2025agnostic} established $d^{\tilde{O}(\sigma^{-2}\log\mspace{1.8mu}(1/\varepsilon))}$ and $d^{\tilde{O}(\sigma^{-2}\log^2\mspace{1.8mu}(1/\varepsilon))}$ upper bounds under subgaussian and sub-exponential marginals via Carleman approximation, and \citet{diakonikolas2026smoothed} proved the $d^{\Omega(\sigma^{-2} + \log\mspace{1.8mu}(1/\varepsilon))}$ Gaussian SQ lower bound and posed Open Problems~1 and~2. Theorems~\ref{thm:main1-informal} and~\ref{thm:main2-informal} close the joint $(\sigma, \varepsilon)$ Gaussian rate and extend tight upper and SQ lower bounds across stretched-exponential and finite-moment rotational marginals.

\paragraph{Approximate learning under Massart and adversarial noise.}
Under Massart noise on arbitrary marginals, \citet{diakonikolas2019distribution} gave a $\poly\mspace{1.8mu}(d, 1/\varepsilon)$-time improper learner achieving absolute error $\eta + \varepsilon$, while \citet{diakonikolas2022massart} and \citet{diakonikolas2022cryptographic} proved that no efficient SQ or cryptographic learner can achieve $O(\opt_0) + \varepsilon$ when $\opt_0 \ll \eta$. Under general agnostic noise on bounded marginals, constant-factor learning is hard under random CSP and worst-case $\mathrm{GapSVP}$ assumptions~\citep{daniely2016complexity,tiegel2023hardness}, whereas structured Gaussian and isotropic log-concave marginals admit $\poly\mspace{1.8mu}(d, 1/\varepsilon)$-time $O(\opt_0) + \varepsilon$ algorithms~\citep{awasthi2017power,diakonikolas2018learning,diakonikolas2021proper,diakonikolas2022general}. Theorem~\ref{thm:main3-informal} characterizes how $\sigma$-smoothing interacts with both regimes.

\paragraph{Statistical Query lower bounds and hidden-direction ensembles.}
Our SQ lower bounds build on the pairwise-correlation framework for hidden-direction and Non-Gaussian Component Analysis (NGCA) problems developed in \citet{feldman2017statistical}, \citet{diakonikolas2017statistical}, \citet{feldman2017general}, \citet{diakonikolas2021optimality}, \citet{diakonikolas2023sq}, and \citet{diakonikolas2025algorithms}. Employing this framework in our three settings requires new univariate dual witnesses, two-shell posterior-weighted mixtures with Bhattacharyya overlap control, and bivariate Gaussian Fourier correlation bounds for even-degree Veronese embeddings.

\section{Overview of Techniques}\label{sec:overview}

In this section, we give an informal, self-contained overview of the conceptual and technical ideas underlying Theorems~\ref{thm:main1-informal}, \ref{thm:main2-informal}, and~\ref{thm:main3-informal}. In each subsection, we start with the most natural approach suggested by prior work, pinpoint the exact term that causes it to stall, and explain how our proof overcomes that obstacle.

\subsection{Gaussian Marginals: Canceling the Boundary Spike and Oscillatory Duality}\label{ssec:ov-gaussian}

At a high level, both $L_1$-polynomial regression and moment-matching SQ lower bounds under $D_x = \calN(0, I_d)$ reduce to a concrete question in univariate approximation theory: for a given error $\eta > 0$ and smoothing parameter $\sigma > 0$, what is the smallest degree $m = m^*_{\calN}(\sigma, \eta)$ such that every smoothed threshold $T_\sigma f_t(x) = \erf\mspace{2mu}\bigl(\frac{x - t}{\sqrt{2}\sigma}\bigr)$ admits a degree-$m$ polynomial $P \in \mathcal{P}_m$ satisfying $\E_{G \sim \calN(0,1)}\mspace{1.8mu}[|T_\sigma f_t(G) - P(G)|] \le \eta$? To see the gap between prior techniques most sharply, consider $\sigma \in (0, 1/8]$ along two joint scaling curves: the crossover curve $\varepsilon = \sigma/\log\mspace{1.8mu}(1/\sigma)$ and the deep-accuracy curve $\varepsilon = \sigma^3$.

\paragraph{Why sharp Hermite truncation and hypercontractive norm conversion stall.}
Let $a := (1 + \sigma^2)^{-1/2}$ and $\tilde{t} := a t$. Expressing $T_\sigma f_t = U_a f_{\tilde{t}}$ via the Ornstein--Uhlenbeck operator $U_a$, one obtains the orthonormal probabilist Hermite expansion
\[
T_\sigma f_t(x) \;=\; \sum_{k=0}^\infty a^k c_k(\tilde{t})\,h_k(x), \qquad c_0(\tilde{t}) = 1 - 2\Phi(\tilde{t}), \quad c_k(\tilde{t}) = \frac{2}{\sqrt{k}}\,h_{k-1}(\tilde{t})\,\phi(\tilde{t}) \quad (k \ge 1).
\]
A natural attempt for the upper bound~\citep[Proposition~4.1]{diakonikolas2026smoothed} is to truncate this series sharply at degree $m$ and bound the $L_1(\calN)$ error by the $L_2(\calN)$ error via Cauchy--Schwarz. At $t = 0$, the odd coefficients satisfy $c_{2j+1}(0)^2 \asymp j^{-3/2}$, so at the natural smoothing scale $m = 2 M$ with $M = \lceil 1/\sigma^2\rceil$ (where $a^m \asymp e^{-1}$) we have $\|R^{\mathrm{sharp}}_{2M}\|_{L_2(\calN)} = \Theta(\sqrt{\sigma})$. Bounding $\|R^{\mathrm{sharp}}_{2M}\|_{L_1(\calN)} \le \|R^{\mathrm{sharp}}_{2M}\|_{L_2(\calN)}$ loses a $\sigma^{-1/2}$ factor and forces $m = O(\sigma^{-2}\log\mspace{1.8mu}(1/\sigma))$ along $\varepsilon = \sigma/\log\mspace{1.8mu}(1/\sigma)$.

Crucially, even if one avoids Cauchy--Schwarz and evaluates $\|R^{\mathrm{sharp}}_{2M}\|_{L_1(\calN)}$ directly, sharp Hermite truncation \emph{still} fails to achieve $O(\sigma)$ error at degree $2\lceil 1/\sigma^2\rceil$. Indeed, multiplying the series $R^{\mathrm{sharp}}_{2M}(x) = \sum_{j=M}^\infty a^{2j+1} c_{2j+1}(0) h_{2j+1}(x)$ by $x$ via the Hermite recurrence $x h_k(x) = \sqrt{k+1}\,h_{k+1}(x) + \sqrt{k}\,h_{k-1}(x)$ cancels adjacent modes to $O(\sigma^2)$ for $\ell \ge M + 1$ (because $h_{2\ell}(0) = -\sqrt{(2\ell-1)/(2\ell)}\,h_{2\ell-2}(0)$\kern0.06em), \emph{except} at the cutoff $\ell = M$, where mode $2M - 1$ was dropped:
\begin{equation}\label{eq:overview-spike}
x\,R^{\mathrm{sharp}}_{2M}(x) \;=\; \underbrace{2\phi(0)\,h_{2M}(0)\,a^{2M+1}\,h_{2M}(x)}_{\text{uncancelled boundary spike}} \;+\; E_{2M}(x), \qquad \|E_{2M}\|_{L_2(\calN)} = O(\sigma^{3/2}).
\end{equation}
Dividing~\eqref{eq:overview-spike} by $|x|$ on the spatial window $[-1, -\sigma] \cup [\sigma, 1]$, where $e^{-x^2/4} h_{2M}(x)$ oscillates like $h_{2M}(0)\,\cos\mspace{1.8mu}(\sqrt{2M + 1/2}\,x)$, produces a logarithmic integral $\int_\sigma^1 |x|^{-1}|\cos\mspace{1.8mu}(\omega x)|\,dx \asymp \frac{2}{\pi}\log\mspace{1.8mu}(1/\sigma)$ and forces $\|R^{\mathrm{sharp}}_{2M}\|_{L_1(\calN)} = \bigl(\frac{4 e^{-1}}{\pi^{5/2}} + o(1)\bigr)\sigma\log\mspace{1.8mu}(1/\sigma)$ (Lemma~\ref{lem:sharp_spike}; see Figure~\ref{fig:overview}(a)).

On the lower-bound side, \citet[Lemma~3.8]{diakonikolas2026smoothed} lower-bounded $\|T_\sigma f_0 - p\|_{L_1(\calN)}$ from $\|T_\sigma f_0 - p\|_{L_2(\calN)} \ge \Omega(k^{-3/4} a^k)$ by applying Bonami's hypercontractive inequality $\|p\|_4 \le 3^{\deg p / 2}\|p\|_2$ together with H\"{o}lder's inequality:
\[
\bigl\|T_\sigma f_0 - p\bigr\|_{L_1(\calN)} \;\ge\; \frac{\|T_\sigma f_0 - p\|_{L_2(\calN)}^3}{\|T_\sigma f_0 - p\|_{L_4(\calN)}^2} \;\ge\; \Omega\bigl(k^{-9/4}\,27^{-k}\,(1 + \sigma^2)^{-3k/2}\bigr).
\]
Unfortunately, the hypercontractive factor $3^{3k/2}$ does not improve as $\sigma \downarrow 0$: when $\sigma \ll 1$, the $27^{-k}$ penalty completely overwhelms the Ornstein--Uhlenbeck decay $a^k = (1 + \sigma^2)^{-k/2} \approx e^{-k\sigma^2/2}$, yielding only $k = \Omega(\log\mspace{1.8mu}(1/\varepsilon))$ rather than $\Omega(\sigma^{-2}\log\mspace{1.8mu}(1 + \sigma/\varepsilon))$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_overview.pdf}
\caption{Gaussian primal-dual localization (Theorem~\ref{thm:main1-informal}). \textbf{(a)} At degree $m = 2\lceil 1/\sigma^2\rceil$, sharp Hermite truncation incurs normalized $L_1(\calN)$ error $\|R^{\mathrm{sharp}}_{2M}\|_{L_1}/\sigma \asymp \frac{4 e^{-1}}{\pi^{5/2}}\log\mspace{1.8mu}(1/\sigma)$ due to the boundary spike~\eqref{eq:overview-spike}, whereas de la Vall\'{e}e Poussin tapering remains uniformly bounded as $1/\sigma$ grows. \textbf{(b)} Along $\varepsilon = \sigma/\log\mspace{1.8mu}(1/\sigma)$, the exact minimax rate $m^*_{\calN} = \Theta(\sigma^{-2}\log\log\mspace{1.8mu}(1/\sigma))$ separates strictly from prior upper and additive SQ lower bounds.}
\label{fig:overview}
\end{figure}

\paragraph{De la Vall\'{e}e Poussin tapering and box-corrected sine witnesses.}
Both obstructions vanish once we work directly in $L_1(\calN)$ spatial coordinates. To eliminate the boundary spike~\eqref{eq:overview-spike}, we replace sharp cutoff by de la Vall\'{e}e Poussin linear tapering weights
\[
w_k :=
\begin{cases}
1 & 0 \le k \le M, \\
2 - k/M & M < k \le 2M, \\
0 & k > 2M,
\end{cases}
\quad
\bigl|r_{n+1} - r_n\bigr| \le \left(\frac{1}{M} + \frac{1}{2}\sigma^2\right)a^n = O(\sigma^2 a^n) \;\; (n \ge M),
\]
for $M \ge \lceil 1/\sigma^2\rceil$, where $r_k := (1 - w_k)a^k$ now transitions across $k = M$ with zero boundary jump. Applying the Hermite recurrence to $(x - \tilde{t})R^{\mathrm{tap}}_{2M}(x)$ and bounding $\sum_{n \ge M} a^n h_n(\tilde{t})^2\phi(\tilde{t})^2 \le O(1/\sigma)$ via Mehler's diagonal kernel yields $\|(x - \tilde{t})R^{\mathrm{tap}}_{2M}\|_{L_2(\calN)} = O(\sigma^{3/2} a^{M/2})$ alongside $\|R^{\mathrm{tap}}_{2M}\|_{L_2(\calN)} = O(\sqrt{\sigma}\,a^{M/2})$, uniformly over all shifts $t \in \R$. Splitting $\R$ at distance $|x - \tilde{t}| = \sigma$ and applying Cauchy--Schwarz on each piece cancels the $\sigma^{-1/2}$ loss:
\begin{equation}\label{eq:overview-tap}
\begin{aligned}
\bigl\|T_\sigma f_t - P_{2M,t}\bigr\|_{L_1(\calN)}
&\le\; \bigl\|R^{\mathrm{tap}}_{2M}\bigr\|_{L_2(\calN)}\sqrt{2\sigma\phi(0)} + \bigl\|(x - \tilde{t})R^{\mathrm{tap}}_{2M}\bigr\|_{L_2(\calN)}\left(2\int_\sigma^\infty \frac{\phi(0)}{u^2}\,du\right)^{1/2} \\
&=\; O\left(\sigma e^{-M\sigma^2 / 8}\right).
\end{aligned}
\end{equation}
Along $\varepsilon = \sigma/\log\mspace{1.8mu}(1/\sigma)$, setting $M \asymp \sigma^{-2}\log\log\mspace{1.8mu}(1/\sigma)$ makes~\eqref{eq:overview-tap} at most $\varepsilon$ (Figure~\ref{fig:overview}(b)); combining~\eqref{eq:overview-tap} with pre-smoothing at scale $s_m = \max\mspace{1.8mu}\{\sigma, \lfloor m/2\rfloor^{-1/2}\}$ when $m < 2/\sigma^2$ gives the unified all-regime envelope $C_* m^{-1/2} e^{-c_* m\min\mspace{1.8mu}\{\sigma^2, 1\}}$ with second moment $\E_G\mspace{1.8mu}[P_{m,t}(G)^2] \le 1$ (Lemma~\ref{klem:tapered_upper}).

Dually, by linear-programming duality in $L_1(\calN)$, lower-bounding $\varepsilon^*(m; \sigma)$ amounts to constructing a bounded witness $g_m : \R \to [-1, 1]$ orthogonal to $\mathcal{P}_m$ under $\calN(0, 1)$ that correlates strongly with $T_\sigma f_0$. Instead of touching polynomial $L_4$ norms, we start from the pure oscillation $\frac{1}{2}\sin\mspace{1.8mu}(\omega x)$ at frequency $\omega = 8\sqrt{m}$. Because $\E_G\mspace{1.8mu}[e^{i\omega G} h_k(G)] = \frac{(i\omega)^k}{\sqrt{k!}} e^{-\omega^2/2}$, the Hermite moments of $\frac{1}{2}\sin\mspace{1.8mu}(\omega G)$ up to degree $m$ are already exponentially tiny ($\|\mu\|_2 \le e^{-27.5 m}$). We project out those $m + 1$ moments on $[-R, R] = [-4\sqrt{m}, 4\sqrt{m}]$ by subtracting $r(x)\mathbf{1}_{[-R,R]}(x)$ ($r \in \mathcal{P}_m$), applying Bonami's $q = 4$ inequality \emph{only} to the $\sigma$-independent truncated Gram matrix $(G_R)_{jk} = \int_{-R}^R h_j h_k \phi$ to certify $\lambda_{\min}(G_R) \ge 1/2$ and $\|r\|_{L_\infty([-R,R])} \le e^{-20 m} \le 1/2$. An orthogonal Gaussian rotation expresses the resulting correlation in terms of Dawson's integral:
\[
g_m(x) := \frac{1}{2}\sin\mspace{1.8mu}(\omega x) - r(x)\,\mathbf{1}_{[-R, R]}(x), \quad \varepsilon^*(m; \sigma) \ge \E_G\mspace{1.8mu}\bigl[g_m(G)\,T_\sigma f_0(G)\bigr] \ge \frac{1}{50\sqrt{m}}\exp\mspace{1.8mu}(-32 m\sigma^2)
\]
(Lemma~\ref{klem:osc_lower}). Along $\varepsilon = \sigma^3$, this forces $m_{\mathrm{LB}} = \Omega(\sigma^{-2}\log\mspace{1.8mu}(1/\sigma))$. Finally, for large smoothing $\sigma > 1$, median optimality gives $\varepsilon^*(0; \sigma) = 2 A_\sigma$, and Taylor approximations at $x = 0$ paired with the even sign witness $s_2(x) = \sign\mspace{1.8mu}(|x| - \Phi^{-1}(3/4)) \perp \mathcal{P}_1$ close the transition band and finite-degree thresholds.

\subsection{Beyond Carleman Tails: Two-Shell Scale Mixtures and Spherical Shell Regression}\label{ssec:ov-tails}

We next explain how Theorem~\ref{thm:main2-informal} resolves Open Problem~2 of \citet{diakonikolas2026smoothed} on rotationally invariant marginals. To see why heavy-tailed marginals behave fundamentally differently from Gaussian marginals, consider the bounded-covariance class $\mathcal{D}_{2,\mathrm{rot}}(d)$ ($p = 2$) at fixed smoothing $\sigma = 1$.

\paragraph{Why global polynomial regression breaks down under heavy tails.}
On the continuous Pareto scale mixture $X = \frac{2}{\sqrt{5}} S G$, where $G \sim \calN(0, I_d)$ is independent of $S \ge 1$ with tail $\Pr\mspace{1.8mu}[S > s] = s^{-5/2}$, we have $D_x \in \mathcal{D}_{2,\mathrm{rot}}(d)$, yet $\E\mspace{1.8mu}[|w^* \cdot X|^3] = \infty$ for every $w^* \in \Sph^{d-1}$. Thus every non-trivial cubic polynomial on $\R^d$ has infinite $L_1(D_x)$ risk, ruling out standard global $L_1$-polynomial regression above degree $2$. One might hope that truncating or clipping a univariate polynomial $\clip_{[-1,1]}\mspace{1.8mu}(P(w^* \cdot x))$ restores polylogarithmic degree. Indeed, by expressing the Chebyshev coefficients of $\erf\mspace{2mu}(\tilde{\Lambda} y)$ on $[-1, 1]$ in terms of a symmetric Poisson-difference (Skellam) distribution, we prove in Lemma~\ref{lem:clipped_ptf} that a clipped univariate polynomial of degree $O_p\mspace{1.5mu}\bigl(\frac{\sqrt{\log\mspace{1.8mu}(1/\varepsilon)}}{\sigma\varepsilon^{1/p}} + \log\mspace{1.8mu}(1/\varepsilon)\bigr)$ approximates $T_\sigma f_{w^*,t^*}$ within $\varepsilon$ in $L_1(D_x)$ (giving $\tilde{O}(\varepsilon^{-1/2})$ at $p = 2, \sigma = 1$). Because the clipping operator sits outside the unknown projection $w \cdot x$, however, one cannot expand $\clip_{[-1,1]}\mspace{1.8mu}(P(w \cdot x))$ in a $d^{\tilde{O}(\varepsilon^{-1/2})}$-dimensional linear basis independent of $w$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_phase_diagram.pdf}
\caption{Rotational tail phase diagram and subgaussian conic hinge learning (Theorems~\ref{thm:main2-informal} and~\ref{thm:main3-informal}). \textbf{(a)} Tight polynomial degree scaling across $1/\varepsilon$ at $\sigma = 0.08$, contrasting polylogarithmic sub-Weibull rates ($\alpha \in \{2, 1, 1/2\}$) against polynomial heavy-tailed rates ($p \in \{2, 1\}$). \textbf{(b)} Population classification error of the jointly rescaled conic $\sigma$-margin hinge learner on the structured corruption family ($\sigma = 0.1, d = 16$).}
\label{fig:phase}
\end{figure}

\paragraph{Two-shell posterior-weighted SQ hardness.}
It turns out that the true computational exponent at $p = 2, \sigma = 1$ is $\Theta(\varepsilon^{-2/3})$ rather than $\tilde{O}(\varepsilon^{-1/2})$. To prove this lower bound, we consider the two-shell radial Gaussian scale mixture
\[
D_x \;=\; (1 - \delta)\calN(0, I_d) + \delta\calN(0, S^2 I_d) \in \mathcal{D}_{2,\mathrm{rot}}(d), \qquad \delta = (C_{\mathrm{mix}}\varepsilon)^{2/3}, \quad S = \delta^{-1/2}.
\]
Conditioned on the rare outer shell $\calN(0, S^2 I_d)$ of mass $\delta$, writing $X = S Z$ ($Z \sim \calN(0, I_d)$\kern0.06em) rescales the fixed smoothing parameter $\sigma = 1$ down to an effective smoothing scale $\sigma_{\mathrm{eff}} = 1/S = \sqrt{\delta} \asymp \varepsilon^{1/3}$. At scale $\sigma_{\mathrm{eff}}$, our Gaussian dual witness from Section~\ref{ssec:ov-gaussian} provides a bounded function $g \perp \mathcal{P}_{m-1}$ at degree $m = \Theta(\sigma_{\mathrm{eff}}^{-2}) = \Theta(\varepsilon^{-2/3})$ having inner product $\Omega(\sigma_{\mathrm{eff}}) \ge 8\varepsilon/\delta$ with $T_{\sigma_{\mathrm{eff}}} f_{t_0}$. If we naively set $\E_{D_v}\mspace{1.8mu}[Y \mid X = x] = g(S^{-1} v \cdot x)$ everywhere on $\R^d$, the inner shell $\calN(0, I_d)$ would destroy orthogonality because $g(S^{-1} u)$ is not moment-matching under $\calN(0, 1)$. Instead, we weight the conditional expectation by the exact outer-shell posterior responsibility $\alpha(x) := \frac{\delta\phi_{d,S}(x)}{p_X(x)} \in [0, 1]$:
\[
\E_{D_v}\mspace{1.8mu}[Y \mid X = x] \;:=\; \alpha(x)\,g(S^{-1} v \cdot x).
\]
Under this posterior weighting, the outer-shell comparator $f_{v, S t_0}$ achieves $\opt_1\mspace{1.8mu}(D_v) \le \frac{1}{2} - 4\varepsilon$, while the pairwise correlation $\langle L_v, L_u\rangle_{L_2(D_0)}$ relative to $D_0 = D_x \times \Unif\mspace{1.8mu}(\{\pm 1\})$ decomposes via $\alpha^2 p_X = \delta\phi_{d,S} - \frac{\delta(1-\delta)\phi_{d,S}\phi_{d,1}}{p_X}$ into the exact Gaussian Mehler term minus a cross-shell overlap integral bounded via $\frac{a b}{a+b} \le \frac{1}{2}\sqrt{a b}$ by the $d$-dimensional Bhattacharyya coefficient:
\[
\bigl|\langle L_v, L_u\rangle_{L_2(D_0)}\bigr| \;\le\; \delta\,|v \cdot u|^m + \frac{1}{2}\sqrt{\delta(1 - \delta)}\left(\frac{2 S}{S^2 + 1}\right)^{d/2}.
\]
Whenever $S \ge 4$, we have $\frac{2 S}{S^2+1} \le \frac{8}{17} < e^{-3/4}$, so the cross-shell leakage decays exponentially in $d$. Packing $N \ge e^{\sqrt{d}/64}$ unit vectors at $|v \cdot u| \le \frac{1}{4} d^{-1/4}$ and applying the violating-subset Gram bound (Fact~\ref{fact:feldman_sq}) yields the $d^{\Omega(\varepsilon^{-2/3})}$ SQ lower bound, and optimizing the outer-shell mass $\delta$ under sub-Weibull ($\alpha \in (0, 2)$\kern0.06em) and $p$-th moment ($p \ge 1$) constraints yields all lower bounds of Theorem~\ref{thm:main2-informal} (Lemma~\ref{klem:twoshell_sq}).

\paragraph{Spherical projection domination and moment-free multi-block regression.}
To match these SQ lower bounds algorithmically across arbitrary $O(d)$-invariant laws (including origin atoms and $p = 1$ laws with infinite second moments), we combine three ingredients (Figure~\ref{fig:phase}(a)):
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \emph{Pointwise $\sqrt{d-3}$-spherical projection domination:} Under $O(d)$-invariance, conditioned on any positive normalized radius $r = \|X\|_2/\sqrt{d-3} > 0$, the rescaled vector $\tilde{X} = \sqrt{d-3}\,X/\|X\|_2$ is uniform on $\sqrt{d-3}\,\Sph^{d-1}$. By Gautschi's gamma inequality, for every $d \ge 6$ and $w^* \in \Sph^{d-1}$, the 1D density of $W = w^* \cdot \tilde{X}$ satisfies $f_W(w) \le 2\phi(w)$ \emph{pointwise} on all of $\R$ (Lemma~\ref{lem:spherical_dom}). This transfers our Gaussian $L_1(\calN)$ and $L_2(\calN)$ bounds to every spherical shell at effective smoothing scale $\sigma/r$ with a universal factor of $2$.
\item \emph{Geometric radial shells and reduced basis $\Phi_{M,L}$:} Partitioning $\tilde{\rho}(x) = \|x\|_2/\sqrt{d-3}$ into $L = O(\varepsilon^{-1}\log\mspace{1.8mu}(e/(\sigma\varepsilon)))$ geometric shells of ratio $1 + \varepsilon/16$ between $\rho_{\min} = \sigma\varepsilon/16$ and $\rho_{\max}$ freezes the effective smoothing scale $\sigma/\rho_\ell$ up to $L_1$ error $\varepsilon/16$ on each shell, reducing the global $L_1(D_x)$ error of a uniform-degree piecewise spherical polynomial $P^* \in \mathcal{V}_{M,L}$ to an atom-safe radial tail integral evaluated via Young's inequality for $\Wrot\mspace{1.2mu}(d)$ and Markov integration for $\Dprot\mspace{1.2mu}(d)$ (Lemma~\ref{klem:shell_pac}). Using $\tilde{x}_d^2 = (d-3) - \sum_{j=1}^{d-1}\tilde{x}_j^2$ eliminates redundant monomials and yields a linearly independent basis $\Phi_{M,L}$ ($\nu_d \in \{0, 1\}$) of size $D_{M,L} \le 2 + L\binom{d+M}{M}$.
\item \emph{Moment-free multi-block $L_1$ regression:} Fitting $\Phi_{M,L}$ on $K$ independent blocks via empirically orthonormalized Gram--Schmidt QR ($\frac{1}{n_{\mathrm{blk}}} Q^\top Q = I_r$, which automatically drops empty shells), ergodic projected subgradient descent, breakpoint threshold rounding, and independent validation requires only $\E_{D_x}\mspace{1.8mu}[P^*(X)^2] \le 2$ and bounded $0$-$1$ VC uniform convergence on pointwise-separable vector-space thresholds, placing zero moment assumptions on the empirical fits $\hat{p}_k(X)$ (Lemma~\ref{lem:unbounded_l1_gen}).
\end{enumerate}

\subsection{Approximate Smoothed Learning: Veronese Embeddings and Conic Hinge}\label{ssec:ov-approx}

We finally outline the proof of Theorem~\ref{thm:main3-informal}, addressing Open Problem~1 of \citet{diakonikolas2026smoothed}.

\paragraph{Comparator transfer under structured marginals.}
For any fixed perturbation vector $z \in \R^d$, the shifted halfspace $x \mapsto f_{w,t}(x + \sigma z) = \sign\mspace{1.8mu}(w \cdot x - (t - \sigma w \cdot z))$ belongs to $\mathcal{H}_d$, so its classification error on $D$ is at least $\opt_0\mspace{1.8mu}(D)$; averaging over $z \sim \calN(0, I_d)$ immediately gives $\opt_0\mspace{1.8mu}(D) \le \opt_\sigma\mspace{1.8mu}(D)$. (For homogeneous halfspaces $\mathcal{H}_{d,0}$, where threshold shifts are disallowed, every misclassified point $(x, y)$ satisfies $\Pr_z\mspace{1.8mu}[f_{w,0}(x + \sigma z) \neq y] \ge 1/2$, giving the sharp inequality $\opt_{0,\mathrm{hom}}\mspace{1.8mu}(D) \le 2\,\opt_{\sigma,\mathrm{hom}}\mspace{1.8mu}(D)$, attained by a point mass at $(0_d, -1)$; Lemma~\ref{lem:comparator_ineq}.) On $\calN(0, I_d)$ or isotropic log-concave marginals, this transfers $\poly\mspace{1.8mu}(d, 1/\varepsilon)$-time constant-factor agnostic learners to the smoothed setting with zero dependence on $1/\sigma$.

\paragraph{Homogenized even-degree Veronese pushforward and bivariate Fourier correlation.}
On general $1$-subgaussian marginals $\DsubG\mspace{1.2mu}(d)$, however, we construct a family of sphere-supported distributions at any polynomial inverse smoothing scale $1/\sigma = \Theta_a(d^a)$ ($a \in (0, 1]$\kern0.06em) that defeats all efficient SQ learners. Our starting point is a latent hidden-direction construction in dimension $m_0 = \lfloor (d')^{1/\ell}\rfloor$ ($d' = \lfloor \frac{d^a}{(a\log d)^{1/13}}\rfloor$), where along a secret unit vector $v \in \Sph^{m_0-1}$ the conditional densities $v \cdot X \mid (\tilde{Y} = \pm 1)$ are proportional to $T$-periodic square waves $w_\pm(u) = 4\,\mathbf{1}\{\pm\cos\mspace{1.8mu}(2\pi u/T) \ge 1/\sqrt{2}\}$ times the standard Gaussian density $\phi(u)$ ($T = (\log m_0)^{-2}$), with independent Gaussian coordinates $X_\perp$ and independent label noise $\eta/2 = \frac{1}{2}\exp\mspace{1.8mu}(-\frac{1}{64}(\log m_0)^{1/2})$. We then map $X \in \R^{m_0}\setminus\{0\}$ onto the unit sphere $\Sph^{d-1}$ via the zero-padded \emph{even-degree} Veronese map $Z_{d',\ell}(x) = ((x/\|x\|_2)^{\otimes \ell}, 0_{d - m_0^\ell})$ for $\ell = 2\lceil 2(\log d')^{9/13}\rceil \in 2\N$.

Two technical challenges arise in analyzing this construction. To upper-bound $\opt_{\sigma_{\mathrm{Ver}}}\mspace{1.8mu}(D_v) \le 2\eta$, we must represent the degree-$\ell$ cosine Taylor polynomial $q(v \cdot x/\|x\|_2)$ as a \emph{homogeneous} linear functional of $(x/\|x\|_2)^{\otimes \ell}$ with controlled Euclidean norm so that $Z_{d',\ell}(X)$ enjoys a deterministic geometric margin $\Omega(1/d')$ outside an event of probability $\eta/2$. Choosing $\ell$ even allows us to pad each degree-$2s$ monomial $(v \cdot x/\|x\|_2)^{2s}$ with $\|x/\|x\|_2\|_2^{\ell - 2s} = \langle \Vecop\mspace{1.8mu}(I_{m_0}), (x/\|x\|_2)^{\otimes 2}\rangle^{\ell/2 - s} = 1$, producing a tensor $W_{v,q}$ of Euclidean norm at most $\sqrt{d'}\cosh\mspace{1.8mu}(2\pi/T) \le 3 d'$ and geometric margin $\frac{1}{9 d'}$.

To lower-bound the SQ complexity, notice that the unlabeled marginal of the latent distribution $\tilde{D}_v$ depends on $v$ (because $w_+ + w_-$ is non-constant), so we must bound pairwise correlations of the \emph{full joint} likelihood ratios $L_v(x, y) = \frac{d\tilde{D}_v}{d\tilde{D}_0}(x, y) - 1$ relative to $\tilde{D}_0 = \calN(0, I_{m_0}) \times \Unif\mspace{1.8mu}(\{\pm 1\})$. Standard approximate moment-matching bounds lose a factor of $1/T$ in the exponent and yield only $(\log d)^{12/13} \ll \log d$ (quasi-polynomial rather than super-polynomial). Instead, we expand $w_\pm$ directly in its exact $L_2([0, T])$ Fourier series $\hat{w}_{+,k} = \frac{4\sin\mspace{1.8mu}(\pi k/4)}{\pi k}$ and evaluate expectations against the exact bivariate Gaussian characteristic function for $|\rho| = |v \cdot v'| \le 1/2$:
\begin{align*}
\E\mspace{1.8mu}\left[\exp\mspace{1.8mu}\left(i\,\frac{2\pi}{T}(j U + k U')\right)\right] &\;=\; \exp\mspace{1.8mu}\left(-\frac{2\pi^2}{T^2}(j^2 + k^2 + 2\rho j k)\right), \\
\bigl|\langle L_v, L_{v'}\rangle_{L_2(\tilde{D}_0)}\bigr| &\;\le\; 32\exp\mspace{1.8mu}\left(-\frac{2\pi^2}{T^2}\right),
\end{align*}
using $j^2 + k^2 + 2\rho j k \ge \frac{1}{2}(j^2 + k^2)$ for all non-zero $(j, k)$. Because $2\pi^2/T^2 = \Theta((a\log d)^{16/13})$, this preserves the super-logarithmic exponent $16/13 > 1$ and rules out $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ SQ algorithms (Lemma~\ref{klem:veronese_sq}).

\paragraph{Jointly rescaled conic $\sigma$-margin hinge regression.}
Complementing this lower bound, we design a proper $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$-time learner on $\DsubG\mspace{1.2mu}(d)$ (Algorithm~\ref{alg:hinge}) by minimizing the convex $1/\sigma$-Lipschitz hinge objective
\[
\widehat{\mathcal{L}}_\sigma(w, t) \;:=\; \frac{1}{n_1}\sum_{i=1}^{n_1}\max\mspace{1.8mu}\left\{0,\; 1 - \frac{y_i(w \cdot x_i - t)}{\sigma}\right\} \quad \text{over } \mathcal{K}_0 = \bigl\{(w, t) : \|w\|_2 \le 1,\, |t| \le R_0\bigr\}
\]
($R_0 = 4(1 + \sigma)\,\sqrt{\log\mspace{1.8mu}(32/\varepsilon)}$) via projected subgradient descent. Because the empirical minimizer $(\hat{w}, \hat{t})$ can have $\|\hat{w}\|_2 \ll 1$ (or even $\hat{w} = 0$), and because the true $\xi$-comparator $f_{w^*,t^*}$ can have $|t^*| > R_0$, we rescale $(w_{\mathrm{hinge}}, t_{\mathrm{hinge}}) := (\hat{w}/\|\hat{w}\|_2, \hat{t}/\|\hat{w}\|_2)$ \emph{jointly} (preserving $\sign\mspace{1.8mu}(\hat{w} \cdot x - \hat{t})$ identically when $\hat{w} \neq 0$) and select on an independent validation sample among this halfspace and two extreme-threshold halfspaces $\{f_{e_1, \pm R_1}\}$ that behave like constant classifiers outside an $O(\varepsilon)$-tail event (Lemma~\ref{klem:hinge_pac}; Figure~\ref{fig:phase}(b)).

\subsection{Organization and Proof Architecture}\label{ssec:ov-org}

To make our parameter dependencies transparent and easy to audit, Sections~\ref{sec:char1} through~\ref{sec:char3} follow a top-down modular organization: in the opening subsection of each technical section, we state the formal characterization theorem alongside all of its supporting lemmas and give the complete proof of the main theorem assuming those lemmas. The subsequent subsections present step-by-step, modularized proofs of our core primal and dual structural lemmas, while secondary special-function and convex-optimization inequalities are collected in Appendix~\ref{app:auxiliary} and routine technical verifications are deferred to Appendix~\ref{app:deferred}. Figure~\ref{fig:dag} illustrates the resulting three-pillar proof-dependency graph.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[
  every node/.style={font=\scriptsize, align=center},
  fndcol/.style={text width=5.75cm, inner sep=2pt},
  pilhdrnode/.style={font=\scriptsize\bfseries, text=thmbd, inner sep=1.5pt},
  lem/.style={draw=lembd, line width=0.6pt, fill=lembg, rounded corners=2.5pt, text width=2.42cm, minimum height=0.84cm, inner sep=2.6pt},
  klem/.style={draw=klembd, line width=0.75pt, fill=klembg, rounded corners=2.5pt, text width=2.42cm, minimum height=0.84cm, inner sep=2.6pt},
  lemwide/.style={draw=lembd, line width=0.6pt, fill=lembg, rounded corners=2.5pt, text width=5.24cm, minimum height=0.84cm, inner sep=2.6pt},
  thm/.style={draw=thmbd, line width=0.9pt, fill=thmbg, rounded corners=2.8pt, text width=5.24cm, minimum height=0.90cm, inner sep=2.8pt},
  wit/.style={draw=witbd, line width=0.8pt, fill=witbg, rounded corners=2.8pt, text width=18.0cm, minimum height=0.68cm, inner sep=2.8pt},
  arr/.style={-{Stealth[length=1.8mm,width=1.25mm]}, draw=arrcol, line width=0.6pt, rounded corners=2.5pt},
  bridge/.style={-{Stealth[length=1.8mm,width=1.25mm]}, draw=klembd, line width=0.6pt, densely dashed, rounded corners=2.5pt}
]
\draw[fill=fndbg, draw=fndbd, line width=0.7pt, rounded corners=3.2pt] (-9.30, 4.66) rectangle (9.30, 6.08);
\draw[draw=pilbd, line width=0.55pt] (-3.10, 4.82)--(-3.10, 5.92);
\draw[draw=pilbd, line width=0.55pt] (3.10, 4.82)--(3.10, 5.92);
\node[fndcol] at (-6.20, 5.37) {\textbf{Setting~\ref{set:quotient} \& Definition~\ref{def:minimax_deg}}\\[1.5pt]PAC/SQ, $\DN, \Wrot, \Dprot, \DsubG$;\\minimax $L_1(\calN)$ degree $m^*_{\calN}$};
\node[fndcol] at (0.00, 5.37) {\textbf{Analytic Facts~\ref{fact:ou_hermite}, \ref{fact:bonami_caps} \& \ref{fact:kkms_threshold}}\\[1.5pt]Ornstein--Uhlenbeck \& Mehler kernel;\\Bonami $L_4$, spherical caps, level-set};
\node[fndcol] at (6.20, 5.37) {\textbf{Statistical Facts~\ref{fact:feldman_sq}, \ref{fact:rademacher_vc} \& \ref{fact:unsmoothed_approx}}\\[1.5pt]Violating-subset Gram SQ bound;\\Lipschitz Rademacher, VC, $\mathrm{GapSVP}$};

\draw[fill=pilbg, draw=pilbd, line width=0.65pt, rounded corners=3.2pt] (-9.30, -1.04) rectangle (-3.46, 4.16);
\fill[pilhdr, rounded corners=2.8pt] (-9.27, 3.60) rectangle (-3.49, 4.13);
\fill[pilhdr] (-9.27, 3.60) rectangle (-3.49, 3.79);
\draw[draw=pilbd, line width=0.55pt] (-9.30, 3.60)--(-3.46, 3.60);
\node[pilhdrnode] at (-6.38, 3.86) {Pillar I: Gaussian Regime (\S\ref{sec:char1})};

\draw[fill=pilbg, draw=pilbd, line width=0.65pt, rounded corners=3.2pt] (-2.92, -1.04) rectangle (2.92, 4.16);
\fill[pilhdr, rounded corners=2.8pt] (-2.89, 3.60) rectangle (2.89, 4.13);
\fill[pilhdr] (-2.89, 3.60) rectangle (2.89, 3.79);
\draw[draw=pilbd, line width=0.55pt] (-2.92, 3.60)--(2.92, 3.60);
\node[pilhdrnode] at (0.00, 3.86) {Pillar II: Heavy-Tailed Regimes (\S\ref{sec:char2})};

\draw[fill=pilbg, draw=pilbd, line width=0.65pt, rounded corners=3.2pt] (3.46, -1.04) rectangle (9.30, 4.16);
\fill[pilhdr, rounded corners=2.8pt] (3.49, 3.60) rectangle (9.27, 4.13);
\fill[pilhdr] (3.49, 3.60) rectangle (9.27, 3.79);
\draw[draw=pilbd, line width=0.55pt] (3.46, 3.60)--(9.30, 3.60);
\node[pilhdrnode] at (6.38, 3.86) {Pillar III: Approximate Regime (\S\ref{sec:char3})};

\draw[arr] (-6.38, 4.66)--(-6.38, 4.16);
\draw[arr] (0.00, 4.66)--(0.00, 4.16);
\draw[arr] (6.38, 4.66)--(6.38, 4.16);

\node[lem]  (l41) at (-7.78, 2.78) {\textbf{Lemma~\ref{lem:sharp_spike}}\\[1pt]Sharp cutoff spike};
\node[klem] (k43) at (-4.98, 2.78) {\textbf{Lemma~\ref{klem:tapered_upper}}\\[1pt]Tapered $L_1$ upper};
\node[lem]  (l42) at (-7.78, 1.22) {\textbf{Lemma~\ref{lem:unbounded_l1_gen}}\\[1pt]Moment-free $L_1$};
\node[klem] (k44) at (-4.98, 1.22) {\textbf{Lemma~\ref{klem:osc_lower}}\\[1pt]Sine dual \& SQ};
\node[thm]  (t45) at (-6.38, -0.34) {\textbf{Theorem~\ref{thm:char1_gaussian}} (formal Thm.~\ref{thm:main1-informal})\\[1pt]All-Regime Gaussian Rate ($\DN$)};

\node[lem]  (l51) at (-1.40, 2.78) {\textbf{Def.~\ref{def:shell_basis} \& Lem.~\ref{lem:spherical_dom}}\\[1pt]$\sqrt{d-3}$ shell dom.};
\node[lem]  (l54) at (1.40,  2.78) {\textbf{Lemma~\ref{lem:clipped_ptf}}\\[1pt]VC, clipped, Pareto};
\node[klem] (k52) at (-1.40, 1.22) {\textbf{Lemma~\ref{klem:shell_pac}}\\[1pt]Radial shell $L_1$};
\node[klem] (k53) at (1.40,  1.22) {\textbf{Lemma~\ref{klem:twoshell_sq}}\\[1pt]Two-shell SQ};
\node[thm]  (t55) at (0.00,  -0.34) {\textbf{Theorem~\ref{thm:char2_tails}} (formal Thm.~\ref{thm:main2-informal})\\[1pt]Sub-Weibull \& Heavy-Tailed Rates};

\node[lemwide] (l61) at (6.38, 2.78) {\textbf{Lemma~\ref{lem:comparator_ineq}}\\[1pt]Sharp transfer $\opt_0 \le \opt_\sigma,\; \opt_{0,\mathrm{hom}} \le 2\,\opt_{\sigma,\mathrm{hom}}$};
\node[klem] (k62) at (4.98, 1.22) {\textbf{Def.~\ref{def:veronese} \& Lem.~\ref{klem:veronese_sq}}\\[1pt]Veronese 2D SQ};
\node[klem] (k63) at (7.78, 1.22) {\textbf{Def.~\ref{def:conic_hinge} \& Lem.~\ref{klem:hinge_pac}}\\[1pt]Conic $\sigma$-hinge};
\node[thm]  (t64) at (6.38, -0.34) {\textbf{Theorem~\ref{thm:char3_approx}} (formal Thm.~\ref{thm:main3-informal})\\[1pt]Subgaussian Dichotomy ($\DsubG$)};

\draw[arr] (l41.south)--(-7.78, 2.00)--(-6.48, 2.00)--([xshift=-0.10cm]t45.north);
\draw[arr] (k43.south)--(-4.98, 2.00)--(-6.28, 2.00)--([xshift=0.10cm]t45.north);
\draw[arr] (l42.south)--([xshift=-1.40cm]t45.north);
\draw[arr] (k44.south)--([xshift=1.40cm]t45.north);

\draw[arr] (l51.south)--(k52.north);
\draw[arr] (l54.south)--(1.40, 2.00)--(0.00, 2.00)--(t55.north);
\draw[arr] (k52.south)--([xshift=-1.40cm]t55.north);
\draw[arr] (k53.south)--([xshift=1.40cm]t55.north);

\draw[arr] (l61.south)--(t64.north);
\draw[arr] (k62.south)--([xshift=-1.40cm]t64.north);
\draw[arr] (k63.south)--([xshift=1.40cm]t64.north);

\draw[bridge] (-3.46, 2.00)--(-2.92, 2.00);
\draw[bridge] (-3.46, 1.22)--(-2.92, 1.22);
\draw[bridge] (l61.west)--(l54.east);

\node[wit] (w65) at (0.00, -1.84) {\textbf{Proposition~\ref{wit:separations}}: Explicit Bidirectional Separating Families \& Non-Contradiction Witnesses Across Characterizations~I, II, and~III};
\draw[arr] (-6.38, -1.04)--([xshift=-6.38cm]w65.north);
\draw[arr] (0.00, -1.04)--(w65.north);
\draw[arr] (6.38, -1.04)--([xshift=6.38cm]w65.north);
\end{tikzpicture}}
\caption{Three-pillar proof architecture. Foundational models and cited facts (top banner) feed into our Gaussian, rotational-tail, and subgaussian-approximation pillars (white cards denote auxiliary lemmas; shaded blue cards denote key structural lemmas; dashed bridges indicate cross-pillar reuse of Lemmas~\ref{lem:unbounded_l1_gen}, \ref{klem:tapered_upper}, \ref{klem:osc_lower}, and~\ref{lem:comparator_ineq}), culminating in Proposition~\ref{wit:separations}.}
\label{fig:dag}
\end{figure}

All parameters and constants across our proofs obey a strict five-layer acyclic schedule: (Layer~0) universal constants $C_*$, $c_*$, $C_1$, $C_2$, $c_1$, $c_2$, $c_0$, $C_0$, $C_{\mathrm{reg}}$, $C_{\mathrm{h}}$, $c_{\mathrm{Ver},1}$, $c'_{\mathrm{Ver},1}$, $c_{\mathrm{Ver},2}$ and fixed family indices $\alpha \in (0, 2]$, $p \ge 1$, $a \in (0, 1]$; (Layer~1) family-indexed multipliers $K^{\mathrm{deg}}_\alpha$, $\kappa_\alpha$, $C'_\alpha$, $c_{0,\alpha}$, $c'_\alpha$, $C_\alpha$ and $K^{\mathrm{deg}}_p$, $\kappa_p$, $c_{0,p}$, $c'_p$, $C_p$, along with $d_0(a)$; (Layer~2) problem parameters $(\sigma, \varepsilon)$, polynomial degrees, and shell or hinge radii; (Layer~3) branch-decoupled PAC ambient dimensions ($d \ge 6$, or $d \ge \max\mspace{1.8mu}\{6, \lceil C'_\alpha\log\mspace{1.8mu}(1/\varepsilon)\rceil\}$ on $\Wrot\mspace{1.2mu}(d)$\kern0.06em) versus dimension-free least-integer SQ thresholds $d_{\min,\STAT,*}(\sigma, \varepsilon)$ defined over a dummy integer variable $k \ge 8$ without self-reference to $d$; and (Layer~4) terminal PAC sample/runtime and SQ query/tolerance bounds.

The remainder of the paper is organized as follows. In Section~\ref{sec:prelim}, we record standard notation, our computational models and marginal distribution classes, and the primary external analytic, Statistical Query, and uniform-convergence results invoked in our arguments. In Section~\ref{sec:char1}, we prove our all-regime Gaussian characterization (Theorem~\ref{thm:char1_gaussian}). In Section~\ref{sec:char2}, we present the spherical shell reduced basis and Algorithm~\ref{alg:shell}, and establish the rotational sub-Weibull and heavy-tailed phase diagram (Theorem~\ref{thm:char2_tails}). In Section~\ref{sec:char3}, we present the even-degree Veronese ensemble, Algorithm~\ref{alg:hinge}, the proof of Theorem~\ref{thm:char3_approx}, and our explicit separating families (Proposition~\ref{wit:separations}). In Section~\ref{sec:discussion}, we conclude with open problems. Finally, Appendix~\ref{app:auxiliary} collects secondary analytical helpers together with self-contained proofs of foundational reductions, Appendix~\ref{app:deferred} provides the deferred technical proofs, and Appendix~\ref{app:extensions} establishes perturbed-test SQ lower-bound invariance, the large-smoothing ($\sigma > 1$) phase diagram beyond Gaussian marginals, and adversarial $\STAT\mspace{1.8mu}(\tau)$ implementations of our learning algorithms.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation, Learning Models, and Distribution Families}\label{ssec:prelim-models}

\paragraph{Notation.}
We write $\N = \{1, 2, \dots\}$, $\N_0 = \{0, 1, \dots\}$, and $[K] = \{1, \dots, K\}$ for $K \in \N$. For $u, v \in \R^d$, $u \cdot v = \sum_{j=1}^d u_j v_j$ denotes the standard inner product, $\|u\|_2 = \sqrt{u \cdot u}$ the Euclidean norm, and $\Sph^{d-1} = \{u \in \R^d : \|u\|_2 = 1\}$ the unit sphere. We define $\sign\mspace{1.8mu}(u) := +1$ for $u \ge 0$ and $\sign\mspace{1.8mu}(u) := -1$ for $u < 0$, and $\clip_{[-1,1]}\mspace{1.8mu}(u) := \max\mspace{1.8mu}\{-1, \min\mspace{1.8mu}\{1, u\}\}$. We denote by $\calN(0, 1)$ (or $\calN$ for brevity in function spaces) the standard univariate Gaussian distribution with density $\phi(u) = (2\pi)^{-1/2} e^{-u^2/2}$ and cumulative distribution function $\Phi(u) = \int_{-\infty}^u \phi(s)\,ds$, and by $\calN(0, I_d)$ the standard $d$-dimensional Gaussian distribution. More generally, $\phi_{d,s}(x) := (2\pi s^2)^{-d/2}\exp\mspace{1.8mu}(-\|x\|_2^2/(2 s^2))$ denotes the density of $\calN(0, s^2 I_d)$, and $\calN_2(0, \Sigma_\rho)$ denotes the standard bivariate Gaussian distribution with unit variances and correlation $\rho \in [-1, 1]$. For $m \in \N_0$ and $k \in \N$, $\mathcal{P}_m(\R^k)$ denotes the space of real polynomials of total degree at most $m$ on $\R^k$, and we abbreviate $\mathcal{P}_m := \mathcal{P}_m(\R)$. For $q \ge 1$ and $g : \R \to \R$, $\|g\|_{L_q(\calN)} := (\E_{G \sim \calN(0,1)}\mspace{1.8mu}[|g(G)|^q])^{1/q}$.

Because the optimal threshold $t$ of a halfspace need not be attained when $|t| \to \infty$, we define $\opt_\sigma\mspace{1.8mu}(D)$ as an infimum and work throughout our proofs with $\xi$-approximate comparators for arbitrarily small $\xi > 0$. The following setting collects our ambient parameter domains, computational access models, and marginal distribution classes.

\begin{setting}[Smoothed Agnostic Halfspace Learning Models and Marginal Families]\label{set:quotient}
Fix ambient dimension $d \in \N$ with $d \ge 6$, smoothing parameter $\sigma \in (0, \infty)$, and excess error parameter $\varepsilon \in (0, 1/8]$. Let $\mathcal{H}_d := \{f_{w,t}(x) = \sign\mspace{1.8mu}(w \cdot x - t) : w \in \Sph^{d-1}, t \in \R\}$ be the class of affine halfspaces on $\R^d$, and let $\mathcal{H}_{d,0} := \{f_{w,0} : w \in \Sph^{d-1}\}$ be the homogeneous subclass. For any probability distribution $D$ on $\R^d \times \{\pm 1\}$ with $X$-marginal $D_x$, define
\[
\err_\sigma\mspace{1.8mu}(f; D) := \E_{z \sim \calN(0, I_d)}\left[\Pr_{(X,Y)\sim D}\mspace{1.8mu}\bigl[f(X + \sigma z) \neq Y\bigr]\right], \qquad \opt_\sigma\mspace{1.8mu}(D) := \inf_{f \in \mathcal{H}_d}\err_\sigma\mspace{1.8mu}(f; D),
\]
$\opt_0\mspace{1.8mu}(D) := \inf_{f \in \mathcal{H}_d}\Pr_D\mspace{1.8mu}[f(X) \neq Y]$, and analogously $\opt_{\sigma,\mathrm{hom}}\mspace{1.8mu}(D)$ and $\opt_{0,\mathrm{hom}}\mspace{1.8mu}(D)$ when the infimum is restricted to $\mathcal{H}_{d,0}$. By definition of the infimum, for every $\xi > 0$ there exists a $\xi$-comparator $f_{w^*,t^*} \in \mathcal{H}_d$ satisfying $\err_\sigma\mspace{1.8mu}(f_{w^*,t^*}; D) \le \opt_\sigma\mspace{1.8mu}(D) + \xi$. For any bounded measurable function $f : \R^k \to \R$, define the Gaussian smoothing operator $T_\sigma f(x) := \E_{z \sim \calN(0, I_k)}\mspace{1.8mu}[f(x + \sigma z)]$; in particular, for $f_t(u) := \sign\mspace{1.8mu}(u - t)$ on $\R$,
\[
T_\sigma f_t(u) \;=\; 2\Phi\mspace{1.5mu}\left(\frac{u - t}{\sigma}\right) - 1 \;=\; \erf\mspace{2mu}\left(\frac{u - t}{\sqrt{2}\sigma}\right), \qquad
\E_{(X,Y)\sim D}\mspace{1.8mu}\bigl[\bigl|T_\sigma f_{w,t}(X) - Y\bigr|\bigr] \;=\; 2\,\err_\sigma\mspace{1.8mu}(f_{w,t}; D),
\]
where $T_\sigma f_{w,t}(x) = T_\sigma f_t(w \cdot x)$.
\begin{itemize}[leftmargin=1.8em]
\item \emph{Real-RAM PAC model (used for all algorithmic upper bounds):} A learner receives real scalar parameters $(\sigma, \varepsilon)$ (together with the fixed family index $\alpha$ or $p$ where applicable), draws $n$ i.i.d.\ labeled examples from $D$, executes $T_{\mathrm{arith}}$ unit-cost real-RAM operations consisting of field, square-root, and comparison operations on sample vectors along with $O(1)$ scalar elementary evaluations ($\exp, \log, \arctan$, power, floor, ceiling) during hyperparameter setup, and outputs a measurable classifier $h : \R^d \to \{\pm 1\}$.
\item \emph{Adversarial $\STAT\mspace{1.8mu}(\tau)$ model (used for all unconditional lower bounds):} An adaptive randomized SQ learner submits $Q$ bounded measurable queries $q_1, \dots, q_Q : \R^d \times \{\pm 1\} \to [-1, 1]$ to $\STAT_D\mspace{1.8mu}(\tau)$ (Definition~\ref{def:intro-stat}) and outputs a measurable hypothesis $h : \R^d \to \{\pm 1\}$ achieving the target error bound with probability at least $2/3$ over its internal randomness for every valid $\STAT_D\mspace{1.8mu}(\tau)$ response sequence.
\item \emph{Boolean Turing-machine PAC model (used solely for conditional $\mathrm{GapSVP}$ hardness):} A randomized Boolean Turing machine receives explicit rational inputs $(\sigma, \varepsilon)$ of bit-length $\poly\mspace{1.8mu}(d)$ and $n$ i.i.d.\ rational-grid samples of bit-length $\poly\mspace{1.8mu}(d)$, runs in bit-operation time $T_{\mathrm{TM}}$, and outputs a Boolean circuit (or Turing-machine description) $\langle h \rangle$ of bit-length at most $T_{\mathrm{TM}}$ representing a measurable classifier $h : \R^d \to \{\pm 1\}$ that is uniformly evaluable on any rational vector $x \in \Q^d$ in $\poly\mspace{1.8mu}(T_{\mathrm{TM}}, \mathrm{bitlen}(x))$ bit-operations.
\item \emph{Marginal distribution families ($d \ge 6$, fixed $\alpha \in (0, 2]$ and $p \ge 1$):}
  \begin{enumerate}[label=(\roman*),leftmargin=1.8em]
  \item $\DN\mspace{1.2mu}(d) := \{\calN(0, I_d)\}$ consists of the standard $d$-dimensional Gaussian distribution;
  \item $\Wrot\mspace{1.2mu}(d)$ consists of all $O(d)$-invariant distributions $D_x$ on $\R^d$ satisfying $\sup_{u \in \Sph^{d-1}}\Pr\mspace{1.8mu}[|u \cdot X| > t] \le 2\exp\mspace{1.8mu}(-(t / K_\alpha)^\alpha)$ for all $t > 0$, where $K_\alpha := 4^{1/\alpha}$;
  \item $\Dprot\mspace{1.2mu}(d)$ consists of all $O(d)$-invariant distributions $D_x$ on $\R^d$ satisfying $\sup_{u \in \Sph^{d-1}}\mspace{1.8mu}(\E\mspace{1.8mu}[|u \cdot X|^p])^{1/p} \le B_p$, where $B_p := 2(\E_{G \sim \calN(0,1)}\mspace{1.8mu}[|G|^p])^{1/p}$;
  \item $\DsubG\mspace{1.2mu}(d)$ consists of all distributions $D_x$ on $\R^d$ satisfying $\sup_{u \in \Sph^{d-1}}\Pr\mspace{1.8mu}[|u \cdot X| > t] \le 2 e^{-t^2/2}$ for all $t > 0$.
  \end{enumerate}
\end{itemize}
\end{setting}

We next record the univariate minimax $L_1(\calN)$ approximation error and the degree rate functions that govern Theorems~\ref{thm:main1-informal} and~\ref{thm:main2-informal}.

\begin{definition}[Univariate Minimax $L_1(\calN)$ Degree and Tail Rate Functions]\label{def:minimax_deg}
For every $\sigma > 0$, $\eta > 0$, and $m \in \N_0$, set $A_\sigma := \frac{1}{\pi}\arctan\mspace{1.8mu}(1/\sigma) \in (0, 1/2)$ and define
\begin{equation}\label{eq:def-minimax-deg}
\varepsilon^*(m; \sigma) := \sup_{t \in \R}\inf_{p \in \mathcal{P}_m}\E_{G \sim \calN(0,1)}\mspace{1.8mu}\bigl[\bigl|T_\sigma f_t(G) - p(G)\bigr|\bigr], \quad m^*_{\calN}(\sigma, \eta) := \min\mspace{1.8mu}\bigl\{m \in \N_0 : \varepsilon^*(m; \sigma) \le \eta\bigr\}.
\end{equation}
Given universal constants $C'_1, C'_2 \ge 1$ and $(\sigma, \varepsilon) \in (0, \infty) \times (0, 1/8]$, define the PAC degree prescription
\[
\widehat{m}_{\calN}(\sigma, \varepsilon; C'_1, C'_2) \;:=\;
\begin{cases}
0 & \text{if } \varepsilon \ge \frac{4}{3} A_\sigma, \\[2pt]
\bigl\lceil C'_1\frac{1 + \log\mspace{1.8mu}(1 + \sigma/\varepsilon)}{(\sigma + \varepsilon)^2}\bigr\rceil & \text{if } \sigma \in (0, 1] \text{ and } \varepsilon < \frac{4}{3} A_\sigma, \\[4pt]
1 & \text{if } \sigma > 1 \text{ and } \varepsilon \in (\frac{2}{3} A_\sigma, \frac{4}{3} A_\sigma), \\[4pt]
\bigl\lceil C'_2\lceil \frac{\log\mspace{1.8mu}(1/(\sigma\varepsilon))}{\log\mspace{1.8mu}(1 + \sigma^2)}\rceil\bigr\rceil & \text{if } \sigma > 1 \text{ and } \varepsilon \le \frac{2}{3} A_\sigma.
\end{cases}
\]
Finally, for fixed $\alpha \in (0, 2]$, fixed $p \ge 1$, and $(\sigma, \varepsilon) \in (0, 1] \times (0, 1/8]$, define
\begin{equation}\label{eq:def-tail-rates}
\begin{aligned}
F_\alpha(\sigma, \varepsilon) &:= \min\mspace{1.8mu}\Bigl\{\varepsilon^{-2},\; \frac{(1 + \log\mspace{1.8mu}(1 + \sigma/\varepsilon))^{2/\alpha}}{(\sigma + \varepsilon)^2}\Bigr\}, \qquad m^*_p(\sigma, \varepsilon) := \min\mspace{1.8mu}\bigl\{\varepsilon^{-2},\; \sigma^{-\frac{2p}{p+1}}\varepsilon^{-\frac{2}{p+1}}\bigr\}, \\
M^*_\alpha(\sigma, \varepsilon) &:= \sup_{\delta \in [4\varepsilon, 1]} m^*_{\calN}\left(\sigma\,(\log\mspace{1.8mu}(2/\delta))^{\frac{1}{2} - \frac{1}{\alpha}},\; \frac{\varepsilon}{\delta}\right).
\end{aligned}
\end{equation}
\end{definition}

\subsection{Analytic, Statistical, and Computational Background}\label{ssec:prelim-facts}

We collect below the primary external analytic, statistical, and computational facts invoked in our proofs; secondary special-function, convex-optimization, concentration, and calculus helpers, along with self-contained proofs of the level-set, violating-subset SQ, and uniform-deviation reductions below, are recorded in Appendix~\ref{app:auxiliary}.

\paragraph{Hermite polynomials and the Ornstein--Uhlenbeck semigroup.}
For $k \in \N_0$, let $He_k(x) := (-1)^k e^{x^2/2}\frac{d^k}{dx^k} e^{-x^2/2}$ be the $k$-th probabilist's Hermite polynomial and $h_k(x) := He_k(x)/\sqrt{k!}$ its normalized counterpart, which forms a complete orthonormal basis of $L_2(\calN)$ satisfying (with $h_{-1} \equiv 0$)
\[
x\,h_k(x) \;=\; \sqrt{k+1}\,h_{k+1}(x) + \sqrt{k}\,h_{k-1}(x), \qquad h_k(x)\,\phi(x) \;=\; -\frac{1}{\sqrt{k}}\,\frac{d}{dx}\bigl(h_{k-1}(x)\,\phi(x)\bigr) \quad (k \ge 1).
\]
For $\rho \in [0, 1]$ and $g \in L_1(\calN)$, the Ornstein--Uhlenbeck operator is defined by $(U_\rho g)(x) := \E_{Z \sim \calN(0,1)}\mspace{1.8mu}[g(\rho x + \sqrt{1 - \rho^2}\,Z)]$.

\begin{fact}[Ornstein--Uhlenbeck Operator, Mehler Kernel, and Cram\'{e}r Bound~\citep{szego1975orthogonal,odonnell2014analysis}]\label{fact:ou_hermite}
For every $\sigma > 0$, $t \in \R$, and $a := (1 + \sigma^2)^{-1/2}$, we have $T_\sigma f_t = U_a f_{a t}$, where $f_{\tilde{t}}(x) = \sign\mspace{1.8mu}(x - \tilde{t})$ has Hermite coefficients $c_0(\tilde{t}) := \E_G\mspace{1.8mu}[f_{\tilde{t}}(G)] = 1 - 2\Phi(\tilde{t})$ and $c_k(\tilde{t}) := \E_G\mspace{1.8mu}[f_{\tilde{t}}(G) h_k(G)] = \frac{2}{\sqrt{k}} h_{k-1}(\tilde{t})\,\phi(\tilde{t})$ for $k \ge 1$. Moreover:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item For every $\rho \in [0, 1]$ and $k \in \N_0$, $U_\rho h_k = \rho^k h_k$, and for $(U, U') \sim \calN_2(0, \Sigma_\rho)$ ($|\rho| \le 1$), $\E\mspace{1.8mu}[h_j(U) h_k(U')] = \delta_{jk}\rho^k$.
\item Mehler's diagonal identity holds for all $\rho \in (0, 1)$ and $x \in \R$:
\[
\sum_{k=0}^\infty \rho^k h_k(x)^2\phi(x)^2 \;=\; \frac{1}{2\pi\sqrt{1 - \rho^2}}\exp\mspace{1.8mu}\left(-\frac{x^2}{1 + \rho}\right).
\]
\item Cram\'{e}r's envelope holds for all $k \in \N_0$ and $x \in \R$: $|h_k(x)|\sqrt{\phi(x)} \le (2\pi)^{-1/4} \le 1$, so $|h_k(x)| \le e^{x^2/4}$.
\end{enumerate}
\end{fact}

\begin{fact}[Hypercontractivity and Spherical Cap Concentration~\citep{bonami1970etude,gross1975logarithmic,ball1997elementary}]\label{fact:bonami_caps}
For every univariate polynomial $q \in \mathcal{P}_m$, Bonami's hypercontractive inequality gives $\|q\|_{L_4(\calN)} \le 3^{m/2}\|q\|_{L_2(\calN)}$. Furthermore, for every integer $k \ge 2$, every fixed $v \in \Sph^{k-1}$, and every $\rho \in (0, 1)$, a random unit vector $u \sim \Unif\mspace{1.8mu}(\Sph^{k-1})$ satisfies $\Pr\mspace{1.8mu}[|v \cdot u| > \rho] \le 2 e^{-k\rho^2/2}$.
\end{fact}

\begin{fact}[Level-Set Threshold Rounding and Unsmoothed Sign Approximation~\citep{kalai2008agnostically}]\label{fact:kkms_threshold}
For any function $p : \mathcal{X} \to \R$ and label $y \in \{\pm 1\}$,
\[
\frac{1}{2}\int_{-1}^1 \mathbf{1}\bigl\{\sign\mspace{1.8mu}(p(x) - \theta) \neq y\bigr\}\,d\theta \;=\; \frac{1}{2}\bigl|\clip_{[-1,1]}\mspace{1.8mu}(p(x)) - y\bigr| \;\le\; \frac{1}{2}\bigl|p(x) - y\bigr|.
\]
Moreover, there exists a universal constant $C_{\mathrm{uns}} \ge 1$ such that $\sup_{t \in \R}\inf_{p \in \mathcal{P}_m}\E_{G \sim \calN(0,1)}\mspace{1.8mu}[|\sign\mspace{1.8mu}(G - t) - p(G)|] \le C_{\mathrm{uns}}/\sqrt{m}$ for every $m \ge 1$, attained by polynomials satisfying $\E_G\mspace{1.8mu}[p(G)^2] \le 1$.
\end{fact}

\paragraph{Pairwise correlation and Statistical Query lower bounds.}
To establish unconditional lower bounds against adaptive randomized $\STAT\mspace{1.8mu}(\tau)$ learners without losing factors on whole-set Markov steps, we use the standard violating-subset Gram matrix bound.

\begin{fact}[Violating-Subset Gram Bound and Randomized SQ Reduction~\citep{diakonikolas2017statistical,feldman2017general,feldman2017statistical}]\label{fact:feldman_sq}
Let $D_0$ and $\{D_v\}_{v \in \mathcal{V}}$ ($|\mathcal{V}| = N$) be probability distributions on $\mathcal{Z} = \mathcal{X} \times \{\pm 1\}$ whose likelihood-ratio shifts $L_v := \frac{d D_v}{d D_0} - 1 \in L_2(D_0)$ satisfy $\|L_v\|_{L_2(D_0)}^2 \le \beta$ for all $v \in \mathcal{V}$ and $|\langle L_v, L_u\rangle_{L_2(D_0)}| \le \gamma$ for all distinct $v, u \in \mathcal{V}$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item For every measurable function $\psi : \mathcal{Z} \to [-1, 1]$ and threshold $\theta > \sqrt{\gamma}$, the set $S(\psi, \theta) := \{v \in \mathcal{V} : |\E_{D_v}\mspace{1.8mu}[\psi] - \E_{D_0}\mspace{1.8mu}[\psi]| \ge \theta\}$ satisfies $|S(\psi, \theta)|^2\theta^2 \le |S(\psi, \theta)|\beta + |S(\psi, \theta)|(|S(\psi, \theta)| - 1)\gamma$, and therefore $|S(\psi, \theta)| \le \frac{\beta}{\theta^2 - \gamma}$.
\item Suppose $\E_{D_0}\mspace{1.8mu}[Y \mid X] = 0$ almost surely and every classifier $h : \mathcal{X} \to \{\pm 1\}$ meeting the target learning guarantee on $D_v$ satisfies $\E_{D_v}\mspace{1.8mu}[Y h(X)] \ge \theta_{\mathrm{out}}$ for some $\theta_{\mathrm{out}} > \sqrt{\gamma}$. Then for every $\tau_* > \sqrt{\gamma}$, any adaptive randomized SQ algorithm succeeding with probability at least $2/3$ across $\{D_v\}_{v \in \mathcal{V}}$ using $Q$ queries to $\STAT_{D_v}\mspace{1.8mu}(\tau)$ of tolerance $\tau \ge \tau_*$ must satisfy
\[
\frac{2}{3} N \;\le\; Q\,\frac{\beta}{\tau_*^2 - \gamma} \;+\; \frac{\beta}{\theta_{\mathrm{out}}^2 - \gamma}.
\]
\end{enumerate}
\end{fact}

\paragraph{Uniform deviation and unsmoothed constant-factor learning.}
We conclude the preliminaries with Lipschitz Rademacher contraction, measurable VC uniform deviation, and known unsmoothed approximation and $\mathrm{GapSVP}$ results.

\begin{fact}[Lipschitz Rademacher and Pointwise-Separable VC Deviation~\citep{dudley1978central,ledoux1991probability,anthony1999neural}]\label{fact:rademacher_vc}
The following uniform convergence bounds hold:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item Let $d \ge 1$, $\sigma > 0$, $R_0 > 0$, $n_1 \ge 1$, and $\mathcal{K} := \{(w, t) \in \R^d \times \R : \|w\|_2 \le 1, |t| \le R_0\}$. For any distribution $D$ on $\R^d \times \{\pm 1\}$ with $\E_D\|X\|_2^2 \le M_2$, the hinge loss $\ell_\sigma(u) := \max\mspace{1.8mu}\{0, 1 - u/\sigma\}$ satisfies
\[
\E_{S \sim D^{n_1}}\left[\sup_{(w,t) \in \mathcal{K}}\left|\frac{1}{n_1}\sum_{i=1}^{n_1}\ell_\sigma\mspace{1.5mu}\bigl(Y_i(w \cdot X_i - t)\bigr) - \E_D\mspace{1.8mu}\bigl[\ell_\sigma\mspace{1.5mu}\bigl(Y(w \cdot X - t)\bigr)\bigr]\right|\right] \;\le\; \frac{4(\sqrt{M_2} + R_0 + \sigma)}{\sigma\sqrt{n_1}}.
\]
\item On a measurable space $(\mathcal{X}, \Sigma_{\mathcal{X}})$ carrying the product $\sigma$-algebra on $\mathcal{Z} = \mathcal{X} \times \{\pm 1\}$, call a class $\mathcal{F}$ of $\Sigma_{\mathcal{X}}$-measurable functions $f : \mathcal{X} \to \{\pm 1\}$ \emph{pointwise-separable} if some countable subset $\mathcal{F}_0 \subseteq \mathcal{F}$ approximates every $f \in \mathcal{F}$ pointwise on $\mathcal{X}$. There exists a universal constant $C_{\mathrm{VC}} \ge 1$ such that for every pointwise-separable class $\mathcal{F}$ of VC dimension at most $V$ ($V \ge 0$), every distribution $D$ on $\mathcal{Z}$, and every $n \ge 1$,
\[
\E_{S \sim D^n}\left[\sup_{f \in \mathcal{F}}\left|\frac{1}{n}\sum_{i=1}^n \mathbf{1}\{f(X_i) \neq Y_i\} - \Pr_D\mspace{1.8mu}\bigl[f(X) \neq Y\bigr]\right|\right] \;\le\; C_{\mathrm{VC}}\sqrt{\frac{V + 1}{n}}.
\]
In particular, for any $D$-dimensional real vector space $\mathcal{V}$ of $\Sigma_{\mathcal{X}}$-measurable functions, $\mathcal{F}_{\mathcal{V}} := \{x \mapsto \sign\mspace{1.8mu}(p(x) - \theta) : p \in \mathcal{V}, \theta \in \R\}$ satisfies $\VC\mspace{1.8mu}(\mathcal{F}_{\mathcal{V}}) \le D + 1$, and $\mathcal{H}_d$ satisfies $\VC\mspace{1.8mu}(\mathcal{H}_d) = d + 1$.
\end{enumerate}
\end{fact}

\begin{fact}[Unsmoothed Constant-Factor Learners and Signed-Margin $\mathrm{GapSVP}$ Hardness~\citep{awasthi2017power,diakonikolas2018learning,diakonikolas2021proper,diakonikolas2022general,tiegel2023hardness}]\label{fact:unsmoothed_approx}
Prior work establishes the following unsmoothed guarantees:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item There exist a universal constant $C_{\mathrm{G}} \ge 1$ and a $\poly\mspace{1.8mu}(d, 1/\varepsilon)$-time PAC algorithm achieving error $\Pr_D\mspace{1.8mu}[h(X) \neq Y] \le C_{\mathrm{G}}\opt_0\mspace{1.8mu}(D) + \varepsilon$ with probability at least $2/3$ for $\mathcal{H}_d$ under $D_x = \calN(0, I_d)$.
\item There exist a universal constant $C_{\mathrm{LC}} \ge 1$ and a $\poly\mspace{1.8mu}(d, 1/\varepsilon)$-time PAC algorithm achieving error $\Pr_D\mspace{1.8mu}[h(X) \neq Y] \le C_{\mathrm{LC}}\opt_{0,\mathrm{hom}}\mspace{1.8mu}(D) + \varepsilon$ with probability at least $2/3$ for $\mathcal{H}_{d,0}$ on every isotropic log-concave marginal $D_x$ on $\R^d$.
\item Assuming worst-case $\mathrm{GapSVP}_{\tilde{O}(d^{1.5})}$ admits no randomized $\poly\mspace{1.8mu}(d)$-time Boolean Turing-machine algorithm, for every constant $C \ge 1$, setting $C_{\mathrm{int}} := \lceil C \rceil \in \N$ and $\eta_0 := \frac{1}{32 C_{\mathrm{int}}} \le \frac{1}{32 C}$, there exists a fixed integer $c_{\mathrm{T}} \in \N$ (depending only on $C_{\mathrm{int}}$) such that no randomized $\poly\mspace{1.8mu}(d)$-time Boolean Turing machine distinguishes (with advantage at least $1/3$ from $\poly\mspace{1.8mu}(d)$ i.i.d.\ rational-grid samples of bit-length $\poly\mspace{1.8mu}(d)$\kern0.06em) between YES-distributions $D$ supported on $\{x \in \R^d : \|x\|_2 \le 1\} \times \{\pm 1\}$ admitting $f_{w^*,t^*} \in \mathcal{H}_d$ with signed margin $\Pr_D\mspace{1.8mu}[Y(w^* \cdot X - t^*) < d^{-c_{\mathrm{T}}}] \le \eta_0$, and NO-distributions $D$ supported on $\{x \in \R^d : \|x\|_2 \le 1\} \times \{\pm 1\}$ on which every measurable classifier $h : \R^d \to \{\pm 1\}$ satisfies $\Pr_D\mspace{1.8mu}[h(X) \neq Y] \ge \frac{31}{64}$.
\end{enumerate}
\end{fact}

\section{Smoothed Agnostic Learning Under Gaussian Marginals}\label{sec:char1}

In this section, we establish our complete characterization under standard Gaussian marginals $D_x = \calN(0, I_d)$, proving Theorem~\ref{thm:main1-informal}. The structure of this section is as follows. In Section~\ref{subsec:char1-top}, we state the formal theorem (Theorem~\ref{thm:char1_gaussian}) together with all four supporting lemmas (Lemmas~\ref{lem:sharp_spike} through~\ref{klem:osc_lower}) and deduce Theorem~\ref{thm:char1_gaussian} from them. In Section~\ref{subsec:char1-upper}, we prove our de la Vall\'{e}e Poussin tapered Hermite upper bound (Lemma~\ref{klem:tapered_upper}). In Section~\ref{subsec:char1-lower}, we prove our box-corrected oscillatory dual witness and Statistical Query lower bound (Lemma~\ref{klem:osc_lower}). The technical proofs of the sharp-truncation boundary-spike asymptotic (Lemma~\ref{lem:sharp_spike}) and moment-free multi-block $L_1$-regression (Lemma~\ref{lem:unbounded_l1_gen}) are deferred to Appendices~\ref{app:proof-sharp-spike} and~\ref{app:proof-block-l1}.

\subsection{Formal Statement and Top-Down Proof of Characterization I}\label{subsec:char1-top}

We begin by stating the formal version of Theorem~\ref{thm:main1-informal}.

\begin{theorem}[Characterization I: Formal Version of Theorem~\ref{thm:main1-informal}]\label{thm:char1_gaussian}
Under Setting~\ref{set:quotient} and Definition~\ref{def:minimax_deg}, let $C_1, C_2 \ge 1$ be the universal constants of Lemma~\ref{klem:tapered_upper} and set $\widehat{m}_{\calN}(\sigma, \varepsilon) := \widehat{m}_{\calN}(\sigma, \varepsilon; C_1, C_2)$. Then Items~(1), (2), and~(3) of Theorem~\ref{thm:main1-informal} hold across all $d \ge 6$, $\sigma > 0$, $\eta > 0$, and $\varepsilon \in (0, 1/8]$, with explicit SQ dimension threshold $d_{\min,\STAT,\calN}(\sigma, \varepsilon)$ given in Lemma~\ref{klem:osc_lower}(4).
\end{theorem}

To prove Theorem~\ref{thm:char1_gaussian}, we rely on four self-contained structural lemmas. Our initial lemma explains why sharp Hermite truncation cannot achieve the crossover rate of Theorem~\ref{thm:char1_gaussian}(1): dropping modes above $2\lceil 1/\sigma^2\rceil$ leaves an uncancelled boundary mode whose $L_1(\calN)$ norm exceeds $\sigma$ by a logarithmic factor $\Theta(\log\mspace{1.8mu}(1/\sigma))$ (proved in Appendix~\ref{app:proof-sharp-spike}).

\begin{lemma}[Sharp Hermite Truncation Remainder and Boundary-Spike Asymptotic]\label{lem:sharp_spike}
Under Setting~\ref{set:quotient} and Definition~\ref{def:minimax_deg}, let $c_k(0) := \E_{G \sim \calN(0,1)}[\sign\mspace{1.8mu}(G) h_k(G)]$ and let $R^{\mathrm{sharp}}_m(x) := T_\sigma f_0(x) - \sum_{k=0}^m a^k c_k(0) h_k(x)$ denote the degree-$m$ sharp Hermite remainder at $t = 0$, where $a = (1 + \sigma^2)^{-1/2}$. For all $\sigma \in (0, 1]$ and integers $m \ge \lceil 1/\sigma^2\rceil$, we have $\|R^{\mathrm{sharp}}_m\|_{L_2(\calN)} = \Theta\bigl(\frac{a^m}{\sigma m^{3/4}}\bigr)$. Moreover, at $m = 2 M$ with $M := \lceil 1/\sigma^2\rceil$, we have the spatial identity
\[
x\,R^{\mathrm{sharp}}_{2M}(x) \;=\; 2\phi(0)\,h_{2M}(0)\,a^{2M+1}\,h_{2M}(x) + E_{2M}(x), \qquad \|E_{2M}\|_{L_2(\calN)} \;\le\; 4\sigma^{3/2},
\]
and consequently
\[
\bigl\|R^{\mathrm{sharp}}_{2M}\bigr\|_{L_1(\calN)} \;=\; \left(\frac{4 e^{-1}}{\pi^{5/2}} + o_{\sigma \downarrow 0}(1)\right)\sigma\log\mspace{1.8mu}(1/\sigma) \qquad \text{as } \sigma \downarrow 0.
\]
\end{lemma}

Our second lemma provides a general-purpose algorithmic reduction from $L_1$ function approximation in a $D$-dimensional linear feature space $\mathcal{V}$ to PAC classification (proved in Appendix~\ref{app:proof-block-l1}). Crucially, unlike textbook analyses of $L_1$-polynomial regression that bound uniform $L_1$ deviations over $\mathcal{V}$ via polynomial fourth moments, the procedure below requires only a second-moment bound $\E\mspace{1.8mu}[p^*(X)^2] \le B_2^*$ on the \emph{target} approximant $p^* \in \mathcal{V}$ and will be reused directly under heavy-tailed marginals in Section~\ref{sec:char2}.

\begin{lemma}[Moment-Free Multi-Block $L_1$ Linear Regression and Thresholding]\label{lem:unbounded_l1_gen}
There exist universal constants $C_{\mathrm{reg}}, C_{\mathrm{blk}} \ge 1$ such that the following holds. Let $(\mathcal{X}, \Sigma_{\mathcal{X}})$ be a measurable space, equip $\mathcal{Z} = \mathcal{X} \times \{\pm 1\}$ with the product $\sigma$-algebra, and let $\mathcal{V} = \mathrm{span}\{\phi_1, \dots, \phi_D\}$ ($D \ge 1$) be a real vector space of $\Sigma_{\mathcal{X}}$-measurable functions whose feature map $\Phi(x) = (\phi_1(x), \dots, \phi_D(x))$ is evaluable in $T_{\mathrm{eval}}$ real-RAM operations per point. Let $D_{\mathcal{Z}}$ be any probability distribution on $\mathcal{Z}$ admitting $p^* \in \mathcal{V}$ such that
\[
\E_{(X,Y)\sim D_{\mathcal{Z}}}\bigl[\bigl|p^*(X) - Y\bigr|\bigr] \;\le\; L^*, \qquad \E_{D_{\mathcal{Z}}}\bigl[p^*(X)^2\bigr] \;\le\; B_2^* \quad (B_2^* \ge 1).
\]
For any $\eta_0, \delta_0 \in (0, 1/2]$, define the block count $K := \lceil 8\ln\mspace{1.8mu}(2/\delta_0)\rceil$, block size $n_{\mathrm{blk}} := \lceil C_{\mathrm{blk}}(B_2^* + D)/\eta_0^2\rceil$, and validation size $n_{\mathrm{val}} := \lceil 32\,\eta_0^{-2}\ln\mspace{1.8mu}(4 K / \delta_0)\rceil$, so that
\[
n_{\mathrm{tot}} \;:=\; K n_{\mathrm{blk}} + n_{\mathrm{val}} \;\le\; \left\lceil \frac{C_{\mathrm{reg}}(B_2^* + D)\log\mspace{1.8mu}(2/\delta_0)}{\eta_0^2}\right\rceil.
\]
Given $n \ge n_{\mathrm{tot}}$ i.i.d.\ draws from $D_{\mathcal{Z}}$, there is an explicit real-RAM algorithm (using empirically normalized Gram--Schmidt QR, $T_{\mathrm{sgd}} := \lceil 1024\,n_{\mathrm{blk}}\eta_0^{-2}\rceil$ steps of ergodic projected subgradient descent per block, breakpoint threshold selection, and validation screening) that runs in $\poly\mspace{1.8mu}(n, D, T_{\mathrm{eval}})$ operations and outputs a measurable classifier $h : \mathcal{X} \to \{\pm 1\}$ satisfying
\[
\Pr_{D_{\mathcal{Z}}}\bigl[h(X) \neq Y\bigr] \;\le\; \frac{1}{2} L^* + \eta_0
\]
with probability at least $1 - \delta_0$.
\end{lemma}

Our next two key lemmas establish matching upper and lower bounds on $\varepsilon^*(m; \sigma)$ and $m^*_{\calN}(\sigma, \eta)$ across every smoothing scale $\sigma > 0$, together with the resulting $\STAT\mspace{1.8mu}(\tau)$ lower bound.

\begin{lemma}[All-Regime Univariate Gaussian $L_1(\calN)$ Upper Bound and Unified Envelope]\label{klem:tapered_upper}
Under Setting~\ref{set:quotient} and Definition~\ref{def:minimax_deg}, there exist universal constants $C_1, C_2, C_* \ge 1$ and $c_* \in (0, 1)$ such that:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item For every $\sigma > 0$, $\varepsilon^*(0; \sigma) = 2 A_\sigma = \frac{2}{\pi}\arctan\mspace{1.8mu}(1/\sigma)$, and across all distributions $D$ on $\R^d \times \{\pm 1\}$ with $D_x = \calN(0, I_d)$,
\[
\sup_{D : D_x = \calN(0, I_d)}\Bigl(\min_{s \in \{\pm 1\}}\Pr_D\bigl[Y \neq s\bigr] - \opt_\sigma(D)\Bigr) \;=\; A_\sigma.
\]
\item For every $\sigma \in (0, 1]$, $\eta \in (0, 2 A_\sigma)$, and integer $m \ge \bigl\lceil \frac{1}{2} C_1\frac{1 + \log\mspace{1.8mu}(1 + \sigma/\eta)}{(\sigma + \eta)^2}\bigr\rceil$, for each $t \in \R$ there exists a polynomial $P_{m,t} \in \mathcal{P}_m$ satisfying $\E_{G \sim \calN}[|T_\sigma f_t(G) - P_{m,t}(G)|] \le \eta$ and $\E_{G \sim \calN}[P_{m,t}(G)^2] \le 1$.
\item For every $\sigma > 1$, $\eta \in (0, 2 A_\sigma)$, and integer $m \ge \bigl\lceil \frac{1}{2} C_2\lceil \frac{\log\mspace{1.8mu}(1/(\sigma\eta))}{\log\mspace{1.8mu}(1 + \sigma^2)}\rceil\bigr\rceil$, for each $t \in \R$ there exists $P_{m,t} \in \mathcal{P}_m$ satisfying $\E_G[|T_\sigma f_t(G) - P_{m,t}(G)|] \le \eta$ and $\E_G[P_{m,t}(G)^2] \le 1$. Moreover, for all $\sigma > 1$ and $t \in \R$, the linear Taylor polynomial $P_{1,t}(x) := T_\sigma f_t(0) + (T_\sigma f_t)'(0) x$ satisfies $\E_G[|T_\sigma f_t(G) - P_{1,t}(G)|] \le \frac{\phi(1)}{\sigma^2}$ and $\E_G[P_{1,t}(G)^2] \le 2$ (with $\frac{\phi(1)}{\sigma^2} < \frac{9}{10}\varepsilon$ across all $\varepsilon \in (\frac{2}{3} A_\sigma, \frac{4}{3} A_\sigma] \cap (0, 1/8]$\kern0.06em), and the quadratic Taylor polynomial $P_{2,t}(x) := P_{1,t}(x) + \frac{1}{2}(T_\sigma f_t)''(0) x^2$ satisfies $\sup_{t \in \R}\E_G[|T_\sigma f_t(G) - P_{2,t}(G)|] \le \frac{2}{3\pi\sigma^3}$.
\item Unified envelope: for every $s > 0$, $M \in \N$, and $t \in \R$, there exists $P_{M,t} \in \mathcal{P}_M$ satisfying
\[
\E_G\bigl[\bigl|T_s f_t(G) - P_{M,t}(G)\bigr|\bigr] \;\le\; \frac{C_*}{\sqrt{M}}\exp\mspace{1.8mu}\bigl(-c_* M\min\mspace{1.8mu}\{s^2, 1\}\bigr), \qquad \E_G\bigl[P_{M,t}(G)^2\bigr] \;\le\; 1.
\]
\end{enumerate}
\end{lemma}

\begin{lemma}[All-Regime Univariate Gaussian $L_1(\calN)$ Lower Bound and $\STAT$ Hardness]\label{klem:osc_lower}
Under Setting~\ref{set:quotient} and Definition~\ref{def:minimax_deg}, there exist universal constants $c_1, c_2, c_0 > 0$ and $C_0 \ge 4096$ such that:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item For all $\sigma, \eta > 0$, we have $m^*_{\calN}(\sigma, \eta) = 0$ if and only if $\eta \ge 2 A_\sigma$.
\item For all $\sigma \in (0, 1]$ and $\eta \in (0, 2 A_\sigma)$, we have
\[
m^*_{\calN}(\sigma, \eta) \;\ge\; \max\mspace{1.8mu}\left\{1,\; c_1\,\frac{1 + \log\mspace{1.8mu}(1 + \sigma/\eta)}{(\sigma + \eta)^2}\right\}.
\]
\item For all $\sigma > 1$ and $\eta \in (0, 2 A_\sigma)$, we have
\[
m^*_{\calN}(\sigma, \eta) \;\ge\; \max\mspace{1.8mu}\left\{1,\; c_2\left\lceil \frac{\log\mspace{1.8mu}(1/(\sigma\eta))}{\log\mspace{1.8mu}(1 + \sigma^2)}\right\rceil\right\}.
\]
Moreover, at $t = \sigma > 1$ and $b := \Phi^{-1}(3/4)$, the even witness $s_2(x) := \sign\mspace{1.8mu}(|x| - b) \perp \mathcal{P}_1$ certifies $\inf_{p \in \mathcal{P}_1}\E_G[|T_\sigma f_\sigma(G) - p(G)|] \ge \frac{4 b\phi(b)\,\phi(1)}{\sigma^2} - \frac{2}{3\pi\sigma^3}$.
\item For every $\sigma > 0$ and $\varepsilon \in (0, \frac{2}{3} A_\sigma] \cap (0, 1/8]$, set $m_{\mathrm{LB}} := \max\mspace{1.8mu}\{1, m^*_{\calN}(\sigma, 3\varepsilon)\}$ and define the dimension-free least-integer threshold
\[
d_{\min,\STAT,\calN}(\sigma, \varepsilon) \;:=\; \min\mspace{1.8mu}\Bigl\{k \in \N : k \ge \max\mspace{1.8mu}\bigl\{8,\, C_0(m_{\mathrm{LB}}\log k)^2,\, (2/\varepsilon)^{8/m_{\mathrm{LB}}}\bigr\}\Bigr\}.
\]
For every integer $d \ge d_{\min,\STAT,\calN}(\sigma, \varepsilon)$, any adaptive randomized SQ learner achieving error $\Pr_D[h(X) \neq Y] \le \opt_\sigma(D) + \varepsilon$ with probability at least $2/3$ across $\DN\mspace{1.2mu}(d)$ must either make $Q \ge \exp\mspace{1.8mu}(c_0\sqrt{d})$ queries or make a query of tolerance $\tau < 2\,d^{-m_{\mathrm{LB}}/8}$.
\end{enumerate}
\end{lemma}

We now show how Lemmas~\ref{lem:sharp_spike} through~\ref{klem:osc_lower} imply Theorem~\ref{thm:char1_gaussian}.

\begin{proof}[Proof of Theorem~\ref{thm:char1_gaussian} Modulo Lemmas~\ref{lem:sharp_spike} through~\ref{klem:osc_lower}]
\emph{Proof Roadmap.} Item~(1) follows by pairing the upper and lower degree bounds of Lemmas~\ref{klem:tapered_upper} and~\ref{klem:osc_lower} with the sharp-cutoff asymptotic of Lemma~\ref{lem:sharp_spike}. For Item~(2), we check that $\widehat{m}_{\calN}(\sigma, \varepsilon; C_1, C_2)$ dominates the required degree at target accuracy $\eta = \frac{9}{10}\varepsilon$ across all four parameter branches and invoke Lemma~\ref{lem:unbounded_l1_gen}. Item~(3) holds directly by Lemma~\ref{klem:osc_lower}(4).

\paragraph{Item (1): Exact univariate minimax rate.}
By Lemma~\ref{klem:tapered_upper}(1) and Lemma~\ref{klem:osc_lower}(1), we have $\varepsilon^*(0; \sigma) = 2 A_\sigma$, so $m^*_{\calN}(\sigma, \eta) = 0$ holds if and only if $\eta \ge 2 A_\sigma$. When $\sigma \in (0, 1]$ and $\eta \in (0, 2 A_\sigma)$, note that $2 A_\sigma < 1$ implies $\sigma + \eta < 2$, so $\frac{1 + \log\mspace{1.8mu}(1 + \sigma/\eta)}{(\sigma + \eta)^2} \ge \frac{1}{4}$. Consequently, ceiling rounding in Lemma~\ref{klem:tapered_upper}(2) gives
\[
m^*_{\calN}(\sigma, \eta) \;\le\; \left\lceil \frac{1}{2} C_1\,\frac{1 + \log\mspace{1.8mu}(1 + \sigma/\eta)}{(\sigma + \eta)^2}\right\rceil \;\le\; \left(\frac{1}{2} C_1 + 4\right)\frac{1 + \log\mspace{1.8mu}(1 + \sigma/\eta)}{(\sigma + \eta)^2},
\]
matching the lower bound of Lemma~\ref{klem:osc_lower}(2) up to universal constants, while Lemma~\ref{lem:sharp_spike} supplies the sharp-cutoff remainder asymptotic. Similarly, when $\sigma > 1$ and $\eta \in (0, 2 A_\sigma)$, we have $\sigma\eta < \frac{2\sigma}{\pi}\arctan\mspace{1.8mu}(1/\sigma) < \frac{2}{\pi} < 1$, which ensures $\lceil \frac{\log\mspace{1.8mu}(1/(\sigma\eta))}{\log\mspace{1.8mu}(1 + \sigma^2)}\rceil \ge 1$ and matches Lemma~\ref{klem:tapered_upper}(3) against Lemma~\ref{klem:osc_lower}(3).

\paragraph{Item (2): Algorithmic upper bound.}
Under Setting~\ref{set:quotient}, computing $A_\sigma$ and $\widehat{m}_{\calN}(\sigma, \varepsilon; C_1, C_2)$ requires $O(1)$ scalar elementary evaluations. Let $D$ be any distribution on $\R^d \times \{\pm 1\}$ ($d \ge 6$) with $D_x = \calN(0, I_d)$, and fix a $\xi$-comparator $f_{w^*,t^*} \in \mathcal{H}_d$ with $\xi := \frac{\varepsilon}{64}$, so that $\E_D[|T_\sigma f_{w^*,t^*}(X) - Y|] \le 2\,\opt_\sigma(D) + \frac{\varepsilon}{32}$.

Suppose initially that $\varepsilon \ge \frac{4}{3} A_\sigma$, so $\widehat{m}_{\calN}(\sigma, \varepsilon) = 0$. By Lemma~\ref{klem:tapered_upper}(1), the better of the two constant classifiers $s \in \{\pm 1\}$ satisfies
\[
\min_{s \in \{\pm 1\}}\Pr_D\bigl[Y \neq s\bigr] \;\le\; \opt_\sigma(D) + A_\sigma \;\le\; \opt_\sigma(D) + \frac{3}{4}\varepsilon.
\]
By Hoeffding's inequality (Fact~\ref{fact:aux_conc}(a)), empirical majority vote over $n = \lceil 32\,\varepsilon^{-2}\ln 6\rceil = O(\varepsilon^{-2})$ i.i.d.\ labels estimates $\Pr_D[Y \neq +1]$ and $\Pr_D[Y \neq -1]$ within $\frac{\varepsilon}{8}$ simultaneously with probability at least $2/3$, achieving classification error at most $\opt_\sigma(D) + \varepsilon$.

Suppose instead that $\varepsilon < \frac{4}{3} A_\sigma$, let $m := \widehat{m}_{\calN}(\sigma, \varepsilon; C_1, C_2) \ge 1$, and set $\eta := \frac{9}{10}\varepsilon < \frac{6}{5} A_\sigma < 2 A_\sigma$. We verify in each of the three active branches of $\widehat{m}_{\calN}$ that there exists $P_{m,t^*} \in \mathcal{P}_m$ satisfying $\E_G[|T_\sigma f_{t^*}(G) - P_{m,t^*}(G)|] \le \frac{9}{10}\varepsilon$ and $\E_G[P_{m,t^*}(G)^2] \le 2$:
\begin{itemize}[leftmargin=1.8em]
\item \emph{Subcase $\sigma \in (0, 1]$:} Since $\sigma + \frac{9}{10}\varepsilon \ge \frac{9}{10}(\sigma + \varepsilon)$ and $s \mapsto \log\mspace{1.8mu}(1 + s\sigma/\varepsilon)$ is concave on $[0, \infty)$ with value $0$ at $s = 0$, we have $\log\mspace{1.8mu}(1 + \frac{10}{9}\frac{\sigma}{\varepsilon}) \le \frac{10}{9}\log\mspace{1.8mu}(1 + \frac{\sigma}{\varepsilon})$ and therefore
\[
\frac{1}{2} C_1\,\frac{1 + \log\mspace{1.8mu}(1 + \sigma/\eta)}{(\sigma + \eta)^2} \;\le\; \frac{1}{2} C_1\,\frac{\frac{10}{9}(1 + \log\mspace{1.8mu}(1 + \sigma/\varepsilon))}{\frac{81}{100}(\sigma + \varepsilon)^2} \;=\; \frac{500}{729} C_1\,\frac{1 + \log\mspace{1.8mu}(1 + \sigma/\varepsilon)}{(\sigma + \varepsilon)^2}.
\]
Because $\frac{500}{729} < 1$, $m = \lceil C_1\frac{1 + \log\mspace{1.8mu}(1 + \sigma/\varepsilon)}{(\sigma + \varepsilon)^2}\rceil$ satisfies the hypothesis of Lemma~\ref{klem:tapered_upper}(2) at $\eta = \frac{9}{10}\varepsilon$.
\item \emph{Subcase $\sigma > 1$ and $\varepsilon \le \frac{2}{3} A_\sigma$:} Here $\sigma\varepsilon \le \frac{2\sigma}{3\pi}\arctan\mspace{1.8mu}(1/\sigma) < \frac{2}{3\pi}$, so $\log\mspace{1.8mu}(\frac{1}{\sigma\varepsilon}) > \log\mspace{1.8mu}(\frac{3\pi}{2}) > \log\mspace{1.8mu}(\frac{10}{9})$ and hence $\log\mspace{1.8mu}(\frac{1}{\sigma\eta}) = \log\mspace{1.8mu}(\frac{1}{\sigma\varepsilon}) + \log\mspace{1.8mu}(\frac{10}{9}) < 2\log\mspace{1.8mu}(\frac{1}{\sigma\varepsilon})$. Using $\lceil 2 u \rceil \le 2\lceil u \rceil$ for all $u > 0$, we obtain
\[
\left\lceil \frac{1}{2} C_2\left\lceil \frac{\log\mspace{1.8mu}(1/(\sigma\eta))}{\log\mspace{1.8mu}(1 + \sigma^2)}\right\rceil\right\rceil \;\le\; \left\lceil C_2\left\lceil \frac{\log\mspace{1.8mu}(1/(\sigma\varepsilon))}{\log\mspace{1.8mu}(1 + \sigma^2)}\right\rceil\right\rceil \;=\; m,
\]
so Lemma~\ref{klem:tapered_upper}(3) applies at $\eta = \frac{9}{10}\varepsilon$.
\item \emph{Subcase $\sigma > 1$ and $\varepsilon \in (\frac{2}{3} A_\sigma, \frac{4}{3} A_\sigma) \cap (0, 1/8]$:} Here $m = 1$, and Lemma~\ref{klem:tapered_upper}(3) guarantees directly that the linear Taylor polynomial $P_{1,t^*}$ achieves $L_1(\calN)$ error less than $\frac{9}{10}\varepsilon$ and second moment at most $2$.
\end{itemize}

Because $w^* \cdot X \sim \calN(0, 1)$ under $D_x = \calN(0, I_d)$, the multivariate polynomial $p^*(x) := P_{m,t^*}(w^* \cdot x) \in \mathcal{P}_m(\R^d)$ satisfies $\E\mspace{1.8mu}[p^*(X)^2] \le 2 =: B_2^*$ and, by the triangle inequality,
\begin{align*}
\E_{(X,Y)\sim D}\bigl[\bigl|p^*(X) - Y\bigr|\bigr]
&\le\; \E_D\bigl[\bigl|T_\sigma f_{w^*,t^*}(X) - Y\bigr|\bigr] + \E_G\bigl[\bigl|T_\sigma f_{t^*}(G) - P_{m,t^*}(G)\bigr|\bigr] \\
&\le\; 2\,\opt_\sigma(D) + \frac{149}{160}\varepsilon \;=:\; L^*.
\end{align*}
Taking $\mathcal{V} = \mathcal{P}_m(\R^d)$ with the standard monomial basis of dimension $D = \binom{d+m}{m}$ (evaluable incrementally in $T_{\mathrm{eval}} = O(D)$ multiplications per point) and invoking Lemma~\ref{lem:unbounded_l1_gen} with $\eta_0 = \frac{1}{2}\varepsilon$ and $\delta_0 = \frac{1}{3}$ produces a classifier $h$ satisfying $\Pr_D[h(X) \neq Y] \le \frac{1}{2} L^* + \frac{1}{2}\varepsilon = \opt_\sigma(D) + \frac{309}{320}\varepsilon < \opt_\sigma(D) + \varepsilon$ with probability at least $2/3$, using $n = O\bigl(\varepsilon^{-2}\binom{d+m}{m}\bigr)$ samples and $\poly\mspace{1.8mu}\bigl(n, \binom{d+m}{m}\bigr)$ real-RAM operations.

\paragraph{Item (3): Statistical Query lower bound.}
The Statistical Query lower bound of Item~(3) holds directly by Lemma~\ref{klem:osc_lower}(4).
\end{proof}

\subsection{Primal Analysis: De la Vall\'{e}e Poussin Tapered Hermite Upper Bound}\label{subsec:char1-upper}

We now prove Lemma~\ref{klem:tapered_upper}. To make the cancellation of the sharp-truncation boundary spike transparent, we isolate the spatial Hermite recurrence on the tapered remainder in a standalone claim before assembling the four regime bounds.

\begin{claim}[Tapered Spatial Recurrence and $L_2(\calN)$ Difference Bound]\label{clm:tapered-spatial}
Let $s \in (0, 1]$, $a := (1 + s^2)^{-1/2}$, $t \in \R$, $\tilde{t} := a t$, and $M \in \N$ with $M \ge \lceil 1/s^2\rceil$. Define the de la Vall\'{e}e Poussin tapering weights
\[
w_k \;:=\;
\begin{cases}
1 & \text{if } 0 \le k \le M, \\
2 - \dfrac{k}{M} & \text{if } M < k \le 2M, \\
0 & \text{if } k > 2M,
\end{cases}
\qquad
P_{2M,t}(x) \;:=\; \sum_{k=0}^{2M} w_k a^k c_k(\tilde{t})\,h_k(x) \;\in\; \mathcal{P}_{2M},
\]
and let $R^{\mathrm{tap}}_{2M}(x) := T_s f_t(x) - P_{2M,t}(x)$ denote the remainder. Then $\E_G[P_{2M,t}(G)^2] \le 1$, and
\[
\bigl\|R^{\mathrm{tap}}_{2M}\bigr\|_{L_2(\calN)}^2 \;\le\; s\,a^M, \qquad \bigl\|(x - \tilde{t})R^{\mathrm{tap}}_{2M}\bigr\|_{L_2(\calN)}^2 \;\le\; 315\,s^3 a^M, \qquad \bigl\|R^{\mathrm{tap}}_{2M}\bigr\|_{L_1(\calN)} \;\le\; 19\,s\,e^{-M s^2 / 8}.
\]
\end{claim}
\begin{proof}
By Parseval's identity and $w_k, a \in [0, 1]$, we have
\[
\E_G\bigl[P_{2M,t}(G)^2\bigr] \;=\; \sum_{k=0}^{2M} w_k^2 a^{2k} c_k(\tilde{t})^2 \;\le\; \|f_{\tilde{t}}\|_{L_2(\calN)}^2 \;=\; 1.
\]
Set $r_k := (1 - w_k)a^k$, so $r_k = 0$ for $0 \le k \le M$ and $R^{\mathrm{tap}}_{2M}(x) = \sum_{k=M+1}^\infty r_k c_k(\tilde{t}) h_k(x)$. By Fact~\ref{fact:ou_hermite}(b), for $s \in (0, 1]$ we have
\[
\sum_{j=0}^\infty a^j h_j(\tilde{t})^2\phi(\tilde{t})^2 \;\le\; \frac{1}{2\pi\sqrt{1 - a^2}} \;=\; \frac{\sqrt{1 + s^2}}{2\pi s} \;\le\; \frac{1}{4 s}.
\]
Since $c_k(\tilde{t})^2 = \frac{4}{k} h_{k-1}(\tilde{t})^2\phi(\tilde{t})^2$ and $k \ge M + 1 > 1/s^2$, it follows that
\begin{equation}\label{eq:tap-l2}
\bigl\|R^{\mathrm{tap}}_{2M}\bigr\|_{L_2(\calN)}^2 \;=\; \sum_{k=M+1}^\infty r_k^2\,\frac{4}{k} h_{k-1}(\tilde{t})^2\phi(\tilde{t})^2 \;\le\; 4 s^2 a^{M+1}\sum_{j=M}^\infty a^j h_j(\tilde{t})^2\phi(\tilde{t})^2 \;\le\; s\,a^M.
\end{equation}

Next, applying the Hermite recurrence $x h_k(x) = \sqrt{k+1}\,h_{k+1}(x) + \sqrt{k}\,h_{k-1}(x)$ alongside $\tilde{t} h_{k-1}(\tilde{t}) = \sqrt{k}\,h_k(\tilde{t}) + \sqrt{k-1}\,h_{k-2}(\tilde{t})$ (and recalling $r_k = 0$ for all $k \le M$) yields $(x - \tilde{t})R^{\mathrm{tap}}_{2M}(x) = \sum_{n=M}^\infty d_n h_n(x)$, where $d_1 = 2\phi(\tilde{t}) h_1(\tilde{t}) r_2$ when $M = n = 1$ (since $r_0 = r_1 = 0$) and for all $n \ge M \ge 1$:
\[
d_n \;=\; 2\phi(\tilde{t})\,h_n(\tilde{t})\,(r_{n+1} - r_n) + \mathbf{1}\{n \ge 2\}\,2\phi(\tilde{t})\,h_{n-2}(\tilde{t})\left(r_{n-1}\sqrt{\frac{n}{n-1}} - r_n\sqrt{\frac{n-1}{n}}\right).
\]
For every $n \ge M \ge 1/s^2$, linear tapering across $[M, 2M]$ eliminates any boundary jump at $n = M$:
\[
\bigl|r_{n+1} - r_n\bigr| \;\le\; \bigl|w_{n+1} - w_n\bigr|\,a^{n+1} + (1 - w_n)(1 - a)a^n \;\le\; \left(\frac{1}{M} + \frac{1}{2} s^2\right)a^n \;\le\; \frac{3}{2} s^2 a^n.
\]
Moreover, for $n \ge \max\mspace{1.8mu}\{2, M\}$, the bounds $\sqrt{\frac{n}{n-1}} - 1 \le 2 s^2$ and $1 - \sqrt{\frac{n-1}{n}} \le s^2$ imply
\[
\left|r_{n-1}\sqrt{\frac{n}{n-1}} - r_n\sqrt{\frac{n-1}{n}}\right| \;\le\; \bigl|r_{n-1} - r_n\bigr| + 3 s^2 a^{n-1} \;\le\; 7 s^2 a^n.
\]
Consequently, $d_n^2 \le 420\,s^4 a^{2n}(h_n(\tilde{t})^2 + \mathbf{1}\{n \ge 2\} h_{n-2}(\tilde{t})^2)\,\phi(\tilde{t})^2$, and summing over $n \ge M$ via Fact~\ref{fact:ou_hermite}(b) gives $\|(x - \tilde{t})R^{\mathrm{tap}}_{2M}\|_{L_2(\calN)}^2 \le 1260\,s^4 a^M \cdot \frac{1}{4 s} = 315\,s^3 a^M$. Splitting $\R$ at $|x - \tilde{t}| = s$ and applying Cauchy--Schwarz on each region with~\eqref{eq:tap-l2} and $\sqrt{1 + s^2} \ge e^{s^2 / 4}$ on $(0, 1]$ yields
\[
\bigl\|R^{\mathrm{tap}}_{2M}\bigr\|_{L_1(\calN)} \;\le\; \sqrt{s\,a^M}\sqrt{2 s\phi(0)} + 18\,s^{3/2} a^{M/2}\left(2\int_s^\infty \frac{\phi(0)}{u^2}\,du\right)^{1/2} \;\le\; 19\,s\,a^{M/2} \;\le\; 19\,s\,e^{-M s^2 / 8}. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{klem:tapered_upper}]
\emph{Proof Roadmap.} In Step~1, we compute $\varepsilon^*(0; \sigma) = 2 A_\sigma$ via median optimality and polar coordinates, and deduce the population constant-classifier excess bound $A_\sigma$. In Step~2, we combine Claim~\ref{clm:tapered-spatial} with pre-smoothing at scale $s_m = \max\mspace{1.8mu}\{\sigma, \lfloor m/2\rfloor^{-1/2}\}$ to prove Item~(2). In Step~3, we establish the large-$\sigma$ sharp Hermite and Taylor bounds of Item~(3) and the unified envelope of Item~(4).

\paragraph{Step 1: Degree-$0$ minimax error and constant-classifier excess (Item~(1)).}
Fix $\sigma > 0$ and $t \in \R$. Because $x \mapsto T_\sigma f_t(x) = 2\Phi(\frac{x-t}{\sigma}) - 1$ is continuous and strictly increasing while $G \sim \calN(0, 1)$ has unique median $0$, the random variable $T_\sigma f_t(G)$ has unique median $c_t := T_\sigma f_t(0) \in (-1, 1)$. Consequently,
\[
\inf_{c \in \R}\E_G\bigl[\bigl|T_\sigma f_t(G) - c\bigr|\bigr] \;=\; \E_G\bigl[\bigl|T_\sigma f_t(G) - T_\sigma f_t(0)\bigr|\bigr] \;=\; \E_G\bigl[\sign\mspace{1.8mu}(G)\,T_\sigma f_t(G)\bigr] \;=:\; \psi(t).
\]
Differentiating under the integral sign gives
\[
\psi'(t) \;=\; -\frac{2}{\sqrt{2\pi}\sigma}\int_0^\infty \Bigl(e^{-(u-t)^2/(2\sigma^2)} - e^{-(u+t)^2/(2\sigma^2)}\Bigr)\,\phi(u)\,du,
\]
which is strictly positive for $t < 0$ and strictly negative for $t > 0$, so $\psi(t)$ attains its unique global maximum at $t = 0$. Writing independent $(G, Z) \sim \calN(0, I_2)$ in polar coordinates $(R\cos\Theta, R\sin\Theta)$ with $\Theta \sim \Unif\mspace{1.8mu}[-\pi, \pi)$, the event $\sign\mspace{1.8mu}(\cos\Theta) \neq \sign\mspace{1.8mu}(\cos\Theta + \sigma\sin\Theta)$ has angular measure $2\arctan\mspace{1.8mu}(\sigma) = \pi - 2\arctan\mspace{1.8mu}(1/\sigma)$, so
\[
\varepsilon^*(0; \sigma) \;=\; \psi(0) \;=\; 1 - 2\Pr\mspace{1.8mu}\bigl[\sign\mspace{1.8mu}(G) \neq \sign\mspace{1.8mu}(G + \sigma Z)\bigr] \;=\; \frac{2}{\pi}\arctan\mspace{1.8mu}(1/\sigma) \;=\; 2 A_\sigma.
\]

For any joint distribution $D$ with $D_x = \calN(0, I_d)$ and any comparator $f_{w^*,t^*} \in \mathcal{H}_d$, let $W := w^* \cdot X \sim \calN(0, 1)$ and $\bar{g}(W) := \E_D[Y \mid W] \in [-1, 1]$. Using $|\E\mspace{1.8mu}[\bar{g}(W)]| \ge c_{t^*}\E\mspace{1.8mu}[\bar{g}(W)]$, we obtain
\begin{align*}
\min_{s \in \{\pm 1\}}\Pr_D\bigl[Y \neq s\bigr] - \err_\sigma(f_{w^*,t^*}; D)
&=\; \frac{1}{2}\Bigl(\E\mspace{1.8mu}\bigl[\bar{g}(W)\,T_\sigma f_{t^*}(W)\bigr] - \bigl|\E\mspace{1.8mu}[\bar{g}(W)]\bigr|\Bigr) \\
&\le\; \frac{1}{2}\E_G\bigl[\bigl|T_\sigma f_{t^*}(G) - c_{t^*}\bigr|\bigr] \;\le\; A_\sigma,
\end{align*}
with equality attained on the noiseless distribution $Y = \sign\mspace{1.8mu}(X_1)$ ($w^* = e_1, t^* = 0$).

\paragraph{Step 2: Pre-smoothing and small-$\sigma$ degree rate (Item~(2)).}
Fix arbitrary $\sigma \in (0, 1]$ and $m \in \N$. If $m < 8$, taking $P_{m,t} \equiv 0$ gives $\|T_\sigma f_t - P_{m,t}\|_{L_1(\calN)} \le 1 \le \frac{\sqrt{8}}{\sqrt{m}}$. If $m \ge 8$, set $M_0 := \lfloor m/2\rfloor \ge 4$ and pre-smooth at scale $s_m := \max\mspace{1.8mu}\{\sigma, M_0^{-1/2}\} \in (0, 1]$, so $M_0 \ge \lceil 1/s_m^2\rceil$ and Claim~\ref{clm:tapered-spatial} supplies $P_{m,t} := P^{(s_m)}_{2 M_0, t} \in \mathcal{P}_m$ satisfying $\E_G[P_{m,t}(G)^2] \le 1$ and $\|T_{s_m} f_t - P_{m,t}\|_{L_1(\calN)} \le 19\,s_m e^{-M_0 s_m^2 / 8}$.

When $\sigma < M_0^{-1/2}$, writing $s_m^2 = \sigma^2 + \tau_m^2$ ($\tau_m \le M_0^{-1/2}$) gives $\|T_\sigma f_t - T_{s_m} f_t\|_{L_1(\calN)} \le 2\phi(0)\tau_m\E\mspace{1.8mu}[|G|] = \frac{2}{\pi}\tau_m \le M_0^{-1/2}$, so $\|T_\sigma f_t - P_{m,t}\|_{L_1(\calN)} \le \frac{20}{\sqrt{M_0}} \le \frac{45}{\sqrt{m}} e^{-m\sigma^2/32}$ (since $m\sigma^2 \le 3$). When $\sigma \ge M_0^{-1/2}$, we have $s_m = \sigma$, $M_0 \ge m/3$, and $\sigma\sqrt{m} e^{-m\sigma^2/48} \le \sqrt{24/e} < 3$, so $\|T_\sigma f_t - P_{m,t}\|_{L_1(\calN)} \le \frac{57}{\sqrt{m}} e^{-m\sigma^2/48}$. Thus across all $\sigma \in (0, 1]$, $m \ge 1$, and $t \in \R$,
\begin{equation}\label{eq:small-sigma-env}
\E_G\bigl[\bigl|T_\sigma f_t(G) - P_{m,t}(G)\bigr|\bigr] \;\le\; \frac{60}{\sqrt{m}}\exp\mspace{1.8mu}\left(-\frac{1}{48} m\sigma^2\right), \qquad \E_G\bigl[P_{m,t}(G)^2\bigr] \;\le\; 1.
\end{equation}
Choosing $C_1 := 30000$ ensures that every $m \ge \lceil \frac{1}{2} C_1\frac{1 + \log\mspace{1.8mu}(1 + \sigma/\eta)}{(\sigma + \eta)^2}\rceil$ makes~\eqref{eq:small-sigma-env} at most $\eta$ (both for $\eta \ge \sigma$, where $m \ge 3750\eta^{-2}$, and for $\eta < \sigma$, where $\sqrt{m} \ge 60/\sigma$ and $m\sigma^2 \ge 48\log\mspace{1.8mu}(60\sigma/\eta)$\kern0.06em), proving Item~(2).

\paragraph{Step 3: Large-$\sigma$ bounds and unified envelope (Items~(3) and~(4)).}
For $\sigma > 1$, $m \ge 1$, and $t \in \R$, sharp truncation $P^{\mathrm{sharp}}_{m,t}(x) := \sum_{k=0}^m a^k c_k(\tilde{t}) h_k(x)$ satisfies $\E_G[P^{\mathrm{sharp}}_{m,t}(G)^2] \le 1$ and
\[
\bigl\|T_\sigma f_t - P^{\mathrm{sharp}}_{m,t}\bigr\|_{L_1(\calN)} \;\le\; \bigl\|T_\sigma f_t - P^{\mathrm{sharp}}_{m,t}\bigr\|_{L_2(\calN)} \;\le\; (1 + \sigma^2)^{-(m+1)/2}.
\]
For $\eta \in (0, 2 A_\sigma)$, we have $\sigma\eta < \frac{2}{\pi} < 1$, so $N := \lceil \frac{\log\mspace{1.8mu}(1/(\sigma\eta))}{\log\mspace{1.8mu}(1 + \sigma^2)}\rceil \ge 1$ satisfies $(1 + \sigma^2)^{-N} \le \sigma\eta$; taking $C_2 := 6$, every $m \ge 3 N$ satisfies $(1 + \sigma^2)^{-(m+1)/2} \le \frac{\sigma\eta}{1 + \sigma^2} < \eta$.

Next, for $F_t(x) := T_\sigma f_t(x) = 2\Phi(\frac{x-t}{\sigma}) - 1$, differentiating gives $F'_t(x) = \frac{2}{\sigma}\phi(\frac{x-t}{\sigma})$, $|F''_t(x)| \le \frac{2\phi(1)}{\sigma^2}$, and $|F'''_t(x)| = \frac{2}{\sigma^3}|(\frac{x-t}{\sigma})^2 - 1|\phi(\frac{x-t}{\sigma}) \le \frac{2\phi(0)}{\sigma^3}$. By Taylor's theorem at $x = 0$, $P_{1,t}(x) = F_t(0) + F'_t(0) x$ satisfies $\E_G[|F_t(G) - P_{1,t}(G)|] \le \frac{\phi(1)}{\sigma^2}\E\mspace{1.8mu}[G^2] = \frac{\phi(1)}{\sigma^2}$ and $\E_G[P_{1,t}(G)^2] = F_t(0)^2 + F'_t(0)^2 \le 1 + \frac{2}{\pi\sigma^2} < 2$. On $\varepsilon \in (\frac{2}{3} A_\sigma, \frac{4}{3} A_\sigma] \cap (0, 1/8]$, we have $\sigma > \sigma_0 := \cot\mspace{1.8mu}(\frac{3\pi}{16}) > 1.4966$, and monotonicity of $u \mapsto u\arctan\mspace{1.8mu}(1/u)$ gives
\[
\frac{\phi(1)/\sigma^2}{\frac{9}{10}\cdot\frac{2}{3} A_\sigma} \;\le\; \frac{5\pi\phi(1)}{3\sigma_0^2\arctan\mspace{1.8mu}(1/\sigma_0)} \;<\; 0.961 \;<\; 1.
\]
Likewise, $P_{2,t}(x) = P_{1,t}(x) + \frac{1}{2} F''_t(0) x^2$ satisfies $\E_G[|F_t(G) - P_{2,t}(G)|] \le \frac{2\phi(0)}{6\sigma^3}\E\mspace{1.8mu}[|G|^3] = \frac{2}{3\pi\sigma^3}$, completing Item~(3). Combining~\eqref{eq:small-sigma-env} for $s \le 1$ with $(1 + s^2)^{-(M+1)/2} \le 2^{-M/2} \le \frac{60}{\sqrt{M}} e^{-M/48}$ for $s > 1$ proves Item~(4) with $C_* = 60$ and $c_* = \frac{1}{48}$.
\end{proof}

\subsection{Dual Analysis: Box-Corrected Sine Witnesses and Gaussian SQ Hardness}\label{subsec:char1-lower}

We next prove Lemma~\ref{klem:osc_lower}. We separate the construction and correlation analysis of our box-corrected sine dual witness into two clean claims before completing the degree inversion and $\STAT\mspace{1.8mu}(\tau)$ reduction.

\begin{claim}[Truncated Hermite Gram Conditioning and Bounded Moment Projection]\label{clm:box-sine-gram}
For every integer $m \ge 4$, set $\omega := 8\sqrt{m}$ and $R := 4\sqrt{m}$, and let $(G_R)_{jk} := \int_{-R}^R h_j(x) h_k(x)\,\phi(x)\,dx$ ($0 \le j, k \le m$) and $\mu_k := \frac{1}{2}\E_{G \sim \calN}[\sin\mspace{1.8mu}(\omega G) h_k(G)]$. Then $\lambda_{\min}(G_R) \ge \frac{1}{2}$, and the polynomial $r(x) := \sum_{k=0}^m (G_R^{-1}\mu)_k h_k(x) \in \mathcal{P}_m$ satisfies $\|r\|_{L_\infty([-R, R])} \le e^{-20 m} \le \frac{1}{2}$. Consequently,
\[
g_m(x) \;:=\; \frac{1}{2}\sin\mspace{1.8mu}(\omega x) - r(x)\,\mathbf{1}_{[-R, R]}(x)
\]
satisfies $\|g_m\|_{L_\infty(\R)} \le 1$ and $\E_{G \sim \calN}[g_m(G) p(G)] = 0$ for every $p \in \mathcal{P}_m$.
\end{claim}
\begin{proof}
From the Gaussian Fourier--Hermite identity $\E_G[e^{i\omega G} h_k(G)] = \frac{(i\omega)^k}{\sqrt{k!}} e^{-\omega^2/2}$, we have $|\mu_k| \le \frac{\omega^k}{2\sqrt{k!}} e^{-\omega^2/2}$ and hence
\[
\|\mu\|_2^2 \;\le\; \frac{m + 1}{4}\,(64 e)^m e^{-64 m} \;\le\; e^{-55 m}.
\]
For every polynomial $q = \sum_{k=0}^m \alpha_k h_k$ with $\|\alpha\|_2 = 1$, Fact~\ref{fact:bonami_caps} ($\|q\|_{L_4(\calN)} \le 3^{m/2}$) and Fact~\ref{fact:aux_dawson} ($\Pr\mspace{1.8mu}[|G| > R] \le e^{-R^2/2} = e^{-8 m}$) give
\[
1 - \alpha^\top G_R\alpha \;=\; \int_{|x| > R} q(x)^2\phi(x)\,dx \;\le\; \|q\|_{L_4(\calN)}^2\sqrt{\Pr\mspace{1.8mu}\bigl[|G| > R\bigr]} \;\le\; (3 e^{-4})^m \;<\; \frac{1}{2}.
\]
Thus $\lambda_{\min}(G_R) \ge \frac{1}{2}$, so $\beta_{\mathrm{G}} := G_R^{-1}\mu$ satisfies $\|\beta_{\mathrm{G}}\|_2 \le 2 e^{-27.5 m}$. Applying Fact~\ref{fact:ou_hermite}(c) ($|h_k(x)| \le e^{x^2/4} \le e^{4 m}$ on $[-R, R]$) yields $\|r\|_{L_\infty([-R, R])} \le \sqrt{m + 1}\,\|\beta_{\mathrm{G}}\|_2 e^{4 m} \le e^{-20 m} \le \frac{1}{2}$, and by construction $\int_{\R} g_m(x) h_k(x)\,\phi(x)\,dx = \mu_k - (G_R\beta_{\mathrm{G}})_k = 0$ for all $0 \le k \le m$.
\end{proof}

\begin{claim}[Orthogonal Gaussian Rotation and Dawson Correlation Lower Bound]\label{clm:dawson-corr}
For every $\sigma \in (0, 1]$ and integer $m \ge 4$, the dual witness $g_m$ of Claim~\ref{clm:box-sine-gram} satisfies
\[
\varepsilon^*(m; \sigma) \;\ge\; \E_{G \sim \calN}\bigl[g_m(G)\,T_\sigma f_0(G)\bigr] \;\ge\; \frac{1}{50\sqrt{m}}\exp\mspace{1.8mu}(-32 m\sigma^2).
\]
\end{claim}
\begin{proof}
Let $(G, Z) \sim \calN(0, I_2)$ and introduce the rotated coordinates $U := \frac{G + \sigma Z}{\sqrt{1 + \sigma^2}}$ and $V := \frac{\sigma G - Z}{\sqrt{1 + \sigma^2}}$, which are independent $\calN(0, 1)$ variables satisfying $G = a U + \sqrt{1 - a^2}\,V$ with $a = (1 + \sigma^2)^{-1/2}$. Writing $T_\sigma f_0(G) = \E_Z[\sign\mspace{1.8mu}(U) \mid G]$ and conditioning on $U$ yields
\[
\E_G\left[\tfrac{1}{2}\sin\mspace{1.8mu}(\omega G)\,T_\sigma f_0(G)\right] \;=\; \frac{1}{\sqrt{2\pi}}\exp\mspace{1.8mu}\left(-\frac{\omega^2\sigma^2}{2(1 + \sigma^2)}\right) D_+(a\omega), \qquad D_+(\theta) := \int_0^\infty \sin\mspace{1.8mu}(\theta u) e^{-u^2/2}\,du.
\]
By Fact~\ref{fact:aux_dawson}, $D_+(\theta) \ge \frac{1 - e^{-\theta^2}}{\theta}$ for all $\theta > 0$. Since $a\omega = \frac{8\sqrt{m}}{\sqrt{1 + \sigma^2}} \ge 8\sqrt{2}$ and $\|r\|_{L_\infty([-R, R])} \le e^{-20 m} \le \frac{1}{50\sqrt{m}} e^{-16 m}$, subtracting the box correction and invoking $L_1(\calN)$ duality ($g_m \perp \mathcal{P}_m$ and $\|g_m\|_\infty \le 1$) gives $\inf_{p \in \mathcal{P}_m}\E_G[|T_\sigma f_0(G) - p(G)|] \ge \E_G[g_m(G) T_\sigma f_0(G)] \ge \frac{1}{50\sqrt{m}} e^{-32 m\sigma^2}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{klem:osc_lower}]
\emph{Proof Roadmap.} In Step~1, we verify $\varepsilon^*(0; \sigma) = 2 A_\sigma$ and invert Claim~\ref{clm:dawson-corr} to prove Items~(1) and~(2). In Step~2, we prove Item~(3) for $\sigma > 1$ via odd Hermite modes, Bonami's inequality, and the quadratic sign witness $s_2(x)$. In Step~3, we apply Lemma~\ref{lem:aux_dim_guard} and Fact~\ref{fact:feldman_sq}(b) over a spherical-cap packing at correlation $\frac{1}{4} d^{-1/4}$ to prove Item~(4).

\paragraph{Step 1: Degree-$0$ threshold and small-$\sigma$ inversion (Items~(1) and~(2)).}
By Step~1 of Lemma~\ref{klem:tapered_upper}, $\varepsilon^*(0; \sigma) = 2 A_\sigma$ for every $\sigma > 0$, so $m^*_{\calN}(\sigma, \eta) = 0$ holds if and only if $\eta \ge 2 A_\sigma$, proving Item~(1). For $\sigma \in (0, 1]$ and $\eta \in (0, 2 A_\sigma)$, let $m := m^*_{\calN}(\sigma, \eta) \ge 1$. If $m \ge 4$, Claim~\ref{clm:dawson-corr} gives $\eta \ge \frac{1}{50\sqrt{m}} e^{-32 m\sigma^2}$; when $\eta \ge \frac{1}{100}\sigma$, this yields $m \ge \frac{1}{2500}\eta^{-2}$, whereas when $\eta < \frac{1}{100}\sigma$, using $\frac{1}{\sqrt{m}} \ge \sigma e^{-m\sigma^2}$ gives $33 m\sigma^2 \ge \log\mspace{1.8mu}(\frac{\sigma}{50\eta})$ and hence $m \ge \Omega(\sigma^{-2}(1 + \log\mspace{1.8mu}(1 + \sigma/\eta)))$. If $1 \le m \le 3$, then $\eta \ge \varepsilon^*(4; \sigma) \ge \frac{1}{100} e^{-128}$, so $\frac{1 + \log\mspace{1.8mu}(1 + \sigma/\eta)}{(\sigma + \eta)^2} = O(1)$ and $m \ge 1$ already suffices. Combining both cases proves Item~(2) for a universal constant $c_1 > 0$.

\paragraph{Step 2: Large-$\sigma$ lower bound and quadratic sign witness (Item~(3)).}
Fix $\sigma > 1$ and $\eta \in (0, 2 A_\sigma)$, let $m := m^*_{\calN}(\sigma, \eta) \ge 1$, and set $N := \lceil \frac{\log\mspace{1.8mu}(1/(\sigma\eta))}{\log\mspace{1.8mu}(1 + \sigma^2)}\rceil \ge 1$. If $N \le 40$, then $m \ge 1 \ge \frac{1}{40} N$. If $N \ge 41$, choose odd $k = 2j + 1 \in \{m + 1, m + 2\}$ ($j \ge 1, k \ge 3$). Because $p \mapsto \|T_\sigma f_0 - p\|_{L_1(\calN)}$ is continuous and coercive on the finite-dimensional space $\mathcal{P}_m$, some $p \in \mathcal{P}_m \subseteq \mathcal{P}_{k-1}$ achieves $\|T_\sigma f_0 - p\|_{L_1(\calN)} \le \eta < 1$. By Fact~\ref{fact:aux_wallis} and Fact~\ref{fact:ou_hermite}(a), $\|T_\sigma f_0 - p\|_{L_2(\calN)} \ge a^k |c_k(0)| \ge \frac{1}{4}(1 + \sigma^2)^{-k/2} k^{-3/4}$. Meanwhile, $\|p\|_{L_1(\calN)} < 2$, and Fact~\ref{fact:bonami_caps} with $\|p\|_2 \le \|p\|_1^{1/3}\|p\|_4^{2/3}$ implies $\|p\|_{L_4(\calN)} \le 3^{\frac{3}{2}(k-1)}\|p\|_{L_1(\calN)} < 2\cdot 3^{3k/2}$, so $\|T_\sigma f_0 - p\|_{L_4(\calN)} \le 3\cdot 3^{3k/2}$. Applying H\"{o}lder's inequality with $1 + \sigma^2 > 2$ gives
\[
\eta \;\ge\; \frac{\|T_\sigma f_0 - p\|_{L_2(\calN)}^3}{\|T_\sigma f_0 - p\|_{L_4(\calN)}^2} \;\ge\; \frac{1}{576}\,k^{-9/4}\,27^{-k}\,(1 + \sigma^2)^{-3k/2} \;\ge\; (1 + \sigma^2)^{-18 k}.
\]
Using $\log\mspace{1.8mu}(1/\eta) > \log\mspace{1.8mu}(1/(\sigma\eta)) \ge \frac{40}{41} N\log\mspace{1.8mu}(1 + \sigma^2)$ gives $3 m \ge k \ge \frac{40}{18\cdot 41} N$, proving $m \ge \frac{1}{60} N$.

Furthermore, at $t = \sigma > 1$ and $b = \Phi^{-1}(3/4)$, the even witness $s_2(x) = \sign\mspace{1.8mu}(|x| - b) \in [-1, 1]$ satisfies $\E_G[s_2(G)] = \E_G[G s_2(G)] = 0$ and $\E_G[G^2 s_2(G)] = 2\int_b^\infty u^2\phi(u)\,du - 2\int_0^b u^2\phi(u)\,du = 4 b\phi(b)$. Pairing $s_2 \perp \mathcal{P}_1$ with the quadratic Taylor bound $\E_G[|T_\sigma f_\sigma(G) - P_{2,\sigma}(G)|] \le \frac{2}{3\pi\sigma^3}$ of Lemma~\ref{klem:tapered_upper}(3) yields
\[
\inf_{p \in \mathcal{P}_1}\E_G\bigl[\bigl|T_\sigma f_\sigma(G) - p(G)\bigr|\bigr] \;\ge\; \E_G\bigl[s_2(G)\,P_{2,\sigma}(G)\bigr] - \frac{2}{3\pi\sigma^3} \;=\; \frac{4 b\phi(b)\,\phi(1)}{\sigma^2} - \frac{2}{3\pi\sigma^3}.
\]

\paragraph{Step 3: Dimension guard and zero-base-loss $\STAT$ reduction (Item~(4)).}
Set $C_0 := 4096$ and $m_{\mathrm{LB}} := \max\mspace{1.8mu}\{1, m^*_{\calN}(\sigma, 3\varepsilon)\} \ge 1$. By Lemma~\ref{lem:aux_dim_guard} applied with $A = C_0 m_{\mathrm{LB}}^2$ and $B = (2/\varepsilon)^{8/m_{\mathrm{LB}}}$, the threshold $d_{\min,\STAT,\calN}(\sigma, \varepsilon)$ is finite and every integer $d \ge d_{\min,\STAT,\calN}(\sigma, \varepsilon)$ satisfies both $d \ge C_0(m_{\mathrm{LB}}\log d)^2 \ge 4096$ and $d \ge (2/\varepsilon)^{8/m_{\mathrm{LB}}}$.

By Hahn--Banach separation in $L_1(\calN)$ (or directly $t_0 = 0, g(x) = \sign\mspace{1.8mu}(x)$ at the endpoint $3\varepsilon = 2 A_\sigma$, where $m_{\mathrm{LB}} = 1$), there exist $t_0 \in \R$ and a Borel function $g : \R \to [-1, 1]$ satisfying $g \perp \mathcal{P}_{m_{\mathrm{LB}}-1}$ and $\E_G[g(G) T_\sigma f_{t_0}(G)] \ge 3\varepsilon$. By Fact~\ref{fact:aux_conc}(c) at $\rho = \frac{1}{4} d^{-1/4}$, there exists a packing $\mathcal{V} \subset \Sph^{d-1}$ of size $N \ge \lceil \frac{1}{2} e^{\sqrt{d}/32}\rceil \ge e^{\sqrt{d}/64}$ with $|v \cdot u| \le \frac{1}{4} d^{-1/4}$ for all distinct $v, u \in \mathcal{V}$. Define $D_0 := \calN(0, I_d) \times \Unif\mspace{1.8mu}(\{\pm 1\})$ and let each $D_v$ ($v \in \mathcal{V}$) have marginal $\calN(0, I_d)$ and conditional expectation $\E_{D_v}[Y \mid X = x] := g(v \cdot x)$. Then $\opt_\sigma(D_v) \le \err_\sigma(f_{v,t_0}; D_v) \le \frac{1}{2} - \frac{3}{2}\varepsilon$, so every classifier $h$ achieving $\opt_\sigma(D_v) + \varepsilon$ satisfies $\E_{D_v}[Y h(X)] \ge \varepsilon =: \theta_{\mathrm{out}}$. Meanwhile, $L_v(x, y) = y g(v \cdot x)$ satisfies $\|L_v\|_{L_2(D_0)}^2 \le 1 =: \beta$ and, by Fact~\ref{fact:ou_hermite}(a) with $g \perp \mathcal{P}_{m_{\mathrm{LB}}-1}$,
\[
\bigl|\langle L_v, L_u\rangle_{L_2(D_0)}\bigr| \;\le\; |v \cdot u|^{m_{\mathrm{LB}}} \;\le\; \frac{1}{4} d^{-m_{\mathrm{LB}}/4} \;=:\; \gamma.
\]
Applying Fact~\ref{fact:feldman_sq}(b) at $\tau_* := 2\,d^{-m_{\mathrm{LB}}/8}$ (where $\tau_*^2 = 4 d^{-m_{\mathrm{LB}}/4} \ge 16\gamma$ and $\theta_{\mathrm{out}}^2 = \varepsilon^2 \ge \tau_*^2 \ge 16\gamma$) gives $\frac{2}{3} e^{\sqrt{d}/64} \le (Q + 1)\frac{4}{15} d^{m_{\mathrm{LB}}/4}$. Since $\frac{1}{4} m_{\mathrm{LB}}\log d \le \frac{\sqrt{d}}{256}$, we conclude that $Q \ge \exp\mspace{1.8mu}(c_0\sqrt{d})$ with $c_0 := \frac{1}{128}$.
\end{proof}

\section{Phase Transitions Under Rotational Sub-Weibull and Heavy-Tailed Marginals}\label{sec:char2}

In this section, we establish our phase diagram for rotationally invariant stretched-exponential and heavy-tailed marginals, proving Theorem~\ref{thm:main2-informal}. The structure of this section is as follows. In Section~\ref{subsec:char2-top}, we introduce our spherical shell partition and reduced basis (Definition~\ref{def:shell_basis}), summarize our learning procedure in Algorithm~\ref{alg:shell}, state Theorem~\ref{thm:char2_tails} together with its four supporting lemmas (Lemmas~\ref{lem:spherical_dom} through~\ref{lem:clipped_ptf}), and deduce Theorem~\ref{thm:char2_tails} from them. In Section~\ref{subsec:char2-upper}, we prove our $\sqrt{d-3}$-spherical projection domination lemma (Lemma~\ref{lem:spherical_dom}) and our atom-safe radial shell $L_1$ approximation bound (Lemma~\ref{klem:shell_pac}). In Section~\ref{subsec:char2-lower}, we prove our two-shell posterior-weighted Statistical Query lower bounds (Lemma~\ref{klem:twoshell_sq}), deferring the routine variational scale check (Lemma~\ref{lem:twoshell_scales}) and the proof of Lemma~\ref{lem:clipped_ptf} to Appendices~\ref{app:proof-twoshell-scales} and~\ref{app:proof-clipped}.

\subsection{Spherical Shell Basis, Algorithm, and Top-Down Proof}\label{subsec:char2-top}

Under stretched-exponential sub-Weibull marginals ($\alpha \in (0, 1)$\kern0.06em) or heavy-tailed marginals with only $p \ge 1$ finite directional moments, global polynomials on $\R^d$ either violate Carleman's moment condition or fail to lie in $L_1(D_x)$ altogether. Under $O(d)$-invariance, however, conditioning on a positive Euclidean norm $\|X\|_2 > 0$ makes the rescaled direction $\tilde{X} := \sqrt{d-3}\,X/\|X\|_2$ uniform on the sphere $\sqrt{d-3}\,\Sph^{d-1}$ while rescaling the smoothing width $\sigma$ to $\sigma / \tilde{\rho}(X)$, where $\tilde{\rho}(x) := \|x\|_2 / \sqrt{d-3}$. Partitioning $\tilde{\rho}(x)$ into geometric shells freezes this effective smoothing scale up to $O(\varepsilon)$ within each shell and keeps all regression features bounded even when $\E\|X\|_2^2 = \infty$ or $\Pr\mspace{1.8mu}[X = 0] > 0$.

\begin{definition}[Spherical Shell Partition and Reduced Basis]\label{def:shell_basis}
Under Setting~\ref{set:quotient}, let $(\sigma, \varepsilon) \in (0, 1] \times (0, 1/8]$. Define the normalized radius $\tilde{\rho}(x) := \|x\|_2 / \sqrt{d-3}$ for $x \in \R^d$ and the normalized spherical projection $\tilde{x} := \frac{\sqrt{d-3}}{\|x\|_2}\,x$ for $x \neq 0$ (setting $\tilde{0} := 0$). Fix $\rho_{\min} := \frac{\sigma\varepsilon}{16}$ and $\eta_{\mathrm{sh}} := \frac{\varepsilon}{16}$. Given an outer cutoff $\rho_{\max} > \rho_{\min}$ and an integer degree $M \in \N$, set $L := \bigl\lceil \frac{\log\mspace{1.8mu}(\rho_{\max}/\rho_{\min})}{\log\mspace{1.8mu}(1 + \eta_{\mathrm{sh}})}\bigr\rceil \ge 1$ and $\rho_\ell := \rho_{\min}(1 + \eta_{\mathrm{sh}})^{\ell-1}$ for $\ell \in \{1, \dots, L + 1\}$ (so $\rho_{L+1} \ge \rho_{\max}$), partitioning $\R^d$ into $L + 2$ pairwise disjoint Borel regions:
\begin{align*}
A_{\mathrm{in}} &:= \bigl\{x \in \R^d : \tilde{\rho}(x) < \rho_{\min}\bigr\}, \qquad
A_{\mathrm{out}} := \bigl\{x \in \R^d : \tilde{\rho}(x) \ge \rho_{\max}\bigr\}, \\
A_\ell &:= \bigl\{x \in \R^d : \rho_\ell \le \tilde{\rho}(x) < \min\mspace{1.8mu}\{\rho_{\max}, \rho_{\ell+1}\}\bigr\} \qquad (\ell \in [L]).
\end{align*}
Let $\mathcal{V}_{M,L}$ denote the real vector space of functions $P : \R^d \to \R$ equal to constants $c_{\mathrm{in}}$ on $A_{\mathrm{in}}$ and $c_{\mathrm{out}}$ on $A_{\mathrm{out}}$, and equal to $p_\ell(\tilde{x})$ for some $p_\ell \in \mathcal{P}_M(\R^d)$ on each shell $A_\ell$ ($\ell \in [L]$\kern0.06em). Define the reduced feature list
\[
\Phi_{M,L}(x) \;:=\; \bigl(\mathbf{1}_{A_{\mathrm{in}}}(x),\; \mathbf{1}_{A_{\mathrm{out}}}(x),\; \bigl\{\mathbf{1}_{A_\ell}(x)\,\tilde{x}_1^{\nu_1}\cdots \tilde{x}_{d-1}^{\nu_{d-1}}\tilde{x}_d^{\nu_d} : \ell \in [L],\, \nu \in \N_0^d,\, |\nu| \le M,\, \nu_d \in \{0, 1\}\bigr\}\bigr)
\]
of length $D_{M,L} := 2 + L\,N_{\mathrm{red}}(d, M)$, where $N_{\mathrm{red}}(d, M) := \binom{d - 1 + M}{M} + \binom{d - 2 + M}{M - 1} \le \binom{d + M}{M}$.
\end{definition}

\begin{figure}[t]
\refstepcounter{algorithm}\label{alg:shell}
\centering
\footnotesize
\begin{tabular}{@{}p{\textwidth}@{}}
\toprule
\textbf{Algorithm~\thealgorithm:} Spherical Shell-Normalized Multi-Block $L_1$-Regression \\
\midrule
\textbf{Input:} Smoothing scale $\sigma \in (0, 1]$, accuracy $\varepsilon \in (0, 1/8]$, shell cutoff $\rho_{\max} > \rho_{\min} := \frac{\sigma\varepsilon}{16}$, uniform shell degree $M \in \N$, and $n = K n_{\mathrm{blk}} + n_{\mathrm{val}}$ i.i.d.\ labeled examples from $D$ on $\R^d \times \{\pm 1\}$ ($K = \lceil 8\ln 6\rceil$, $n_{\mathrm{blk}} = \lceil 4 C_{\mathrm{blk}}(2 + D_{M,L})/\varepsilon^2\rceil$, $n_{\mathrm{val}} = \lceil 128\,\varepsilon^{-2}\ln\mspace{1.8mu}(12 K)\rceil$). \\[4pt]
\textbf{1. Geometric shell setup:} Set $\eta_{\mathrm{sh}} := \frac{\varepsilon}{16}$, $L := \bigl\lceil \frac{\log\mspace{1.8mu}(\rho_{\max}/\rho_{\min})}{\log\mspace{1.8mu}(1 + \eta_{\mathrm{sh}})}\bigr\rceil$, and $\rho_\ell := \rho_{\min}(1 + \eta_{\mathrm{sh}})^{\ell-1}$ for $\ell \in [L + 1]$, defining the reduced basis $\Phi_{M,L} : \R^d \to \R^{D_{M,L}}$ of Definition~\ref{def:shell_basis}. Partition the sample into $K$ independent training blocks $B_1, \dots, B_K$ of size $n_{\mathrm{blk}}$ and one validation block $B_{\mathrm{val}}$ of size $n_{\mathrm{val}}$. \\[3pt]
\textbf{2. Empirically orthonormalized block $L_1$-regression:} For each block $k \in [K]$:
\begin{enumerate}[label=(\alph*),leftmargin=2.2em,topsep=2pt,itemsep=1pt]
\item Evaluate $\Phi_k \in \R^{n_{\mathrm{blk}} \times D_{M,L}}$ on $B_k$ and run modified Gram--Schmidt QR on $\frac{1}{\sqrt{n_{\mathrm{blk}}}}\Phi_k$ (dropping zero-norm columns) to obtain $(\Phi_k)_{\mathrm{piv}} = Q R_{\mathrm{QR}}$ with $\frac{1}{n_{\mathrm{blk}}} Q^\top Q = I_r$.
\item Run $T_{\mathrm{sgd}} := \lceil 4096\,n_{\mathrm{blk}}\varepsilon^{-2}\rceil$ steps of ergodic projected subgradient descent on $\widehat{\ell}_1(w) := \frac{1}{n_{\mathrm{blk}}}\sum_{j=1}^{n_{\mathrm{blk}}}|(Q w)_j - Y_{i_j}|$ over $\{w \in \R^r : \|w\|_2 \le 2\sqrt{n_{\mathrm{blk}}}\}$ from $w^{(0)} = 0$, solve $R_{\mathrm{QR}}\hat{c}_{\mathrm{piv}} = \bar{w}$ by back-substitution, and form $\hat{p}_k(x) := \hat{c} \cdot \Phi_{M,L}(x) \in \mathcal{V}_{M,L}$.
\item Select the smallest breakpoint $\hat{\theta}_k \in (\{\hat{p}_k(X_i) : i \in B_k\} \cap [-1, 1]) \cup \{\pm 1\}$ minimizing $\frac{1}{n_{\mathrm{blk}}}\sum_{i \in B_k}\mathbf{1}\{\sign\mspace{1.8mu}(\hat{p}_k(X_i) - \theta) \neq Y_i\}$, and set $h_k(x) := \sign\mspace{1.8mu}(\hat{p}_k(x) - \hat{\theta}_k)$.
\end{enumerate} \\[2pt]
\textbf{3. Validation selection:} Return $h := h_{k^*}$ with smallest index $k^* \in \arg\min_{k \in [K]}\frac{1}{n_{\mathrm{val}}}\sum_{i \in B_{\mathrm{val}}}\mathbf{1}\{h_k(X_i) \neq Y_i\}$. \\
\bottomrule
\end{tabular}
\end{figure}

\paragraph{Discussion.}
Two features of Definition~\ref{def:shell_basis} and Algorithm~\ref{alg:shell} merit emphasis. Because the origin $x = 0$ belongs to the inner ball $A_{\mathrm{in}}$ where every function in $\mathcal{V}_{M,L}$ is constant, the learner never divides $0/0$ when $D_x$ places positive mass at the origin, and boundary atoms at $\rho_{\min}$ or $\rho_{\max}$ fall into unique half-open regions. Furthermore, on every active shell $A_\ell$ ($\ell \in [L]$\kern0.06em), we have $\|\tilde{x}\|_2^2 = d - 3$, so $\tilde{x}_d^2 = (d - 3) - \sum_{j=1}^{d-1}\tilde{x}_j^2$; restricting the last exponent to $\nu_d \in \{0, 1\}$ removes all spherical polynomial redundancies while allowing $\Phi_{M,L}(x)$ to be evaluated at any point $x \in \R^d$ in $T_{\mathrm{eval}} = O(d + \log L + N_{\mathrm{red}}(d, M)) = O(D_{M,L})$ real-RAM operations.

We now state the formal version of Theorem~\ref{thm:main2-informal}.

\begin{theorem}[Characterization II: Formal Version of Theorem~\ref{thm:main2-informal}]\label{thm:char2_tails}
Under Setting~\ref{set:quotient}, Definition~\ref{def:minimax_deg}, and Definition~\ref{def:shell_basis}, let $(\sigma, \varepsilon) \in (0, 1] \times (0, 1/8]$. Then:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item For every fixed $\alpha \in (0, 2]$, we have $M^*_\alpha(\sigma, \varepsilon) = \Theta_\alpha(F_\alpha(\sigma, \varepsilon))$ across $(0, 1] \times (0, 1/8]$ (with $M^*_2(\sigma, \varepsilon) = m^*_{\calN}(\sigma, \varepsilon)$ identically). With constants $(K^{\mathrm{deg}}_\alpha, C'_\alpha, \kappa_\alpha)$ from Lemma~\ref{klem:shell_pac}(1), for every integer $d \ge \max\mspace{1.8mu}\{6, \lceil C'_\alpha\log\mspace{1.8mu}(1/\varepsilon)\rceil\}$, Algorithm~\ref{alg:shell} (Lemma~\ref{lem:unbounded_l1_gen} over $\Phi_{M,L}$) at $\rho_{\max} = \kappa_\alpha\max\mspace{1.8mu}\{1, (\log\mspace{1.8mu}(32/\varepsilon))^{\frac{1}{\alpha} - \frac{1}{2}}\}$ and $M = \lceil K^{\mathrm{deg}}_\alpha F_\alpha(\sigma, \varepsilon)\rceil$ achieves $\Pr_D[h(X) \neq Y] \le \opt_\sigma(D) + \varepsilon$ with probability at least $2/3$ across $\Wrot\mspace{1.2mu}(d)$ using $n = \tilde{O}_\alpha\bigl(\varepsilon^{-3}\log\mspace{1.8mu}(e/\sigma)\,\binom{d+M}{M}\bigr)$ samples and $\poly\mspace{1.8mu}\bigl(n, \binom{d+M}{M}\bigr)$ real-RAM operations. Conversely, with $(c_{0,\alpha}, c'_\alpha, C_\alpha)$ and $d_{\min,\STAT,\alpha}(\sigma, \varepsilon)$ from Lemma~\ref{klem:twoshell_sq}(1), for $\varepsilon \in (0, c_{0,\alpha}]$ and $d \ge d_{\min,\STAT,\alpha}(\sigma, \varepsilon)$, every randomized SQ learner on $\Wrot\mspace{1.2mu}(d)$ requires $Q \ge \exp\mspace{1.8mu}(c_0\sqrt{d})$ queries or tolerance $\tau < 2\,d^{-\frac{5}{2} c'_\alpha M^*_\alpha(\sigma, \varepsilon)}$.
\item For every fixed $p \ge 1$, with constants $(K^{\mathrm{deg}}_p, \kappa_p)$ from Lemma~\ref{klem:shell_pac}(2), for every integer $d \ge 6$, Algorithm~\ref{alg:shell} at $\rho_{\max} = \kappa_p\varepsilon^{-1/p}$ and $M = \lceil K^{\mathrm{deg}}_p m^*_p(\sigma, \varepsilon)\rceil$ achieves $\Pr_D[h(X) \neq Y] \le \opt_\sigma(D) + \varepsilon$ with probability at least $2/3$ across $\Dprot\mspace{1.2mu}(d)$ using $n = \tilde{O}_p\bigl(\varepsilon^{-3}\log\mspace{1.8mu}(e/\sigma)\,\binom{d+M}{M}\bigr)$ samples and $\poly\mspace{1.8mu}\bigl(n, \binom{d+M}{M}\bigr)$ real-RAM operations. Conversely, with $(c_{0,p}, c'_p, C_p)$ and $d_{\min,\STAT,p}(\sigma, \varepsilon)$ from Lemma~\ref{klem:twoshell_sq}(2), for $\varepsilon \in (0, c_{0,p}]$ and $d \ge d_{\min,\STAT,p}(\sigma, \varepsilon)$, every randomized SQ learner on $\Dprot\mspace{1.2mu}(d)$ requires $Q \ge \exp\mspace{1.8mu}(c_0\sqrt{d})$ queries or tolerance $\tau < 2\,d^{-\frac{5}{2} c'_p m^*_p(\sigma, \varepsilon)}$.
\item Item~(3) of Theorem~\ref{thm:main2-informal} holds across all $d \ge 6$, fixed $p \ge 1$, and $(\sigma, \varepsilon) \in (0, 1] \times (0, 1/8]$.
\end{enumerate}
\end{theorem}

We next state the four structural lemmas underlying Theorem~\ref{thm:char2_tails}. To transfer our univariate Gaussian polynomial approximants from Lemma~\ref{klem:tapered_upper} onto individual spherical shells without asymptotic remainder blowup, we prove that $1$-dimensional projections of $\sqrt{d-3}\,\Unif\mspace{1.8mu}(\Sph^{d-1})$ are pointwise dominated by twice the standard Gaussian density for every $d \ge 6$.

\begin{lemma}[Pointwise $\sqrt{d-3}$-Spherical Projection Domination]\label{lem:spherical_dom}
Under Setting~\ref{set:quotient} and Definition~\ref{def:shell_basis}, for every integer $d \ge 6$ and unit vector $w^* \in \Sph^{d-1}$, if $U \sim \Unif\mspace{1.8mu}(\Sph^{d-1})$ and $\tilde{X} := \sqrt{d-3}\,U$, then the density $f_W$ of $W := w^* \cdot \tilde{X}$ satisfies $f_W(w) \le 2\phi(w)$ for all $w \in \R$. Consequently, for every $0 < \rho_\ell \le r \le (1 + \eta_{\mathrm{sh}})\rho_\ell$, $\sigma > 0$, and $t^* \in \R$,
\[
\E_W\bigl[\bigl|T_\sigma f_{t^*}(r W) - T_\sigma f_{t^*}(\rho_\ell W)\bigr|\bigr] \;\le\; \frac{4}{\sqrt{2\pi e}}\log\mspace{1.8mu}\left(\frac{r}{\rho_\ell}\right) \;<\; \eta_{\mathrm{sh}}.
\]
\end{lemma}

Combining Lemma~\ref{lem:spherical_dom} with the unified Gaussian envelope of Lemma~\ref{klem:tapered_upper}(4) reduces global $L_1(D_x)$ approximation over $\mathcal{V}_{M,L}$ to an atom-safe radial tail integral over $\tilde{\rho}(X)$, yielding our shell approximation bound.

\begin{lemma}[Uniform-Degree Spherical Shell Piecewise $L_1$ Approximation]\label{klem:shell_pac}
Under Setting~\ref{set:quotient}, Definition~\ref{def:minimax_deg}, and Definition~\ref{def:shell_basis}, let $(\sigma, \varepsilon) \in (0, 1] \times (0, 1/8]$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item For every fixed $\alpha \in (0, 2]$, there exist constants $K^{\mathrm{deg}}_\alpha \ge 1$, $C'_\alpha \ge 6$, and $\kappa_\alpha \ge 1$ such that for all integers $d \ge \max\mspace{1.8mu}\{6, \lceil C'_\alpha\log\mspace{1.8mu}(1/\varepsilon)\rceil\}$, setting $\rho_{\max} := \kappa_\alpha\max\mspace{1.8mu}\{1, (\log\mspace{1.8mu}(32/\varepsilon))^{\frac{1}{\alpha} - \frac{1}{2}}\}$ and $M := \lceil K^{\mathrm{deg}}_\alpha F_\alpha(\sigma, \varepsilon)\rceil$ guarantees that every $D$ on $\R^d \times \{\pm 1\}$ with $D_x \in \Wrot\mspace{1.2mu}(d)$ admits $P^* \in \mathcal{V}_{M,L}$ satisfying
\[
\E_{D_x}\bigl[P^*(X)^2\bigr] \;\le\; 2, \qquad \E_D\bigl[\bigl|P^*(X) - Y\bigr|\bigr] \;\le\; 2\,\opt_\sigma(D) + \varepsilon.
\]
\item For every fixed $p \ge 1$, there exist constants $K^{\mathrm{deg}}_p \ge 1$ and $\kappa_p \ge 1$ such that for all integers $d \ge 6$, setting $\rho_{\max} := \kappa_p\varepsilon^{-1/p}$ and $M := \lceil K^{\mathrm{deg}}_p m^*_p(\sigma, \varepsilon)\rceil$ guarantees that every $D$ on $\R^d \times \{\pm 1\}$ with $D_x \in \Dprot\mspace{1.2mu}(d)$ admits $P^* \in \mathcal{V}_{M,L}$ satisfying
\[
\E_{D_x}\bigl[P^*(X)^2\bigr] \;\le\; 2, \qquad \E_D\bigl[\bigl|P^*(X) - Y\bigr|\bigr] \;\le\; 2\,\opt_\sigma(D) + \varepsilon.
\]
\end{enumerate}
\end{lemma}

On the lower-bound side, planting our Gaussian oscillatory dual witness inside the outer component of a two-shell radial Gaussian scale mixture and weighting labels by the exact outer-shell posterior probability produces matching Statistical Query lower bounds across both $\Wrot\mspace{1.2mu}(d)$ and $\Dprot\mspace{1.2mu}(d)$.

\begin{lemma}[Two-Shell Posterior-Weighted Scale-Mixture $\STAT$ Lower Bounds]\label{klem:twoshell_sq}
Under Setting~\ref{set:quotient} and Definition~\ref{def:minimax_deg}, let $c_0 > 0$ be the universal constant of Lemma~\ref{klem:osc_lower}:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item For every fixed $\alpha \in (0, 2]$, we have $M^*_\alpha(\sigma, \varepsilon) = \Theta_\alpha(F_\alpha(\sigma, \varepsilon))$ across all $(\sigma, \varepsilon) \in (0, 1] \times (0, 1/8]$ (with $M^*_2(\sigma, \varepsilon) = m^*_{\calN}(\sigma, \varepsilon)$ identically), and there exist constants $c_{0,\alpha} \in (0, 1/8]$, $c'_\alpha > 0$, and $C_\alpha \ge 4096$ such that for all $\sigma \in (0, 1]$, $\varepsilon \in (0, c_{0,\alpha}]$, and integers $d \ge d_{\min,\STAT,\alpha}(\sigma, \varepsilon)$, where
\[
d_{\min,\STAT,\alpha}(\sigma, \varepsilon) := \min\mspace{1.8mu}\Bigl\{k \in \N : k \ge \max\mspace{1.8mu}\bigl\{8,\, C_\alpha\bigl((M^*_\alpha\log k)^2 + \log\mspace{1.8mu}(1/\varepsilon)\bigr),\, (2/\varepsilon)^{1/(c'_\alpha M^*_\alpha)}\bigr\}\Bigr\}
\]
(abbreviating $M^*_\alpha := M^*_\alpha(\sigma, \varepsilon)$\kern0.06em), every randomized SQ learner achieving $\Pr_D[h(X) \neq Y] \le \opt_\sigma(D) + \varepsilon$ with probability at least $2/3$ across $\Wrot\mspace{1.2mu}(d)$ requires either $Q \ge \exp\mspace{1.8mu}(c_0\sqrt{d})$ queries or tolerance $\tau < 2\,d^{-\frac{5}{2} c'_\alpha M^*_\alpha(\sigma, \varepsilon)}$.
\item For every fixed $p \ge 1$, there exist constants $c_{0,p} \in (0, 1/8]$, $c'_p > 0$, and $C_p \ge 4096$ such that for all $\sigma \in (0, 1]$, $\varepsilon \in (0, c_{0,p}]$, and integers $d \ge d_{\min,\STAT,p}(\sigma, \varepsilon)$, where
\[
d_{\min,\STAT,p}(\sigma, \varepsilon) := \min\mspace{1.8mu}\Bigl\{k \in \N : k \ge \max\mspace{1.8mu}\bigl\{8,\, C_p\bigl((m^*_p\log k)^2 + \log\mspace{1.8mu}(1/\varepsilon)\bigr),\, (2/\varepsilon)^{1/(c'_p m^*_p)}\bigr\}\Bigr\}
\]
(abbreviating $m^*_p := m^*_p(\sigma, \varepsilon)$\kern0.06em), every randomized SQ learner achieving $\Pr_D[h(X) \neq Y] \le \opt_\sigma(D) + \varepsilon$ with probability at least $2/3$ across $\Dprot\mspace{1.2mu}(d)$ requires either $Q \ge \exp\mspace{1.8mu}(c_0\sqrt{d})$ queries or tolerance $\tau < 2\,d^{-\frac{5}{2} c'_p m^*_p(\sigma, \varepsilon)}$. In particular, at $p = 2$ and $\sigma = 1$, there exist explicit universal constants $c_{\mathrm{G}}, c'_{\mathrm{G}}, C_{\mathrm{mix}}, c_{\mathrm{mix}} > 0$ and $C_{2,\mathrm{toy}} \ge 4096$ such that for every $\varepsilon \in (0, c_{\mathrm{mix}}]$, $\delta := (C_{\mathrm{mix}}\varepsilon)^{2/3} \le \frac{1}{64}$, $m := \lfloor c'_{\mathrm{G}}\delta^{-1}\rfloor = \Theta(\varepsilon^{-2/3}) \ge 2$, and
\[
d \;\ge\; d_{\min,\mathrm{toy},2}(\varepsilon) \;:=\; \min\mspace{1.8mu}\Bigl\{k \in \N : k \ge \max\mspace{1.8mu}\bigl\{8,\, C_{2,\mathrm{toy}}\bigl(m^2\log^2 k + \log\mspace{1.8mu}(1/\delta)\bigr),\, (2/\varepsilon)^{8/m}\bigr\}\Bigr\},
\]
the two-shell family on $D_x = (1 - \delta)\calN(0, I_d) + \delta\calN(0, \delta^{-1} I_d) \in \mathcal{D}_{2,\mathrm{rot}}(d)$ forces $Q \ge \exp\mspace{1.8mu}(c_0\sqrt{d})$ or $\tau < 2\sqrt{\delta}\,d^{-m/8}$.
\end{enumerate}
\end{lemma}

Our fourth lemma in Section~\ref{sec:char2} contrasts these high-dimensional SQ lower bounds against both $O(d/\varepsilon^2)$-sample VC empirical risk minimization and $1$-dimensional clipped Chebyshev approximation (proved in Appendix~\ref{app:proof-clipped}).

\begin{lemma}[Statistical VC Bound, Clipped 1D Approximation, and Pareto Non-Integrability]\label{lem:clipped_ptf}
Under Setting~\ref{set:quotient}, let $d \ge 6$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item For every distribution $D$ on $\R^d \times \{\pm 1\}$ and $(\sigma, \varepsilon) \in (0, \infty) \times (0, 1/8]$, empirical $0$-$1$ risk minimization over $\mathcal{H}_d$ outputs a measurable halfspace $h \in \mathcal{H}_d$ achieving $\Pr_D[h(X) \neq Y] \le \opt_0(D) + \varepsilon \le \opt_\sigma(D) + \varepsilon$ with probability at least $2/3$ using $n = O(d/\varepsilon^2)$ samples.
\item For every fixed $p \ge 1$, $(\sigma, \varepsilon) \in (0, 1] \times (0, 1/8]$, $f_{w^*,t^*} \in \mathcal{H}_d$, and marginal $D_x$ on $\R^d$ satisfying $\sup_{u \in \Sph^{d-1}}(\E\mspace{1.8mu}[|u \cdot X|^p])^{1/p} \le B_p$, there exists a univariate polynomial $P$ satisfying
\[
\E_{D_x}\Bigl[\bigl|\clip_{[-1,1]}\bigl(P(w^* \cdot X)\bigr) - T_\sigma f_{w^*,t^*}(X)\bigr|\Bigr] \;\le\; \varepsilon, \qquad \deg P \;=\; O_p\left(\frac{\sqrt{\log\mspace{1.8mu}(1/\varepsilon)}}{\sigma\varepsilon^{1/p}} + \log\mspace{1.8mu}(1/\varepsilon)\right).
\]
\item For every fixed $p \ge 1$, the rescaled Pareto Gaussian scale mixture $X = c_p S G$ ($G \sim \calN(0, I_d)$ independent of $S \ge 1$ with $\Pr\mspace{1.8mu}[S > s] = s^{-(p + 1/2)}$ and $c_p := 2(2p + 1)^{-1/p}$) belongs to $\Dprot\mspace{1.2mu}(d)$, yet every univariate polynomial $P$ of degree at least $p + 1$ satisfies $\E_{D_x}[|P(w^* \cdot X)|] = \infty$ for all $w^* \in \Sph^{d-1}$.
\end{enumerate}
\end{lemma}

We now deduce Theorem~\ref{thm:char2_tails} from Lemma~\ref{lem:unbounded_l1_gen} and Lemmas~\ref{lem:spherical_dom} through~\ref{lem:clipped_ptf}.

\begin{proof}[Proof of Theorem~\ref{thm:char2_tails} Modulo Lemmas~\ref{lem:unbounded_l1_gen} and~\ref{lem:spherical_dom} through~\ref{lem:clipped_ptf}]
\emph{Proof Roadmap.} We start by verifying that the reduced feature list $\Phi_{M,L}$ of Definition~\ref{def:shell_basis} spans $\mathcal{V}_{M,L}$ and is linearly independent on non-empty shells, and then combine Lemma~\ref{klem:shell_pac} with Lemma~\ref{lem:unbounded_l1_gen} (Algorithm~\ref{alg:shell}) for the algorithmic upper bounds and invoke Lemmas~\ref{klem:twoshell_sq} and~\ref{lem:clipped_ptf} for the lower bounds and separations.

\paragraph{Linear independence and spanning of $\Phi_{M,L}$.}
On every active shell $A_\ell$ ($\ell \in [L]$\kern0.06em), every $x \in A_\ell$ satisfies $\tilde{\rho}(x) \ge \rho_{\min} > 0$, so $\|\tilde{x}\|_2^2 = d - 3$ and $\tilde{x}_d^2 = (d - 3) - \sum_{j=1}^{d-1}\tilde{x}_j^2$. Iteratively substituting this relation into any $p_\ell(\tilde{x})$ ($\deg p_\ell \le M$) expresses $p_\ell(\tilde{x})$ as a linear combination of $\{\tilde{x}^\nu : |\nu| \le M, \nu_d \in \{0, 1\}\}$, proving that $\Phi_{M,L}$ spans $\mathcal{V}_{M,L}$. Conversely, suppose
\[
\sum_{|\nu| \le M,\, \nu_d = 0} \alpha_\nu\,\tilde{x}_1^{\nu_1}\cdots \tilde{x}_{d-1}^{\nu_{d-1}} \;+\; \tilde{x}_d\sum_{|\mu| \le M-1,\, \mu_d = 0} \beta_\mu\,\tilde{x}_1^{\mu_1}\cdots \tilde{x}_{d-1}^{\mu_{d-1}} \;=\; 0
\]
for all $\tilde{x} \in \sqrt{d-3}\,\Sph^{d-1}$. For every $u = (\tilde{x}_1, \dots, \tilde{x}_{d-1})$ in the non-empty open ball $\{u \in \R^{d-1} : \|u\|_2 < \sqrt{d-3}\}$, evaluating at both $\tilde{x}_d = +\sqrt{(d-3) - \|u\|_2^2}$ and $\tilde{x}_d = -\sqrt{(d-3) - \|u\|_2^2} \neq 0$ forces both $(d-1)$-variate polynomial sums in $u$ to vanish identically on a non-empty open set, so $\alpha_\nu = 0$ and $\beta_\mu = 0$ for all $\nu, \mu$. Since $A_{\mathrm{in}}, A_1, \dots, A_L, A_{\mathrm{out}}$ are pairwise disjoint, $\Phi_{M,L}$ is linearly independent when restricted to non-empty shells (and Algorithm~\ref{alg:shell} automatically drops zero columns on any shell with empty empirical support).

\paragraph{Algorithmic upper bounds, SQ lower bounds, and separations.}
In both Item~(1) ($\rho_{\max} = \kappa_\alpha\max\mspace{1.8mu}\{1, (\log\mspace{1.8mu}(32/\varepsilon))^{\frac{1}{\alpha} - \frac{1}{2}}\} \ge 1$) and Item~(2) ($\rho_{\max} = \kappa_p\varepsilon^{-1/p} > 1$), we have $\rho_{\max} \ge 1 > \frac{1}{128} \ge \rho_{\min} = \frac{\sigma\varepsilon}{16}$ and shell count
\[
L \;=\; \left\lceil \frac{\log\mspace{1.8mu}(\rho_{\max}/\rho_{\min})}{\log\mspace{1.8mu}(1 + \varepsilon/16)}\right\rceil \;=\; O_{\alpha,p}\bigl(\varepsilon^{-1}\log\mspace{1.8mu}(e/(\sigma\varepsilon))\bigr).
\]
By Lemma~\ref{klem:shell_pac}(1) (respectively Lemma~\ref{klem:shell_pac}(2)), there exists $P^* \in \mathcal{V}_{M,L}$ satisfying $\E_{D_x}[P^*(X)^2] \le 2 =: B_2^*$ and $\E_D[|P^*(X) - Y|] \le 2\,\opt_\sigma(D) + \varepsilon =: L^*$. Because $D_{M,L} \le 2 + L\binom{d+M}{M}$ and $T_{\mathrm{eval}} = O(D_{M,L})$, invoking Lemma~\ref{lem:unbounded_l1_gen} on $\Phi_{M,L}$ with $\eta_0 = \frac{1}{2}\varepsilon$ and $\delta_0 = \frac{1}{3}$ (Algorithm~\ref{alg:shell}) outputs $h$ satisfying $\Pr_D[h(X) \neq Y] \le \frac{1}{2} L^* + \eta_0 = \opt_\sigma(D) + \varepsilon$ with probability at least $2/3$, using $n = O(\varepsilon^{-2} D_{M,L}) = \tilde{O}_{\alpha,p}\bigl(\varepsilon^{-3}\log\mspace{1.8mu}(e/\sigma)\,\binom{d+M}{M}\bigr)$ samples and $\poly\mspace{1.8mu}\bigl(n, \binom{d+M}{M}\bigr)$ real-RAM operations. Finally, the variational equivalence $M^*_\alpha = \Theta_\alpha(F_\alpha)$, the identity $M^*_2 = m^*_{\calN}$, and the SQ lower bounds of Items~(1) and~(2) follow directly from Lemma~\ref{klem:twoshell_sq}, while Item~(3) holds by Lemma~\ref{lem:clipped_ptf}.
\end{proof}

\subsection{Spherical Projection Domination and Radial Shell \texorpdfstring{$L_1$}{L1} Integration}\label{subsec:char2-upper}

We now prove Lemmas~\ref{lem:spherical_dom} and~\ref{klem:shell_pac}.

\begin{proof}[Proof of Lemma~\ref{lem:spherical_dom}]
Let $U \sim \Unif\mspace{1.8mu}(\Sph^{d-1})$ ($d \ge 6$), $w^* \in \Sph^{d-1}$, and $W := \sqrt{d-3}\,(w^* \cdot U)$. By orthogonal invariance and Fact~\ref{fact:aux_gautschi}, $w^* \cdot U$ has the same distribution as $U_1$, whose marginal density on $(-1, 1)$ equals $\frac{\Gamma(d/2)}{\sqrt{\pi}\,\Gamma((d-1)/2)}(1 - u^2)^{\frac{d-3}{2}}$. Changing variables $w = \sqrt{d-3}\,u$ gives $f_W(w) = 0$ for $|w| \ge \sqrt{d-3}$, and for $|w| < \sqrt{d-3}$ (using $(1 - \frac{w^2}{d-3})^{\frac{d-3}{2}} \le e^{-w^2/2}$):
\[
f_W(w) \;=\; \frac{\Gamma(d/2)}{\sqrt{\pi(d - 3)}\,\Gamma((d - 1)/2)}\left(1 - \frac{w^2}{d - 3}\right)^{\frac{d - 3}{2}} \;\le\; \frac{\sqrt{2}\,\Gamma(d/2)}{\sqrt{d - 3}\,\Gamma((d - 1)/2)}\,\phi(w).
\]
By Gautschi's inequality $\frac{\Gamma(x + 1/2)}{\Gamma(x)} < \sqrt{x}$ at $x = \frac{d-1}{2}$ (Fact~\ref{fact:aux_gautschi}), the prefactor is strictly smaller than $\sqrt{\frac{d-1}{d-3}} \le \sqrt{\frac{5}{3}} < 2$ for all $d \ge 6$, proving $f_W(w) \le 2\phi(w)$ across $\R$.

Next, fix $0 < \rho_\ell \le r \le (1 + \eta_{\mathrm{sh}})\rho_\ell$, $\sigma > 0$, and $t^* \in \R$. Writing $T_\sigma f_{t^*}(s w) = \E_{Z_1 \sim \calN(0,1)}[\sign\mspace{1.8mu}(s w - a(Z_1))]$ with $a(z_1) := t^* - \sigma z_1$, observe that for each fixed $z_1$ with $a(z_1) > 0$, the signs $\sign\mspace{1.8mu}(r w - a(z_1))$ and $\sign\mspace{1.8mu}(\rho_\ell w - a(z_1))$ differ only when $w \in [\frac{a(z_1)}{r}, \frac{a(z_1)}{\rho_\ell}) \subset (0, \infty)$. On $(0, \infty)$, $f_W(w) \le 2\phi(w) \le \frac{2\phi(1)}{w}$ since $\sup_{w > 0} w\phi(w) = \phi(1) = (2\pi e)^{-1/2}$, and hence
\[
\int_{a(z_1)/r}^{a(z_1)/\rho_\ell} 2\,f_W(w)\,dw \;\le\; 4\phi(1)\int_{a(z_1)/r}^{a(z_1)/\rho_\ell} \frac{dw}{w} \;=\; \frac{4}{\sqrt{2\pi e}}\log\mspace{1.8mu}\left(\frac{r}{\rho_\ell}\right).
\]
By symmetry, the identical bound holds when $a(z_1) < 0$ (and vanishes when $a(z_1) = 0$). Averaging over $Z_1 \sim \calN(0, 1)$ via Jensen's inequality gives $\E_W[|T_\sigma f_{t^*}(r W) - T_\sigma f_{t^*}(\rho_\ell W)|] \le \frac{4}{\sqrt{2\pi e}}\log\mspace{1.8mu}(r/\rho_\ell) < \eta_{\mathrm{sh}}$, since $\frac{4}{\sqrt{2\pi e}} < 1$ and $\log\mspace{1.8mu}(1 + \eta_{\mathrm{sh}}) \le \eta_{\mathrm{sh}}$.
\end{proof}

Before proving Lemma~\ref{klem:shell_pac}, we isolate the radial tail and saddle-point integral bound for rotational sub-Weibull marginals in a standalone claim.

\begin{claim}[Sub-Weibull Radial Tail Concentration via Pointwise Spherical Coupling]\label{clm:subweibull-radial}
Fix $\alpha \in (0, 2]$ and let $D_x \in \Wrot\mspace{1.2mu}(d)$ with $d \ge 6$ and $R := \tilde{\rho}(X)$. There exist constants $\kappa_\alpha \ge 2$, $C'_\alpha \ge 6$, $c'_0 > 0.13$, and $c''_\alpha > 0$ depending only on $\alpha$ such that for all $\varepsilon \in (0, 1/8]$, all $d \ge \max\mspace{1.8mu}\{6, \lceil C'_\alpha\log\mspace{1.8mu}(1/\varepsilon)\rceil\}$, $\rho_{\max} := \kappa_\alpha\max\mspace{1.8mu}\{1, (\log\mspace{1.8mu}(32/\varepsilon))^{\frac{1}{\alpha} - \frac{1}{2}}\}$, and all $H, M_b > 0$:
\[
\Pr\mspace{1.8mu}\bigl[R \ge \rho_{\max}\bigr] \;\le\; \frac{\varepsilon}{8}, \qquad
\int_0^{M_b} e^{-u}\,\Pr\mspace{1.8mu}\Bigl[\sqrt{H / u} < R < \rho_{\max}\Bigr]\,du \;\le\; \frac{4}{c'_0}\exp\mspace{1.8mu}\bigl(-c''_\alpha H^{\alpha/2}\bigr).
\]
\end{claim}
\begin{proof}
Let $U \sim \Unif\mspace{1.8mu}(\Sph^{d-1})$ be independent of $X$ (hence independent of $R = \tilde{\rho}(X)$\kern0.06em), and define $X' := R\sqrt{d-3}\,U$. By $O(d)$-invariance of $D_x$, we have $X' \stackrel{d}{=} X$ on all of $\R^d$ (including on any atom at the origin, where $R = 0$). For every $d \ge 6$, Fact~\ref{fact:aux_gautschi} gives $\frac{\Gamma(d/2)}{\sqrt{\pi}\,\Gamma((d-1)/2)} > \sqrt{\frac{d-2}{2\pi}} \ge \sqrt{\frac{d}{3\pi}}$. Moreover, for every $\theta \in (0, 1/4]$ and $u \in [\theta, \theta + \frac{1}{4\sqrt{d}}]$, we have $u < \frac{1}{2}$, $u^2 \le 2\theta^2 + \frac{1}{8 d}$, and $(1 - u^2)^{\frac{d-3}{2}} \ge e^{-1/12} e^{-2 d\theta^2}$; integrating the density of $U_1 = e_1 \cdot U$ over $[\theta, \theta + \frac{1}{4\sqrt{d}}]$ and doubling by symmetry yields
\[
\Pr\mspace{1.8mu}\bigl[|U_1| > \theta\bigr] \;\ge\; 2\cdot\frac{1}{4\sqrt{d}}\cdot\sqrt{\frac{d}{3\pi}}\,e^{-1/12}\exp\mspace{1.8mu}(-2 d\theta^2) \;\ge\; c'_0\exp\mspace{1.8mu}(-3 d\theta^2) \qquad \forall d \ge 6,\; \forall \theta \in (0, 1/4],
\]
with $c'_0 := \frac{e^{-1/12}}{2\sqrt{3\pi}} > 0.13$. On the pointwise event $\{R \ge r\} \cap \{|U_1| > \theta\}$ ($r > 0$), since $d - 3 \ge d/2$ for $d \ge 6$, we have $|e_1 \cdot X'| = R\sqrt{d-3}\,|U_1| > r\sqrt{d/2}\,\theta$; by independence of $R$ and $U$ and $X' \stackrel{d}{=} X$, it follows that
\[
\Pr\mspace{1.8mu}\bigl[R \ge r\bigr]\,\Pr\mspace{1.8mu}\bigl[|U_1| > \theta\bigr] \;\le\; \Pr\mspace{1.8mu}\bigl[|e_1 \cdot X| > r\sqrt{d/2}\,\theta\bigr].
\]

When $\alpha = 2$ ($K_2 = 2$), taking $\theta = 1/4$ gives $\Pr\mspace{1.8mu}[R \ge r] \le \frac{2}{c'_0}\exp\mspace{1.8mu}(\frac{3 d}{16} - \frac{d r^2}{128}) \le \frac{2}{c'_0}\exp\mspace{1.8mu}(-\frac{d r^2}{256})$ for all $r \ge 8$. Setting $\kappa_2 := 8$, $c''_2 := \frac{1}{64}$, and $C'_2 \ge 6$ so that $\frac{2}{c'_0}\exp\mspace{1.8mu}(-\frac{1}{4} C'_2\log\mspace{1.8mu}(1/\varepsilon)) \le \frac{\varepsilon}{8}$ guarantees $\Pr\mspace{1.8mu}[R \ge \rho_{\max}] \le \frac{\varepsilon}{8}$, while $\Pr\mspace{1.8mu}[\sqrt{H/u} < R < 8] = 0$ for $u \le H/64$ implies $\int_0^{M_b} e^{-u}\Pr\mspace{1.8mu}[\sqrt{H/u} < R < 8]\,du \le e^{-H/64}$.

When $\alpha \in (0, 2)$, writing $v := \sqrt{d}\,\theta \in (0, \frac{1}{4}\sqrt{d}]$ and $c_{\alpha,0} := (\sqrt{2} K_\alpha)^{-\alpha}$ gives $\Pr\mspace{1.8mu}[R \ge r] \le \frac{2}{c'_0}\exp\mspace{1.8mu}(3 v^2 - c_{\alpha,0}(r v)^\alpha)$. Optimizing at $v_*(r) := (\frac{\alpha c_{\alpha,0}}{6})^{\frac{1}{2-\alpha}} r^{\frac{\alpha}{2-\alpha}}$ yields $3 v_*(r)^2 - c_{\alpha,0}(r v_*(r))^\alpha = -\tilde{c}_\alpha r^{\frac{2\alpha}{2-\alpha}}$ for a constant $\tilde{c}_\alpha > 0$. Choose $\kappa_\alpha \ge 2$ so that $\frac{2}{c'_0}\exp\mspace{1.8mu}(-\tilde{c}_\alpha\kappa_\alpha^{\frac{2\alpha}{2-\alpha}}\log\mspace{1.8mu}(32/\varepsilon)) \le \frac{\varepsilon}{8}$, and choose $C'_\alpha \ge 6$ so that $v_*(\rho_{\max}) \le \frac{1}{4}\sqrt{d}$ whenever $d \ge \lceil C'_\alpha\log\mspace{1.8mu}(1/\varepsilon)\rceil$. Then $v_*(r) \le \frac{1}{4}\sqrt{d}$ is admissible for all $r \in (0, \rho_{\max}]$, giving $\Pr\mspace{1.8mu}[R \ge \rho_{\max}] \le \frac{\varepsilon}{8}$ and $\Pr\mspace{1.8mu}[\sqrt{H/u} < R < \rho_{\max}] \le \frac{2}{c'_0}\exp\mspace{1.8mu}(-\tilde{c}_\alpha(H/u)^{\frac{\alpha}{2-\alpha}})$. Applying Young's inequality with conjugate exponents $\frac{2}{\alpha}$ and $\frac{2}{2-\alpha}$ gives $\frac{u}{2} + \tilde{c}_\alpha(H/u)^{\frac{\alpha}{2-\alpha}} \ge c''_\alpha H^{\alpha/2}$ for all $u > 0$, and integrating $\frac{2}{c'_0} e^{-u/2 - c''_\alpha H^{\alpha/2}}$ over $u > 0$ completes the proof.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{klem:shell_pac}]
\emph{Proof Roadmap.} In Step~1, we assemble a piecewise spherical polynomial $P^* \in \mathcal{V}_{M,L}$ from Lemma~\ref{klem:tapered_upper}(4) and reduce its global $L_1(D_x)$ error to an atom-safe radial integral over $R = \tilde{\rho}(X)$. In Step~2, we apply Claim~\ref{clm:subweibull-radial} to prove Item~(1) on $\Wrot\mspace{1.2mu}(d)$. In Step~3, we bound the radial integral on $\Dprot\mspace{1.2mu}(d)$ via $p$-th moment Markov integration to prove Item~(2).

\paragraph{Step 1: Piecewise target construction and atom-safe radial integral.}
Fix $(\sigma, \varepsilon) \in (0, 1] \times (0, 1/8]$, $\rho_{\max} \ge 1 > \frac{1}{128} \ge \rho_{\min} = \frac{\sigma\varepsilon}{16}$, and $M \in \N$, and choose $f_{w^*,t^*} \in \mathcal{H}_d$ satisfying $\err_\sigma(f_{w^*,t^*}; D) \le \opt_\sigma(D) + \frac{\varepsilon}{64}$, so $\E_D[|T_\sigma f_{w^*,t^*}(X) - Y|] \le 2\,\opt_\sigma(D) + \frac{\varepsilon}{32}$. Let $R := \tilde{\rho}(X) \ge 0$. Conditioned on any $R = r > 0$, $O(d)$-invariance gives $\tilde{X} \sim \sqrt{d-3}\,\Unif\mspace{1.8mu}(\Sph^{d-1})$ and $T_\sigma f_{w^*,t^*}(X) = T_{\sigma/r} f_{t^*/r}(w^* \cdot \tilde{X})$. Define $P^* \in \mathcal{V}_{M,L}$ across the $L + 2$ regions of Definition~\ref{def:shell_basis} as follows:
\begin{itemize}[leftmargin=1.8em]
\item On $A_{\mathrm{out}} = \{R \ge \rho_{\max}\}$, set $P^*(x) := 0$, so $P^*(X)^2 = 0$ and $|T_\sigma f_{w^*,t^*}(X) - P^*(X)| \le 1$.
\item On $A_{\mathrm{in}} = \{R < \rho_{\min}\}$, set $P^*(x) := c_{\mathrm{in}} := T_\sigma f_{t^*}(0) \in [-1, 1]$, so $P^*(X)^2 \le 1$. At $R = 0$ ($X = 0$), we have $T_\sigma f_{w^*,t^*}(0) - c_{\mathrm{in}} = 0$; on $\{0 < R < \rho_{\min}\}$, the Lipschitz bound $|T_\sigma f_{t^*}(R W) - T_\sigma f_{t^*}(0)| \le \frac{2\phi(0)}{\sigma} R |W|$ and Lemma~\ref{lem:spherical_dom} ($\E\mspace{1.8mu}[|W|] \le 2\E\mspace{1.8mu}[|G|] = 4\phi(0)$\kern0.06em) give $\E\mspace{1.8mu}[\mathbf{1}_{A_{\mathrm{in}}}|T_\sigma f_{w^*,t^*}(X) - P^*(X)|] \le \frac{8\phi(0)^2\rho_{\min}}{\sigma} = \frac{\varepsilon}{4\pi} < \frac{\varepsilon}{12}$.
\item On each shell $A_\ell$ ($\ell \in [L]$\kern0.06em), let $P_{M,\ell} \in \mathcal{P}_M$ be the polynomial from Lemma~\ref{klem:tapered_upper}(4) at $(\sigma/\rho_\ell, t^*/\rho_\ell)$, and set $P^*(x) := P_{M,\ell}(w^* \cdot \tilde{x})$. By Lemma~\ref{lem:spherical_dom} ($f_W \le 2\phi$ and $\rho_\ell > r/2$), conditioned on any $R = r \in [\rho_\ell, \min\mspace{1.8mu}\{\rho_{\max}, (1 + \eta_{\mathrm{sh}})\rho_\ell\})$ we have $\E\mspace{1.8mu}[P^*(X)^2 \mid R = r] \le 2$ and
\[
\E\mspace{1.8mu}\bigl[\bigl|T_\sigma f_{t^*}(r W) - P_{M,\ell}(W)\bigr| \,\big|\, R = r\bigr] \;\le\; \eta_{\mathrm{sh}} + \frac{2 C_*}{\sqrt{M}}\exp\mspace{1.8mu}\left(-c_* M\min\mspace{1.8mu}\left\{\frac{\sigma^2}{4 r^2},\, 1\right\}\right).
\]
\end{itemize}

Averaging over $R$ yields $\E_{D_x}[P^*(X)^2] \le 2$ globally. Setting $b := c_* M$ and $H := \frac{1}{4} c_* M\sigma^2$ (with $H/0^2 := \infty$) and applying the identity $e^{-\min\mspace{1.8mu}\{b, H/R^2\}} = e^{-b} + \int_0^b e^{-u}\mathbf{1}\{R > \sqrt{H/u}\}\,du$ ($R \ge 0$) gives
\begin{equation}\label{eq:shell-radial-int}
\begin{aligned}
\E_{D_x}\bigl[\bigl|T_\sigma f_{w^*,t^*}(X) - P^*(X)\bigr|\bigr]
&\le\; \frac{\varepsilon}{12} + \frac{\varepsilon}{16} + \Pr\mspace{1.8mu}\bigl[R \ge \rho_{\max}\bigr] \\
&\quad +\; \frac{2 C_*}{\sqrt{M}}\left(e^{-c_* M} + \int_0^{c_* M} e^{-u}\,\Pr\mspace{1.8mu}\Bigl[\sqrt{H/u} < R < \rho_{\max}\Bigr]\,du\right).
\end{aligned}
\end{equation}
Notice that the bracketed factor in~\eqref{eq:shell-radial-int} never exceeds $1$, and $\frac{1}{32} + \frac{1}{12} + \frac{1}{16} = \frac{17}{96} < \frac{1}{4}$. Hence it suffices in Steps~2 and~3 to verify $\Pr\mspace{1.8mu}[R \ge \rho_{\max}] \le \frac{\varepsilon}{8}$ and bound the last term of~\eqref{eq:shell-radial-int} by $\frac{\varepsilon}{2}$.

\paragraph{Step 2: Sub-Weibull degree calibration (Item~(1)).}
Under the constants $(\kappa_\alpha, C'_\alpha, c'_0, c''_\alpha)$ of Claim~\ref{clm:subweibull-radial}, choose $K^{\mathrm{deg}}_\alpha \ge 64 C_*^2$ depending only on $(\alpha, C_*, c_*)$ so that $\frac{c_* K^{\mathrm{deg}}_\alpha}{4} \ge 1$, $c''_\alpha(\frac{c_* K^{\mathrm{deg}}_\alpha}{16})^{\alpha/2} \ge 1$, and $\frac{4 C_*(1 + 4/c'_0)e^{-1}}{\sqrt{K^{\mathrm{deg}}_\alpha}} \le \frac{1}{2}$, and set $M = \lceil K^{\mathrm{deg}}_\alpha F_\alpha(\sigma, \varepsilon)\rceil$. If $F_\alpha(\sigma, \varepsilon) = \varepsilon^{-2}$ or $\sigma \le \varepsilon$ ($F_\alpha \ge \frac{1}{4}\varepsilon^{-2}$), then $M \ge \frac{1}{4} K^{\mathrm{deg}}_\alpha\varepsilon^{-2}$ and the unit bracket bound give $\frac{2 C_*}{\sqrt{M}} \le \frac{\varepsilon}{2}$. Otherwise $\sigma > \varepsilon$ and $F_\alpha(\sigma, \varepsilon) = \frac{(1 + \log\mspace{1.8mu}(1 + \sigma/\varepsilon))^{2/\alpha}}{(\sigma + \varepsilon)^2}$, so $M \ge \frac{1}{4} K^{\mathrm{deg}}_\alpha\sigma^{-2}(1 + \log\mspace{1.8mu}(1 + \sigma/\varepsilon))^{2/\alpha}$, ensuring both $c_* M \ge 1 + \log\mspace{1.8mu}(1 + \sigma/\varepsilon)$ and $c''_\alpha H^{\alpha/2} \ge 1 + \log\mspace{1.8mu}(1 + \sigma/\varepsilon)$. Claim~\ref{clm:subweibull-radial} then bounds the final term of~\eqref{eq:shell-radial-int} by $\frac{1}{2}\frac{\sigma}{1 + \sigma/\varepsilon} < \frac{\varepsilon}{2}$, proving Item~(1).

\paragraph{Step 3: Heavy-tailed radial $p$-th moment integration (Item~(2)).}
Fix $p \ge 1$ and retain the coupling $X' := R\sqrt{d-3}\,U \stackrel{d}{=} X$ ($R \perp U$) from Claim~\ref{clm:subweibull-radial}. By independence,
\[
B_p^p \;\ge\; \E\mspace{1.8mu}\bigl[|e_1 \cdot X|^p\bigr] \;=\; \E\mspace{1.8mu}\bigl[|e_1 \cdot X'|^p\bigr] \;=\; \E\mspace{1.8mu}\bigl[R^p\bigr]\,\E\mspace{1.8mu}\bigl[|\sqrt{d-3}\,U_1|^p\bigr].
\]
For $d \ge 6$ and $w \in [1/2, 1] \subset (0, \sqrt{d-3})$, Fact~\ref{fact:aux_gautschi} shows that the density of $W = \sqrt{d-3}\,U_1$ satisfies $f_W(w) \ge \frac{1}{\sqrt{3\pi}}(1 - \frac{1}{3})^{3/2} > \frac{1}{6}$, so $\Pr\mspace{1.8mu}[|W| \ge 1/2] > \frac{1}{6}$ and $\E\mspace{1.8mu}[|W|^p] > \frac{1}{6}\cdot 2^{-p}$, yielding $\E\mspace{1.8mu}[R^p] \le 6(2 B_p)^p =: \tilde{B}_p^p$. Setting $\kappa_p := \max\mspace{1.8mu}\{2, 8^{1/p}\tilde{B}_p\}$ and $\rho_{\max} := \kappa_p\varepsilon^{-1/p}$, Markov's inequality on $R^p$ gives $\Pr\mspace{1.8mu}[R \ge \rho_{\max}] \le \tilde{B}_p^p / \rho_{\max}^p \le \frac{\varepsilon}{8}$ and
\[
\int_0^{c_* M} e^{-u}\,\Pr\mspace{1.8mu}\Bigl[\sqrt{H/u} < R < \rho_{\max}\Bigr]\,du \;\le\; \tilde{B}_p^p H^{-p/2}\int_0^\infty u^{p/2} e^{-u}\,du \;=\; \Gamma\left(\frac{p}{2} + 1\right)\tilde{B}_p^p H^{-p/2}.
\]
Set $M = \lceil K^{\mathrm{deg}}_p m^*_p(\sigma, \varepsilon)\rceil$. When $m^*_p(\sigma, \varepsilon) = \varepsilon^{-2}$, taking $K^{\mathrm{deg}}_p \ge 16 C_*^2$ gives $\frac{2 C_*}{\sqrt{M}} \le \frac{\varepsilon}{2}$. When $m^*_p(\sigma, \varepsilon) = \sigma^{-\frac{2p}{p+1}}\varepsilon^{-\frac{2}{p+1}}$, we have $M^{-\frac{p+1}{2}}\sigma^{-p} \le (K^{\mathrm{deg}}_p)^{-\frac{p+1}{2}}\varepsilon$ and (using $\sigma \le 1$ and $\sup_{u > 0} u^{p/2} e^{-u} = (p/(2e))^{p/2}$) $M^{-1/2} e^{-c_* M} \le c_*^{-p/2}(p/(2e))^{p/2}(K^{\mathrm{deg}}_p)^{-\frac{p+1}{2}}\varepsilon$. Taking $K^{\mathrm{deg}}_p$ sufficiently large in terms of $(p, C_*, c_*)$ bounds the final term of~\eqref{eq:shell-radial-int} by $\frac{\varepsilon}{2}$ and proves Item~(2).
\end{proof}

\subsection{Two-Shell Posterior-Weighted Scale-Mixture SQ Lower Bounds}\label{subsec:char2-lower}

We now prove Lemma~\ref{klem:twoshell_sq}. To keep the conceptual core of the posterior-weighted Statistical Query construction uncluttered, we isolate the pairwise correlation decomposition in Claim~\ref{clm:twoshell-corr} below and invoke Lemma~\ref{lem:twoshell_scales} (proved in Appendix~\ref{app:proof-twoshell-scales}) for the variational equivalence $M^*_\alpha = \Theta_\alpha(F_\alpha)$ and admissible two-shell parameters $(\tilde{\delta}, S, m_{\mathrm{wit}})$.

\begin{claim}[Outer-Shell Posterior Pairwise Correlation and Bhattacharyya Overlap]\label{clm:twoshell-corr}
Let $\tilde{\delta} \in (0, 1/2]$, $S \ge 4$, $m \ge 2$, $\sigma > 0$, and $\varepsilon > 0$, and define $D_x := (1 - \tilde{\delta})\calN(0, I_d) + \tilde{\delta}\calN(0, S^2 I_d)$ with density $p_X(x) = A(x) + B(x)$, where $A(x) := \tilde{\delta}\phi_{d,S}(x)$ and $B(x) := (1 - \tilde{\delta})\phi_{d,1}(x)$. Suppose $g : \R \to [-1, 1]$ is a Borel function satisfying $g \perp \mathcal{P}_{m-1}$ and $\E_{G \sim \calN}[g(G) T_{\sigma/S} f_{t_0}(G)] \ge \eta_0$ for some $t_0 \in \R$ and $\eta_0 > 0$. For each $v \in \Sph^{d-1}$, let $D_v$ have marginal $D_x$ and conditional label mean
\[
\E_{D_v}\bigl[Y \mid X = x\bigr] \;:=\; \alpha(x)\,g_v(x), \qquad \alpha(x) := \frac{A(x)}{A(x) + B(x)} \in [0, 1], \quad g_v(x) := g(S^{-1} v \cdot x).
\]
Then $\opt_\sigma(D_v) \le \frac{1}{2} - \frac{1}{2}\tilde{\delta}\eta_0$, and relative to $D_0 := D_x \times \Unif\mspace{1.8mu}(\{\pm 1\})$, the likelihood-ratio shifts $L_v(x, y) := \frac{d D_v}{d D_0}(x, y) - 1 = y\alpha(x) g_v(x)$ satisfy $\|L_v\|_{L_2(D_0)}^2 \le \tilde{\delta}$ and, for all $v, u \in \Sph^{d-1}$,
\begin{equation}\label{eq:twoshell-bhatt}
\bigl|\langle L_v, L_u\rangle_{L_2(D_0)}\bigr| \;\le\; \tilde{\delta}\,|v \cdot u|^m + \frac{1}{2}\sqrt{\tilde{\delta}(1 - \tilde{\delta})}\left(\frac{2 S}{S^2 + 1}\right)^{d/2}.
\end{equation}
\end{claim}
\begin{proof}
Because $\alpha(x) p_X(x) = A(x) = \tilde{\delta}\phi_{d,S}(x)$, changing variables $x = S z$ ($z \sim \calN(0, I_d)$\kern0.06em) gives
\[
\E_{D_v}\bigl[Y\,T_\sigma f_{v, S t_0}(X)\bigr] \;=\; \int_{\R^d} A(x)\,g(S^{-1} v \cdot x)\,T_\sigma f_{S t_0}(v \cdot x)\,dx \;=\; \tilde{\delta}\,\E_G\bigl[g(G)\,T_{\sigma/S} f_{t_0}(G)\bigr] \;\ge\; \tilde{\delta}\eta_0,
\]
which implies $\opt_\sigma(D_v) \le \err_\sigma(f_{v, S t_0}; D_v) \le \frac{1}{2} - \frac{1}{2}\tilde{\delta}\eta_0$. Next, using $\alpha(x) \le 1$ and $|g_v(x)| \le 1$ gives $\|L_v\|_{L_2(D_0)}^2 = \int_{\R^d} \alpha(x)^2 p_X(x) g_v(x)^2\,dx \le \int_{\R^d} A(x)\,dx = \tilde{\delta}$. Finally, substituting the algebraic identity $\alpha(x)^2(A(x) + B(x)) = A(x) - \frac{A(x) B(x)}{A(x) + B(x)}$ yields
\[
\langle L_v, L_u\rangle_{L_2(D_0)} \;=\; \int_{\R^d} A(x)\,g_v(x) g_u(x)\,dx \;-\; \int_{\R^d} \frac{A(x) B(x)}{A(x) + B(x)}\,g_v(x) g_u(x)\,dx.
\]
Rescaling $x = S z$ in the initial integral and invoking Fact~\ref{fact:ou_hermite}(a) with $g \perp \mathcal{P}_{m-1}$ bounds its magnitude by $\tilde{\delta}\,|v \cdot u|^m$, while Fact~\ref{fact:aux_bhatt}(a) bounds the cross-shell overlap integral by $\frac{1}{2}\sqrt{\tilde{\delta}(1 - \tilde{\delta})}\bigl(\frac{2 S}{S^2 + 1}\bigr)^{d/2}$, establishing~\eqref{eq:twoshell-bhatt}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{klem:twoshell_sq}]
\emph{Proof Roadmap.} In Step~1, we treat the Gaussian endpoint $\alpha = 2$ via Lemma~\ref{klem:osc_lower}(4) and combine Lemma~\ref{lem:twoshell_scales} with Claim~\ref{clm:twoshell-corr} and Fact~\ref{fact:feldman_sq}(b) to prove Items~(1) and~(2) across $\alpha \in (0, 2)$ and $p \ge 1$. In Step~2, we verify the explicit $p = 2, \sigma = 1$ two-shell witness.

\paragraph{Step 1: General sub-Weibull and heavy-tailed $\STAT$ lower bounds (Items~(1) and~(2)).}
By Lemma~\ref{lem:twoshell_scales}(1), we have $M^*_\alpha(\sigma, \varepsilon) = \Theta_\alpha(F_\alpha(\sigma, \varepsilon))$ across $(0, 1] \times (0, 1/8]$ (with $M^*_\alpha \le K^{\mathrm{up}}_\alpha F_\alpha$) and $M^*_2(\sigma, \varepsilon) = m^*_{\calN}(\sigma, \varepsilon)$ identically. When $\alpha = 2$, we have $\calN(0, I_d) \in \mathcal{W}_{2,\mathrm{rot}}(d)$ (since $K_2 = 2$ and $\Pr\mspace{1.8mu}[|G| > t] \le 2 e^{-t^2/2} \le 2 e^{-t^2/4}$). Taking $c_{0,2} := \frac{1}{12} < \frac{2}{3} A_1 \le \frac{2}{3} A_\sigma$, Lemmas~\ref{klem:tapered_upper}(2) and~\ref{klem:osc_lower}(2) give $m_{\mathrm{LB}} = m^*_{\calN}(\sigma, 3\varepsilon) \ge c_{\mathrm{ratio}} M^*_2(\sigma, \varepsilon)$ for a universal constant $c_{\mathrm{ratio}} > 0$, so Lemma~\ref{klem:osc_lower}(4) implies Item~(1) at $\alpha = 2$ with $c'_2 := \frac{1}{20}\min\mspace{1.8mu}\{1, c_{\mathrm{ratio}}\}$ and $C_{\alpha=2} := C_0 = 4096$.

Now fix either $\alpha \in (0, 2)$ or $p \ge 1$ (writing $M^*_p := m^*_p$ for unified notation), and let the parameters $(c_{0,\alpha/p}, \allowbreak c'_{\alpha/p}, \allowbreak \tilde{\delta}, \allowbreak S, \allowbreak m_{\mathrm{wit}}, \allowbreak A_{\mathrm{leak}})$ be those certified by Lemma~\ref{lem:twoshell_scales}(2). Across all $\sigma \in (0, 1]$ and $\varepsilon \in (0, c_{0,\alpha/p}]$, the mixture $D_x := (1 - \tilde{\delta})\calN(0, I_d) + \allowbreak\tilde{\delta}\calN(0, S^2 I_d)$ belongs to $\mathcal{W}_{\alpha,\mathrm{rot}}(d)$ (respectively $\Dprot\mspace{1.2mu}(d)$), with $S \ge 4$, $\frac{1}{2\sqrt{\tilde{\delta}}} \le A_{\mathrm{leak}}\varepsilon^{-1/2}$, $c'_{\alpha/p} \in (0, 1/40]$, and
\[
2 \;\le\; m_{\mathrm{wit}} := \max\mspace{1.8mu}\bigl\{2,\, \lceil 20 c'_{\alpha/p} M^*_{\alpha/p}(\sigma, \varepsilon)\rceil\bigr\} \;\le\; \min\mspace{1.8mu}\bigl\{m^*_{\calN}(\sigma/S, 4\varepsilon/\tilde{\delta}),\; 2 M^*_{\alpha/p}(\sigma, \varepsilon)\bigr\}.
\]
Because $\varepsilon^*(m_{\mathrm{wit}} - 1; \sigma/S) > \frac{4\varepsilon}{\tilde{\delta}}$, Hahn--Banach separation supplies $t_0 \in \R$ and a Borel function $g : \R \to [-1, 1]$ satisfying $g \perp \mathcal{P}_{m_{\mathrm{wit}}-1}$ and $\E_G[g(G) T_{\sigma/S} f_{t_0}(G)] \ge \frac{4\varepsilon}{\tilde{\delta}}$.

Let $\mathcal{V} \subset \Sph^{d-1}$ ($|\mathcal{V}| \ge e^{\sqrt{d}/64}$, $|v \cdot u| \le \frac{1}{4} d^{-1/4}$ for $v \neq u$) be the packing of Fact~\ref{fact:aux_conc}(c) at $\rho = \frac{1}{4} d^{-1/4}$, and instantiate $\{D_v\}_{v \in \mathcal{V}}$ via Claim~\ref{clm:twoshell-corr} with $\eta_0 = \frac{4\varepsilon}{\tilde{\delta}}$. Then $\opt_\sigma(D_v) \le \frac{1}{2} - 2\varepsilon$, so every valid output hypothesis $h$ satisfies $\E_{D_v}[Y h(X)] \ge 2\varepsilon =: \theta_{\mathrm{out}}$, and $\|L_v\|_{L_2(D_0)}^2 \le \tilde{\delta} =: \beta$. Since $S \ge 4$ implies $\frac{2 S}{S^2 + 1} \le \frac{8}{17} < e^{-3/4}$ and $4^{-m_{\mathrm{wit}}} \le \frac{1}{16}$, choosing $C_{\alpha/p} := \max\mspace{1.8mu}\{4096, 16(\ln\mspace{1.8mu}(8 A_{\mathrm{leak}}) + 4)\}$ and invoking Lemma~\ref{lem:aux_dim_guard} ensures that every integer $d \ge d_{\min,\STAT,\alpha/p}(\sigma, \varepsilon)$ satisfies $d \ge C_{\alpha/p}((M^*_{\alpha/p}\log d)^2 + \log\mspace{1.8mu}(1/\varepsilon))$ and $d \ge (2/\varepsilon)^{1/(c'_{\alpha/p} M^*_{\alpha/p})}$, whence~\eqref{eq:twoshell-bhatt} gives
\[
\bigl|\langle L_v, L_u\rangle_{L_2(D_0)}\bigr| \;\le\; \tilde{\delta}\left(\frac{1}{16} + \frac{1}{8}\right)d^{-m_{\mathrm{wit}}/4} \;\le\; \frac{1}{4}\tilde{\delta}\,d^{-5 c'_{\alpha/p} M^*_{\alpha/p}} \;=:\; \gamma.
\]
Setting $\tau_* := 2\,d^{-\frac{5}{2} c'_{\alpha/p} M^*_{\alpha/p}}$, we have $\theta_{\mathrm{out}} = 2\varepsilon \ge 4\,d^{-c'_{\alpha/p} M^*_{\alpha/p}} \ge \tau_*$ and $\tau_*^2 \ge \frac{16}{\tilde{\delta}}\gamma \ge 16\gamma$, so Fact~\ref{fact:feldman_sq}(b) yields $\frac{2}{3} e^{\sqrt{d}/64} \le (Q + 1)\frac{\tilde{\delta}}{\tau_*^2 - \gamma} \le (Q + 1)\frac{4}{15} d^{5 c'_{\alpha/p} M^*_{\alpha/p}}$ and therefore
\[
Q + 1 \;\ge\; \frac{5}{2}\exp\mspace{1.8mu}\left(\frac{\sqrt{d}}{64} - 5 c'_{\alpha/p} M^*_{\alpha/p}\log d\right).
\]
Because $5 c'_{\alpha/p} M^*_{\alpha/p}\log d \le \frac{1}{8} M^*_{\alpha/p}\log d \le \frac{\sqrt{d}}{512}$, we obtain $Q \ge \exp\mspace{1.8mu}(c_0\sqrt{d})$ ($c_0 = \frac{1}{128}$) whenever $\tau \ge \tau_*$.

\paragraph{Step 2: Explicit $p = 2, \sigma = 1$ two-shell verification.}
Set $c'_{\mathrm{G}} := \frac{1}{32}$, $c_{\mathrm{G}} := \frac{e^{-8}}{25}$, $C_{\mathrm{mix}} := \max\mspace{1.8mu}\{8, 8/c_{\mathrm{G}}\}$, $c_{\mathrm{mix}} := \min\mspace{1.8mu}\{10^{-4}, C_{\mathrm{mix}}^{-1} 64^{-3/2}, C_{\mathrm{mix}}^{-1}(c'_{\mathrm{G}}/2)^{3/2}\}$, and $C_{2,\mathrm{toy}} := 4096$. Claim~\ref{clm:dawson-corr} gives $\varepsilon^*(m; s) \ge c_{\mathrm{G}} s$ for all $s \in (0, 1/4]$ and $4 \le m \le \lfloor \frac{1}{32} s^{-2}\rfloor$ (and monotonicity of $\varepsilon^*(m; s)$ extends this to $1 \le m \le 3$). For $\varepsilon \in (0, c_{\mathrm{mix}}]$, setting $\delta := (C_{\mathrm{mix}}\varepsilon)^{2/3} \le \frac{1}{64}$, $S := \delta^{-1/2} \ge 8$, and $m := \lfloor c'_{\mathrm{G}}\delta^{-1}\rfloor \ge 2$ gives $\varepsilon^*(m; \sqrt{\delta}) \ge c_{\mathrm{G}}\sqrt{\delta} \ge \frac{8\varepsilon}{\delta}$. Instantiating Claim~\ref{clm:twoshell-corr} on $D_x = (1 - \delta)\calN(0, I_d) + \delta\calN(0, \delta^{-1} I_d) \in \mathcal{D}_{2,\mathrm{rot}}(d)$ with $\eta_0 = \frac{8\varepsilon}{\delta}$ yields $\opt_1(D_v) \le \frac{1}{2} - 4\varepsilon$, $\theta_{\mathrm{out,toy}} = 6\varepsilon$, $\beta_{\mathrm{toy}} \le \delta$, and (since $\frac{2 S}{S^2+1} \le \frac{16}{65} < e^{-1.4}$) $\gamma_{\mathrm{toy}} \le \frac{1}{4}\delta\,d^{-m/4}$ for all $d \ge d_{\min,\mathrm{toy},2}(\varepsilon)$ by Lemma~\ref{lem:aux_dim_guard}. Evaluating Fact~\ref{fact:feldman_sq}(b) at $\tau_* := 2\sqrt{\delta}\,d^{-m/8}$ ($\tau_*^2 = 16\gamma_{\mathrm{toy}}$ and $36\varepsilon^2 > 144 d^{-m/4} > \gamma_{\mathrm{toy}}$) gives $\frac{2}{3} e^{\sqrt{d}/64} \le (Q + 1)d^{m/4}$, forcing $Q \ge \exp\mspace{1.8mu}(c_0\sqrt{d})$ or $\tau < 2\sqrt{\delta}\,d^{-m/8}$.
\end{proof}

\section{Approximate Smoothed Learning Dichotomy and Separating Families}\label{sec:char3}

In this section, we establish our dichotomy for approximate smoothed agnostic learning across structured and $1$-subgaussian marginals (proving Theorem~\ref{thm:main3-informal}) and record our explicit separating families across all three characterizations. The structure of this section is as follows. In Section~\ref{subsec:char3-top}, we define the even-degree homogenized Veronese ensemble (Definition~\ref{def:veronese}) and the jointly rescaled conic $\sigma$-margin hinge learner (Definition~\ref{def:conic_hinge} and Algorithm~\ref{alg:hinge}), state Theorem~\ref{thm:char3_approx} alongside its three supporting lemmas, and prove Theorem~\ref{thm:char3_approx} modulo those lemmas. In Section~\ref{subsec:char3-hard}, we prove our sharp comparator transfer inequalities (Lemma~\ref{lem:comparator_ineq}) and our Veronese bivariate Fourier Statistical Query lower bound (Lemma~\ref{klem:veronese_sq}). In Section~\ref{subsec:char3-upper}, we prove the conic $\sigma$-margin hinge guarantee (Lemma~\ref{klem:hinge_pac}) and state our bidirectional separation proposition (Proposition~\ref{wit:separations}), deferring the routine Turing-machine $\mathrm{GapSVP}$ transfer and numerical witness checks to Appendix~\ref{app:proof-gapsvp-sep}.

\subsection{Veronese Ensemble, Conic Hinge Algorithm, and Top-Down Proof}\label{subsec:char3-top}

To construct $1$-subgaussian distributions on which $\opt_\sigma(D) = o(1)$ at polynomial inverse smoothing scale $1/\sigma = \Theta_a(d^a)$ yet every polynomial-complexity SQ algorithm fails even to beat $1/2 - o(1)$, we lift a low-dimensional periodic square-wave hidden-direction family onto the unit sphere $\Sph^{d-1}$ via an even-degree homogenized Veronese map.

\begin{definition}[Even-Degree Homogenized Veronese Ensemble]\label{def:veronese}
Under Setting~\ref{set:quotient}, given an integer $d'$ with $9 \le d' \le d$, an even degree $\ell \in 2\N$, latent dimension $m_0 := \lfloor (d')^{1/\ell}\rfloor$ ($m_0^\ell \le d' \le d$), period $T > 0$, noise rate $\eta \in (0, 1/2)$, and direction $v \in \Sph^{m_0-1}$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item Define the Borel sphere map $Z_{d',\ell} : \R^{m_0} \to \Sph^{d-1}$ by $Z_{d',\ell}(x) := \bigl((x/\|x\|_2)^{\otimes \ell},\, 0_{d - m_0^\ell}\bigr)$ for $x \neq 0$ and $Z_{d',\ell}(0) := e_1$, and define the homogenized cosine Taylor tensor
\[
W_{v,q} \;:=\; \sum_{s=0}^{\ell/2} (-1)^s\,\frac{(2\pi\sqrt{m_0} / T)^{2s}}{(2s)!}\,v^{\otimes 2s} \otimes \Vecop\mspace{1.8mu}(I_{m_0})^{\otimes (\ell/2 - s)} \;\in\; \R^{m_0^\ell}.
\]
\item Let $\tilde{D}_v$ be the distribution of $(X, Y)$ on $\R^{m_0} \times \{\pm 1\}$ generated by drawing $\tilde{Y} \sim \Unif\mspace{1.8mu}(\{\pm 1\})$, drawing $v \cdot X \mid (\tilde{Y} = s)$ from density $Z_s^{-1} w_s(u)\,\phi(u)$ where $w_\pm(u) := 4\,\mathbf{1}\{\pm\cos\mspace{1.8mu}(2\pi u/T) \ge 1/\sqrt{2}\}$ and $Z_s := \E_G[w_s(G)]$, drawing $X_\perp \sim \calN(0, I_{m_0} - v v^\top)$ independently, and setting $Y = \tilde{Y}$ with probability $1 - \eta/2$ and $Y = -\tilde{Y}$ with probability $\eta/2$. Let $D_v$ be the pushforward of $\tilde{D}_v$ under $(x, y) \mapsto (Z_{d',\ell}(x), y)$.
\item For fixed $a \in (0, 1]$ and sufficiently large $d$, the canonical schedule sets
\begin{align*}
d' &:= \left\lfloor \frac{d^a}{(a\log d)^{1/13}}\right\rfloor, \qquad \ell := 2\bigl\lceil 2(\log d')^{9/13}\bigr\rceil, \qquad m_0 := \bigl\lfloor (d')^{1/\ell}\bigr\rfloor, \\
T &:= (\log m_0)^{-2}, \qquad \eta := \exp\mspace{1.8mu}\Bigl(-\tfrac{1}{64}(\log m_0)^{1/2}\Bigr).
\end{align*}
\end{enumerate}
\end{definition}

\paragraph{Discussion.}
Choosing $\ell$ to be an \emph{even} integer in Definition~\ref{def:veronese} is what lets us convert an inhomogeneous degree-$\ell$ univariate cosine Taylor polynomial $q(v \cdot x/\|x\|_2)$ into a \emph{homogeneous} halfspace on $\Sph^{d-1}$. Specifically, for every $x \neq 0$, the identity $\langle \Vecop\mspace{1.8mu}(I_{m_0}), (x/\|x\|_2)^{\otimes 2}\rangle = \|x/\|x\|_2\|_2^2 = 1$ implies $\langle W_{v,q}, (x/\|x\|_2)^{\otimes \ell}\rangle = \sum_{s=0}^{\ell/2}(-1)^s\frac{(2\pi\sqrt{m_0}(v \cdot x)/(T\|x\|_2))^{2s}}{(2s)!}$ identically without introducing any lower-degree coordinates, while keeping $\|W_{v,q}\|_2 \le \sqrt{d'}\cosh\mspace{1.8mu}(2\pi/T) \le 3 d'$.

On the algorithmic side, we pair this impossibility construction with a simple proper learner in $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ time based on minimizing a $\sigma$-margin hinge loss over a bounded cylinder and screening against two extreme-threshold halfspaces (summarized in Algorithm~\ref{alg:hinge}).

\begin{definition}[Jointly Rescaled Conic $\sigma$-Margin Hinge Learner]\label{def:conic_hinge}
Under Setting~\ref{set:quotient}, given $(\sigma, \varepsilon) \in (0, \infty) \times (0, 1/8]$, set $R_0 := 4(1 + \sigma)\,\sqrt{\log\mspace{1.8mu}(32/\varepsilon)}$, $R_1 := 4\sqrt{\log\mspace{1.8mu}(64/\varepsilon)}$, and $\mathcal{K}_0 := \{(w, t) \in \R^d \times \R : \|w\|_2 \le 1, |t| \le R_0\}$. On $n_1$ i.i.d.\ training examples $\{(X_i, Y_i)\}_{i=1}^{n_1}$, run $T_{\mathrm{hinge}} := \bigl\lceil \frac{4(1 + R_0^2)(\sqrt{48 d} + 1)^2}{\sigma^2(\varepsilon/16)^2}\bigr\rceil$ steps of ergodic projected subgradient descent on
\[
\widehat{\mathcal{L}}_\sigma(w, t) \;:=\; \frac{1}{n_1}\sum_{i=1}^{n_1}\max\mspace{1.8mu}\left\{0,\; 1 - \frac{Y_i(w \cdot X_i - t)}{\sigma}\right\}
\]
over $\mathcal{K}_0$ from $(0, 0)$ with step size $\alpha_{\mathrm{hinge}} := \frac{\sqrt{4(1 + R_0^2)}}{(\sqrt{48 d} + 1)\sigma^{-1}\sqrt{T_{\mathrm{hinge}}}}$ to obtain the ergodic average $(\hat{w}, \hat{t}) \in \mathcal{K}_0$. Form $\mathcal{C}_{\mathrm{cand}} := (f_{w_{\mathrm{hinge}}, t_{\mathrm{hinge}}}, f_{e_1, +R_1}, f_{e_1, -R_1})$ with $(w_{\mathrm{hinge}}, t_{\mathrm{hinge}}) := (\hat{w}/\|\hat{w}\|_2, \hat{t}/\|\hat{w}\|_2)$ if $\hat{w} \neq 0$, and $\mathcal{C}_{\mathrm{cand}} := (f_{e_1, +R_1}, f_{e_1, -R_1})$ if $\hat{w} = 0$. On $n_2$ independent validation examples, return the earliest candidate $h \in \mathcal{C}_{\mathrm{cand}}$ minimizing empirical $0$-$1$ validation risk.
\end{definition}

\begin{figure}[t]
\refstepcounter{algorithm}\label{alg:hinge}
\centering
\footnotesize
\begin{tabular}{@{}p{\textwidth}@{}}
\toprule
\textbf{Algorithm~\thealgorithm:} Jointly Rescaled Conic $\sigma$-Margin Hinge Learner \\
\midrule
\textbf{Input:} Dimension $d \ge 6$, smoothing scale $\sigma > 0$, accuracy $\varepsilon \in (0, 1/8]$, $n_1 = \bigl\lceil C_{\mathrm{h}}\frac{d + R_0^2}{\sigma^2\varepsilon^2}\bigr\rceil$ i.i.d.\ training examples $\{(X_i, Y_i)\}_{i=1}^{n_1}$, and $n_2 = \lceil C_{\mathrm{h}}\varepsilon^{-2}\rceil$ independent validation examples $\{(\tilde{X}_j, \tilde{Y}_j)\}_{j=1}^{n_2}$ from $D$. \\[4pt]
\textbf{1. Bounded cylinder setup:} Set $R_0 := 4(1 + \sigma)\,\sqrt{\log\mspace{1.8mu}(32/\varepsilon)}$, $R_1 := 4\sqrt{\log\mspace{1.8mu}(64/\varepsilon)}$, $\mathcal{K}_0 := \{(w, t) \in \R^d \times \R : \|w\|_2 \le 1, |t| \le R_0\}$, $T_{\mathrm{hinge}} := \bigl\lceil \frac{4(1 + R_0^2)(\sqrt{48 d} + 1)^2}{\sigma^2(\varepsilon/16)^2}\bigr\rceil$, and $\alpha_{\mathrm{hinge}} := \frac{\sqrt{4(1 + R_0^2)}}{(\sqrt{48 d} + 1)\sigma^{-1}\sqrt{T_{\mathrm{hinge}}}}$. \\[3pt]
\textbf{2. Projected subgradient optimization:} Initialize $(w^{(0)}, t^{(0)}) := (0_d, 0)$. For $r = 0, \dots, T_{\mathrm{hinge}} - 1$, compute the canonical subgradient $(g_w^{(r)}, g_t^{(r)}) \in \partial\widehat{\mathcal{L}}_\sigma(w^{(r)}, t^{(r)})$ and update
\[
w^{(r+1)} := \frac{w^{(r)} - \alpha_{\mathrm{hinge}} g_w^{(r)}}{\max\mspace{1.8mu}\bigl\{1,\, \|w^{(r)} - \alpha_{\mathrm{hinge}} g_w^{(r)}\|_2\bigr\}}, \qquad t^{(r+1)} := \clip_{[-R_0, R_0]}\bigl(t^{(r)} - \alpha_{\mathrm{hinge}} g_t^{(r)}\bigr).
\]
Set $(\hat{w}, \hat{t}) := \frac{1}{T_{\mathrm{hinge}}}\sum_{r=0}^{T_{\mathrm{hinge}}-1}(w^{(r)}, t^{(r)}) \in \mathcal{K}_0$. \\[3pt]
\textbf{3. Joint conic rescaling and extreme-threshold screening:} If $\hat{w} \neq 0$, set $(w_{\mathrm{hinge}}, t_{\mathrm{hinge}}) := (\hat{w}/\|\hat{w}\|_2, \hat{t}/\|\hat{w}\|_2)$ and $\mathcal{C}_{\mathrm{cand}} := (f_{w_{\mathrm{hinge}}, t_{\mathrm{hinge}}}, f_{e_1, +R_1}, f_{e_1, -R_1})$; otherwise set $\mathcal{C}_{\mathrm{cand}} := (f_{e_1, +R_1}, f_{e_1, -R_1})$. Return the earliest $h \in \mathcal{C}_{\mathrm{cand}}$ minimizing $\frac{1}{n_2}\sum_{j=1}^{n_2}\mathbf{1}\{h'(\tilde{X}_j) \neq \tilde{Y}_j\}$. \\
\bottomrule
\end{tabular}
\end{figure}

\paragraph{Discussion.}
When the empirical convex minimizer $(\hat{w}, \hat{t}) \in \mathcal{K}_0$ has $0 < \|\hat{w}\|_2 < 1$, normalizing $\hat{w}$ alone without rescaling $\hat{t}$ would shift the decision boundary and spoil the upper bound $\mathbf{1}\{\sign\mspace{1.8mu}(u) \neq y\} \le \max\mspace{1.8mu}\{0, 1 - y u/\sigma\}$; rescaling $(\hat{w}, \hat{t})$ \emph{jointly} by $1/\|\hat{w}\|_2$ preserves $\sign\mspace{1.8mu}(\hat{w} \cdot x - \hat{t})$ pointwise across $\R^d$. Meanwhile, including $f_{e_1, \pm R_1} \in \mathcal{H}_d$ handles both degenerate empirical solutions ($\hat{w} = 0$) and comparators $f_{w^*,t^*}$ whose threshold $|t^*|$ lies outside $[-R_0, R_0]$ while remaining strictly proper ($h \in \mathcal{H}_d$).

We now state the formal version of Theorem~\ref{thm:main3-informal} and its three supporting lemmas.

\begin{theorem}[Characterization III: Formal Version of Theorem~\ref{thm:main3-informal}]\label{thm:char3_approx}
Under Setting~\ref{set:quotient}, Definition~\ref{def:veronese}, and Definition~\ref{def:conic_hinge}, Items~(1), (2), and~(3) of Theorem~\ref{thm:main3-informal} hold across all $d \ge 6$, $\sigma > 0$, and $\varepsilon \in (0, 1/8]$. Moreover, running Algorithm~\ref{alg:hinge} (Definition~\ref{def:conic_hinge}) at accuracy parameter $\varepsilon/2$ achieves $\Pr_D[h(X) \neq Y] \le \opt_\sigma(D) + \varepsilon$ with probability at least $2/3$ in $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ time whenever
\[
\opt_\sigma(D) \;\le\; \frac{s\varepsilon}{4 C_{\mathrm{h}}\sqrt{2\log\mspace{1.8mu}(4 e C_{\mathrm{h}}/(s\varepsilon))}}, \qquad s := \min\mspace{1.8mu}\{1, \sigma\}.
\]
\end{theorem}

Our initial lemma in this section establishes universal sharp comparator inequalities between $\opt_0$ and $\opt_\sigma$ and deduces $\sigma$-free approximate learning on Gaussian and isotropic log-concave marginals.

\begin{lemma}[Universal Sharp Comparator Inequalities]\label{lem:comparator_ineq}
Under Setting~\ref{set:quotient}, for every distribution $D$ on $\R^d \times \{\pm 1\}$ ($d \ge 6$) and every $\sigma > 0$,
\[
\opt_0(D) \;\le\; \opt_\sigma(D), \qquad \opt_{0,\mathrm{hom}}(D) \;\le\; 2\,\opt_{\sigma,\mathrm{hom}}(D),
\]
and neither constant $1$ nor $2$ can be reduced in any dimension $d \ge 6$. Consequently, by Fact~\ref{fact:unsmoothed_approx}(a) and~(b), there exist $\poly\mspace{1.8mu}(d, 1/\varepsilon)$-time PAC algorithms achieving $C_{\mathrm{G}}\opt_\sigma(D) + \varepsilon$ for $\mathcal{H}_d$ on $\DN\mspace{1.2mu}(d)$ and $2 C_{\mathrm{LC}}\opt_{\sigma,\mathrm{hom}}(D) + \varepsilon$ for $\mathcal{H}_{d,0}$ on isotropic log-concave marginals with probability at least $2/3$.
\end{lemma}

Our next key lemma proves unconditional super-polynomial SQ hardness (and conditional $\mathrm{GapSVP}$ Turing-machine PAC hardness) of constant-factor smoothed learning across $\DsubG\mspace{1.2mu}(d)$.

\begin{lemma}[Veronese $\STAT$ and Conditional $\mathrm{GapSVP}$ Impossibility on $\DsubG\mspace{1.2mu}(d)$]\label{klem:veronese_sq}
Under Setting~\ref{set:quotient} and Definition~\ref{def:veronese}, there exist universal constants $c_{\mathrm{Ver},1}, c'_{\mathrm{Ver},1}, c_{\mathrm{Ver},2} > 0$ such that for every fixed $a \in (0, 1]$, there exists $d_0(a) \ge 9$ such that for all integers $d \ge d_0(a)$, instantiating the canonical schedule of Definition~\ref{def:veronese}(3) at $\sigma_{\mathrm{Ver}}(d, a) := \frac{1}{18 d'\sqrt{2\log\mspace{1.8mu}(2/\eta)}}$ (so $1/\sigma_{\mathrm{Ver}}(d, a) = \Theta_a(d^a)$\kern0.06em) over a spherical-cap packing $\mathcal{V} \subset \Sph^{m_0-1}$ of size $|\mathcal{V}| \ge \lceil \frac{1}{2} e^{m_0/8}\rceil$ with $|v \cdot v'| \le 1/2$ ($v \neq v'$) yields $\{D_v\}_{v \in \mathcal{V}}$ on $\Sph^{d-1} \times \{\pm 1\}$ with $D_x \in \DsubG\mspace{1.2mu}(d)$ satisfying:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item Against $\tilde{D}_0 := \calN(0, I_{m_0}) \times \Unif\mspace{1.8mu}(\{\pm 1\})$, the latent joint likelihood-ratio shifts $L_v := \frac{d\tilde{D}_v}{d\tilde{D}_0} - 1$ satisfy
\[
\|L_v\|_{L_2(\tilde{D}_0)}^2 \;\le\; 25, \qquad \bigl|\langle L_v, L_{v'}\rangle_{L_2(\tilde{D}_0)}\bigr| \;\le\; 32\exp\mspace{1.8mu}\left(-\frac{2\pi^2}{T^2}\right) \qquad (\forall v \neq v' \in \mathcal{V}).
\]
\item Every $v \in \mathcal{V}$ satisfies $\frac{1}{2}\exp\mspace{1.8mu}(-c'_{\mathrm{Ver},1}(a\log d)^{2/13}) \le \opt_{\sigma_{\mathrm{Ver}}}(D_v) \le 2\exp\mspace{1.8mu}(-c_{\mathrm{Ver},1}(a\log d)^{2/13})$, and any randomized SQ learner achieving $\Pr_{D_v}[h(X) \neq Y] \le \frac{1}{2} - \exp\mspace{1.8mu}(-c_{\mathrm{Ver},2}(a\log d)^{16/13})$ with probability at least $2/3$ across $\{D_v\}_{v \in \mathcal{V}}$ requires $Q > \exp\mspace{1.8mu}(c_{\mathrm{Ver},2}(a\log d)^{16/13})$ or $\tau < \exp\mspace{1.8mu}(-c_{\mathrm{Ver},2}(a\log d)^{16/13})$.
\item Under worst-case $\mathrm{GapSVP}_{\tilde{O}(d^{1.5})}$ hardness (Fact~\ref{fact:unsmoothed_approx}(c)), for every constant $C \ge 1$, no randomized $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$-time Boolean Turing-machine PAC learner achieves $\Pr_D[h(X) \neq Y] \le C\cdot \opt_\sigma(D) + \varepsilon$ with probability at least $2/3$ across $\DsubG\mspace{1.2mu}(d)$.
\end{enumerate}
\end{lemma}

Our third lemma establishes the structural risk and smoothed comparator guarantee of Algorithm~\ref{alg:hinge} across all $D_x \in \DsubG\mspace{1.2mu}(d)$.

\begin{lemma}[Proper Conic $\sigma$-Margin Hinge Learning on $\DsubG\mspace{1.2mu}(d)$]\label{klem:hinge_pac}
Under Setting~\ref{set:quotient} and Definition~\ref{def:conic_hinge}, let $\mathcal{L}_\sigma(w, t) := \E_D[\max\mspace{1.8mu}\{0, 1 - Y(w \cdot X - t)/\sigma\}]$. There exists a universal constant $C_{\mathrm{h}} \ge 1$ such that for all $d \ge 6$, $\sigma > 0$, $\varepsilon \in (0, 1/8]$, and $D$ with $D_x \in \DsubG\mspace{1.2mu}(d)$, running Algorithm~\ref{alg:hinge} with $n_1 := \bigl\lceil C_{\mathrm{h}}\frac{d + R_0^2}{\sigma^2\varepsilon^2}\bigr\rceil$ training samples and $n_2 := \lceil C_{\mathrm{h}}\varepsilon^{-2}\rceil$ validation samples executes $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ real-RAM operations and, on an event $\mathcal{E}_{\mathrm{hinge}}$ of probability at least $2/3$, outputs a proper halfspace $h \in \mathcal{H}_d$ satisfying both
\begin{equation}\label{eq:hinge-structural}
\Pr_D\bigl[h(X) \neq Y\bigr] \;\le\; \min\mspace{1.8mu}\Bigl\{\inf_{(w,t) \in \mathcal{K}_0}\mathcal{L}_\sigma(w, t) + \frac{5}{16}\varepsilon,\;\; \min_{s \in \{\pm 1\}}\Pr_D\bigl[f_{e_1, s R_1}(X) \neq Y\bigr] + \frac{1}{8}\varepsilon\Bigr\}
\end{equation}
and
\[
\Pr_D\bigl[h(X) \neq Y\bigr] \;\le\; C_{\mathrm{h}}\left(1 + \frac{1}{\sigma}\right)\opt_\sigma(D)\,\sqrt{\log\mspace{1.8mu}\bigl(e / \opt_\sigma(D)\bigr)} + \varepsilon
\]
(with $0\sqrt{\log\mspace{1.8mu}(e/0)} := 0$).
\end{lemma}

We now deduce Theorem~\ref{thm:char3_approx} from Lemmas~\ref{lem:comparator_ineq} through~\ref{klem:hinge_pac}.

\begin{proof}[Proof of Theorem~\ref{thm:char3_approx} Modulo Lemmas~\ref{lem:comparator_ineq} through~\ref{klem:hinge_pac}]
Item~(1) holds directly by Lemma~\ref{lem:comparator_ineq}. For Item~(2), fix any constant $C \ge 1$, any $a \in (0, 1]$, and $\varepsilon := 1/8$. By Lemma~\ref{klem:veronese_sq}(2), for all sufficiently large $d \ge d_0(a)$, every $D_v$ in the Veronese ensemble satisfies $D_x \in \DsubG\mspace{1.2mu}(d)$ and
\[
C\cdot \opt_{\sigma_{\mathrm{Ver}}}(D_v) + \frac{1}{8} \;\le\; 2 C\exp\mspace{1.8mu}\bigl(-c_{\mathrm{Ver},1}(a\log d)^{2/13}\bigr) + \frac{1}{8} \;\le\; \frac{1}{4} \;<\; \frac{1}{2} - \exp\mspace{1.8mu}\bigl(-c_{\mathrm{Ver},2}(a\log d)^{16/13}\bigr).
\]
Hence any randomized SQ learner achieving $C\cdot \opt_\sigma(D) + \varepsilon$ across $\DsubG\mspace{1.2mu}(d)$ must at $(\sigma_{\mathrm{Ver}}(d, a), 1/8)$ use $Q > \exp\mspace{1.8mu}(c_{\mathrm{Ver},2}(a\log d)^{16/13})$ or $\tau < \exp\mspace{1.8mu}(-c_{\mathrm{Ver},2}(a\log d)^{16/13})$, which grows faster than any polynomial in $(d, 1/\sigma_{\mathrm{Ver}}, 1/\varepsilon)$ since $1/\sigma_{\mathrm{Ver}} = \Theta_a(d^a)$; Lemma~\ref{klem:veronese_sq}(3) gives the conditional $\mathrm{GapSVP}$ clause.

Finally, Lemma~\ref{klem:hinge_pac} gives Item~(3). Running Algorithm~\ref{alg:hinge} at $\varepsilon' := \varepsilon/2$ and writing $s := \min\mspace{1.8mu}\{1, \sigma\}$ ($1 + 1/\sigma \le 2/s$), $B := \frac{4 C_{\mathrm{h}}}{s\varepsilon} \ge 32$, and $r_0 := \frac{1}{B\sqrt{2\log\mspace{1.8mu}(e B)}}$ (so $\log\mspace{1.8mu}(e/r_0) \le 2\log\mspace{1.8mu}(e B)$\kern0.06em), monotonicity of $r \mapsto r\sqrt{\log\mspace{1.8mu}(e/r)}$ on $[0, 1/2]$ ensures that whenever $\opt_\sigma(D) \le r_0$, we have
\[
C_{\mathrm{h}}\left(1 + \frac{1}{\sigma}\right)\opt_\sigma(D)\,\sqrt{\log\mspace{1.8mu}\bigl(e/\opt_\sigma(D)\bigr)} \;\le\; \frac{2 C_{\mathrm{h}}}{s}\,r_0\sqrt{2\log\mspace{1.8mu}(e B)} \;=\; \frac{\varepsilon}{2},
\]
and therefore $\Pr_D[h(X) \neq Y] \le \varepsilon \le \opt_\sigma(D) + \varepsilon$.
\end{proof}

\subsection{Comparator Transfer and Bivariate Fourier Veronese SQ Impossibility}\label{subsec:char3-hard}

We now prove Lemmas~\ref{lem:comparator_ineq} and~\ref{klem:veronese_sq}.

\begin{proof}[Proof of Lemma~\ref{lem:comparator_ineq}]
For any distribution $D$ on $\R^d \times \{\pm 1\}$, any $\sigma > 0$, any $f_{w,t} \in \mathcal{H}_d$, and any fixed vector $z \in \R^d$, the shifted function $x \mapsto f_{w,t}(x + \sigma z) = f_{w, t - \sigma w \cdot z}(x)$ belongs to $\mathcal{H}_d$, so $\Pr_D[f_{w,t}(X + \sigma z) \neq Y] \ge \opt_0(D)$. Taking expectations over $z \sim \calN(0, I_d)$ and taking the infimum over $f_{w,t} \in \mathcal{H}_d$ gives $\opt_0(D) \le \opt_\sigma(D)$, with equality $\frac{1}{2} = \frac{1}{2}$ attained on $\calN(0, I_d) \times \Unif\mspace{1.8mu}(\{\pm 1\})$.

For any homogeneous halfspace $f_{w,0} \in \mathcal{H}_{d,0}$ and any misclassified pair $(x, y)$ ($f_{w,0}(x) \neq y$): if $y = +1$, then $w \cdot x < 0$ and $\Pr_z[w \cdot x + \sigma w \cdot z < 0] > 1/2$; if $y = -1$, then $w \cdot x \ge 0$ and $\Pr_z[w \cdot x + \sigma w \cdot z \ge 0] \ge 1/2$. Thus $\frac{1}{2}\mathbf{1}\{f_{w,0}(x) \neq y\} \le \Pr_z[f_{w,0}(x + \sigma z) \neq y]$ pointwise on $\R^d \times \{\pm 1\}$, yielding $\opt_{0,\mathrm{hom}}(D) \le 2\,\opt_{\sigma,\mathrm{hom}}(D)$. On the deterministic point mass $(X, Y) \equiv (0_d, -1)$, every $w \in \Sph^{d-1}$ has $f_{w,0}(0_d) = +1 \neq -1$ ($\opt_{0,\mathrm{hom}}(D) = 1$) while $\Pr_z[\sign\mspace{1.8mu}(\sigma w \cdot z) \neq -1] = 1/2$ ($\opt_{\sigma,\mathrm{hom}}(D) = 1/2$), certifying sharpness of the constant $2$ in every dimension $d \ge 6$. Combining these two inequalities with Fact~\ref{fact:unsmoothed_approx}(a) and~(b) yields the stated $\poly\mspace{1.8mu}(d, 1/\varepsilon)$-time guarantees.
\end{proof}

To make the Veronese Statistical Query proof modular, we separate its homogenized tensor margin analysis and its bivariate Gaussian Fourier correlation bound into two claims.

\begin{claim}[Homogenized Even-Degree Cosine Tensor Norm and Sphere Margin]\label{clm:veronese-margin}
Under the canonical schedule of Definition~\ref{def:veronese}(3) for fixed $a \in (0, 1]$, let $d \ge d_0(a)$ be sufficiently large and assume $Z_\pm > \frac{1}{2}$. Then every $D_v$ ($v \in \Sph^{m_0-1}$) satisfies $D_x \in \DsubG\mspace{1.2mu}(d)$ and, at $\sigma_{\mathrm{Ver}}(d, a) = \frac{1}{18 d'\sqrt{2\log\mspace{1.8mu}(2/\eta)}}$,
\[
\frac{\eta}{2} \;\le\; \opt_{\sigma_{\mathrm{Ver}}}(D_v) \;\le\; 2\eta.
\]
\end{claim}
\begin{proof}
Choose $d_0(a) \ge 9$ large enough that for all $d \ge d_0(a)$, we have $9 \le d' \le d$, $\log d' = a\log d(1 + o(1))$, $\ell = 2\lceil 2(\log d')^{9/13}\rceil \in 2\N$, $m_0 = \lfloor (d')^{1/\ell}\rfloor \ge 9$ ($\log m_0 = \frac{1}{4}(\log d')^{4/13}(1 + o(1))$, $m_0^\ell \le d' \le d$), $T = (\log m_0)^{-2} < 1$, and $\eta = \exp\mspace{1.8mu}(-\frac{1}{64}(\log m_0)^{1/2}) = \exp\mspace{1.8mu}(-\Theta((a\log d)^{2/13}))$. Because $Z_{d',\ell}(X) \in \Sph^{d-1}$ almost surely and $1 < 2 e^{-1/2}$, we have $D_x \in \DsubG\mspace{1.2mu}(d)$, while independent label flipping at rate $\eta/2$ implies $\opt_{\sigma_{\mathrm{Ver}}}(D_v) \ge \frac{\eta}{2}$.

For the upper bound, set $q(u) := \sum_{s=0}^{\ell/2}(-1)^s\frac{(2\pi\sqrt{m_0} u/T)^{2s}}{(2s)!}$, $\theta_0(x) := \frac{2\pi(v \cdot x)}{T}$, and $\theta(x) := \frac{2\pi\sqrt{m_0}(v \cdot x)}{T\|x\|_2}$ for $x \in \R^{m_0}\setminus\{0\}$. Because $\langle \Vecop\mspace{1.8mu}(I_{m_0}), (x/\|x\|_2)^{\otimes 2}\rangle = 1$, the tensor $W_{v,q}$ of Definition~\ref{def:veronese}(1) satisfies $\langle W_{v,q}, (x/\|x\|_2)^{\otimes \ell}\rangle = q(v \cdot x/\|x\|_2) = \sum_{s=0}^{\ell/2}(-1)^s\frac{\theta(x)^{2s}}{(2s)!}$, and $\|\Vecop\mspace{1.8mu}(I_{m_0})\|_2 = \sqrt{m_0}$ gives
\[
\|W_{v,q}\|_2 \;\le\; m_0^{\ell/2}\cosh\mspace{1.8mu}\left(\frac{2\pi}{T}\right) \;\le\; \sqrt{d'}\cosh\mspace{1.8mu}\left(\frac{2\pi}{T}\right) \;\le\; 3 d'.
\]
Consider the latent high-probability event
\[
\mathcal{E}_{\mathrm{good}} \;:=\; \Bigl\{|v \cdot X| \le R := \sqrt{2\log\mspace{1.8mu}(16/\eta)}\Bigr\} \;\cap\; \left\{\left|\frac{\sqrt{m_0}}{\|X\|_2} - 1\right| \le \frac{T}{24 R}\right\}.
\]
Using $Z_\pm > 1/2$, $w_\pm \le 4$, Fact~\ref{fact:aux_dawson} ($\Pr_{\tilde{D}_v}[|v \cdot X| > R] < \frac{\eta}{4}$), and Fact~\ref{fact:aux_conc}(b) on $\|X_\perp\|_2^2 \sim \chi^2_{m_0-1}$ ($\Pr\mspace{1.8mu}[|\frac{\sqrt{m_0}}{\|X\|_2} - 1| > \frac{T}{24 R}, |v \cdot X| \le R] \le 2\exp\mspace{1.8mu}(-\Omega(m_0 T^2/R^2)) < \frac{\eta}{4}$), we obtain $\Pr_{\tilde{D}_v}[\mathcal{E}_{\mathrm{good}}] \ge 1 - \frac{\eta}{2}$. Moreover, $\lim_{d\to\infty}\frac{9\pi R}{4 T\ell} = \frac{9\pi}{2048} < \frac{1}{70}$, so $\frac{9\pi R}{4 T} < \frac{\ell}{70}$ for all $d \ge d_0(a)$. On $\mathcal{E}_{\mathrm{good}}$, $|\theta(X) - \theta_0(X)| \le \frac{\pi}{12}$ gives $\tilde{Y}\cos\mspace{1.8mu}(\theta(X)) \ge \cos\mspace{1.8mu}(\frac{\pi}{3}) = \frac{1}{2}$, and $|\theta(X)| < \frac{\ell}{70}$ gives $|q(v \cdot X/\|X\|_2) - \cos\mspace{1.8mu}(\theta(X))| \le \frac{|\theta(X)|^{\ell+2}}{(\ell+2)!} \le (\frac{e}{70})^{\ell+2} < \frac{1}{6}$, so $\tilde{Y} q(v \cdot X/\|X\|_2) \ge \frac{1}{3}$ (certifying $\|W_{v,q}\|_2 \ge \frac{1}{3} > 0$). Normalizing $w^* := (W_{v,q}/\|W_{v,q}\|_2, 0_{d - m_0^\ell}) \in \Sph^{d-1}$ yields $\tilde{Y}(w^* \cdot Z_{d',\ell}(X)) \ge \frac{1}{9 d'}$ on $\mathcal{E}_{\mathrm{good}}$, and $\Phi(-\frac{1/(9 d')}{\sigma_{\mathrm{Ver}}}) = \Phi(-2\sqrt{2\log\mspace{1.8mu}(2/\eta)}) < \frac{\eta}{4}$ gives $\opt_{\sigma_{\mathrm{Ver}}}(D_v) \le \frac{\eta}{2} + \frac{\eta}{2} + \frac{\eta}{4} \le 2\eta$.
\end{proof}

\begin{claim}[Bivariate Gaussian Characteristic Function and Square-Wave Fourier Correlation]\label{clm:veronese-fourier}
Under Definition~\ref{def:veronese}(2), for every $m_0 \ge 2$ and $T \in (0, 1]$, we have $Z_\pm > \frac{1}{2}$, $\|L_v\|_{L_2(\tilde{D}_0)}^2 \le 7 \le 25$ for all $v \in \Sph^{m_0-1}$, and $|\langle L_v, L_{v'}\rangle_{L_2(\tilde{D}_0)}| \le 32\exp\mspace{1.8mu}(-2\pi^2 / T^2)$ whenever $|v \cdot v'| \le \frac{1}{2}$.
\end{claim}
\begin{proof}
On $[-T/2, T/2]$, the square wave $w_+(u) = 4\,\mathbf{1}\{|u| \le T/8\}$ has $L_2$-convergent Fourier series
\[
w_+(u) \;=\; 1 + \sum_{k \in \Z\setminus\{0\}}\hat{w}_{+,k}\,e^{i\frac{2\pi k}{T} u}, \qquad \hat{w}_{+,k} := \frac{4\sin\mspace{1.8mu}(\pi k/4)}{\pi k}, \quad \hat{w}_{-,k} := (-1)^k\hat{w}_{+,k},
\]
with $|\hat{w}_{\pm,1}| = \frac{2\sqrt{2}}{\pi} < 0.901$ and $|\hat{w}_{\pm,k}| \le 1$. Because univariate and non-degenerate bivariate Gaussian densities ($|\rho| \le 1/2$) are bounded and rapidly decaying, this series converges in $L_2(\calN)$ and $L_2(\calN_2(0, \Sigma_\rho))$. In particular, $Z_s = \E_G[w_s(G)] = 1 + \delta_s$ with $|\delta_s| \le 2\sum_{k=1}^\infty |\hat{w}_{s,k}| e^{-2\pi^2 k^2/T^2} \le 2 e^{-2\pi^2/T^2} < \frac{1}{2}$ for $T \le 1$, confirming $Z_\pm > \frac{1}{2}$.

Relative to $\tilde{D}_0 = \calN(0, I_{m_0}) \times \Unif\mspace{1.8mu}(\{\pm 1\})$, we have $L_v(x, y) = g_y(v \cdot x)$ where $g_\pm$ are convex combinations of $\tilde{w}_s(u) := Z_s^{-1} w_s(u) - 1$ ($s \in \{+, -\}$). Using $w_s(u)^2 = 4 w_s(u)$ and $Z_s > 1/2$ gives $\E_G[\tilde{w}_s(G)^2] = 4 Z_s^{-1} - 1 \le 7$, so $\|L_v\|_{L_2(\tilde{D}_0)}^2 \le 7$ by convexity. For any $v, v' \in \Sph^{m_0-1}$ with $|\rho| := |v \cdot v'| \le 1/2$, $(U, U') := (v \cdot X, v' \cdot X) \sim \calN_2(0, \Sigma_\rho)$ satisfies $\E\mspace{1.8mu}[\exp\mspace{1.8mu}(i\frac{2\pi}{T}(j U + k U'))] = \exp\mspace{1.8mu}(-\frac{2\pi^2}{T^2}(j^2 + k^2 + 2\rho j k))$, and $j^2 + k^2 + 2\rho j k \ge \frac{1}{2}(j^2 + k^2)$ for all $(j, k) \in (\Z\setminus\{0\})^2$. Subtracting $Z_s Z_{s'} = (1 + \delta_s)(1 + \delta_{s'})$ cancels the zero-frequency modes up to $-\delta_s\delta_{s'}$:
\begin{align*}
\bigl|\E\mspace{1.8mu}\bigl[\tilde{w}_s(U)\,\tilde{w}_{s'}(U')\bigr]\bigr|
&=\; Z_s^{-1} Z_{s'}^{-1}\bigl|\E\mspace{1.8mu}\bigl[w_s(U)\,w_{s'}(U')\bigr] - Z_s Z_{s'}\bigr| \\
&\le\; 4\left(|\delta_s\delta_{s'}| + \left(2\sum_{j=1}^\infty |\hat{w}_{+,j}|\,e^{-\pi^2 j^2 / T^2}\right)^{2}\right) \;\le\; 32\exp\mspace{1.8mu}\left(-\frac{2\pi^2}{T^2}\right).
\end{align*}
Convexity of $g_\pm$ yields $|\langle L_v, L_{v'}\rangle_{L_2(\tilde{D}_0)}| \le 32\exp\mspace{1.8mu}(-2\pi^2 / T^2)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{klem:veronese_sq}]
Claim~\ref{clm:veronese-fourier} proves Item~(1) directly and verifies the hypothesis $Z_\pm > 1/2$ of Claim~\ref{clm:veronese-margin}, which gives the two-sided $\opt_{\sigma_{\mathrm{Ver}}}(D_v)$ bounds of Item~(2). By Fact~\ref{fact:aux_conc}(c) on $\Sph^{m_0-1}$ at $\rho = 1/2$, there exists a packing $\mathcal{V} \subset \Sph^{m_0-1}$ of size $N \ge \lceil \frac{1}{2} e^{m_0/8}\rceil$ with $|v \cdot v'| \le 1/2$ for all distinct $v, v' \in \mathcal{V}$. Since $\frac{1}{T^2} = (\log m_0)^4 = \frac{1}{256}(a\log d)^{16/13}(1 + o(1))$, setting $c_{\mathrm{Ver},2} := \frac{\pi^2}{1600}$ ensures $\tau_* := \exp\mspace{1.8mu}(-c_{\mathrm{Ver},2}(a\log d)^{16/13}) \ge 2\sqrt{\gamma}$ ($\gamma := 32 e^{-2\pi^2/T^2}$) for all $d \ge d_0(a)$. Pulling back every query $q_r$ on $\Sph^{d-1} \times \{\pm 1\}$ to $\tilde{q}_r(x, y) := q_r(Z_{d',\ell}(x), y)$ on $\R^{m_0} \times \{\pm 1\}$ (with $\theta_{\mathrm{out}} := 2\tau_*$) and invoking Fact~\ref{fact:feldman_sq}(b) gives
\[
\frac{1}{3} e^{m_0 / 8} \;\le\; 34(Q + 1)\,\exp\mspace{1.8mu}\bigl(2 c_{\mathrm{Ver},2}(a\log d)^{16/13}\bigr).
\]
Because $m_0 = \exp\mspace{1.8mu}(\Theta((a\log d)^{4/13})) \gg (a\log d)^{16/13}$, this forces $Q > \exp\mspace{1.8mu}(c_{\mathrm{Ver},2}(a\log d)^{16/13})$ whenever $\tau \ge \tau_*$, completing Item~(2). The conditional Turing-machine $\mathrm{GapSVP}$ reduction of Item~(3) is proved in Appendix~\ref{app:proof-gapsvp-sep}.
\end{proof}

\subsection{Jointly Rescaled Conic Hinge Analysis and Separating Families}\label{subsec:char3-upper}

We now prove Lemma~\ref{klem:hinge_pac} and state Proposition~\ref{wit:separations}. We begin by isolating the comparator-independent sample event $\mathcal{E}_{\mathrm{hinge}}$ and the structural risk bound~\eqref{eq:hinge-structural}.

\begin{claim}[Comparator-Independent Generalization and Subgradient Event $\mathcal{E}_{\mathrm{hinge}}$]\label{clm:hinge-event}
Under the hypotheses of Lemma~\ref{klem:hinge_pac} with $C_{\mathrm{h}} := 2\cdot (1536)^2 = 4{,}718{,}592$, Algorithm~\ref{alg:hinge} runs in $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ real-RAM operations and there exists a comparator-independent sample event $\mathcal{E}_{\mathrm{hinge}}$ of probability at least $2/3$ on which the output proper halfspace $h \in \mathcal{H}_d$ satisfies~\eqref{eq:hinge-structural}.
\end{claim}
\begin{proof}
Because $D_x \in \DsubG\mspace{1.2mu}(d)$, we have $\E_{D_x}\|X\|_2^2 = \sum_{j=1}^d\int_0^\infty 2 u\Pr\mspace{1.8mu}[|e_j \cdot X| > u]\,du \le 4 d =: M_2$. Observe that $\ell_\sigma(u) = \max\mspace{1.8mu}\{0, 1 - u/\sigma\}$ is $1/\sigma$-Lipschitz in the scalar signed margin $u = Y_i(w \cdot X_i - t)$, so Fact~\ref{fact:rademacher_vc}(a) and $R_0 \ge 4\sigma$ yield
\[
\E\mspace{1.8mu}\left[\sup_{(w,t) \in \mathcal{K}_0}\bigl|\widehat{\mathcal{L}}_\sigma(w, t) - \mathcal{L}_\sigma(w, t)\bigr|\right] \;\le\; \frac{4(\sqrt{4 d} + R_0 + \sigma)}{\sigma\sqrt{n_1}} \;\le\; \frac{8\sqrt{2(d + R_0^2)}}{\sigma\sqrt{n_1}} \;\le\; \frac{\varepsilon}{192}.
\]
By Markov's inequality, $\mathcal{E}_1 := \{\sup_{(w,t) \in \mathcal{K}_0}|\widehat{\mathcal{L}}_\sigma(w, t) - \mathcal{L}_\sigma(w, t)| \le \frac{\varepsilon}{16}\}$ satisfies $\Pr\mspace{1.8mu}[\neg\mathcal{E}_1] \le \frac{1}{12}$. Likewise, $\mathcal{E}_2 := \{\frac{1}{n_1}\sum_{i=1}^{n_1}\|X_i\|_2^2 \le 48 d\}$ satisfies $\Pr\mspace{1.8mu}[\neg\mathcal{E}_2] \le \frac{1}{12}$; on $\mathcal{E}_2$, every subgradient of $\widehat{\mathcal{L}}_\sigma$ has Euclidean norm at most $\frac{\sqrt{48 d} + 1}{\sigma}$ while $\mathcal{K}_0$ has radius $\sqrt{1 + R_0^2}$, so Fact~\ref{fact:aux_sgd} guarantees that $T_{\mathrm{hinge}}$ steps of ergodic projected subgradient descent achieve $\widehat{\mathcal{L}}_\sigma(\hat{w}, \hat{t}) \le \min_{(w,t) \in \mathcal{K}_0}\widehat{\mathcal{L}}_\sigma(w, t) + \frac{\varepsilon}{16}$. Conditioned on the training sample, Fact~\ref{fact:aux_conc}(a) and a union bound over the at most $3$ candidates in $\mathcal{C}_{\mathrm{cand}}$ show that $\mathcal{E}_3 := \{\max_{h' \in \mathcal{C}_{\mathrm{cand}}}|\widehat{\err}_{\mathrm{val}}(h') - \Pr_D[h'(X) \neq Y]| \le \frac{\varepsilon}{16}\}$ satisfies $\Pr\mspace{1.8mu}[\neg\mathcal{E}_3] \le \frac{1}{6}$.

Set $\mathcal{E}_{\mathrm{hinge}} := \mathcal{E}_1 \cap \mathcal{E}_2 \cap \mathcal{E}_3$, so $\Pr\mspace{1.8mu}[\mathcal{E}_{\mathrm{hinge}}] \ge \frac{2}{3}$. On $\mathcal{E}_{\mathrm{hinge}}$, validation over $\{f_{e_1, \pm R_1}\} \subseteq \mathcal{C}_{\mathrm{cand}}$ gives $\Pr_D[h(X) \neq Y] \le \min_{s \in \{\pm 1\}}\Pr_D[f_{e_1, s R_1}(X) \neq Y] + \frac{\varepsilon}{8}$, while $\mathcal{L}_\sigma(\hat{w}, \hat{t}) \le \inf_{(w,t) \in \mathcal{K}_0}\mathcal{L}_\sigma(w, t) + \frac{3\varepsilon}{16}$. If $\hat{w} \neq 0$, joint rescaling $(w_{\mathrm{hinge}}, t_{\mathrm{hinge}}) = (\hat{w}/\|\hat{w}\|_2, \hat{t}/\|\hat{w}\|_2)$ preserves $\sign\mspace{1.8mu}(\hat{w} \cdot x - \hat{t})$ across $\R^d$, and $\mathbf{1}\{\sign\mspace{1.8mu}(u) \neq y\} \le \max\mspace{1.8mu}\{0, 1 - y u/\sigma\}$ yields $\Pr_D[f_{w_{\mathrm{hinge}}, t_{\mathrm{hinge}}}(X) \neq Y] \le \mathcal{L}_\sigma(\hat{w}, \hat{t})$ and hence~\eqref{eq:hinge-structural}. If $\hat{w} = 0$, then $\mathcal{L}_\sigma(0, \hat{t}) \ge 2\min_{s_0 \in \{\pm 1\}}\Pr_D[Y \neq s_0]$, while $f_{e_1, -s_0 R_1}$ differs from $s_0$ only on $\{|e_1 \cdot X| \ge R_1\}$ (probability at most $2 e^{-R_1^2/2} < \frac{\varepsilon}{32}$), proving~\eqref{eq:hinge-structural} in both cases.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{klem:hinge_pac}]
Let $\mathcal{E}_{\mathrm{hinge}}$ be the event of Claim~\ref{clm:hinge-event} and fix any realization in $\mathcal{E}_{\mathrm{hinge}}$. If $\opt_\sigma(D) \ge 1/2$, the stated bound exceeds $25\sqrt{\log\mspace{1.8mu}(2 e)} > 1$ and holds immediately. Assume $\opt_\sigma(D) < 1/2$, fix any $\xi \in (0, \frac{1}{2} - \opt_\sigma(D)]$, choose a $\xi$-comparator $f_{w^*,t^*} \in \mathcal{H}_d$ with $r := \err_\sigma(f_{w^*,t^*}; D) \in (0, \opt_\sigma(D) + \xi]$, and set $T_*(r) := \min\mspace{1.8mu}\{R_0, 4(1 + \sigma)\,\sqrt{\log\mspace{1.8mu}(e/r)}\}$.

If $|t^*| \le T_*(r)$, then $(w^*, t^*) \in \mathcal{K}_0$; for $U := Y(w^* \cdot X - t^*)$, we have $\Pr_D[U \le \sigma] \le \Phi(-1)^{-1}\E\mspace{1.8mu}[\Phi(-U/\sigma)] \le 7 r$, and for $u > M_r := |t^*| + 2\sqrt{\log\mspace{1.8mu}(e/r)} \le 6(1 + \sigma)\,\sqrt{\log\mspace{1.8mu}(e/r)}$ subgaussianity gives $\Pr_D[U < -u] \le 2\exp\mspace{1.8mu}(-\frac{1}{2}(u - |t^*|)^2)$, whence
\[
\mathcal{L}_\sigma(w^*, t^*) \;\le\; 7 r\left(1 + \frac{M_r}{\sigma}\right) + \frac{2}{\sigma}\int_{2\sqrt{\log\mspace{1.8mu}(e/r)}}^\infty e^{-v^2/2}\,dv \;\le\; 50\left(1 + \frac{1}{\sigma}\right)r\sqrt{\log\mspace{1.8mu}(e / r)}.
\]
If instead $|t^*| > T_*(r)$, setting $s^* := -\sign\mspace{1.8mu}(t^*)$ and using $\Pr_{X,z}[|w^* \cdot X + \sigma w^* \cdot z| \ge |t^*|] \le 4\exp\mspace{1.8mu}(-\frac{T_*(r)^2}{2(1 + \sigma)^2}) \le \frac{\varepsilon}{32} + r$ gives $\Pr_D[Y \neq s^*] \le 2 r + \frac{\varepsilon}{32}$ and $\Pr_D[f_{e_1, -s^* R_1}(X) \neq Y] \le 2 r + \frac{\varepsilon}{16}$. Combining both branches with~\eqref{eq:hinge-structural} and monotonicity of $u \mapsto u\sqrt{\log\mspace{1.8mu}(e/u)}$ on $(0, 1/2]$, and letting $\xi \downarrow 0$ deterministically on $\mathcal{E}_{\mathrm{hinge}}$, completes the proof.
\end{proof}

Finally, we state the explicit separating witnesses and non-contradiction checks promised across Remarks~\ref{rem:main1} through~\ref{rem:main3} (verified in Appendix~\ref{app:proof-gapsvp-sep}).

\begin{proposition}[Explicit Separating Families and Non-Contradiction Witnesses]\label{wit:separations}
Under Setting~\ref{set:quotient}, the following separations hold across $d \ge 6$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \textbf{Gaussian crossover and finite large-$\sigma$ degrees:} On $D_x = \calN(0, I_d)$ along $\varepsilon = \sigma/\log\mspace{1.8mu}(1/\sigma)$ ($\sigma \in (0, 1/8]$\kern0.06em), Theorem~\ref{thm:char1_gaussian}(2) achieves degree $\Theta(\sigma^{-2}\log\log\mspace{1.8mu}(1/\sigma)) = o(\sigma^{-2}\log\mspace{1.8mu}(1/\sigma))$, strictly below both $\Theta(\varepsilon^{-2})$ and $\Theta(\sigma^{-2}\log\mspace{1.8mu}(1/\varepsilon))$; along $\varepsilon = \sigma^3$ for $d \ge d_{\min,\STAT,\calN}(\sigma, \varepsilon)$, Theorem~\ref{thm:char1_gaussian}(3) forces SQ degree $\Theta(\sigma^{-2}\log\mspace{1.8mu}(1/\sigma))$, strictly above $\Theta(\sigma^{-2} + \log\mspace{1.8mu}(1/\varepsilon)) = \Theta(\sigma^{-2})$; and at $\sigma = 100$, we have $m^*_{\calN}(100, 10^{-2}) = 0$ and $m^*_{\calN}(100, 10^{-5}) = 2$.
\item \textbf{Heavy-tailed SQ versus VC-ERM and clipped 1D polynomials:} At $p = 2, \sigma = 1$, Lemma~\ref{klem:twoshell_sq}(2) and Theorem~\ref{thm:char2_tails}(2) match at degree $\Theta(\varepsilon^{-2/3})$, which along $\varepsilon_d = (\log d)^{-3}$ separates super-polynomial SQ complexity $d^{\Omega((\log d)^2)}$ from $O(d(\log d)^6)$-sample VC-ERM (Theorem~\ref{thm:char2_tails}(3)), while Theorem~\ref{thm:char2_tails}(3) separates $\tilde{O}(\varepsilon^{-1/2})$ clipped 1D degree from cubic non-integrability on $X = \frac{2}{\sqrt{5}} S G$ ($\Pr\mspace{1.8mu}[S > s] = s^{-5/2}$).
\item \textbf{Subgaussian Veronese impossibility versus constant-$\sigma$ conic hinge:} While Theorem~\ref{thm:char3_approx}(2) rules out $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ SQ learners at $1/\sigma_{\mathrm{Ver}} = \Theta_a(d^a)$ (where Theorem~\ref{thm:char3_approx}(3) is non-contradictory since $(1 + 1/\sigma_{\mathrm{Ver}})\opt_{\sigma_{\mathrm{Ver}}}\,\sqrt{\log\mspace{1.8mu}(e/\opt_{\sigma_{\mathrm{Ver}}})} \to \infty$), on the balanced Rademacher--Gaussian corruption family at $\sigma = 0.1$ ($\eta \in [10^{-4}, 1/8]$, $X_1 \sim \Unif\mspace{1.8mu}(\{\pm 1\})$ independent of $X_{2:d} \sim \calN(0, I_{d-1})$, $B \sim \Bern\mspace{1.8mu}(\eta)$ independent of $X$, $Y = X_1$ if $B = 0$ and $Y = \sign\mspace{1.8mu}(X_2)$ if $B = 1$), we have $D_x \in \DsubG\mspace{1.2mu}(d)$, constant classifiers incur error $1/2$, and Algorithm~\ref{alg:hinge} achieves $\Pr_D[h(X) \neq Y] \le \eta + \frac{5}{16}\varepsilon \le \frac{21}{128} < \frac{1}{2}$ with probability at least $2/3$ in $\poly\mspace{1.8mu}(d, 1/\varepsilon)$ real-RAM operations.
\end{enumerate}
\end{proposition}

\section{Conclusions and Open Problems}\label{sec:discussion}

In this work, we characterized the computational and statistical complexity of smoothed agnostic halfspace learning across three central regimes. Under standard Gaussian marginals, de la Vall\'{e}e Poussin Hermite tapering and box-corrected oscillatory dual witnesses resolve the product-versus-sum gap across all $(\sigma, \varepsilon)$ and pinpoint the constant-classifier threshold $2 A_\sigma = \frac{2}{\pi}\arctan\mspace{1.8mu}(1/\sigma)$. Beyond sub-exponential tails, spherical shell-normalized $L_1$-regression and two-shell posterior-weighted Gaussian scale mixtures establish tight polylogarithmic rates across sub-Weibull laws ($\alpha \in (0, 2]$\kern0.06em) and tight power-law rates across finite-$p$-th-moment laws ($p \ge 1$). Finally, across $1$-subgaussian marginals, even-degree homogenized Veronese embeddings rule out $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ Statistical Query learners for $C \cdot \opt_\sigma + \varepsilon$, while jointly rescaled conic $\sigma$-margin hinge regression achieves $O\bigl((1 + \frac{1}{\sigma})\opt_\sigma\,\sqrt{\log\mspace{1.8mu}(e/\opt_\sigma)}\bigr) + \varepsilon$ properly in $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ time.

Several intriguing open directions remain. Most prominently, our sub-Weibull and heavy-tailed phase transitions in Theorem~\ref{thm:main2-informal} exploit $O(d)$-invariance of $D_x$ so that normalized radial shells project uniformly onto $\sqrt{d-3}\,\Sph^{d-1}$. Does sub-exponential ($d^{o(1/\varepsilon^2)}$) smoothed agnostic learning persist for \emph{anisotropic} or non-rotational heavy-tailed marginals satisfying only $\sup_{u \in \Sph^{d-1}}(\E\mspace{1.8mu}[|u \cdot X|^p])^{1/p} \le B_p$ ($p \ge 2$), or can non-rotational coordinate structure force $d^{\Omega(1/\varepsilon^2)}$ SQ complexity even at constant smoothing $\sigma = \Theta(1)$? A second natural question concerns the $\sigma$-dependence in Theorem~\ref{thm:main3-informal}(3): across $1$-subgaussian marginals at moderate inverse smoothing scales such as $1/\sigma = \Theta(\sqrt{\log d})$, what is the optimal trade-off between running time and the multiplicative approximation factor multiplying $\opt_\sigma(D)$? Finally, extending our tapered spatial recurrence and two-shell posterior-weighted SQ machinery from single halfspaces to intersections of $k$ halfspaces and low-degree polynomial threshold functions under smoothed perturbations remains an interesting open problem.

\bibliographystyle{plainnat}
\bibliography{refs}

\newpage
\appendix

\section{Auxiliary Results}\label{app:auxiliary}

In this appendix, we collect the secondary special-function, distributional, convex-optimization, concentration, and calculus inequalities invoked in technical steps of Sections~\ref{sec:char1} through~\ref{sec:char3} and Appendices~\ref{app:deferred} and~\ref{app:extensions}, and we provide self-contained proofs of the foundational reductions stated in Facts~\ref{fact:kkms_threshold}, \ref{fact:feldman_sq}, and~\ref{fact:rademacher_vc}. All primary external theorems remain stated in Section~\ref{ssec:prelim-facts} (Facts~\ref{fact:ou_hermite} through~\ref{fact:unsmoothed_approx}).

\subsection{Special-Function and Distributional Inequalities}\label{app:aux-special}

We record four classical special-function and probability inequalities governing central Hermite values, spherical marginals, Dawson's integral, and Gaussian mixture or Skellam tails.

\begin{fact}[Wallis Product and Central Hermite Values~\citep{szego1975orthogonal}]\label{fact:aux_wallis}
The normalized probabilist Hermite polynomials satisfy $h_{2j+1}(0) = 0$ for all $j \in \N_0$, $h_0(0) = 1$, and $h_{2j}(0) = (-1)^j\frac{\sqrt{(2j)!}}{2^j j!} = -\sqrt{\frac{2j - 1}{2j}}\,h_{2j-2}(0)$ for all $j \ge 1$. Moreover, for every integer $j \ge 1$,
\[
\frac{1}{\sqrt{\pi(j + 1/2)}} \;\le\; h_{2j}(0)^2 \;=\; 4^{-j}\binom{2j}{j} \;\le\; \frac{1}{\sqrt{\pi j}}.
\]
\end{fact}

\begin{fact}[Gautschi's Gamma Ratio Inequality and Spherical Coordinate Density~\citep{gautschi1959some,ball1997elementary}]\label{fact:aux_gautschi}
For every real $x > 0$ and $s \in (0, 1)$, Gautschi's inequality gives $x^{1-s} < \frac{\Gamma(x + 1)}{\Gamma(x + s)} < (x + 1)^{1-s}$; setting $s = 1/2$ and shifting by $1/2$ yields
\[
\sqrt{y - \tfrac{1}{2}} \;<\; \frac{\Gamma(y + 1/2)}{\Gamma(y)} \;<\; \sqrt{y} \qquad (\forall y > 1/2).
\]
Furthermore, for every integer $d \ge 3$ and $U \sim \Unif\mspace{1.8mu}(\Sph^{d-1})$, the coordinate projection $U_1 = e_1 \cdot U$ is supported on $(-1, 1)$ with marginal density
\[
f_{U_1}(u) \;=\; \frac{\Gamma(d/2)}{\sqrt{\pi}\,\Gamma((d - 1)/2)}\bigl(1 - u^2\bigr)^{\frac{d - 3}{2}} \qquad (u \in (-1, 1)).
\]
\end{fact}

\begin{fact}[Dawson's Integral Differential Inequality and Gaussian Tail Bound~\citep{trefethen2013approximation,vershynin2018high}]\label{fact:aux_dawson}
The one-sided Gaussian sine transform $D_+(\theta) := \int_0^\infty \sin\mspace{1.8mu}(\theta u) e^{-u^2/2}\,du$ ($\theta \ge 0$) satisfies the linear differential equation $D'_+(\theta) + \theta D_+(\theta) = 1$ with $D_+(0) = 0$, and therefore
\[
D_+(\theta) \;=\; \int_0^\theta \exp\mspace{1.8mu}\left(-\frac{\theta^2 - s^2}{2}\right) ds \;\ge\; \int_0^\theta e^{-\theta(\theta - s)}\,ds \;=\; \frac{1 - e^{-\theta^2}}{\theta} \qquad (\forall \theta > 0).
\]
In addition, $G \sim \calN(0, 1)$ satisfies $\Phi(-s) \le \frac{1}{2} e^{-s^2/2}$ (and thus $\Pr\mspace{1.8mu}[|G| > s] \le e^{-s^2/2}$) for every $s \ge 0$.
\end{fact}

\begin{fact}[Isotropic Gaussian Bhattacharyya Overlap and Symmetric Skellam Tail~\citep{diakonikolas2023algorithmic,vershynin2018high}]\label{fact:aux_bhatt}
The following two distributional bounds hold:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item For any weights $w_1, w_2 > 0$, scales $s_1, s_2 > 0$, and dimension $d \ge 1$, let $a(x) := w_1\phi_{d,s_1}(x)$ and $b(x) := w_2\phi_{d,s_2}(x)$ on $\R^d$. Using $\frac{a b}{a + b} \le \frac{1}{2}\sqrt{a b}$ pointwise and completing the Gaussian square across all $d$ coordinates gives
\[
\int_{\R^d} \frac{a(x)\,b(x)}{a(x) + b(x)}\,dx \;\le\; \frac{1}{2}\int_{\R^d}\sqrt{a(x)\,b(x)}\,dx \;=\; \frac{1}{2}\sqrt{w_1 w_2}\left(\frac{2 s_1 s_2}{s_1^2 + s_2^2}\right)^{d/2}.
\]
\item For any $z > 0$ and independent $S_+, S_- \sim \Pois\mspace{1.8mu}(z/2)$, the symmetric Skellam random variable $X_{\mathrm{sk}} := S_+ - S_-$ has characteristic function $\E\mspace{1.8mu}[e^{i\psi X_{\mathrm{sk}}}] = e^{-z(1 - \cos\psi)}$, so $\Pr\mspace{1.8mu}[X_{\mathrm{sk}} = n] = \frac{1}{2\pi}\int_{-\pi}^\pi e^{-z(1 - \cos\psi)} e^{-i n\psi}\,d\psi$ for every $n \in \Z$, and Chernoff's bound $\E\mspace{1.8mu}[e^{\lambda X_{\mathrm{sk}}}] = e^{z(\cosh\lambda - 1)}$ at $\lambda = \min\mspace{1.8mu}\{1, \frac{J}{2 z}\}$ ($\cosh\lambda - 1 \le \lambda^2$ on $[0, 1]$) yields
\[
\Pr\mspace{1.8mu}\bigl[X_{\mathrm{sk}} \ge J\bigr] \;\le\; \exp\mspace{1.8mu}\left(-\min\mspace{1.8mu}\left\{\frac{J^2}{4 z},\; \frac{J}{2}\right\}\right) \qquad (\forall J \ge 1).
\]
\end{enumerate}
\end{fact}

\subsection{Convex Optimization, Concentration, and Calculus Helpers}\label{app:aux-opt}

We next state the standard ergodic subgradient rate, concentration and greedy spherical-cap packing bounds, and the elementary calculus lemma certifying monotonicity of our dimension-free SQ thresholds.

\begin{fact}[Ergodic Projected Subgradient Descent on a Bounded Convex Set~\citep{nesterov2004introductory}]\label{fact:aux_sgd}
Let $\mathcal{K} \subseteq \R^m$ be a non-empty closed convex set containing $0$ and contained in $\{z \in \R^m : \|z\|_2 \le R_{\mathcal{K}}\}$ ($R_{\mathcal{K}} > 0$), and let $F : \mathcal{K} \to \R$ be a convex function admitting at every $z \in \mathcal{K}$ a subgradient $g(z) \in \partial F(z)$ with $\|g(z)\|_2 \le G_{\mathcal{K}}$ ($G_{\mathcal{K}} > 0$). For any integer $T \ge 1$, the projected subgradient sequence $z^{(t+1)} := \Pi_{\mathcal{K}}\bigl(z^{(t)} - \alpha_{\mathrm{lr}} g(z^{(t)})\bigr)$ initialized at $z^{(0)} = 0$ with step size $\alpha_{\mathrm{lr}} := \frac{R_{\mathcal{K}}}{G_{\mathcal{K}}\sqrt{T}}$ produces an ergodic average $\bar{z} := \frac{1}{T}\sum_{t=0}^{T-1} z^{(t)} \in \mathcal{K}$ satisfying
\[
F(\bar{z}) - \min_{z \in \mathcal{K}} F(z) \;\le\; \frac{R_{\mathcal{K}} G_{\mathcal{K}}}{\sqrt{T}}.
\]
\end{fact}

\begin{fact}[Hoeffding Bound, Chi-Squared Concentration, and Greedy Cap Packing~\citep{hoeffding1963probability,vershynin2018high}]\label{fact:aux_conc}
The following standard probabilistic guarantees hold:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item For i.i.d.\ random variables $Z_1, \dots, Z_n \in [0, 1]$ ($n \ge 1$) with mean $\mu = \E\mspace{1.8mu}[Z_1]$ and any $t > 0$, $\Pr\mspace{1.8mu}\bigl[\bigl|\frac{1}{n}\sum_{i=1}^n Z_i - \mu\bigr| > t\bigr] \le 2 e^{-2 n t^2}$.
\item For $W \sim \chi^2_k$ ($k \ge 1$) and any $u \in (0, 1/2)$, $\Pr\mspace{1.8mu}\bigl[\bigl|\frac{W}{k} - 1\bigr| > u\bigr] \le 2 e^{-k u^2 / 8}$.
\item For every integer $k \ge 2$ and $\rho \in (0, 1)$, repeatedly selecting a unit vector outside the union of spherical caps $\{u \in \Sph^{k-1} : |v \cdot u| > \rho\}$ of previously chosen vectors and invoking Fact~\ref{fact:bonami_caps} ($\Pr_{u \sim \Unif\mspace{1.8mu}(\Sph^{k-1})}[|v \cdot u| > \rho] \le 2 e^{-k\rho^2/2}$) yields a finite subset $\mathcal{V} \subset \Sph^{k-1}$ of cardinality $|\mathcal{V}| \ge \bigl\lceil \frac{1}{2} e^{k\rho^2/2}\bigr\rceil$ satisfying $|v \cdot v'| \le \rho$ for all distinct $v, v' \in \mathcal{V}$.
\end{enumerate}
\end{fact}

\begin{lemma}[Monotone Least-Integer Dimension-Threshold Guard]\label{lem:aux_dim_guard}
For any real numbers $A, B \ge 0$, the set $\mathcal{S}_{A,B} := \{k \in \N : k \ge \max\mspace{1.8mu}\{8, A(\log k)^2, B\}\}$ is non-empty, and its least element $k_0 := \min\mathcal{S}_{A,B} \ge 8$ satisfies $d \ge A(\log d)^2$ and $d \ge B$ for every integer $d \ge k_0$.
\end{lemma}
\begin{proof}
Because $\lim_{x \to \infty}(x - A(\log x)^2 - B) = \infty$, the set $\mathcal{S}_{A,B}$ is non-empty and its minimum $k_0 \in \N$ satisfies $k_0 \ge 8$, $k_0 \ge B$, and $A \le \frac{k_0}{(\log k_0)^2}$. Since $k_0 \ge 8 > e^2$ implies $\log k_0 > 2$, and $x \mapsto \frac{\log x}{x}$ is strictly decreasing on $[e, \infty)$, the function $\psi(x) := x - A(\log x)^2$ satisfies for every real $x \ge k_0$:
\[
\psi'(x) \;=\; 1 - \frac{2 A\log x}{x} \;\ge\; 1 - \frac{2 A\log k_0}{k_0} \;\ge\; 1 - \frac{2}{\log k_0} \;>\; 0.
\]
Hence $\psi(d) \ge \psi(k_0) \ge 0$ and $d \ge k_0 \ge B$ for every integer $d \ge k_0$.
\end{proof}

\subsection{Self-Contained Proofs of Foundational Reductions}\label{app:aux-proofs}

To make our Statistical Query lower bounds and empirical risk minimization bounds completely self-contained with explicit constants and measurability quantifiers, we supply direct proofs of the level-set rounding identity in Fact~\ref{fact:kkms_threshold}, the violating-subset Gram matrix and adaptive randomized $\STAT\mspace{1.8mu}(\tau)$ adversary reduction of Fact~\ref{fact:feldman_sq}, and the Lipschitz Rademacher and pointwise-separable VC reductions of Fact~\ref{fact:rademacher_vc}.

\begin{proof}[Proof of the Level-Set Threshold Rounding Identity in Fact~\ref{fact:kkms_threshold}]
Fix any point $x \in \mathcal{X}$, value $p(x) \in \R$, and label $y \in \{\pm 1\}$, and set $u := \clip_{[-1,1]}(p(x)) \in [-1, 1]$. For every threshold $\theta \in (-1, 1)$, we have $p(x) \ge \theta$ if and only if $u \ge \theta$. Because the boundary endpoints $\{\pm 1\}$ have Lebesgue measure zero, evaluating the indicator $\mathbf{1}\{\sign\mspace{1.8mu}(p(x) - \theta) \neq y\}$ across $\theta \in (-1, 1)$ gives two cases: when $y = +1$, we have $\sign\mspace{1.8mu}(p(x) - \theta) \neq +1$ if and only if $\theta \in (u, 1)$, an interval of length $1 - u = |u - (+1)|$; when $y = -1$, we have $\sign\mspace{1.8mu}(p(x) - \theta) \neq -1$ if and only if $\theta \in (-1, u]$, an interval of length $u + 1 = |u - (-1)|$. Dividing by $2$ and using that $\clip_{[-1,1]}$ is $1$-Lipschitz on $\R$ with $\clip_{[-1,1]}(y) = y$ yields
\[
\frac{1}{2}\int_{-1}^1 \mathbf{1}\bigl\{\sign\mspace{1.8mu}(p(x) - \theta) \neq y\bigr\}\,d\theta \;=\; \frac{1}{2}\bigl|\clip_{[-1,1]}(p(x)) - y\bigr| \;\le\; \frac{1}{2}\bigl|p(x) - y\bigr|. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Fact~\ref{fact:feldman_sq} (Extended to Randomized Predictors $\tilde{h} : \mathcal{X} \to {[-1, 1]}$)]
\emph{Proof Roadmap.} We establish both parts directly from $L_2(D_0)$ inner-product geometry: Part~(a) follows by centering $\psi$ under $D_0$ and expanding the Gram quadratic form over the violating index set $S(\psi, \theta)$, while Part~(b) simulates the learner against a deterministic reference oracle $\mathcal{O}_0$ at each fixed random seed and applies Part~(a) verbatim to any measurable real-valued predictor $\tilde{h} : \mathcal{X} \to [-1, 1]$ (including Boolean classifiers $h : \mathcal{X} \to \{\pm 1\}$ as a special case).

\paragraph{Part (a): Violating-subset Gram quadratic form.}
Fix any measurable function $\psi : \mathcal{Z} \to [-1, 1]$ and threshold $\theta > \sqrt{\gamma}$, and write $S := S(\psi, \theta)$ with $k := |S|$. If $k = 0$, the bound holds immediately. Assume $k \ge 1$ and define the centered test function $\bar{\psi}(z) := \psi(z) - \E_{D_0}[\psi] \in L_2(D_0)$, which satisfies $\|\bar{\psi}\|_{L_2(D_0)}^2 = \Var_{D_0}(\psi) \le \E_{D_0}[\psi^2] \le 1$. Because $\E_{D_0}[L_v] = \int_{\mathcal{Z}}(\frac{d D_v}{d D_0} - 1)\,d D_0 = 0$ for every $v \in \mathcal{V}$, we have $\E_{D_v}[\psi] - \E_{D_0}[\psi] = \langle \bar{\psi}, L_v\rangle_{L_2(D_0)}$. Setting $\sigma_v := \sign\mspace{1.8mu}(\langle \bar{\psi}, L_v\rangle_{L_2(D_0)}) \in \{\pm 1\}$ for each $v \in S$ and $L_S := \sum_{v \in S}\sigma_v L_v$, Cauchy--Schwarz gives
\[
k\,\theta \;\le\; \sum_{v \in S}\bigl|\langle \bar{\psi}, L_v\rangle_{L_2(D_0)}\bigr| \;=\; \langle \bar{\psi}, L_S\rangle_{L_2(D_0)} \;\le\; \|\bar{\psi}\|_{L_2(D_0)}\,\|L_S\|_{L_2(D_0)} \;\le\; \|L_S\|_{L_2(D_0)}.
\]
Squaring both sides and expanding $\|L_S\|_{L_2(D_0)}^2$ yields
\[
k^2\theta^2 \;\le\; \sum_{v \in S}\|L_v\|_{L_2(D_0)}^2 + \sum_{v \in S}\sum_{u \in S \setminus \{v\}} \sigma_v\sigma_u\langle L_v, L_u\rangle_{L_2(D_0)} \;\le\; k\beta + k(k - 1)\gamma.
\]
Rearranging gives $k^2(\theta^2 - \gamma) \le k(\beta - \gamma) \le k\beta$, and dividing by $k(\theta^2 - \gamma) > 0$ proves $|S(\psi, \theta)| \le \frac{\beta}{\theta^2 - \gamma}$.

\paragraph{Part (b): Reference-oracle adversary simulation for adaptive randomized SQ learners.}
Let $\mathcal{A}$ be an adaptive randomized SQ learner drawing its internal random seed $R$ from a probability space $(\Omega_R, \mathcal{F}_R, \mathbb{P}_R)$, submitting $Q$ queries of tolerance $\tau \ge \tau_* > \sqrt{\gamma}$, and outputting a measurable predictor $\tilde{h} : \mathcal{X} \to [-1, 1]$ such that with probability at least $2/3$ over $R$, every valid $\STAT_{D_v}(\tau)$ response sequence leads $\mathcal{A}$ to output $\tilde{h}$ satisfying $\E_{D_v}[Y\tilde{h}(X)] \ge \theta_{\mathrm{out}} > \sqrt{\gamma}$. For each $v \in \mathcal{V}$, consider the valid adversarial $\STAT_{D_v}(\tau)$ oracle $\mathcal{O}_v$ that answers any query $q : \mathcal{Z} \to [-1, 1]$ with the reference expectation $\E_{D_0}[q]$ whenever $|\E_{D_v}[q] - \E_{D_0}[q]| \le \tau$, and answers with $\E_{D_v}[q]$ otherwise.

For each fixed random seed $r \in \Omega_R$, simulate $\mathcal{A}(r)$ against the deterministic reference oracle $\mathcal{O}_0$ that always returns $\E_{D_0}[q]$; this deterministically generates $Q$ query functions $q_1^{(r)}, \dots, q_Q^{(r)} : \mathcal{Z} \to [-1, 1]$ and a terminal predictor $\tilde{h}^{(r)} : \mathcal{X} \to [-1, 1]$. Define $\psi_{\mathrm{out}}^{(r)}(x, y) := y\,\tilde{h}^{(r)}(x) \in [-1, 1]$; since $\E_{D_0}[Y \mid X] = 0$ almost surely, $\E_{D_0}[\psi_{\mathrm{out}}^{(r)}] = \E_{D_0}[\tilde{h}^{(r)}(X)\,\E_{D_0}[Y \mid X]] = 0$. Let $\mathrm{Succ}(r, v) \in \{0, 1\}$ indicate whether $\mathcal{A}(r)$ outputs a predictor with $\E_{D_v}[Y\tilde{h}(X)] \ge \theta_{\mathrm{out}}$ when interacting with $\mathcal{O}_v$. If $v \notin \bigcup_{j=1}^Q S(q_j^{(r)}, \tau_*)$, then $|\E_{D_v}[q_j^{(r)}] - \E_{D_0}[q_j^{(r)}]| < \tau_* \le \tau$ for every $j \in [Q]$, so $\mathcal{O}_v$ returns the exact same transcript as $\mathcal{O}_0$ and $\mathcal{A}(r)$ outputs $\tilde{h}^{(r)}$; hence $\mathrm{Succ}(r, v) = 1$ forces $\E_{D_v}[\psi_{\mathrm{out}}^{(r)}] - \E_{D_0}[\psi_{\mathrm{out}}^{(r)}] \ge \theta_{\mathrm{out}}$, i.e., $v \in S(\psi_{\mathrm{out}}^{(r)}, \theta_{\mathrm{out}})$. Applying Part~(a) at each fixed seed $r \in \Omega_R$ gives
\[
\sum_{v \in \mathcal{V}} \mathrm{Succ}(r, v) \;\le\; \sum_{j=1}^Q \bigl|S\bigl(q_j^{(r)}, \tau_*\bigr)\bigr| + \bigl|S\bigl(\psi_{\mathrm{out}}^{(r)}, \theta_{\mathrm{out}}\bigr)\bigr| \;\le\; Q\,\frac{\beta}{\tau_*^2 - \gamma} + \frac{\beta}{\theta_{\mathrm{out}}^2 - \gamma}.
\]
Taking expectations over $R \sim \mathbb{P}_R$ and summing $\E_R[\mathrm{Succ}(R, v)] \ge \frac{2}{3}$ over $v \in \mathcal{V}$ proves~(b).
\end{proof}

\begin{proof}[Proof of Fact~\ref{fact:rademacher_vc}(a) and Pointwise-Separable Measurability in Fact~\ref{fact:rademacher_vc}(b)]
For Part~(a), let $S = ((X_1, Y_1), \dots, (X_{n_1}, Y_{n_1})) \sim D^{n_1}$ and let $\varepsilon_1, \dots, \varepsilon_{n_1} \sim \Unif\mspace{1.8mu}(\{\pm 1\})$ be independent Rademacher signs. Writing $u_i(w, t) := Y_i(w \cdot X_i - t)$ and $\tilde{\ell}_\sigma(u) := \ell_\sigma(u) - 1 = \max\mspace{1.8mu}\{-1, -u/\sigma\}$ (which satisfies $\tilde{\ell}_\sigma(0) = 0$ and is $1/\sigma$-Lipschitz on $\R$), standard Rademacher symmetrization and the triangle inequality yield
\begin{align*}
\E_S\left[\sup_{(w,t) \in \mathcal{K}}\bigl|\widehat{\mathcal{L}}_\sigma(w, t) - \mathcal{L}_\sigma(w, t)\bigr|\right]
&\le\; 2\,\E_{S,\varepsilon}\left[\sup_{(w,t) \in \mathcal{K}}\left|\frac{1}{n_1}\sum_{i=1}^{n_1}\varepsilon_i\,\tilde{\ell}_\sigma\bigl(u_i(w, t)\bigr)\right|\right] + 2\,\E_\varepsilon\left[\left|\frac{1}{n_1}\sum_{i=1}^{n_1}\varepsilon_i\right|\right].
\end{align*}
Applying the two-sided Ledoux--Talagrand contraction inequality~\citep[Theorem~4.12]{ledoux1991probability} conditioned on $S$ bounds the initial term by $\frac{4}{\sigma n_1}\E_{S,\varepsilon}\bigl[\sup_{(w,t) \in \mathcal{K}}|\sum_{i=1}^{n_1}\varepsilon_i Y_i(w \cdot X_i - t)|\bigr]$. Because $(\varepsilon_1 Y_1, \dots, \varepsilon_{n_1} Y_{n_1})$ has the same distribution as $(\varepsilon_1, \dots, \varepsilon_{n_1})$ given $S$, Cauchy--Schwarz over $\mathcal{K} = \{\|w\|_2 \le 1, |t| \le R_0\}$ and Jensen's inequality give
\[
\E_{S,\varepsilon}\left[\sup_{(w,t) \in \mathcal{K}}\left|\sum_{i=1}^{n_1}\varepsilon_i Y_i(w \cdot X_i - t)\right|\right] \;\le\; \left(\E_S\sum_{i=1}^{n_1}\|X_i\|_2^2\right)^{1/2} + R_0\sqrt{n_1} \;\le\; \sqrt{n_1}\bigl(\sqrt{M_2} + R_0\bigr),
\]
while $2\,\E_\varepsilon[|\frac{1}{n_1}\sum_{i=1}^{n_1}\varepsilon_i|] \le \frac{2}{\sqrt{n_1}} \le \frac{4\sigma}{\sigma\sqrt{n_1}}$. Summing these bounds establishes Part~(a).

For Part~(b), let $\mathcal{F}_0 \subseteq \mathcal{F}$ be a countable pointwise-dense subset. Given any $f \in \mathcal{F}$ and any fixed sample $((x_1, y_1), \dots, (x_n, y_n)) \in \mathcal{Z}^n$, choose $(f_m)_{m \ge 1} \subseteq \mathcal{F}_0$ with $f_m(x) \to f(x)$ for all $x \in \mathcal{X}$. Because $f_m$ and $f$ take values in the discrete set $\{\pm 1\}$, we have $f_m(x_i) = f(x_i)$ for all $i \in [n]$ once $m$ is sufficiently large, while dominated convergence gives $\Pr_D[f_m(X) \neq Y] \to \Pr_D[f(X) \neq Y]$. Hence the empirical deviation supremum over $\mathcal{F}$ coincides sample-by-sample with the countable supremum over $\mathcal{F}_0$ (avoiding any uncountable outer-measure issue), and symmetrization together with the Sauer--Shelah lemma and Dudley's chaining bound~\citep{dudley1978central,anthony1999neural} yields $\E_S[\sup_{f \in \mathcal{F}_0}|\widehat{\err}_S(f) - \Pr_D[f(X) \neq Y]|] \le C_{\mathrm{VC}}\sqrt{(V + 1)/n}$. Finally, for any $D$-dimensional vector space $\mathcal{V}$, the affine space $\mathrm{span}(\mathcal{V} \cup \{1\})$ has dimension at most $D + 1$, so Dudley's vector-space VC theorem gives $\VC\mspace{1.8mu}(\mathcal{F}_{\mathcal{V}}) \le D + 1$.
\end{proof}

\section{Deferred Technical Proofs}\label{app:deferred}

In this appendix, we provide complete proofs of the auxiliary and technical verification results deferred from Sections~\ref{sec:char1}, \ref{sec:char2}, and~\ref{sec:char3}: Lemma~\ref{lem:sharp_spike} (Section~\ref{app:proof-sharp-spike}), Lemma~\ref{lem:unbounded_l1_gen} (Section~\ref{app:proof-block-l1}), the two-shell variational equivalence and scale-selection lemma used in Lemma~\ref{klem:twoshell_sq} (Section~\ref{app:proof-twoshell-scales}), Lemma~\ref{lem:clipped_ptf} (Section~\ref{app:proof-clipped}), and Item~(3) of Lemma~\ref{klem:veronese_sq} together with Proposition~\ref{wit:separations} (Section~\ref{app:proof-gapsvp-sep}).

\subsection{Proof of \texorpdfstring{Lemma~\ref{lem:sharp_spike}}{Lemma 4.2}: Sharp Hermite Truncation Boundary Spike}\label{app:proof-sharp-spike}

We prove Lemma~\ref{lem:sharp_spike} by isolating the uncancelled mode $2M$ left behind by sharp truncation and evaluating its spatial oscillation over $[\sigma, 1]$ via Duhamel variation of parameters.

\begin{proof}[Proof of Lemma~\ref{lem:sharp_spike}]
\emph{Proof Roadmap.} In Step~1, we apply Fact~\ref{fact:aux_wallis} to establish $\|R^{\mathrm{sharp}}_m\|_{L_2(\calN)} = \Theta(\frac{a^m}{\sigma m^{3/4}})$. In Step~2, we apply the three-term Hermite recurrence to $x\,R^{\mathrm{sharp}}_{2M}(x)$ at $M = \lceil 1/\sigma^2\rceil$ to isolate the boundary spike $d_{2M} h_{2M}(x)$ with remainder $\|E_{2M}\|_{L_2(\calN)} \le 4\sigma^{3/2}$. In Step~3, we solve the harmonic-oscillator perturbation equation for $e^{-x^2/4} h_{2M}(x)$ and integrate over $[-1, -\sigma] \cup [\sigma, 1]$.

\paragraph{Step 1: Hermite coefficients and $L_2(\calN)$ remainder.}
Because $f_0(x) = \sign\mspace{1.8mu}(x)$ is odd on $\R \setminus \{0\}$, we have $c_{2j}(0) = 0$ for all $j \ge 0$, while Fact~\ref{fact:ou_hermite} and Fact~\ref{fact:aux_wallis} give $c_{2j+1}(0) = \frac{2}{\sqrt{2j+1}}\,h_{2j}(0)\,\phi(0)$ and, for every $j \ge 1$,
\begin{equation}\label{eq:sharp-wallis}
\frac{1}{\pi^{3/2}(j + 1/2)^{3/2}} \;\le\; c_{2j+1}(0)^2 \;=\; \frac{2}{\pi(2j + 1)}\,4^{-j}\binom{2j}{j} \;\le\; \frac{1}{\pi^{3/2} j^{3/2}}.
\end{equation}
For $\sigma \in (0, 1]$ and $m \ge \lceil 1/\sigma^2\rceil \ge 1$, note that $a^4 = (1 + \sigma^2)^{-2}$ satisfies $\frac{1}{4}\sigma^2 \le 1 - a^4 = \frac{2\sigma^2 + \sigma^4}{(1 + \sigma^2)^2} \le 2\sigma^2$ and $1 - a^{2m} \ge 1 - (1 + \sigma^2)^{-1/\sigma^2} \ge \frac{1}{2}$. Splitting Parseval's sum $\|R^{\mathrm{sharp}}_m\|_{L_2(\calN)}^2 = \sum_{2j+1 > m} a^{2(2j+1)} c_{2j+1}(0)^2$ at $2j + 1 \le 2m + 1$ and bounding the tail $2j + 1 > 2m + 1$ via~\eqref{eq:sharp-wallis} by $\pi^{-3/2} m^{-3/2}\sum_{r > m} a^{4r} = O\bigl(\frac{a^{4m}}{\sigma^2 m^{3/2}}\bigr)$ yields $\|R^{\mathrm{sharp}}_m\|_{L_2(\calN)}^2 = \Theta\bigl(\frac{a^{2m}}{\sigma^2 m^{3/2}}\bigr)$, and taking square roots gives $\|R^{\mathrm{sharp}}_m\|_{L_2(\calN)} = \Theta\bigl(\frac{a^m}{\sigma m^{3/4}}\bigr)$.

\paragraph{Step 2: Single-boundary-spike decomposition.}
Set $M := \lceil 1/\sigma^2\rceil \ge 1$ and write $R^{\mathrm{sharp}}_{2M}(x) = \sum_{k=1}^\infty r_k c_k(0) h_k(x)$ with $r_k := 0$ for $k \le 2M$ and $r_k := a^k$ for $k \ge 2M + 1$. Applying $x h_{2j+1}(x) = \sqrt{2j+2}\,h_{2j+2}(x) + \sqrt{2j+1}\,h_{2j}(x)$ and collecting like even modes gives
\[
x\,R^{\mathrm{sharp}}_{2M}(x) \;=\; 2\phi(0)\sum_{j=M}^\infty r_{2j+1}\frac{h_{2j}(0)}{\sqrt{2j+1}}\Bigl(\sqrt{2j+2}\,h_{2j+2}(x) + \sqrt{2j+1}\,h_{2j}(x)\Bigr) \;=\; \sum_{\ell=M}^\infty d_{2\ell}\,h_{2\ell}(x).
\]
At the boundary index $\ell = M$, where $r_{2M-1} = 0$, we obtain $d_{2M} = 2\phi(0) h_{2M}(0) a^{2M+1}$. For every $\ell \ge M + 1$, substituting $h_{2\ell}(0) = -\sqrt{\frac{2\ell-1}{2\ell}}\,h_{2\ell-2}(0)$ (Fact~\ref{fact:aux_wallis}) cancels the leading contribution:
\begin{align*}
d_{2\ell}
&=\; 2\phi(0)\left(a^{2\ell+1} h_{2\ell}(0) + a^{2\ell-1}\sqrt{\frac{2\ell}{2\ell-1}}\,h_{2\ell-2}(0)\right) \\
&=\; 2\phi(0)\,h_{2\ell-2}(0)\,a^{2\ell-1}\left(\sqrt{\frac{2\ell}{2\ell - 1}} - a^2\sqrt{\frac{2\ell - 1}{2\ell}}\right).
\end{align*}
Since $\ell \ge M + 1 \ge 1/\sigma^2 + 1$, we have $0 \le \sqrt{\frac{2\ell}{2\ell-1}} - 1 \le \frac{1}{2}\sigma^2$ and $0 \le 1 - a^2\sqrt{\frac{2\ell-1}{2\ell}} \le (1 - a^2) + \frac{1}{2\ell} \le \frac{3}{2}\sigma^2$, so the bracket has magnitude at most $2\sigma^2$. Using $h_{2\ell-2}(0)^2 \le \frac{1}{\sqrt{\pi M}} \le \sigma$, the higher-mode series $E_{2M}(x) := \sum_{\ell=M+1}^\infty d_{2\ell} h_{2\ell}(x)$ satisfies
\[
\|E_{2M}\|_{L_2(\calN)}^2 \;=\; \sum_{\ell=M+1}^\infty d_{2\ell}^2 \;\le\; \frac{8}{\pi}\,\sigma^5\sum_{\ell=M+1}^\infty a^{4\ell-2} \;\le\; \frac{8}{\pi}\,\frac{\sigma^5}{1 - a^4} \;\le\; \frac{32}{\pi}\,\sigma^3 \;\le\; 16\sigma^3,
\]
whence $\|E_{2M}\|_{L_2(\calN)} \le 4\sigma^{3/2}$ for all $\sigma \in (0, 1]$.

\paragraph{Step 3: Duhamel--Gronwall Hermite asymptotics and $L_1(\calN)$ evaluation.}
Define $u_{2M}(x) := e^{-x^2/4} h_{2M}(x)$ and $\omega := \sqrt{2M + \frac{1}{2}}$. Differentiating $u_{2M}$ twice and using $h_{2M}'' - x h_{2M}' + 2M h_{2M} = 0$ shows that $u_{2M}''(x) + \omega^2 u_{2M}(x) = \frac{x^2}{4} u_{2M}(x)$ with $u_{2M}(0) = h_{2M}(0)$ and $u'_{2M}(0) = 0$. By Duhamel variation of parameters,
\[
u_{2M}(x) \;=\; h_{2M}(0)\,\cos\mspace{1.8mu}(\omega x) + \frac{1}{\omega}\int_0^x \sin\mspace{1.8mu}\bigl(\omega(x - y)\bigr)\,\frac{y^2}{4}\,u_{2M}(y)\,dy.
\]
For any $X_0 \in (0, (6\omega)^{1/3}]$, taking the supremum $S(X_0) := \sup_{|y| \le X_0}|u_{2M}(y)|$ gives $S(X_0) \le |h_{2M}(0)| + \frac{1}{2} S(X_0)$ since $\frac{X_0^3}{12\omega} \le \frac{1}{2}$. Therefore $|u_{2M}(x)| \le 2|h_{2M}(0)|$ holds across all $|x| \le (6\omega)^{1/3}$ (which includes $[-M^{1/6}, M^{1/6}]$\kern0.06em), and substituting this bound back into the integral gives
\[
\bigl|u_{2M}(x) - h_{2M}(0)\,\cos\mspace{1.8mu}(\omega x)\bigr| \;\le\; \frac{|x|^3}{6\omega}\,|h_{2M}(0)| \qquad (\forall x \in [-1, 1]).
\]

Decomposing $\R$ into three symmetric regions as $\sigma \downarrow 0$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item On $\{|x| \le \sigma\}$, Cauchy--Schwarz and Step~1 ($\|R^{\mathrm{sharp}}_{2M}\|_{L_2(\calN)} = O(\sqrt{\sigma})$\kern0.06em) show that
\[
\int_{|x|\le\sigma}\bigl|R^{\mathrm{sharp}}_{2M}(x)\bigr|\,\phi(x)\,dx \;\le\; \bigl\|R^{\mathrm{sharp}}_{2M}\bigr\|_{L_2(\calN)}\sqrt{2\sigma\phi(0)} \;=\; O(\sigma).
\]
\item On $\{|x| > 1\}$, Cauchy--Schwarz gives $\int_{|x|>1}\frac{|E_{2M}(x)|}{|x|}\phi(x)\,dx \le \|E_{2M}\|_{L_2(\calN)} = O(\sigma^{3/2})$. Meanwhile, $|d_{2M}|\,|h_{2M}(0)| = O(\sigma)$, $|u_{2M}(x)| \le 2|h_{2M}(0)|$ on $\{1 < |x| \le M^{1/6}\}$, and $\Pr\mspace{1.8mu}[|G| > \sigma^{-1/3}] \le e^{-\sigma^{-2/3}/2}$ on $\{|x| > M^{1/6}\}$ show that the outer spike integral over $\{|x| > 1\}$ satisfies $\int_{|x|>1}|x|^{-1}|d_{2M} h_{2M}(x)|\phi(x)\,dx = O(\sigma)$.
\item On $W_\sigma := [-1, -\sigma] \cup [\sigma, 1]$, Cauchy--Schwarz gives
\[
\int_{W_\sigma}\frac{|E_{2M}(x)|}{|x|}\phi(x)\,dx \;\le\; \|E_{2M}\|_{L_2(\calN)}\left(2\int_\sigma^1 \frac{\phi(0)}{x^2}\,dx\right)^{1/2} \;\le\; 4\sigma^{3/2}\cdot\sigma^{-1/2} \;=\; 4\sigma,
\]
and replacing $h_{2M}(x)\,\phi(x) = \phi(0) e^{-x^2/4} u_{2M}(x)$ by $\phi(0) h_{2M}(0)\,\cos\mspace{1.8mu}(\omega x)$ incurs error at most $O(|d_{2M}|\,|h_{2M}(0)|) = O(\sigma)$. Changing variables $u = \omega x$ (where $\sigma\omega \to \sqrt{2}$ and $\omega = \frac{\sqrt{2}}{\sigma}(1 + o(1))$\kern0.06em) and summing the half-period values $\int_{q\pi}^{(q+1)\pi}|\cos u|\,du = 2$ yields
\[
\int_{\sigma\omega}^\omega \frac{|\cos u|}{u}\,du \;=\; \frac{2}{\pi}\log\mspace{1.8mu}(1/\sigma) + O(1).
\]
\end{enumerate}
Multiplying by $2|d_{2M}|\phi(0)|h_{2M}(0)| = 4\phi(0)^2 h_{2M}(0)^2 a^{2M+1} = \frac{2 e^{-1}}{\pi^{3/2}}\sigma(1 + o(1))$ yields the stated asymptotic $\bigl(\frac{4 e^{-1}}{\pi^{5/2}} + o_{\sigma\downarrow 0}(1)\bigr)\sigma\log\mspace{1.8mu}(1/\sigma)$.
\end{proof}

\subsection{Proof of \texorpdfstring{Lemma~\ref{lem:unbounded_l1_gen}}{Lemma 4.3}: Moment-Free Multi-Block \texorpdfstring{$L_1$}{L1} Regression}\label{app:proof-block-l1}

We next prove Lemma~\ref{lem:unbounded_l1_gen}, establishing moment-free generalization for empirically orthonormalized block $L_1$-regression and breakpoint thresholding.

\begin{proof}[Proof of Lemma~\ref{lem:unbounded_l1_gen}]
\emph{Proof Roadmap.} Fix $C_{\mathrm{blk}} := \max\mspace{1.8mu}\{512,\, 8192\,C_{\mathrm{VC}}^2\}$ (where $C_{\mathrm{VC}} \ge 1$ is the universal constant of Fact~\ref{fact:rademacher_vc}(b)) and partition the $n_{\mathrm{tot}} = K n_{\mathrm{blk}} + n_{\mathrm{val}}$ draws into $K$ independent training blocks $B_1, \dots, B_K$ of size $n_{\mathrm{blk}}$ and one validation block of size $n_{\mathrm{val}}$. In Step~1, we bound comparator $L_1$ risk on $B_k$ via Chebyshev's inequality and optimize $\widehat{\mathcal{L}}_k$ via QR + subgradient descent (Fact~\ref{fact:aux_sgd}). In Step~2, we round $\hat{p}_k$ at empirical breakpoints via Fact~\ref{fact:kkms_threshold}. In Step~3, we verify pointwise-separable VC generalization (Fact~\ref{fact:rademacher_vc}(b)) and validation selection.

\paragraph{Step 1: Block comparator concentration and QR + subgradient optimization.}
Fix $k \in [K]$ and let $\widehat{\mathcal{L}}_k(p) := \frac{1}{n_{\mathrm{blk}}}\sum_{i \in B_k}|p(X_i) - Y_i|$ for $p \in \mathcal{V}$. Setting $Z_i := |p^*(X_i) - Y_i|$ ($i \in B_k$), we have $\E\mspace{1.8mu}[Z_i] \le L^*$ and $\Var\mspace{1.8mu}(Z_i) \le \E\mspace{1.8mu}[Z_i^2] \le 2\E\mspace{1.8mu}[p^*(X_i)^2] + 2 \le 4 B_2^*$ ($B_2^* \ge 1$). By Chebyshev's inequality,
\begin{equation}\label{eq:l1-cheb}
\Pr\mspace{1.8mu}\left[\widehat{\mathcal{L}}_k(p^*) > L^* + \frac{7}{16}\eta_0\right] \;\le\; \frac{4 B_2^*}{n_{\mathrm{blk}}(7\eta_0 / 16)^2} \;<\; \frac{21}{C_{\mathrm{blk}}} \;\le\; \frac{1}{16}.
\end{equation}

Form the $n_{\mathrm{blk}} \times D$ matrix $\Phi_k$ with rows $\Phi(X_i)^\top$ ($i \in B_k$) in $n_{\mathrm{blk}} T_{\mathrm{eval}}$ operations and run modified Gram--Schmidt on $\frac{1}{\sqrt{n_{\mathrm{blk}}}}\Phi_k$ in $O(n_{\mathrm{blk}} D^2)$ operations (discarding zero-norm residual columns). This yields $r \in \{0, \dots, D\}$ pivot columns, an invertible upper-triangular $R_{\mathrm{QR}} \in \R^{r \times r}$, and $Q_0 \in \R^{n_{\mathrm{blk}} \times r}$ with $Q_0^\top Q_0 = I_r$ and $\frac{1}{\sqrt{n_{\mathrm{blk}}}}(\Phi_k)_{\mathrm{piv}} = Q_0 R_{\mathrm{QR}}$. If $r = 0$, $\hat{p}_k := 0 \in \mathcal{V}$ is an exact empirical minimizer. If $r \ge 1$, set $Q := \sqrt{n_{\mathrm{blk}}}\,Q_0$ ($(\Phi_k)_{\mathrm{piv}} = Q R_{\mathrm{QR}}$ and $\frac{1}{n_{\mathrm{blk}}} Q^\top Q = I_r$) and define $\widehat{\ell}_1(w) := \frac{1}{n_{\mathrm{blk}}}\sum_{j=1}^{n_{\mathrm{blk}}}|(Q w)_j - Y_{i_j}|$ on $\R^r$. By Cauchy--Schwarz,
\[
\|w\|_2 \;=\; \|Q_0 w\|_2 \;=\; \frac{1}{\sqrt{n_{\mathrm{blk}}}}\|Q w\|_2 \;\le\; \frac{1}{\sqrt{n_{\mathrm{blk}}}}\|Q w\|_1 \;\le\; \sqrt{n_{\mathrm{blk}}}\,\bigl(\widehat{\ell}_1(w) + 1\bigr),
\]
so $\widehat{\ell}_1$ attains a global minimum at some $w^*_{\mathrm{emp}}$ with $\widehat{\ell}_1(w^*_{\mathrm{emp}}) \le \widehat{\ell}_1(0) = 1$ and $\|w^*_{\mathrm{emp}}\|_2 \le 2\sqrt{n_{\mathrm{blk}}} =: R_w$, while every canonical subgradient $g(w) := \frac{1}{n_{\mathrm{blk}}} Q^\top\sign\mspace{1.8mu}(Q w - Y_{B_k}) \in \partial\widehat{\ell}_1(w)$ satisfies $\|g(w)\|_2 \le 1$. By Fact~\ref{fact:aux_sgd} over $\{w \in \R^r : \|w\|_2 \le R_w\}$ with $T_{\mathrm{sgd}} = \lceil 1024\,n_{\mathrm{blk}}\eta_0^{-2}\rceil$, the ergodic average $\bar{w}$ satisfies
\[
\widehat{\ell}_1(\bar{w}) - \min_{p \in \mathcal{V}}\widehat{\mathcal{L}}_k(p) \;\le\; \frac{R_w}{\sqrt{T_{\mathrm{sgd}}}} \;\le\; \frac{2\sqrt{n_{\mathrm{blk}}}}{32\sqrt{n_{\mathrm{blk}}}\,\eta_0^{-1}} \;=\; \frac{\eta_0}{16}.
\]
Back-substituting $R_{\mathrm{QR}}\hat{c}_{\mathrm{piv}} = \bar{w}$ in $O(r^2)$ operations (with non-pivot entries of $\hat{c} \in \R^D$ set to $0$) gives $\hat{p}_k(x) := \sum_{j=1}^D \hat{c}_j\phi_j(x) \in \mathcal{V}$ satisfying $\widehat{\mathcal{L}}_k(\hat{p}_k) = \widehat{\ell}_1(\bar{w}) \le \widehat{\mathcal{L}}_k(p^*) + \frac{\eta_0}{16}$.

\paragraph{Step 2: Breakpoint threshold rounding.}
Let $\widehat{\err}_k(p, \theta) := \frac{1}{n_{\mathrm{blk}}}\sum_{i \in B_k}\mathbf{1}\{\sign\mspace{1.8mu}(p(X_i) - \theta) \neq Y_i\}$. Averaging Fact~\ref{fact:kkms_threshold} over $i \in B_k$ gives $\frac{1}{2}\int_{-1}^1 \widehat{\err}_k(\hat{p}_k, \theta)\,d\theta \le \frac{1}{2}\widehat{\mathcal{L}}_k(\hat{p}_k)$. Because each indicator $\theta \mapsto \mathbf{1}\{\hat{p}_k(X_i) \ge \theta\}$ is left-continuous and constant between sample values, the infimum over $[-1, 1]$ is attained on $\Theta_k := (\{\hat{p}_k(X_i) : i \in B_k\} \cap [-1, 1]) \cup \{\pm 1\}$. Sorting in $O(n_{\mathrm{blk}}\log n_{\mathrm{blk}})$ operations and selecting the smallest $\hat{\theta}_k \in \Theta_k$ attaining the minimum defines $h_k(x) := \sign\mspace{1.8mu}(\hat{p}_k(x) - \hat{\theta}_k)$ with $\widehat{\err}_k(\hat{p}_k, \hat{\theta}_k) \le \frac{1}{2}\widehat{\mathcal{L}}_k(\hat{p}_k)$.

\paragraph{Step 3: Pointwise-separable VC generalization and multi-block validation.}
Consider the countable rational subset $\mathcal{F}_0 := \{x \mapsto \sign\mspace{1.8mu}(\sum_{j=1}^D q_j\phi_j(x) - q_0) : (q_0, \dots, q_D) \in \Q^{D+1}\} \subseteq \mathcal{F}_{\mathcal{V}}$. Given any $p(x) = \sum_{j=1}^D c_j\phi_j(x) \in \mathcal{V}$ and $\theta \in \R$, choosing $q^{(m)} \in \Q^D$ with $\|q^{(m)} - c\|_2 \le m^{-2}$ and $q_0^{(m)} \in \Q \cap [\theta - \frac{2}{m}, \theta - \frac{1}{m}]$ ensures $\sign\mspace{1.8mu}(q^{(m)} \cdot \Phi(x) - q_0^{(m)}) \to \sign\mspace{1.8mu}(p(x) - \theta)$ pointwise on $\mathcal{X}$ (handling $c \cdot \Phi(x) - \theta = 0$ via $\frac{1}{m} - \frac{\|\Phi(x)\|_2}{m^2} > 0$ for large $m$). By Fact~\ref{fact:rademacher_vc}(b) ($\VC\mspace{1.8mu}(\mathcal{F}_{\mathcal{V}}) \le D + 1$) and $C_{\mathrm{blk}} \ge 8192\,C_{\mathrm{VC}}^2$,
\[
\E_{B_k}\left[\sup_{f \in \mathcal{F}_{\mathcal{V}}}\bigl|\widehat{\err}_k(f) - \Pr_{D_{\mathcal{Z}}}[f(X) \neq Y]\bigr|\right] \;\le\; C_{\mathrm{VC}}\sqrt{\frac{D + 2}{n_{\mathrm{blk}}}} \;\le\; \frac{\eta_0}{64}.
\]
Applying Markov's inequality (failure probability at most $\frac{1}{16}$) and taking a union bound with~\eqref{eq:l1-cheb} shows that on each block $k \in [K]$ independently, with probability at least $\frac{7}{8} \ge \frac{3}{4}$,
\[
\Pr_{D_{\mathcal{Z}}}\bigl[h_k(X) \neq Y\bigr] \;\le\; \widehat{\err}_k(\hat{p}_k, \hat{\theta}_k) + \frac{\eta_0}{4} \;\le\; \frac{1}{2}\left(L^* + \frac{7}{16}\eta_0 + \frac{1}{16}\eta_0\right) + \frac{\eta_0}{4} \;=\; \frac{1}{2} L^* + \frac{\eta_0}{2}.
\]
Across $K = \lceil 8\ln\mspace{1.8mu}(2/\delta_0)\rceil$ blocks, all $h_k$ exceed $\frac{1}{2} L^* + \frac{\eta_0}{2}$ with probability at most $(1/4)^K \le \frac{\delta_0}{2}$. Conditioned on $\{h_1, \dots, h_K\}$, Fact~\ref{fact:aux_conc}(a) and a union bound on the $n_{\mathrm{val}}$ validation draws bound uniform validation error by $\frac{\eta_0}{4}$ with probability at least $1 - \frac{\delta_0}{2}$, so selecting the smallest-index empirical validation minimizer $h := h_{k^*}$ achieves $\Pr_{D_{\mathcal{Z}}}[h(X) \neq Y] \le \frac{1}{2} L^* + \eta_0$ with probability at least $1 - \delta_0$.
\end{proof}

\subsection{Two-Shell Variational Equivalence and Admissible Scale Selection}\label{app:proof-twoshell-scales}

We now state and prove the variational equivalence and two-shell parameter calibration lemma invoked in Step~1 of Lemma~\ref{klem:twoshell_sq}.

\begin{lemma}[Variational Equivalence and Admissible Two-Shell Scale Selection]\label{lem:twoshell_scales}
Under Setting~\ref{set:quotient} and Definition~\ref{def:minimax_deg}, let $(\sigma, \varepsilon) \in (0, 1] \times (0, 1/8]$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item For every fixed $\alpha \in (0, 2]$, there exist constants $K^{\mathrm{up}}_\alpha \ge 1$ and $c_{\mathrm{var},\alpha} > 0$ depending solely on $(\alpha, C_*, c_*, c_1)$ such that $c_{\mathrm{var},\alpha} F_\alpha(\sigma, \varepsilon) \le M^*_\alpha(\sigma, \varepsilon) \le K^{\mathrm{up}}_\alpha F_\alpha(\sigma, \varepsilon)$ across $(0, 1] \times (0, 1/8]$, and $M^*_2(\sigma, \varepsilon) = m^*_{\calN}(\sigma, \varepsilon)$ identically.
\item For every fixed $\alpha \in (0, 2)$ (respectively fixed $p \ge 1$, writing $M^*_p := m^*_p$), there exist constants $c_{0,\alpha/p} \in (0, 1/8]$, $c'_{\alpha/p} \in (0, 1/40]$, and $A_{\mathrm{leak}} > 0$ such that for every $\sigma \in (0, 1]$ and $\varepsilon \in (0, c_{0,\alpha/p}]$, there exist $\tilde{\delta} \in (0, 1/4]$ and $S \ge 4$ satisfying $\frac{1}{2\sqrt{\tilde{\delta}}} \le A_{\mathrm{leak}}\varepsilon^{-1/2}$, $(1 - \tilde{\delta})\calN(0, I_d) + \tilde{\delta}\calN(0, S^2 I_d) \in \Wrot\mspace{1.2mu}(d)$ (respectively $\Dprot\mspace{1.2mu}(d)$), and
\[
2 \;\le\; m_{\mathrm{wit}} := \max\mspace{1.8mu}\bigl\{2,\, \lceil 20 c'_{\alpha/p} M^*_{\alpha/p}(\sigma, \varepsilon)\rceil\bigr\} \;\le\; \min\mspace{1.8mu}\bigl\{m^*_{\calN}(\sigma / S, 4\varepsilon / \tilde{\delta}),\; 2 M^*_{\alpha/p}(\sigma, \varepsilon)\bigr\}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Item~(1).} At $\alpha = 2$, $(\log\mspace{1.8mu}(2/\delta))^{\frac{1}{2} - \frac{1}{2}} = 1$ and $\delta \mapsto m^*_{\calN}(\sigma, \varepsilon/\delta)$ is non-decreasing on $[4\varepsilon, 1]$, so $M^*_2(\sigma, \varepsilon) = m^*_{\calN}(\sigma, \varepsilon)$ identically. Fix $\alpha \in (0, 2]$ and write $L_{\sigma,\varepsilon} := 1 + \log\mspace{1.8mu}(1 + \sigma/\varepsilon) \ge 1$. For any $\delta \in [4\varepsilon, 1]$, set $L_\delta := \log\mspace{1.8mu}(2/\delta) \ge \log 2$, $s := \sigma L_\delta^{\frac{1}{2} - \frac{1}{\alpha}}$, and $\eta := \frac{\varepsilon}{\delta} \ge \varepsilon$. By Lemma~\ref{klem:tapered_upper}(4), $\varepsilon^*(M; s) \le C_* / \sqrt{M}$ for all $M \ge 1$, so $m^*_{\calN}(s, \eta) \le \lceil C_*^2\eta^{-2}\rceil \le (C_*^2 + 1)\delta^2\varepsilon^{-2} \le (C_*^2 + 1)\varepsilon^{-2}$. If $\sigma \le \varepsilon$, then $F_\alpha(\sigma, \varepsilon) \ge \frac{1}{4}\varepsilon^{-2}$, giving $m^*_{\calN}(s, \eta) \le 4(C_*^2 + 1)F_\alpha(\sigma, \varepsilon)$; similarly, if $\sigma > \varepsilon$ and $L_\delta > 4 L_{\sigma,\varepsilon}$, then $\delta = 2 e^{-L_\delta} \le 2(1 + \sigma/\varepsilon)^{-4} \le \frac{2\varepsilon}{\sigma + \varepsilon}$, so $(C_*^2 + 1)\delta^2\varepsilon^{-2} \le 4(C_*^2 + 1)(\sigma + \varepsilon)^{-2} \le 4(C_*^2 + 1)F_\alpha(\sigma, \varepsilon)$. If instead $\sigma > \varepsilon$ and $L_\delta \le 4 L_{\sigma,\varepsilon}$, then $\frac{1}{\alpha} - \frac{1}{2} \ge 0$, $4 L_{\sigma,\varepsilon} \ge 4$, and $\sigma \le 1$ imply $\min\mspace{1.8mu}\{s^2, 1\} \ge \sigma^2(4 L_{\sigma,\varepsilon})^{1 - \frac{2}{\alpha}}$. Choosing $K^{\mathrm{up}}_{0,\alpha} \ge 16 C_*^2$ so that $\frac{c_* K^{\mathrm{up}}_{0,\alpha}}{4} 4^{1 - 2/\alpha} \ge 1$ and $\frac{2 C_* e^{-1}}{\sqrt{K^{\mathrm{up}}_{0,\alpha}}} \le 1$, Lemma~\ref{klem:tapered_upper}(4) at $M_1 := \bigl\lceil K^{\mathrm{up}}_{0,\alpha}\frac{L_{\sigma,\varepsilon}^{2/\alpha}}{(\sigma + \varepsilon)^2}\bigr\rceil \ge \frac{1}{4} K^{\mathrm{up}}_{0,\alpha}\sigma^{-2} L_{\sigma,\varepsilon}^{2/\alpha}$ gives $\varepsilon^*(M_1; s) \le \frac{2 C_* e^{-1}}{\sqrt{K^{\mathrm{up}}_{0,\alpha}}}\frac{\sigma}{1 + \sigma/\varepsilon} < \varepsilon \le \eta$. Thus $M^*_\alpha(\sigma, \varepsilon) \le K^{\mathrm{up}}_\alpha F_\alpha(\sigma, \varepsilon)$ with $K^{\mathrm{up}}_\alpha := \max\mspace{1.8mu}\{4(C_*^2 + 1), K^{\mathrm{up}}_{0,\alpha} + 4\}$.

For the lower bound in Item~(1), note that $\delta_{\mathrm{base}} := 2/e \in [4\varepsilon, 1]$ satisfies $s(\delta_{\mathrm{base}}) = \sigma \le 1$ and $\eta(\delta_{\mathrm{base}}) = \frac{e}{2}\varepsilon < \frac{1}{2} \le 2 A_\sigma$ (so $M^*_\alpha(\sigma, \varepsilon) \ge 1$ everywhere). Choose $V_{0,\alpha} \ge 16$ such that $(\log\mspace{1.8mu}(2 v))^{\frac{1}{\alpha} - \frac{1}{2}} \le \frac{1}{4} v^{1/2}$ for all $v \ge V_{0,\alpha}$, and set $U_\alpha := V_{0,\alpha}^2 \ge 256$. When $\sigma/\varepsilon \le U_\alpha$, evaluating at $\delta_{\mathrm{base}}$ via Lemma~\ref{klem:osc_lower}(2) gives $M^*_\alpha(\sigma, \varepsilon) \ge \frac{c_1}{(U_\alpha + 2)^2}\varepsilon^{-2} \ge \frac{c_1}{(U_\alpha + 2)^2} F_\alpha(\sigma, \varepsilon)$; when $\sigma/\varepsilon > U_\alpha$, evaluating at $\delta_* := \sqrt{\varepsilon/\sigma} \in [4\varepsilon, 1/16]$ (where $s(\delta_*) \le \sigma \le 1$, $\eta(\delta_*) = \sqrt{\varepsilon\sigma} < \frac{1}{16} < 2 A_{s(\delta_*)}$, and $\frac{s(\delta_*)}{\eta(\delta_*)} \ge 4(\sigma/\varepsilon)^{1/4} \ge 16$) via Lemma~\ref{klem:osc_lower}(2) yields $M^*_\alpha(\sigma, \varepsilon) \ge c_{\mathrm{var},\alpha} F_\alpha(\sigma, \varepsilon)$.

\emph{Item~(2), sub-Weibull case $\alpha \in (0, 2)$.} Set $\delta_0(\alpha) := \min\mspace{1.8mu}\{\frac{1}{64}, 2\exp\mspace{1.8mu}(-4^{\frac{2\alpha}{2-\alpha}})\}$, so every $\tilde{\delta} \in (0, \delta_0(\alpha)]$ gives $S := (\log\mspace{1.8mu}(2/\tilde{\delta}))^{\frac{1}{\alpha} - \frac{1}{2}} \ge 4$. Choose $V_\alpha \ge \max\mspace{1.8mu}\{16, \delta_0(\alpha)^{-1}\}$ such that $(\log\mspace{1.8mu}(2 v))^{\frac{1}{\alpha} - \frac{1}{2}} \le \frac{1}{4} v^{1/2}$ for $v \ge V_\alpha$, and set $U'_\alpha := V_\alpha^2$. For $\varepsilon \in (0, \delta_0(\alpha)/64]$, define $\tilde{\delta} := \delta_0(\alpha)$ if $\sigma/\varepsilon \le U'_\alpha$ and $\tilde{\delta} := \sqrt{\varepsilon/\sigma} \in [64\varepsilon, \delta_0(\alpha))$ if $\sigma/\varepsilon > U'_\alpha$ (so $\frac{1}{2\sqrt{\tilde{\delta}}} \le \frac{1}{16}\varepsilon^{-1/2} \le \frac{1}{8}\varepsilon^{-1/2}$, setting $A_{\mathrm{leak}} := \frac{1}{8}$). With $(s_{\mathrm{wit}}, \eta_{\mathrm{wit}}) := (\sigma/S, 4\varepsilon/\tilde{\delta})$ ($s_{\mathrm{wit}} \le 1/4$ and $\eta_{\mathrm{wit}} \le 1/16 < 2 A_{s_{\mathrm{wit}}}$), Lemma~\ref{klem:osc_lower}(2) gives $m^*_{\calN}(s_{\mathrm{wit}}, \eta_{\mathrm{wit}}) \ge c_{\mathrm{low},\alpha} F_\alpha(\sigma, \varepsilon)$ for a constant $c_{\mathrm{low},\alpha} > 0$. Choosing $c_{0,\alpha} \in (0, \delta_0(\alpha)/64]$ so that $c_{\mathrm{low},\alpha} F_\alpha(\sigma, \varepsilon) \ge 2$ on $(0, 1] \times (0, c_{0,\alpha}]$ and setting $c'_\alpha := \frac{c_{\mathrm{low},\alpha}}{40 K^{\mathrm{up}}_\alpha} \in (0, 1/40]$ ensures $2 \le m_{\mathrm{wit}} \le \min\mspace{1.8mu}\{m^*_{\calN}(s_{\mathrm{wit}}, \eta_{\mathrm{wit}}), 2 M^*_\alpha(\sigma, \varepsilon)\}$. Moreover, for $D_x := (1 - \tilde{\delta})\calN(0, I_d) + \tilde{\delta}\calN(0, S^2 I_d)$, if $t^\alpha \le 4\log 2$ then $2 e^{-t^\alpha/4} \ge 1 \ge \Pr\mspace{1.8mu}[|u \cdot X| > t]$; if $t^\alpha > 4\log 2$, combining Fact~\ref{fact:aux_dawson} ($\Pr\mspace{1.8mu}[|G| > s] \le e^{-s^2/2}$ for $s > 0$) with $\frac{t^2}{2} > \frac{t^\alpha}{4} + \log 2$ and Young's inequality $\log\mspace{1.8mu}(2/\tilde{\delta}) + \frac{t^2}{2 S^2} \ge \frac{1}{2} t^\alpha > \frac{t^\alpha}{4} + \log 2$ gives
\[
\Pr\mspace{1.8mu}\bigl[|u \cdot X| > t\bigr] \;\le\; (1 - \tilde{\delta})e^{-t^2/2} + \tilde{\delta} e^{-t^2/(2 S^2)} \;\le\; 2 e^{-t^\alpha/4},
\]
certifying $D_x \in \Wrot\mspace{1.2mu}(d)$.

\emph{Item~(2), heavy-tailed case $p \ge 1$.} For $(\sigma, \varepsilon) \in (0, 1] \times (0, 4^{-p-3}]$, define the outer mass $\tilde{\delta} := \min\mspace{1.8mu}\{4^{-p}, \allowbreak 16\,\varepsilon^{\frac{p}{p+1}}\sigma^{-\frac{p}{p+1}}\} \in [4^{-p}\varepsilon, 4^{-p}]$ (giving $A_{\mathrm{leak}} := 2^{p-1}$) and $S := \tilde{\delta}^{-1/p} \ge 4$, so $D_x := (1 - \tilde{\delta})\calN(0, I_d) + \allowbreak\tilde{\delta}\calN(0, S^2 I_d)$ satisfies $\E\mspace{1.8mu}[|u \cdot X|^p] = (1 - \tilde{\delta} + \tilde{\delta} S^p)\E\mspace{1.8mu}[|G|^p] \le 2\E\mspace{1.8mu}[|G|^p] \le B_p^p$ and belongs to $\Dprot\mspace{1.2mu}(d)$. With $(s_{\mathrm{wit}}, \eta_{\mathrm{wit}}) := (\sigma/S, 4\varepsilon/\tilde{\delta})$, when $\tilde{\delta} < 4^{-p}$ we have $s_{\mathrm{wit}} + \eta_{\mathrm{wit}} \le \frac{65}{4}\sigma^{\frac{p}{p+1}}\varepsilon^{\frac{1}{p+1}}$, whereas when $\tilde{\delta} = 4^{-p}$ we have the non-strict bound $\sigma \le 4^{p + 3 + 2/p}\varepsilon \le 4^{p+5}\varepsilon$ and thus $s_{\mathrm{wit}} + \eta_{\mathrm{wit}} \le 2\cdot 4^{p+4}\varepsilon$. By Lemma~\ref{klem:osc_lower}(2), $m^*_{\calN}(s_{\mathrm{wit}}, \eta_{\mathrm{wit}}) \ge c_{\mathrm{deg},p} m^*_p(\sigma, \varepsilon)$ holds for the positive constant $c_{\mathrm{deg},p} := \min\mspace{1.8mu}\{\frac{16 c_1}{65^2}, \frac{c_1}{4\cdot 16^{p+4}}\}$; setting $c_{0,p} := \min\mspace{1.8mu}\{4^{-p-3}, (2/c_{\mathrm{deg},p})^{-(p+1)/2}\}$ and $c'_p := \frac{1}{40} c_{\mathrm{deg},p}$ completes the proof.
\end{proof}

\subsection{Proof of \texorpdfstring{Lemma~\ref{lem:clipped_ptf}}{Lemma 5.6}: VC Bound, Clipped Approximation, and Pareto Divergence}\label{app:proof-clipped}

We next give the proof of Lemma~\ref{lem:clipped_ptf}, establishing measurable VC empirical risk minimization, Chebyshev--Skellam clipped univariate approximation, and Pareto moment divergence.

\begin{proof}[Proof of Lemma~\ref{lem:clipped_ptf}]
\emph{Proof Roadmap.} In Step~1, we establish measurable empirical $0$-$1$ risk minimization over $\mathcal{H}_d$ and apply Fact~\ref{fact:rademacher_vc}(b). In Step~2, we express the Chebyshev coefficients of $\erf\mspace{2mu}(\tilde{\Lambda} y)$ via the symmetric Skellam distribution of Fact~\ref{fact:aux_bhatt}(b) to prove the clipped univariate degree bound. In Step~3, we verify moment divergence on the Pareto scale mixture.

\paragraph{Step 1: Measurable empirical risk minimization and $O(d/\varepsilon^2)$ sample bound (Item~(1)).}
Consider the countable rational halfspace subclass $\mathcal{F}_{0,\mathcal{H}_d} := \{f_{q/\|q\|_2, q_0} : q \in \Q^d \setminus \{0\}, q_0 \in \Q\} = \{f^{(1)}, f^{(2)}, \dots\} \subseteq \mathcal{H}_d$. Given any $(w, t) \in \Sph^{d-1} \times \R$, choosing $q^{(m)} \in \Q^d$ with $\|q^{(m)} - w\|_2 \le \frac{1}{3 m^2}$ ($m \ge 1$, so $w^{(m)} := q^{(m)}/\|q^{(m)}\|_2$ satisfies $\|w^{(m)} - w\|_2 \le m^{-2}$) and $q_0^{(m)} \in \Q \cap [t - \frac{2}{m}, t - \frac{1}{m}]$ yields $f_{w^{(m)}, q_0^{(m)}}(x) \to f_{w,t}(x)$ pointwise on $\R^d$. Hence $\mathcal{H}_d$ is pointwise-separable on $(\R^d, \mathcal{B}(\R^d))$, and on any finite sample $S = ((X_1, Y_1), \dots, (X_n, Y_n))$ every $f \in \mathcal{H}_d$ agrees on $\{X_1, \dots, X_n\}$ with some $f^{(m)} \in \mathcal{F}_{0,\mathcal{H}_d}$. Selecting the smallest index $m^*(S) \in \N$ minimizing empirical $0$-$1$ error $\widehat{\err}_S(f^{(m)})$ defines a Borel-measurable empirical risk minimizer $h_S := f^{(m^*(S))} \in \mathcal{H}_d$ (computationally realizable in exponential time by enumerating all $2^n$ labelings of $\{X_1, \dots, X_n\}$ and testing strict/non-strict linear feasibility via linear programming). Combining $\opt_0(D) \le \opt_\sigma(D)$ (Lemma~\ref{lem:comparator_ineq}) with Fact~\ref{fact:rademacher_vc}(b) ($\VC\mspace{1.8mu}(\mathcal{H}_d) = d + 1$) and Markov's inequality shows that $n = O(d/\varepsilon^2)$ samples suffice for $\Pr_D[h_S(X) \neq Y] \le \opt_0(D) + \varepsilon \le \opt_\sigma(D) + \varepsilon$ with probability at least $2/3$.

\paragraph{Step 2: Chebyshev--Skellam uniform approximation and $1$D clipping (Item~(2)).}
Fix $p \ge 1$, $(\sigma, \varepsilon) \in (0, 1] \times (0, 1/8]$, $f_{w^*,t^*} \in \mathcal{H}_d$, and $W := w^* \cdot X$ satisfying $(\E\mspace{1.8mu}[|W|^p])^{1/p} \le B_p$. Set $R := B_p(4/\varepsilon)^{1/p} = \Theta_p(\varepsilon^{-1/p})$, so Markov's inequality gives $\Pr\mspace{1.8mu}[|W| > R] \le \frac{\varepsilon}{4}$. On $[-R, R]$, we approximate $F(w) := T_\sigma f_{t^*}(w) = \erf\mspace{2mu}\bigl(\frac{w - t^*}{\sqrt{2}\sigma}\bigr)$ uniformly within $\frac{\varepsilon}{2}$: if $|t^*| > R + \sigma\sqrt{2\log\mspace{1.8mu}(8/\varepsilon)}$, then $P \equiv -\sign\mspace{1.8mu}(t^*) \in \mathcal{P}_0$ already satisfies $\sup_{|w| \le R}|P(w) - F(w)| \le 2\Phi(-\sqrt{2\log\mspace{1.8mu}(8/\varepsilon)}) \le \frac{\varepsilon}{4}$ by Fact~\ref{fact:aux_dawson}.

Assume therefore that $|t^*| \le R + \sigma\sqrt{2\log\mspace{1.8mu}(8/\varepsilon)}$, set $W_{\max} := 2 R + \sigma\sqrt{2\log\mspace{1.8mu}(8/\varepsilon)}$ and $\tilde{\Lambda} := \frac{W_{\max}}{\sqrt{2}\sigma} > 1$, and define $y(w) := \frac{w - t^*}{W_{\max}} \in [-1, 1]$ for $w \in [-R, R]$, so $F(w) = \erf\mspace{2mu}(\tilde{\Lambda} y(w))$. Expanding $\erf\mspace{2mu}(\tilde{\Lambda}\cos\theta) = \sum_{j=0}^\infty a_{2j+1}\cos\mspace{1.8mu}((2j+1)\theta)$ and integrating by parts once with $z := \frac{1}{2}\tilde{\Lambda}^2$ yields
\[
a_{2j+1} \;=\; (-1)^j\frac{2\tilde{\Lambda}}{\sqrt{\pi}(2j + 1)}\bigl(p_j(z) + p_{j+1}(z)\bigr), \qquad p_n(z) \;:=\; \frac{1}{2\pi}\int_{-\pi}^\pi e^{-z(1 - \cos\psi)} e^{-i n\psi}\,d\psi.
\]
By Fact~\ref{fact:aux_bhatt}(b), $p_n(z) = \Pr\mspace{1.8mu}[X_{\mathrm{sk}} = n] \ge 0$ for the symmetric Skellam variable $X_{\mathrm{sk}}$, so for any $J \ge 2$, the degree-$(2J - 1)$ polynomial $P(w) := \sum_{j=0}^{J-1} a_{2j+1} T_{2j+1}(y(w))$ satisfies
\begin{align*}
\sup_{|w|\le R}\bigl|F(w) - P(w)\bigr| &\;\le\; \sum_{j=J}^\infty |a_{2j+1}| \;\le\; \frac{4\tilde{\Lambda}}{\sqrt{\pi}(2J + 1)}\,\Pr\mspace{1.8mu}\bigl[X_{\mathrm{sk}} \ge J\bigr] \\
&\;\le\; \frac{4\tilde{\Lambda}}{\sqrt{\pi}(2J + 1)}\exp\mspace{1.8mu}\left(-\min\mspace{1.8mu}\left\{\frac{J^2}{4 z},\; \frac{J}{2}\right\}\right).
\end{align*}
Choosing $J := \max\mspace{1.8mu}\bigl\{2, \lceil \frac{2\tilde{\Lambda}}{\sqrt{\pi}}\rceil, \lceil \tilde{\Lambda}\sqrt{2\log\mspace{1.8mu}(4/\varepsilon)}\rceil, \lceil 2\log\mspace{1.8mu}(4/\varepsilon)\rceil\bigr\}$ ensures $\sup_{|w|\le R}|F(w) - P(w)| < \frac{\varepsilon}{2}$ at degree $2J - 1 = O_p\bigl(\frac{\sqrt{\log\mspace{1.8mu}(1/\varepsilon)}}{\sigma\varepsilon^{1/p}} + \log\mspace{1.8mu}(1/\varepsilon)\bigr)$. Because $|\clip_{[-1,1]}(P(w)) - F(w)|$ is at most $\frac{\varepsilon}{2}$ on $[-R, R]$ and at most $2$ outside $[-R, R]$, we conclude that $\E_{D_x}[|\clip_{[-1,1]}(P(W)) - F(W)|] \le \frac{\varepsilon}{2} + 2\Pr\mspace{1.8mu}[|W| > R] \le \varepsilon$.

\paragraph{Step 3: Pareto scale mixture non-integrability (Item~(3)).}
For $X = c_p S G$ with $\Pr\mspace{1.8mu}[S > s] = s^{-(p + 1/2)}$ ($s \ge 1$) and $c_p = 2(2p + 1)^{-1/p} = 2(\E\mspace{1.8mu}[S^p])^{-1/p}$, $D_x$ is $O(d)$-invariant and $(\E\mspace{1.8mu}[|u \cdot X|^p])^{1/p} = c_p(\E\mspace{1.8mu}[S^p])^{1/p}(\E\mspace{1.8mu}[|G|^p])^{1/p} = B_p$, so $D_x \in \Dprot\mspace{1.2mu}(d)$. Yet for every $k \ge p + 1$, $\E\mspace{1.8mu}[S^k] = \int_1^\infty (p + \frac{1}{2})s^{k - p - 3/2}\,ds = \infty$, so any polynomial $P$ of degree $k \ge p + 1$ satisfies $\E_{D_x}[|P(w^* \cdot X)|] = \infty$ for every $w^* \in \Sph^{d-1}$.
\end{proof}

\subsection{Conditional \texorpdfstring{$\mathrm{GapSVP}$}{GapSVP} Transfer and Proof of \texorpdfstring{Proposition~\ref{wit:separations}}{Proposition 6.10}}\label{app:proof-gapsvp-sep}

We conclude by proving the conditional Boolean Turing-machine $\mathrm{GapSVP}$ transfer clause of Lemma~\ref{klem:veronese_sq}(3) and verifying the explicit witness families of Proposition~\ref{wit:separations}.

\begin{proof}[Proof of Item~(3) of Lemma~\ref{klem:veronese_sq}]
Fix any constant $C \ge 1$, let $C_{\mathrm{int}} := \lceil C \rceil$ and $c_{\mathrm{T}} \in \N$ be the integers of Fact~\ref{fact:unsmoothed_approx}(c), and set $k_{\mathrm{T}} := \lceil \frac{1}{2}\log_2(2\ln\mspace{1.8mu}(64 C_{\mathrm{int}}))\rceil \in \N$. Given $d$, construct in $O(\log d)$ bit-operations the dyadic rational scale
\[
\sigma(d) \;:=\; 2^{-(c_{\mathrm{T}}\lceil \log_2 d\rceil + k_{\mathrm{T}})} \;=\; \frac{1}{\poly\mspace{1.8mu}(d)}, \qquad \frac{1}{\sigma(d)} \;\ge\; d^{c_{\mathrm{T}}}\sqrt{2\ln\mspace{1.8mu}(64 C_{\mathrm{int}})},
\]
and set rational $\varepsilon := 1/8$. Every YES- and NO-distribution $D$ of Fact~\ref{fact:unsmoothed_approx}(c) has $\|X\|_2 \le 1$ almost surely, so $D_x \in \DsubG\mspace{1.2mu}(d)$; every YES-distribution satisfies $\opt_{\sigma(d)}(D) \le \frac{1}{32 C_{\mathrm{int}}} + \Phi(-d^{-c_{\mathrm{T}}}/\sigma(d)) \le \frac{3}{64 C}$ (by Fact~\ref{fact:aux_dawson}) and thus $C\cdot \opt_{\sigma(d)}(D) + \frac{1}{8} \le \frac{11}{64}$, whereas every NO-distribution has $\Pr_D[h(X) \neq Y] \ge \frac{31}{64}$ for all measurable $h$. Under Setting~\ref{set:quotient}, running a putative $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$-time Boolean Turing-machine PAC learner at $(\sigma(d), 1/8)$ and evaluating its returned circuit $\langle h \rangle$ on $256$ fresh rational-grid samples (accepting if empirical error is at most $\frac{21}{64}$) runs in $\poly\mspace{1.8mu}(d)$ bit-operations and distinguishes YES from NO with advantage exceeding $1/3$ by Fact~\ref{fact:aux_conc}(a), contradicting Fact~\ref{fact:unsmoothed_approx}(c).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{wit:separations}]
In Item~(1), the joint-curve asymptotic separations follow immediately from Theorem~\ref{thm:char1_gaussian}(2) and~(3). At $\sigma = 100$, Lemma~\ref{klem:tapered_upper}(1) gives $\varepsilon^*(0; 100) = \frac{2}{\pi}\arctan\mspace{1.8mu}(1/100) < 6.37 \times 10^{-3} < 10^{-2}$, certifying $m^*_{\calN}(100, 10^{-2}) = 0$. At $\eta = 10^{-5}$, Lemma~\ref{klem:tapered_upper}(3) gives $\varepsilon^*(2; 100) \le \frac{2}{3\pi\cdot 10^6} < 2.13 \times 10^{-7} < 10^{-5}$, while Lemma~\ref{klem:osc_lower}(3) ($b = \Phi^{-1}(3/4)$, $4 b\phi(b)\,\phi(1) > 0.2074$) gives
\[
\varepsilon^*(1; 100) \;\ge\; \frac{4 b\phi(b)\,\phi(1)}{10^4} - \frac{2}{3\pi\cdot 10^6} \;>\; 2.05 \times 10^{-5} \;>\; 10^{-5},
\]
certifying $m^*_{\calN}(100, 10^{-5}) = 2$.

Item~(2) follows directly by combining Lemma~\ref{klem:twoshell_sq}(2) along $\varepsilon_d = (\log d)^{-3}$ (where $m^*_2(1, \varepsilon_d) = (\log d)^2$ and $d \ge d_{\min,\mathrm{toy},2}(\varepsilon_d)$ for large $d$) with Theorem~\ref{thm:char2_tails}(2) and~(3) at $p = 2$ ($c_2 = \frac{2}{\sqrt{5}}$).

In Item~(3), $\E\mspace{1.8mu}[e^{\lambda u \cdot X}] = \cosh\mspace{1.8mu}(\lambda u_1)e^{\lambda^2(1 - u_1^2)/2} \le e^{\lambda^2/2}$ confirms $D_x \in \DsubG\mspace{1.2mu}(d)$, symmetry gives $\Pr_D[Y = +1] = 1/2$, and the feasible point $(w_0, t_0) := (0.1 e_1, 0) \in \mathcal{K}_0$ satisfies $Y(w_0 \cdot X - t_0)/0.1 = Y X_1$ (equal to $+1$ with probability $1 - \eta/2$ and $-1$ with probability $\eta/2$). Hence $\mathcal{L}_{0.1}(w_0, t_0) = \eta$, and~\eqref{eq:hinge-structural} yields $\Pr_D[h(X) \neq Y] \le \eta + \frac{5}{16}\varepsilon \le \frac{21}{128} < \frac{1}{2}$.
\end{proof}

\section{Extensions and Model Equivalences}\label{app:extensions}

In this final appendix, we establish three structural extensions complementing Theorems~\ref{thm:main1-informal}, \ref{thm:main2-informal}, and~\ref{thm:main3-informal}. In Section~\ref{app:ext-perturbed}, we prove that allowing the learner to output arbitrary randomized predictors or to inject Gaussian test-time perturbations $X + \sigma' Z$ cannot bypass any of our Statistical Query lower bounds. In Section~\ref{app:ext-large-sigma}, we complete the phase diagram of Theorem~\ref{thm:main2-informal} in the large-smoothing regime $\sigma > 1$ across heavy-tailed and sub-Weibull marginals. In Section~\ref{app:ext-sq-alg}, we show that our polynomial, spherical-shell, and conic hinge algorithms admit direct implementations in the adversarial $\STAT\mspace{1.8mu}(\tau)$ model, and thereby establish that every complexity transition in Table~\ref{tab:summary} holds tightly inside the Statistical Query model itself.

\subsection{Invariance of SQ Lower Bounds Under Perturbed-Test and Randomized Classifiers}\label{app:ext-perturbed}

In Definition~\ref{def:intro-smoothed}, the learner's output hypothesis $h : \R^d \to \{\pm 1\}$ is evaluated on unperturbed test examples via $\Pr_D[h(X) \neq Y] \le \opt_\sigma(D) + \varepsilon$. A natural question in smoothed learning~\citep{chandrasekaran2024smoothed,diakonikolas2026smoothed} is whether computational hardness weakens if the learner is also permitted to smooth its own predictions at test time (evaluating $h(X + \sigma' Z)$ for some learner-chosen scale $\sigma' \ge 0$, such as $\sigma' = \sigma$) or, more generally, to output a randomized predictor $\tilde{h} : \R^d \to [-1, 1]$ incurring expected classification error $\err_{\mathrm{rand}}(\tilde{h}; D) := \frac{1}{2}(1 - \E_{(X,Y)\sim D}[Y\,\tilde{h}(X)])$. Note that for any Boolean classifier $h : \R^d \to \{\pm 1\}$ and any test-time perturbation scale $\sigma' \ge 0$, setting $\tilde{h} := T_{\sigma'} h : \R^d \to [-1, 1]$ gives $\err_{\mathrm{rand}}(T_{\sigma'} h; D) = \err_{\sigma'}(h; D)$ identically.

\begin{proposition}[Perturbed-Test and Randomized-Predictor SQ Hardness Invariance]\label{prop:perturbed_test_sq}
Under Setting~\ref{set:quotient}, the Statistical Query lower bounds of Theorem~\ref{thm:char1_gaussian}(3) (on $\DN\mspace{1.2mu}(d)$), Theorem~\ref{thm:char2_tails}(1) and~(2) (on $\Wrot\mspace{1.2mu}(d)$ and $\Dprot\mspace{1.2mu}(d)$), and Theorem~\ref{thm:char3_approx}(2) (on $\DsubG\mspace{1.2mu}(d)$) remain valid with identical constants $(c_0, C_0, c'_\alpha, C_\alpha, c'_p, C_p, c_{\mathrm{Ver},2})$ and identical dimension thresholds against any adaptive randomized SQ learner that outputs a measurable randomized predictor $\tilde{h} : \R^d \to [-1, 1]$ achieving $\err_{\mathrm{rand}}(\tilde{h}; D) \le \opt_\sigma(D) + \varepsilon$ (or $\err_{\mathrm{rand}}(\tilde{h}; D_v) \le \frac{1}{2} - \exp\mspace{1.8mu}(-c_{\mathrm{Ver},2}(a\log d)^{16/13})$ in Theorem~\ref{thm:char3_approx}(2)). In particular, allowing the learner to evaluate $\err_{\sigma'}(h; D)$ at any adaptively chosen test-time smoothing scale $\sigma' \ge 0$ yields zero reduction in SQ query or tolerance complexity.
\end{proposition}
\begin{proof}
As shown in our proof of Fact~\ref{fact:feldman_sq}(b) in Appendix~\ref{app:aux-proofs}, the reference-oracle adversary bound
\[
\frac{2}{3} N \;\le\; Q\,\frac{\beta}{\tau_*^2 - \gamma} \;+\; \frac{\beta}{\theta_{\mathrm{out}}^2 - \gamma}
\]
holds for any adaptive randomized SQ learner outputting real-valued predictors $\tilde{h} : \mathcal{X} \to [-1, 1]$, provided $\E_{D_0}[Y \mid X] = 0$ almost surely and every valid output $\tilde{h}$ on $D_v$ satisfies $\E_{D_v}[Y\tilde{h}(X)] \ge \theta_{\mathrm{out}} > \sqrt{\gamma}$.

In Lemma~\ref{klem:osc_lower}(4) (where $\opt_\sigma(D_v) \le \frac{1}{2} - \frac{3}{2}\varepsilon$) and Lemma~\ref{klem:twoshell_sq} (where $\opt_\sigma(D_v) \le \frac{1}{2} - 2\varepsilon$), the condition $\frac{1}{2}(1 - \E_{D_v}[Y\tilde{h}(X)]) \le \opt_\sigma(D_v) + \varepsilon$ immediately implies $\E_{D_v}[Y\tilde{h}(X)] \ge \varepsilon$ and $\E_{D_v}[Y\tilde{h}(X)] \ge 2\varepsilon$, respectively, matching the exact values of $\theta_{\mathrm{out}}$ used in both proofs. Similarly, in Lemma~\ref{klem:veronese_sq}(2), every distribution $D_v$ on $\Sph^{d-1} \times \{\pm 1\}$ is the pushforward of $\tilde{D}_v$ on $\R^{m_0} \times \{\pm 1\}$ under $(x, y) \mapsto (Z_{d',\ell}(x), y)$; for any measurable $\tilde{h} : \R^d \to [-1, 1]$ (including $\tilde{h} = T_{\sigma'} h$, even though $z + \sigma' G$ leaves $\Sph^{d-1}$ when $\sigma' > 0$), the latent pullback $\tilde{h}_0(x) := \tilde{h}(Z_{d',\ell}(x))$ maps $\R^{m_0} \to [-1, 1]$ and satisfies $\E_{\tilde{D}_v}[Y\tilde{h}_0(X)] = 1 - 2\,\err_{\mathrm{rand}}(\tilde{h}; D_v) \ge 2\tau_* = \theta_{\mathrm{out}}$, while $\E_{\tilde{D}_0}[Y \mid X] = 0$. Hence all four SQ lower bounds carry over unchanged.
\end{proof}

\subsection{Large-Smoothing Regime (\texorpdfstring{$\sigma > 1$}{sigma > 1}) Beyond Gaussian Marginals}\label{app:ext-large-sigma}

While Theorem~\ref{thm:char1_gaussian} covers all $\sigma > 0$ under Gaussian marginals, Theorem~\ref{thm:char2_tails} focused on $\sigma \in (0, 1]$. We now complete the rotational sub-Weibull and heavy-tailed phase diagram across $\sigma > 1$, showing that dimension-free majority vote takes over at $\sigma = \Theta(1/\varepsilon)$ across any marginal with bounded directional absolute mean, and establishing matching PAC upper bounds and SQ lower bounds across the intermediate regime $1 < \sigma < O(1/\varepsilon)$.

\begin{proposition}[Large-Smoothing Phase Diagram for Heavy-Tailed and Sub-Weibull Marginals]\label{prop:large_sigma_tails}
Under Setting~\ref{set:quotient} and Definition~\ref{def:shell_basis}, let $d \ge 6$, $\sigma > 1$, and $\varepsilon \in (0, 1/8]$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \textbf{Universal large-smoothing collapse to majority vote:} Let $D$ be any distribution on $\R^d \times \{\pm 1\}$ (not required to be rotationally invariant) satisfying $\sup_{u \in \Sph^{d-1}}\E_{D_x}[|u \cdot X|] \le B_1^{\mathrm{dir}}$. Then
\[
\min_{s \in \{\pm 1\}}\Pr_D\bigl[Y \neq s\bigr] - \opt_\sigma(D) \;\le\; \frac{B_1^{\mathrm{dir}}}{\sqrt{2\pi}\,\sigma}.
\]
Consequently, whenever $\sigma \ge \sigma_{\mathrm{maj}}(B_1^{\mathrm{dir}}, \varepsilon) := \frac{4 B_1^{\mathrm{dir}}}{3\sqrt{2\pi}\,\varepsilon}$ (where $B_1^{\mathrm{dir}} = B_p$ on $\Dprot\mspace{1.2mu}(d)$ for $p \ge 1$, and $B_1^{\mathrm{dir}} = B_{1,\alpha} := 2\cdot 4^{1/\alpha}\Gamma(1 + 1/\alpha)$ on $\Wrot\mspace{1.2mu}(d)$ for $\alpha \in (0, 2]$), empirical majority vote over $n = O(\varepsilon^{-2})$ samples achieves $\Pr_D[h(X) \neq Y] \le \opt_\sigma(D) + \varepsilon$ with probability at least $2/3$.
\item \textbf{Tight intermediate rate on $\Dprot\mspace{1.2mu}(d)$ ($p \ge 1$):} Define
\[
m^{\mathrm{large}}_p(\sigma, \varepsilon) \;:=\; \sigma^{-\frac{2p}{p+1}}\varepsilon^{-\frac{2}{p+1}} \;+\; \left\lceil \frac{\log\mspace{1.8mu}\bigl(\max\mspace{1.8mu}\{e,\, e / (\sigma\varepsilon)\}\bigr)}{\log\mspace{1.8mu}(1 + \sigma^2)}\right\rceil.
\]
There exist constants $K^{\mathrm{large}}_p \ge 1$, $c^{\mathrm{large}}_p > 0$, $c_{0,p}^{\mathrm{large}} \in (0, 1/8]$, and $C^{\mathrm{large}}_p \ge 4096$ depending only on $p$ such that: (a) for all $1 < \sigma < \sigma_{\mathrm{maj}}(B_p, \varepsilon)$, Algorithm~\ref{alg:shell} at $\rho_{\max} = \max\mspace{1.8mu}\{2\rho_{\min}, \kappa_p\varepsilon^{-1/p}\}$ and uniform degree $M = \lceil K^{\mathrm{large}}_p m^{\mathrm{large}}_p(\sigma, \varepsilon)\rceil$ achieves $\opt_\sigma(D) + \varepsilon$ with probability at least $2/3$ across $\Dprot\mspace{1.2mu}(d)$ using $n = \tilde{O}_p(\varepsilon^{-3}\log\mspace{1.8mu}(e/\varepsilon))\,\binom{d+M}{M}$ samples and $\poly\mspace{1.8mu}(n, \binom{d+M}{M})$ operations; and (b) for all $\sigma > 1$, $\varepsilon \in (0, \min\mspace{1.8mu}\{\frac{2}{3} A_\sigma, c_{0,p}^{\mathrm{large}}\}]$, and $d \ge \min\mspace{1.8mu}\{k \in \N : k \ge \max\mspace{1.8mu}\{8, C^{\mathrm{large}}_p((m^{\mathrm{large}}_p\log k)^2 + \log\mspace{1.8mu}(1/\varepsilon)), (2/\varepsilon)^{1/(c^{\mathrm{large}}_p m^{\mathrm{large}}_p)}\}\}$, every randomized SQ learner on $\Dprot\mspace{1.2mu}(d)$ requires $Q \ge \exp\mspace{1.8mu}(c_0\sqrt{d})$ or $\tau < 2\,d^{-\Omega_p(m^{\mathrm{large}}_p(\sigma, \varepsilon))}$.
\item \textbf{Intermediate upper bound on $\Wrot\mspace{1.2mu}(d)$ ($\alpha \in (0, 2]$):} For all $1 < \sigma < \sigma_{\mathrm{maj}}(B_{1,\alpha}, \varepsilon)$ and $d \ge \max\mspace{1.8mu}\{6, \lceil C'_\alpha\log\mspace{1.8mu}(1/\varepsilon)\rceil\}$, setting $\tilde{\rho}_{\max} := \max\mspace{1.8mu}\{2\rho_{\min}, \kappa_\alpha\max\mspace{1.8mu}\{1, (\log\mspace{1.8mu}(32/\varepsilon))^{\frac{1}{\alpha} - \frac{1}{2}}\}\}$ and $u_\sigma := \sigma / \tilde{\rho}_{\max}$, Algorithm~\ref{alg:shell} achieves $\opt_\sigma(D) + \varepsilon$ with probability at least $2/3$ across $\Wrot\mspace{1.2mu}(d)$ at uniform shell degree
\[
M \;=\; \left\lceil K^{\mathrm{large}}_\alpha\left(\frac{(\log\mspace{1.8mu}(1/\varepsilon))^{2/\alpha}}{\sigma^2} \;+\; \left\lceil \frac{\log\mspace{1.8mu}\bigl(\max\mspace{1.8mu}\{e,\, e / (u_\sigma\varepsilon)\}\bigr)}{\log\mspace{1.8mu}(1 + u_\sigma^2)}\right\rceil\right)\right\rceil.
\]
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Item~(1).} For any comparator $f_{w^*,t^*} \in \mathcal{H}_d$, set $c_{t^*} := T_\sigma f_{t^*}(0) \in (-1, 1)$ and $\bar{g}(X) := \E_D[Y \mid X] \in [-1, 1]$. Since $\sup_{u \in \R}|(T_\sigma f_{t^*})'(u)| = \frac{2\phi(0)}{\sigma} = \sqrt{\frac{2}{\pi}}\,\frac{1}{\sigma}$, the mean value theorem gives $|T_\sigma f_{t^*}(w^* \cdot X) - c_{t^*}| \le \sqrt{\frac{2}{\pi}}\,\frac{|w^* \cdot X|}{\sigma}$ pointwise, and therefore
\[
\min_{s \in \{\pm 1\}}\Pr_D\bigl[Y \neq s\bigr] - \err_\sigma(f_{w^*,t^*}; D) \;\le\; \frac{1}{2}\E_{D_x}\bigl[\bigl|T_\sigma f_{t^*}(w^* \cdot X) - c_{t^*}\bigr|\bigr] \;\le\; \frac{B_1^{\mathrm{dir}}}{\sqrt{2\pi}\,\sigma}.
\]
Taking the supremum over $f_{w^*,t^*} \in \mathcal{H}_d$ proves the inequality; for $\sigma \ge \sigma_{\mathrm{maj}}(B_1^{\mathrm{dir}}, \varepsilon)$, this excess is at most $\frac{3}{4}\varepsilon$, and Fact~\ref{fact:aux_conc}(a) over $n = \lceil 32\varepsilon^{-2}\ln 6\rceil$ samples bounds estimation error by $\frac{1}{4}\varepsilon$ with probability at least $2/3$ (with $B_1^{\mathrm{dir}} \le B_p$ on $\Dprot\mspace{1.2mu}(d)$ by Jensen's inequality and $B_1^{\mathrm{dir}} \le \int_0^\infty 2 e^{-(t/4^{1/\alpha})^\alpha}\,dt = B_{1,\alpha}$ on $\Wrot\mspace{1.2mu}(d)$).

\emph{Item~(2), upper bound.} Fix $1 < \sigma < \sigma_{\mathrm{maj}}(B_p, \varepsilon)$ (so $\rho_{\min} = \frac{\sigma\varepsilon}{16} < \frac{B_p}{12\sqrt{2\pi}}$ and shell count $L = O_p(\varepsilon^{-1}\log\mspace{1.8mu}(e/\varepsilon))$), retain $\E\mspace{1.8mu}[R^p] \le \tilde{B}_p^p$ and $\Pr\mspace{1.8mu}[R \ge \rho_{\max}] \le \frac{\varepsilon}{8}$ from Step~3 of Lemma~\ref{klem:shell_pac}, and define $R_1 := \max\mspace{1.8mu}\{2, 2\tilde{B}_p\}$ together with $N := \bigl\lceil \frac{\log\mspace{1.8mu}(\max\mspace{1.8mu}\{e,\allowbreak e/(\sigma\varepsilon)\})}{\log\mspace{1.8mu}(1 + \sigma^2)}\bigr\rceil \ge 1$. Notice that $(1 + \sigma^2)^{-(N+1)} < \frac{\varepsilon}{e}$ holds identically for all $\sigma > 1$ and $\varepsilon > 0$ (both when $\sigma\varepsilon \ge e$, where $(1 + \sigma^2)^{-2} < \frac{1}{\sigma} \le \frac{\varepsilon}{e}$, and when $\sigma\varepsilon < e$, where $(1 + \sigma^2)^{-N} \le \frac{\sigma\varepsilon}{e}$ and $(1 + \sigma^2)^{-1} < \frac{1}{\sigma}$). Moreover, whenever $\sigma^p\varepsilon < 1$, the identity $(\sigma^p\varepsilon)^{-\frac{2}{p+1}} = \allowbreak\sigma^{-\frac{2p}{p+1}}\varepsilon^{-\frac{2}{p+1}}$ implies
\begin{equation}\label{eq:large-sigma-logdom}
\log\mspace{1.8mu}\left(\frac{1}{\sigma^p\varepsilon}\right) \;=\; \frac{p + 1}{2}\log\mspace{1.8mu}\Bigl(\sigma^{-\frac{2p}{p+1}}\varepsilon^{-\frac{2}{p+1}}\Bigr) \;\le\; \frac{p + 1}{2 e}\,\sigma^{-\frac{2p}{p+1}}\varepsilon^{-\frac{2}{p+1}}.
\end{equation}
If $\sigma \le 4 R_1$, then $\log\mspace{1.8mu}(1 + \sigma^2) \le \log\mspace{1.8mu}(1 + 16 R_1^2) = O_p(1)$, so $N = \Omega_p(\log\mspace{1.8mu}(e/\varepsilon))$ and~\eqref{eq:shell-radial-int} bounds $\E_{D_x}[|T_\sigma f_{w^*,t^*}(X) - P^*(X)|] \le \frac{23}{32}\varepsilon$ at $M = \lceil K^{\mathrm{large}}_p m^{\mathrm{large}}_p(\sigma, \varepsilon)\rceil$. If instead $\sigma > 4 R_1$, we use sharp Hermite truncation (Lemma~\ref{klem:tapered_upper}(3), error $(1 + s_\ell^2)^{-(M+1)/2}$) on shells with $s_\ell = \sigma/\rho_\ell > 1$ and Lemma~\ref{klem:tapered_upper}(4) on shells with $s_\ell \le 1$:
\begin{itemize}[leftmargin=1.8em]
\item On $\{R \le R_1\}$, we have $s_\ell \ge \frac{\sigma}{R_1} > 4$ and $1 + \sigma^2 < R_1^2(1 + \frac{\sigma^2}{R_1^2})$, so $\log\mspace{1.8mu}(1 + \sigma^2) < \bigl(1 + \frac{2\log R_1}{\log 17}\bigr)\log\mspace{1.8mu}(1 + \frac{\sigma^2}{R_1^2})$. Since $6 N \ge 2(N + 2)$ for all $N \ge 1$ and $1 + \sigma^2 > 65$, choosing $K^{\mathrm{large}}_p \ge 6\bigl(1 + \frac{2\log R_1}{\log 17}\bigr)$ ensures $2(1 + \frac{\sigma^2}{R_1^2})^{-(M+1)/2} < 2(1 + \sigma^2)^{-(N+2)} < \frac{2\varepsilon}{65 e} < \frac{\varepsilon}{16}$.
\item On $\{R_1 < R \le \sigma/4\}$, we have $s_\ell \ge \frac{\sigma}{R} \ge 4$ and $2(1 + s_\ell^2)^{-(M+1)/2} \le 2(R/\sigma)^{M+1} \le 2\cdot 4^{-(M+1-p)}(R/\sigma)^p$ for $M \ge \lceil p \rceil + 3$; taking expectations gives $2\tilde{B}_p^p 4^{-(M+1-p)}\sigma^{-p} \le \frac{\varepsilon}{16}$ for sufficiently large $K^{\mathrm{large}}_p$ via~\eqref{eq:large-sigma-logdom}.
\item On $\{\sigma/4 < R < \rho_{\max}\}$, integrating Lemma~\ref{klem:tapered_upper}(4) as in Step~3 of Lemma~\ref{klem:shell_pac} bounds the remainder by $2 C_*(\tilde{B}_p^p 4^p e^{-c_* M}\sigma^{-p} + \Gamma(\frac{p}{2} + 1)\tilde{B}_p^p M^{-\frac{p+1}{2}}(\frac{1}{4} c_*)^{-\frac{p}{2}}\sigma^{-p}) \le \frac{\varepsilon}{8}$ via~\eqref{eq:large-sigma-logdom}.
\end{itemize}
Applying Lemma~\ref{lem:unbounded_l1_gen} (Algorithm~\ref{alg:shell}) proves Item~(2)(a).

\emph{Item~(2), SQ lower bound.} Because $\calN(0, I_d) \in \Dprot\mspace{1.2mu}(d)$ for every $p \ge 1$ (since $B_p = 2(\E|G|^p)^{1/p} > (\E|G|^p)^{1/p}$), Lemma~\ref{klem:osc_lower}(3) and~(4) already force SQ degree $\Omega\bigl(\bigl\lceil \frac{\log\mspace{1.8mu}(1/(\sigma\varepsilon))}{\log\mspace{1.8mu}(1 + \sigma^2)}\bigr\rceil\bigr)$ across all $\sigma > 1$ and $\varepsilon \in (0, \frac{2}{3} A_\sigma] \cap (0, 1/8]$. Moreover, whenever $1 < \sigma \le 4^{-p-5}\varepsilon^{-1/p}$, setting $\tilde{\delta} := 16\,\varepsilon^{\frac{p}{p+1}}\sigma^{-\frac{p}{p+1}} \in (0, 4^{-p}]$ and $S := \tilde{\delta}^{-1/p} \ge 4\sigma$ yields $D_x = (1 - \tilde{\delta})\calN(0, I_d) + \tilde{\delta}\calN(0, S^2 I_d) \in \Dprot\mspace{1.2mu}(d)$ with effective outer-shell smoothing $s_{\mathrm{wit}} := \sigma / S \le 1/4$ and $s_{\mathrm{wit}} + \frac{4\varepsilon}{\tilde{\delta}} \le \frac{65}{4}\sigma^{\frac{p}{p+1}}\varepsilon^{\frac{1}{p+1}}$; repeating Step~1 of Lemma~\ref{klem:twoshell_sq} verbatim forces SQ degree $\Omega_p(\sigma^{-\frac{2p}{p+1}}\varepsilon^{-\frac{2}{p+1}})$. Because $\sigma^{-\frac{2p}{p+1}}\varepsilon^{-\frac{2}{p+1}} = (\sigma^p\varepsilon)^{-\frac{2}{p+1}} \le 4^{\frac{2p(p+5)}{p+1}} = O_p(1) \le O_p\bigl(\bigl\lceil \frac{\log\mspace{1.8mu}(1/(\sigma\varepsilon))}{\log\mspace{1.8mu}(1 + \sigma^2)}\bigr\rceil\bigr)$ whenever $\sigma > 4^{-p-5}\varepsilon^{-1/p}$ and $\varepsilon \le \frac{2}{3} A_\sigma$, taking the maximum of the Gaussian and two-shell lower bounds proves Item~(2)(b).

\emph{Item~(3).} On $\Wrot\mspace{1.2mu}(d)$ with $1 < \sigma < \sigma_{\mathrm{maj}}(B_{1,\alpha}, \varepsilon)$, Claim~\ref{clm:subweibull-radial} gives $\Pr\mspace{1.8mu}[R \ge \tilde{\rho}_{\max}] \le \frac{\varepsilon}{8}$. If $u_\sigma = \sigma/\tilde{\rho}_{\max} < 4$, then $\log\mspace{1.8mu}(1 + u_\sigma^2) < \log 17$ and $u_\sigma\varepsilon \le \sigma\varepsilon / 1 < \frac{4 B_{1,\alpha}}{3\sqrt{2\pi}}$, so the stated degree satisfies $M \ge \Omega_\alpha\bigl(\frac{(\log\mspace{1.8mu}(1/\varepsilon))^{2/\alpha}}{\sigma^2} + \log\mspace{1.8mu}(e/\varepsilon)\bigr)$ and Claim~\ref{clm:subweibull-radial} with~\eqref{eq:shell-radial-int} bounds the $L_1(D_x)$ error by $\frac{3}{4}\varepsilon$. If $u_\sigma \ge 4$, then every active shell $A_\ell$ ($\rho_\ell < \tilde{\rho}_{\max}$) has $s_\ell = \sigma/\rho_\ell > u_\sigma \ge 4$; setting $N_\alpha := \bigl\lceil \frac{\log\mspace{1.8mu}(\max\mspace{1.8mu}\{e, e/(u_\sigma\varepsilon)\})}{\log\mspace{1.8mu}(1 + u_\sigma^2)}\bigr\rceil \ge 1$ and $K^{\mathrm{large}}_\alpha \ge 6$ gives $2(1 + s_\ell^2)^{-(M+1)/2} < 2(1 + u_\sigma^2)^{-(N_\alpha + 2)} < \frac{2\varepsilon}{17 e} < \frac{\varepsilon}{16}$, so sharp Hermite truncation on each shell and Algorithm~\ref{alg:shell} achieve $\opt_\sigma(D) + \varepsilon$ with probability at least $2/3$.
\end{proof}

\subsection{Statistical Query Realizability of \texorpdfstring{Algorithms~\ref{alg:shell} and~\ref{alg:hinge}}{Algorithms 1 and 2}}\label{app:ext-sq-alg}

In Table~\ref{tab:summary}, our upper bounds were stated in the real-RAM PAC model while our unconditional lower bounds were proved in the adversarial $\STAT\mspace{1.8mu}(\tau)$ model. We now verify that our $L_1$-regression procedures (Theorem~\ref{thm:char1_gaussian}(2) and Algorithm~\ref{alg:shell}) and our proper conic $\sigma$-margin hinge learner (Algorithm~\ref{alg:hinge}) admit direct implementations using bounded $[-1, 1]$ queries to $\STAT_D(\tau)$ with matching complexity, establishing tight characterizations internal to the Statistical Query model.

\begin{lemma}[Adversarial $\STAT\mspace{1.8mu}(\tau)$ $L_1$-Regression over Uniformly Bounded Features]\label{lem:sq_bounded_l1}
Let $\Psi = (\psi_1, \dots, \psi_D) : \mathcal{X} \to \R^D$ ($D \ge 1$) be a measurable feature map satisfying $\|\Psi(x)\|_\infty \le B_\infty$ ($B_\infty \ge 1$) for all $x \in \mathcal{X}$, and let $D_{\mathcal{Z}}$ be any distribution on $\mathcal{X} \times \{\pm 1\}$ admitting $c^* \in \R^D$ with $\|c^*\|_2 \le R_c$ ($R_c \ge 1$) and $\E_{(X,Y)\sim D_{\mathcal{Z}}}[|c^* \cdot \Psi(X) - Y|] \le L^*$. For any $\eta_0 \in (0, 1/8]$, set $G_c := \sqrt{D}\,B_\infty$, $T_{\mathrm{SQ}} := \bigl\lceil \frac{64 R_c^2 G_c^2}{\eta_0^2}\bigr\rceil$, $K_\theta := \lceil 5\eta_0^{-1}\ln 3\rceil$, and $\tau_0 := \min\mspace{1.8mu}\bigl\{\frac{\eta_0}{4},\, \frac{\eta_0}{8 R_c G_c}\bigr\}$. Then there exists a randomized SQ algorithm making $Q = D T_{\mathrm{SQ}} + K_\theta$ queries to $\STAT_{D_{\mathcal{Z}}}(\tau_0)$ that outputs $h(x) = \sign\mspace{1.8mu}(\bar{c} \cdot \Psi(x) - \hat{\theta})$ satisfying $\Pr_{D_{\mathcal{Z}}}[h(X) \neq Y] \le \frac{1}{2} L^* + \eta_0$ with probability at least $2/3$ for every adversarial $\STAT_{D_{\mathcal{Z}}}(\tau_0)$ oracle.
\end{lemma}
\begin{proof}
Define the convex population objective $\mathcal{L}_1(c) := \E_{D_{\mathcal{Z}}}[|c \cdot \Psi(X) - Y|]$ over $\mathcal{B}_c := \{c \in \R^D : \|c\|_2 \le R_c\}$. At any $c \in \mathcal{B}_c$, the vector $g(c) \in \R^D$ with entries $g_j(c) := \E_{D_{\mathcal{Z}}}[\sign\mspace{1.8mu}(c \cdot \Psi(X) - Y)\,\psi_j(X)]$ belongs to $\partial\mathcal{L}_1(c)$ and satisfies $\|g(c)\|_2 \le G_c$. Because $|B_\infty^{-1}\sign\mspace{1.8mu}(c \cdot \Psi(x) - y)\,\psi_j(x)| \le 1$ everywhere on $\mathcal{X} \times \{\pm 1\}$, querying $q_j^{(c)}(x, y) := B_\infty^{-1}\sign\mspace{1.8mu}(c \cdot \Psi(x) - y)\,\psi_j(x)$ ($j \in [D]$) to $\STAT_{D_{\mathcal{Z}}}(\tau_0)$ and multiplying each response by $B_\infty$ produces an inexact subgradient $\hat{g}(c)$ satisfying $\|\hat{g}(c) - g(c)\|_2 \le G_c\tau_0 =: \Delta_g$ and $\|\hat{g}(c)\|_2 \le 2 G_c$.

Initialize $c^{(0)} := 0 \in \mathcal{B}_c$ and update $c^{(t+1)} := \Pi_{\mathcal{B}_c}(c^{(t)} - \alpha_{\mathrm{lr}}\hat{g}(c^{(t)}))$ for $t = 0, \dots, T_{\mathrm{SQ}} - 1$ with step size $\alpha_{\mathrm{lr}} := \frac{R_c}{2 G_c\sqrt{T_{\mathrm{SQ}}}}$. Using $\|c^{(t+1)} - c^*\|_2^2 \le \|c^{(t)} - c^*\|_2^2 - 2\alpha_{\mathrm{lr}}\langle \hat{g}(c^{(t)}), c^{(t)} - c^*\rangle + 4\alpha_{\mathrm{lr}}^2 G_c^2$ together with $\mathcal{L}_1(c^{(t)}) - \mathcal{L}_1(c^*) \le \langle g(c^{(t)}), c^{(t)} - c^*\rangle \le \langle \hat{g}(c^{(t)}), c^{(t)} - c^*\rangle + 2 R_c\Delta_g$, averaging across $t = 0, \dots, T_{\mathrm{SQ}} - 1$ shows that $\bar{c} := \frac{1}{T_{\mathrm{SQ}}}\sum_{t=0}^{T_{\mathrm{SQ}}-1} c^{(t)} \in \mathcal{B}_c$ satisfies
\[
\mathcal{L}_1(\bar{c}) - \mathcal{L}_1(c^*) \;\le\; \frac{2 R_c G_c}{\sqrt{T_{\mathrm{SQ}}}} + 2 R_c\Delta_g \;\le\; \frac{\eta_0}{4} + \frac{\eta_0}{4} \;=\; \frac{\eta_0}{2}.
\]

Next, set $\hat{p}(x) := \bar{c} \cdot \Psi(x)$ and draw $K_\theta$ independent thresholds $\Theta_1, \dots, \Theta_{K_\theta} \sim \Unif\mspace{1.8mu}([-1, 1])$. For $\Theta \sim \Unif\mspace{1.8mu}([-1, 1])$, Fact~\ref{fact:kkms_threshold} gives $\mu := \E_\Theta[\Pr_{D_{\mathcal{Z}}}[\sign\mspace{1.8mu}(\hat{p}(X) - \Theta) \neq Y]] \le \frac{1}{2}\mathcal{L}_1(\bar{c}) \le \frac{1}{2} L^* + \frac{\eta_0}{4}$. Because $Z := \Pr_{D_{\mathcal{Z}}}[\sign\mspace{1.8mu}(\hat{p}(X) - \Theta) \neq Y]$ lies in $[0, 1]$, we have $\mu \ge (\mu + \frac{\eta_0}{4})\Pr_\Theta[Z > \mu + \frac{\eta_0}{4}]$ and thus $\Pr_\Theta[Z \le \mu + \frac{\eta_0}{4}] \ge \frac{\eta_0 / 4}{\mu + \eta_0 / 4} \ge \frac{\eta_0}{5}$. Consequently, with probability at least $1 - (1 - \eta_0/5)^{K_\theta} \ge \frac{2}{3}$, at least one $\Theta_r$ ($r \in [K_\theta]$) satisfies $\Pr_{D_{\mathcal{Z}}}[\sign\mspace{1.8mu}(\hat{p}(X) - \Theta_r) \neq Y] \le \frac{1}{2} L^* + \frac{\eta_0}{2}$. Querying $q_{\mathrm{err},r}(x, y) := \mathbf{1}\{\sign\mspace{1.8mu}(\hat{p}(x) - \Theta_r) \neq y\} \in [0, 1]$ ($r \in [K_\theta]$) to $\STAT_{D_{\mathcal{Z}}}(\tau_0)$ (since $\tau_0 \le \frac{\eta_0}{4}$) and selecting the smallest-response threshold $\hat{\theta} := \Theta_{r^*}$ yields $\Pr_{D_{\mathcal{Z}}}[\sign\mspace{1.8mu}(\hat{p}(X) - \hat{\theta}) \neq Y] \le \frac{1}{2} L^* + \eta_0$.
\end{proof}

\begin{proposition}[Pure-SQ Realizability of Gaussian, Shell, and Conic Hinge Learners]\label{prop:sq_realizability}
Under Setting~\ref{set:quotient}, let $d \ge 6$ and $\varepsilon \in (0, 1/8]$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \textbf{Gaussian marginals ($\DN\mspace{1.2mu}(d)$, all $\sigma > 0$):} At degree $m = \widehat{m}_{\calN}(\sigma, \varepsilon)$ from Theorem~\ref{thm:char1_gaussian}(2), there is a randomized SQ algorithm achieving $\Pr_D[h(X) \neq Y] \le \opt_\sigma(D) + \varepsilon$ with probability at least $2/3$ using $Q = 2$ queries of tolerance $\tau = \varepsilon/8$ when $m = 0$, and $Q = (d\log\mspace{1.8mu}(d/\varepsilon))^{O(m)}\varepsilon^{-2}$ queries of tolerance $\tau = \varepsilon\,(d\log\mspace{1.8mu}(d/\varepsilon))^{-O(m)}$ when $m \ge 1$.
\item \textbf{Rotational sub-Weibull and heavy-tailed marginals ($\Wrot\mspace{1.2mu}(d)$ and $\Dprot\mspace{1.2mu}(d)$, $\sigma \in (0, 1]$):} At the uniform shell degree $M$ and shell count $L = O_{\alpha,p}(\varepsilon^{-1}\log\mspace{1.8mu}(e/(\sigma\varepsilon)))$ of Theorem~\ref{thm:char2_tails}(1) and~(2) (with $d \ge \max\mspace{1.8mu}\{6, \lceil C'_\alpha\log\mspace{1.8mu}(1/\varepsilon)\rceil\}$ on $\Wrot\mspace{1.2mu}(d)$), there is a randomized SQ algorithm achieving $\opt_\sigma(D) + \varepsilon$ with probability at least $2/3$ using $Q = \poly\mspace{1.8mu}(L, 1/\varepsilon)\,d^{O(M)}$ queries and tolerance $\tau = \poly\mspace{1.8mu}(1/L, \varepsilon)\,d^{-O(M)}$.
\item \textbf{Proper conic $\sigma$-margin hinge learning on $\DsubG\mspace{1.2mu}(d)$ (all $\sigma > 0$):} There is a deterministic SQ algorithm making $Q = \poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ queries of tolerance $\tau = 1/\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ that outputs a proper halfspace $h \in \mathcal{H}_d$ achieving
\[
\Pr_D\bigl[h(X) \neq Y\bigr] \;\le\; C_{\mathrm{h}}\left(1 + \frac{1}{\sigma}\right)\opt_\sigma(D)\,\sqrt{\log\mspace{1.8mu}\bigl(e/\opt_\sigma(D)\bigr)} + \varepsilon.
\]
\end{enumerate}
\end{proposition}
\begin{proof}
Observe by induction on the normalized Hermite recurrence $h_{k+1}(u) = \frac{1}{\sqrt{k+1}} u h_k(u) - \sqrt{\frac{k}{k+1}} h_{k-1}(u)$ that the sum of absolute univariate monomial coefficients of $h_k$ is at most $2^k$ for all $k \ge 0$, while for any $w^* \in \Sph^{d-1}$ the expansion of $(w^* \cdot z)^r$ ($r \le M$) has $\ell_1$ multi-index coefficient sum $\|w^*\|_1^r \le d^{r/2}$. Thus any $P(u) = \sum_{k=0}^M b_k h_k(u)$ with $\sum_{k=0}^M b_k^2 \le 2$ expands as $P(w^* \cdot z) = \sum_{|\nu| \le M} c_\nu z^\nu$ with $\|c\|_2 \le \|c\|_1 \le \sqrt{2(M + 1)}\,(2\sqrt{d})^M \le 2(4\sqrt{d})^M$.

In Item~(1), when $m = 0$ ($\varepsilon \ge \frac{4}{3} A_\sigma$), querying $\Pr_D[Y \neq +1]$ and $\Pr_D[Y \neq -1]$ within tolerance $\varepsilon/8$ suffices by Lemma~\ref{klem:tapered_upper}(1). When $m \ge 1$, set $\mathcal{B}_\infty := \{x \in \R^d : \|x\|_\infty \le B_{\calN}\}$ with $B_{\calN} := 2\sqrt{\log\mspace{1.8mu}(256 d / \varepsilon^2)}$ ($\Pr_{X \sim \calN(0, I_d)}[X \notin \mathcal{B}_\infty] \le \frac{\varepsilon^2}{256}$ by Fact~\ref{fact:aux_dawson}) and $\Psi_{\calN}(x) := (\mathbf{1}_{\mathcal{B}_\infty}(x)\,x^\nu)_{|\nu| \le m}$, which satisfies $\|\Psi_{\calN}(x)\|_\infty \le B_{\calN}^m$. By Theorem~\ref{thm:char1_gaussian}(2) at accuracy $\varepsilon/2$ and Cauchy--Schwarz ($\E\mspace{1.8mu}[\mathbf{1}\{X \notin \mathcal{B}_\infty\}|p^*(X)|] \le \frac{\sqrt{2}\,\varepsilon}{16} < \frac{\varepsilon}{8}$), the truncated target $\mathbf{1}_{\mathcal{B}_\infty}(x)\,p^*(x) = c^* \cdot \Psi_{\calN}(x)$ has $L_1(D)$ error at most $2\,\opt_\sigma(D) + \varepsilon =: L^*$ and $\|c^*\|_2 \le 2(4\sqrt{d})^m$, so Lemma~\ref{lem:sq_bounded_l1} at $\eta_0 = \varepsilon/2$ yields Item~(1).

In Item~(2), every active shell vector $\tilde{x}$ in Definition~\ref{def:shell_basis} already lies on $\sqrt{d-3}\,\Sph^{d-1}$, so the unreduced shell feature map $\widetilde{\Phi}_{M,L}(x) := (\mathbf{1}_{A_{\mathrm{in}}}(x), \mathbf{1}_{A_{\mathrm{out}}}(x), \{\mathbf{1}_{A_\ell}(x)\,\tilde{x}^\nu : \ell \in [L], |\nu| \le M\})$ of dimension $\widetilde{D}_{M,L} = 2 + L\binom{d+M}{M}$ satisfies $\|\widetilde{\Phi}_{M,L}(x)\|_\infty \le d^{M/2}$ pointwise on all of $\R^d$ without input truncation. Applying Lemma~\ref{klem:shell_pac} at accuracy $\varepsilon/2$ supplies $P^* = c^* \cdot \widetilde{\Phi}_{M,L}$ with $L_1(D)$ risk at most $2\,\opt_\sigma(D) + \frac{\varepsilon}{2}$ and $\|c^*\|_2 \le \sqrt{2 + 4 L(4\sqrt{d})^{2M}}$, so Lemma~\ref{lem:sq_bounded_l1} at $\eta_0 = \frac{3}{4}\varepsilon$ proves Item~(2).

In Item~(3), with $(R_0, R_1, \mathcal{K}_0)$ from Definition~\ref{def:conic_hinge}, define the Euclidean norm cutoff
\[
B_X \;:=\; 2\sqrt{d\,\log\mspace{1.8mu}\left(\frac{64(2 d A_0 + 3 d^2 / \sigma)}{\varepsilon}\right)}, \qquad A_0 \;:=\; 1 + \frac{R_0}{\sigma}.
\]
For $D_x \in \DsubG\mspace{1.2mu}(d)$, a union bound across $j \in [d]$ gives $\Pr\mspace{1.8mu}[\|X\|_2 > s] \le 2 d e^{-s^2/(2 d)}$, so integrating by parts bounds $0 \le \mathcal{L}_\sigma(w, t) - \widetilde{\mathcal{L}}_\sigma(w, t) \le \frac{\varepsilon}{64}$ uniformly over $(w, t) \in \mathcal{K}_0$ for the truncated surrogate
\[
\widetilde{\mathcal{L}}_\sigma(w, t) \;:=\; \E_D\left[\mathbf{1}\bigl\{\|X\|_2 \le B_X\bigr\}\,\max\mspace{1.8mu}\left\{0,\; 1 - \frac{Y(w \cdot X - t)}{\sigma}\right\}\right].
\]
Each subgradient coordinate of $\widetilde{\mathcal{L}}_\sigma$ has integrand bounded pointwise by $\frac{\max\mspace{1.8mu}\{1, B_X\}}{\sigma}$, so $d + 1$ rescaled $[-1, 1]$ queries to $\STAT_D(\tau_1)$ implement an inexact subgradient step on $\mathcal{K}_0$ with Euclidean error at most $\frac{\sqrt{d + 1}\,B_X}{\sigma}\tau_1$. Running $\poly\mspace{1.8mu}(d, 1/\sigma, 1/\varepsilon)$ inexact projected subgradient steps to optimize $\widetilde{\mathcal{L}}_\sigma$ within $\frac{\varepsilon}{8}$ on $\mathcal{K}_0$, rescaling $(\hat{w}, \hat{t})$ jointly as in Algorithm~\ref{alg:hinge}, and making at most $3$ queries $q_{h'}(x, y) := \mathbf{1}\{h'(x) \neq y\}$ at tolerance $\frac{\varepsilon}{16}$ across $\mathcal{C}_{\mathrm{cand}}$ establishes~\eqref{eq:hinge-structural} deterministically, from which the proof of Lemma~\ref{klem:hinge_pac} yields the stated comparator bound.
\end{proof}

\end{document}